\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage[margin=1.04in]{geometry}
\usepackage[titles]{tocloft}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{nosep}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathcal H}
\newcommand{\id}{\mathbf1}
\newcommand{\ex}{H_{\rm ex}}
\newcommand{\ee}{e_{\rm f}}
\newcommand{\Ztwo}{\mathbb Z_2}
\newcommand{\flatf}{\mathrm f}
\newcommand{\nrot}{\mathcal N}
\newcommand{\av}[1]{\left\langle #1\right\rangle_{\!k}}

\title{Vortex Mass, Chiral Stability, and Magnetic-Field Gaps\\
in the Kitaev Honeycomb Model}
\author{Yuanda Xu\thanks{Correspondence to \texttt{yuanda@math.princeton.edu}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In Kitaev's honeycomb model, one spin flip creates an adjacent vortex
pair or hops a vortex across a bond, so the shortest time-reversal-odd
return to zero flux takes three flips around a triangle. We prove this
sets the gap of the full isotropic spin-$1/2$ model (exchange $J$, no
plaquette penalty): taking $L\to\infty$ first on size-$L$ tori, a weak
fixed-direction uniform field ($h_xh_yh_z\ne0$) isolates three locally
indistinguishable ground states of splitting $O(L^{-\infty})$, with gap
asymptotic to $6\sqrt3\,\mathcal K_3|h_xh_yh_z|/J^2$
($\mathcal K_3>289.20$). Of the four spin structures, only the doubly
periodic vacuum has non-physical parity; one quasiparticle repairs it
and supplies the fourth level.

Two effects could overwhelm this cubic scale: first-order vortex
hopping, and second-order four-fermion interactions parametrically
larger than the gap. We show that exchange alone imposes a positive cost
per vortex even in arbitrarily dilute configurations, and that the
$O(s^2)$ Dirac-cone phase space below an intermediate scale $s$
suppresses scattering below the cubic mass. Both intermediate steps use
the single-reversed-bond many-body resolvent; we prove that
$\mathcal K_3$ exceeds twice the static adjacent-pair estimate, even
including the four-Majorana Y-star.

For the unpenalized static chiral model (coupling $K$), we prove
full-spin stability for $0<|K|/J\le 2/5$ and instability to the
$\pi$-flux crystal for $|K|/J\ge 1.31$. With a plaquette penalty $J_W$,
Y-star Wick contraction enhances Kitaev's bare mass by over $52\%$;
constructive renormalization establishes this gap in the joint
field--volume limit to the inverse-mass scale (up to logarithms), while
normal forms cover sublinear penalties and periodic textures with
vanishing on-site $h_xh_yh_z$.
\end{abstract}

\setcounter{tocdepth}{2}
{\small\tableofcontents}
\newpage

\section{Introduction and main results}\label{sec:intro}

\subsection{Why a cubic gap?}
Consider two hexagons sharing an $a$-bond in Kitaev's honeycomb
model~\cite{kitaev}. Acting with $\sigma_j^a$ at either endpoint
reverses both plaquette fluxes, creating an adjacent vortex pair when
both hexagons are empty, annihilating an existing pair, or hopping a
vortex across the bond. Starting from the vortex-free sector, a second
flip on the same bond can restore the fluxes, but this two-step process
is even under time reversal. The shortest odd-length return takes the
virtual pair around a primal site $j$: one flip creates the pair, a
second moves one vortex onto the third incident hexagon, and a third
annihilates it. Because the three bonds meeting at $j$ have distinct
colors $x,y,z$, the amplitude carries the product $h_xh_yh_z$, giving
the mechanism behind Kitaev's cubic gap prediction~\cite[\S6.1]{kitaev}.

Whether this third-order process actually governs the gap of the full
spin Hamiltonian does not follow automatically. Once vortices are present, a
single spin flip moves them at first order in the field; even inside the
vortex-free sector, two flips generate second-order interactions that
are parametrically larger than the cubic scale.
Theorem~\ref{thm:unpenalized} establishes that the cubic law survives
both effects in the isotropic model with no added plaquette penalty, and
identifies its exact asymptotic prefactor and the quasiparticle
character of the fourth spin level.

\subsection{The weak-field spin gap}
Consider a rectangular torus $\Lambda=\ZZ/L_1\ZZ\times\ZZ/L_2\ZZ$ of $N=L_1L_2$
unit cells with $L=\min(L_1,L_2)\ge 2$ and bounded aspect ratio
$\max(L_1,L_2)/L\le\rho_0$. Distances and boxes $B_r(x)$ are measured in unit
cells in the $\ell^\infty$ metric. Each cell $r=(r_1,r_2)$ contains two
spin-$1/2$ sites $A_r,B_r$, giving Hilbert space $\HH=(\CC^2)^{\otimes 2N}$.
Nearest-neighbor bonds $e=\langle ij\rangle_a$ of colors $a\in\{x,y,z\}$ connect
$A_r$ to $B_{r+e_1}$, $B_{r+e_2}$, and $B_r$, respectively. Write
$n_a(i)$ for the $a$-neighbor of $i$, $B_e=\sigma_i^a\sigma_j^a$ for
the bond operator and $T_{\rm ex}=-J\sum_e B_e$ for the exchange, $J>0$.
The cyclic product of the six bonds around a hexagon $p$ is its flux
$W_p$. A vortex is a plaquette with $W_p=-1$.

Let $D=\sum_p(1-W_p)/2$ count vortices. We include a tunable energy
$J_W\ge0$ per vortex to compare the physical model ($J_W=0$) with a
regime in which an intermediate pair has a known leading energy:
\begin{equation}
 H_{\rm Z}(\mathbf h)=J_W D+T_{\rm ex}-\sum_{i,a}h_a\sigma_i^a,\qquad
 t=\frac{\|\mathbf h\|_\infty}{J},\quad W=\frac{J_W}{J}.
 \label{eq:generalfield}
\end{equation}
We use $O(L^{-\infty})$ for decay faster than every inverse power of $L$.

\begin{theorem}[Zero-penalty weak-field gap]\label{thm:unpenalized}
Fix $J>0$ and an aspect bound $\max(L_1,L_2)/L\le\rho_0$, and set $J_W=0$ in
\eqref{eq:generalfield}. There exist constants $t_0,C>0$ such that for every
spatially uniform field
\[
 h_a=Jtr_a,\qquad 0<t<t_0,\qquad
 \max_a|r_a|=1,\qquad |r_xr_yr_z|\ge t^{1/20},
\]
the ordered full-spin eigenvalues $E_1\le E_2\le\cdots$ of
$H_{\rm Z}(\mathbf h)$ on $\HH=(\CC^2)^{\otimes 2N}$ satisfy
\begin{equation}
 \limsup_{L\to\infty}
 \left|\frac{E_4-E_3}{6\sqrt3\,\mathcal K_3 |h_xh_yh_z|/J^2}
                     -1\right|\le C t^{1/20},
 \qquad \mathcal K_3>289.20 .                             \label{eq:zerogap}
\end{equation}
Here $\mathcal K_3$ is the limiting cubic Wick coefficient of
Proposition~\ref{prop:zerocubic}. The lowest three levels have width
$O_{t,r}(J L^{-\infty})$. Their projection $P_{\rm gs}$ satisfies
\[
 \inf_{z\in\CC}\|P_{\rm gs}OP_{\rm gs}-zP_{\rm gs}\|
 \le \|O\|\,O_{t,r}(L^{-\infty})
\]
for every spin observable $O$ supported in a box of radius $\kappa L$,
with some $\kappa>0$.
The same conclusions hold for $h_{i,a}=Jt\,s_{i,a}r_a+b_{i,a}$ with any sign
pattern obeying $s_{i,a}=\pm1$, $\prod_a s_{i,a}=1$, $s_{i,a}=s_{n_a(i),a}$ and
any perturbation $\max_{i,a}|b_{i,a}|/J\le t^{B_0}$ for a sufficiently large
fixed $B_0$, with the original uniform components in \eqref{eq:zerogap}.
\end{theorem}

\paragraph{The fourth spin level and torus parity.}
On the vortex-free torus, the free Majorana matter fermions admit four
choices of periodic or antiperiodic boundary conditions. In three of
these sectors the unconstrained Fock vacuum has the fermion parity
required of a physical spin state, so every physical excitation requires
at least two quasiparticles. In the doubly periodic sector, by contrast,
the vacuum itself lies in the non-physical parity block, and exciting a
single quasiparticle restores physical parity. As the four vacuum
energies coalesce in the large-volume limit, this periodic
one-quasiparticle state supplies the fourth spin level. Indeed, in the
rotated frame of Section~\ref{sec:below}, the weight of the fourth
eigenvector outside the periodic one-quasiparticle subspace has
large-volume $\limsup$ at most $O(t^{1/20})$.

Taking $L\to\infty$ at fixed field resolves the displaced Dirac cones
below the finite-size momentum spacing and twist splitting, down to
field directions approaching a coordinate plane: for
$r=(1,1,t^{1/20})$, the leading gap is $6\sqrt3\,\mathcal K_3 J t^{61/20}$.

\paragraph{Mobile vortices.}
At zero field, each configuration of plaquette fluxes and torus Wilson
loops defines a free Majorana Hamiltonian. Although the vortex-free
spectrum hosts two gapless Dirac cones, creating an adjacent vortex pair
still costs finite energy. Because a single spin flip can hop a vortex
to at most six neighboring plaquettes, the total kinetic energy of real
vortices grows at most linearly with the vortex count $D$; stability
against first-order hopping therefore hinges on a strictly positive
energy cost \emph{per vortex}, uniform over arbitrary clustered or
arbitrarily dilute configurations.

\paragraph{Virtual propagation and Dirac phase space.}
While a virtual pair is present, the matter fermions propagate in a
modified exchange Hamiltonian. Conjugation by the spin flip $\sigma_j^a$
reverses the two exchange bonds at $j$ of colors other than $a$, and a
further conjugation by the site Majorana $c_j$ reverses all three,
leaving a Hamiltonian with only \emph{one reversed bond}. Its many-body
resolvent determines the exact cubic coefficient $\mathcal K_3$.
The two vortices are adjacent in both intermediate states, but the
matter excitation energy can vary. On the infinite plane the cost of
reversing one bond is $\Delta_{\rm bond}\approx 0.2634J$. Replacing
both intermediate resolvents by $1/\Delta_{\rm bond}$ gives
$6(J/\Delta_{\rm bond})^2\approx 86.5$ from the six orderings of the
three-spin chains, and
\begin{equation}
 \mathcal K_{\rm stat}:=6(1+\kappa(0))(J/\Delta_{\rm bond})^2
 \approx 132                                             \label{eq:staticpair}
\end{equation}
once the Y-star contraction described below is included. Keeping the
full matter propagation yields $\mathcal K_3>289.20>2\mathcal K_{\rm stat}$
(Proposition~\ref{prop:zerocubic}). Physically, the Dirac mass measures not
only how a shift of the Dirac zero modes acts at the endpoints of the
three-step loop, but also how it perturbs the single-reversed-bond
Hamiltonian \emph{during} the virtual excursion. Freezing each intermediate
propagator to $1/\Delta_{\rm bond}$ suppresses this dynamical response,
which pulls the local matter cloud on the reversed bond into phase with the
other two bonds of the triangle and more than doubles the effective cubic
coupling.

Second-order virtual pairs also renormalize the matter Hamiltonian.
Their quadratic part displaces the Dirac cones without gapping them, so
we measure the chiral mass at the displaced zeros. For the remaining
interactions, suppression comes from the small phase space near a
two-dimensional Dirac cone: in exchange units, momenta below energy $s$
occupy area $O(s^2)$, which bounds the operator norm of a restricted
local field by $O(s)$. In a quartic scattering vertex, two fields count
the incoming and outgoing excitations while the remaining two supply a
factor $s^2$, leaving an intermediate window $m_R\ll s\ll 1$ in which
second-order scattering falls parametrically below the cubic mass.

The proof of Theorem~\ref{thm:unpenalized} is assembled in Part~IV
(Sections~\ref{sec:fixedW}--\ref{sec:protected}), after the vortex-mass,
doubling, and low-energy rotation tools are developed in Parts~I--III.

\subsection{A static chiral coupling and the cost of a vortex}
We can open a gap at the two cones while keeping the fluxes fixed.
This separates the question of stability from the calculation of the
field-induced mass. For each site $j$ and cyclic color triple
$(a,b,c)\in\{(x,y,z),(y,z,x),(z,x,y)\}$ define the chain and Y-star
\begin{equation}
 T_{j,ab}=\sigma_{n_a(j)}^a\sigma_j^c\sigma_{n_b(j)}^b,\qquad
 Y_j=\sigma_{n_x(j)}^x\sigma_{n_y(j)}^y\sigma_{n_z(j)}^z.  \label{eq:triples}
\end{equation}
There are $3N$ bonds, $6N$ chains and $2N$ stars. Adding just the chains
to the exchange gives the solvable chiral Hamiltonian
\begin{equation}
 H=H_{\rm K}+J_W D,\qquad
 H_{\rm K}=-J\sum_e B_e-K\sum_{j,(a,b)}T_{j,ab}.             \label{eq:model}
\end{equation}
For $K\ne0$ the two cones have opposite orientations and acquire opposite
masses. Their contributions to the Chern number add to $\nu=\sgn K$.

Like $W_p$, the two commuting $\Ztwo$ Wilson loops are ordered products
of bonds, now along the primitive torus cycles. Their joint sectors are labeled by
$(w,\eta)$, where $w\in\{\pm1\}^N$ obeys $\prod_p w_p=1$ and $\eta\in\{\pm1\}^2$.
Write $d(w)=\#\{p:w_p=-1\}$ for the (even) vortex count, $E^p_{w,\eta}$ for the
lowest eigenvalue of $H_{\rm K}$ restricted to the physical sector $(w,\eta)$,
and $E^v_u$ for the unconstrained Majorana vacuum energy in any link
representative $u$ of that sector (Section~\ref{sec:physical}).
Write $\ee(L_1,L_2)$ (abbreviated $\ee(L)$) for the unconstrained Majorana vacuum
energy in the vortex-free antiperiodic sector $\eta=(-1,-1)$. Over the fixed
bounded-aspect torus family $\max(L_1,L_2)/L\le\rho_0$, define the asymptotic
per-vortex threshold
\begin{equation}
 \mu(J,K)=\limsup_{L\to\infty}\ \max_{w\ne\id,\,\eta}
           \frac{\ee(L)-E^p_{w,\eta}}{d(w)}.                \label{eq:threshold}
\end{equation}

A Hermitian spin perturbation $V=\sum_X\Phi(X)$ (modulo scalars) is
exponentially local with decay rate $a_0>0$ if
$j:=\sup_i\sum_{X\ni i}e^{a_0\diam X}\|\Phi(X)\|<\infty$. Constants below may
depend on the fixed geometric parameters $\rho_0$ and $a_0$, and $O(L^{-\infty})$
denotes a quantity bounded by $C_b L^{-b}$ for every $b>0$, uniformly across the
torus family and perturbation path.

Adding the plaquette penalty $J_W D$ leaves an asymptotic energy margin
$J_W-\mu(J,K)$ per vortex, and positivity of this margin guarantees
stability of the vortex-free ground band under generic flux-changing
perturbations.

\begin{theorem}[Full-spin stability above the vortex threshold]\label{thm:main}
For every $J>0$ and $K\ne0$, the threshold \eqref{eq:threshold} obeys
$\mu(J,K)\le C_v(J,K)<\infty$. Whenever $J_W\ge0$ satisfies $J_W>\mu(J,K)$ (in
particular for every $J_W>C_v(J,K)$), there exist $\Delta_0,j_*,\kappa>0$ and
$L_0$ such that for all $L\ge L_0$, $j\le j_*$, and $s\in[0,1]$, the lowest
three eigenvalues $E_1(s)\le E_2(s)\le E_3(s)$ of $H+sV$ satisfy
\[
 E_4(s)-E_3(s)\ge \Delta_0,\qquad E_3(s)-E_1(s)=O(L^{-\infty}),
\]
and their spectral projection $P_s$ obeys torus local indistinguishability: for
every spin observable $O$ supported in a box of radius $\kappa L$,
\[
 \inf_{z\in\CC}\|P_s O P_s-zP_s\|\le \|O\|\,O(L^{-\infty}),
\]
with $P_s=T_s P_0 T_s^*$ related to the unperturbed ground projection by a
uniformly quasi-local spectral-flow unitary $T_s$. For thermodynamically
consistent interactions, the infinite-volume spectral flow converges strongly on
quasi-local observables and the limiting GNS ground states have a bulk spectral
gap at least $\Delta_0$. Conversely, if $J_W<\mu(J,K)$, a vortical sector lies
strictly below the vortex-free band at $s=0$ along a subsequence of tori.
\end{theorem}

At zero plaquette penalty ($J_W=0$), Theorem~\ref{thm:main} requires
$\mu(J,K)<0$ so that the exchange and chiral couplings generate a
positive energy margin per vortex on their own. The next theorem shows
that this vortex mass remains strictly positive throughout
$0\le|K|/J\le 2/5$, even as the matter gap closes at $K=0$.

\begin{theorem}[Uniform vortex mass and zero-penalty stability]\label{thm:zero}
Let $J>0$ and fix an aspect bound $\max(L_1,L_2)/L\le\rho_0$. There exists
$L_0(\rho_0)$ such that for all bounded-aspect tori with $L\ge L_0$, all
$w\ne\id$, all $\eta\in\{\pm1\}^2$, and all $0\le |K|/J\le 2/5$,
\[
 E^p_{w,\eta}(J,K)\ge E^v_u(J,K)\ge\ee(L)+0.001\,J\,d(w),
 \qquad \mu(J,K)\le -0.001\,J .
\]
At $K=0$, the bulk per-vortex lower bound exceeds $0.0417J$. Consequently, for
every fixed $0<|K|/J\le 2/5$, the unpenalized chiral Hamiltonian $H_{\rm K}+sV$
($J_W=0$) satisfies Theorem~\ref{thm:main}, with matter gap vanishing as
$K\to 0$. On the moderate-chirality window $7/40\le |K|/J\le 2/5$---spanning
both the Dirac-cone regime $m=6\sqrt3|K|<2J$ and the zone-edge regime
$m=2J$---the per-vortex lower bound improves to $0.0072J$ (Table~\ref{tab:mass}),
and the stability constants $\Delta_0,j_*,\kappa,L_0$ of
Theorem~\ref{thm:main} at $J_W=0$ hold uniformly across $[7/40,2/5]$.
\end{theorem}

Increasing $|K|/J$, however, does not stabilize the chiral spin liquid
indefinitely. While small and moderate chirality raises the vortex
cost through $JK$-loop interference around each hexagon, the negative
$K^4$ contribution eventually outweighs the positive $J^2K^2$ term in
the fourth moment, and direct band comparison shows that at
$|K|/J\ge 1.31$ and $J_W=0$ the fully vortical $\pi$-flux crystal (one
vortex on every hexagon) has strictly lower ground-state energy density
than the vortex-free sector (Theorem~\ref{thm:crystal} and
Figure~\ref{fig:phase}a).
Together, Theorems~\ref{thm:zero} and~\ref{thm:crystal} bracket the
breakdown of vortex-free stability inside $2/5<|K|/J<1.31$.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_vortex_phase.pdf}
\caption{(a)~Two ways of adding flux at $J_W=0$: an adjacent pair on a
$6\times6$ torus and a crystal with one vortex per cell. The crystal
curve shows the excess energy density $(e_{\rm c}-e_{\flatf})/J$ in the
thermodynamic limit. In the green region every flux configuration with
vortices costs energy (Theorem~\ref{thm:zero}); beyond the red dashed
line the crystal has lower limiting energy density than the flat state
(Theorem~\ref{thm:crystal}).
(b)~The loss $12(k+1)e_k/J$ from clean shells decays exponentially
with the shell index $k$.}\label{fig:phase}
\end{figure}

\subsection{Plaquette penalty, Y-star mass enhancement, and periodic textures}
Returning to the microscopic Zeeman Hamiltonian \eqref{eq:generalfield}
with no explicit three-spin coupling, let $P_{\rm flat}=\id_{\{D=0\}}$
project onto the vortex-free subspace. Adding a large plaquette
penalty $J_W$ sets the leading intermediate-pair denominator to $2J_W$
and makes the third-order effective Hamiltonian explicit, including a
many-body correction to Kitaev's bare three-spin mass at the same order
$h^3/J_W^2$.

\paragraph{Y-star constructive reinforcement ($+52\%$) and the joint limit.}
Fix a primal site $j$ and hold two spin flips on outer neighbors of $j$
along two incident bonds; the third flip closing the flux triangle may
act either at $j$ itself (producing the three-spin chain $T_{j,ab}$) or
at the outer endpoint of the remaining bond (producing the Y-star
$Y_j$), while traversing the same sequence of intermediate
vortices. For a uniform $[111]$ field $-hF:=-h\sum_{i,a}\sigma_i^a$,
write
\begin{equation}
 H_{\rm Z}(h)=J_W D+T_{\rm ex}-h F.                         \label{eq:zeeman}
\end{equation}
In the canonical third-order expansion (Theorem~\ref{th:coeff}), the
chain $T_{j,ab}$ and the four-Majorana star $Y_j$ enter with the
same bare coupling $K_*=3h^3/(2J_W^2)$. In Kitaev's perturbative
discussion~\cite[\S6.1]{kitaev}, attention centered on the quadratic
chain $T_{j,ab}$. Because $Y_j$ contains the central Majorana $c_j$
alongside its three neighbors, Wick-contracting $c_j$ with one leaf
produces a next-nearest-neighbor hopping between the other two leaves
whose sign \emph{reinforces} the chain (Proposition~\ref{pr:wick}),
enhancing the chiral mass by the universal factor
\[
 1+\kappa(0)>1.5236,\qquad
 \kappa(0)=\frac13\av{|1+e^{ik_1}+e^{ik_2}|},
\]
where $\kappa(0)$ is the nearest-neighbor bond expectation in the
zero-field vacuum and the brackets denote the normalized Brillouin-zone
average. The normal-ordered quartic remainder $:Y_j:$ still carries
strength $O(|K_*|)$ comparable to the Dirac mass itself, putting it
outside the scope of generic small-perturbation bounds such as
Corollary~\ref{cor:flat} (Proposition~\ref{pr:comp}). Using constructive renormalization in the
vortex-free sector (Theorem~\ref{thm:rg_gap}) and extending the vacuum
rotation across mobile vortical sectors (Theorem~\ref{thm:full_zeeman}),
we prove that the enhanced spin gap
$E_4-E_3>1.52\cdot 6\sqrt3\,|K_*|$ persists in the full spin Hamiltonian
even when the field shrinks jointly with the torus size down to the
inverse-mass scale $L\gtrsim g^{-1}\log^3(2/g)$.

\paragraph{Periodic field textures and path products.}
In a uniform field, the cubic gap is proportional to the on-site product
$h_xh_yh_z$, yet the underlying spin mechanism depends only on the
product along a closed triangle of three bonds. For example, taking a
sublattice-alternating texture proportional to $(1,1,0)$ on sublattice
$A$ and $(0,1,1)$ on sublattice $B$ makes the on-site product vanish
identically everywhere, while an $x$-flip at an $A$-site paired with $y$-
and $z$-flips at two neighboring $B$-sites still closes a flux triangle.
Theorem~\ref{thm:micro} and Corollary~\ref{cor:signfield} extend the
full-spin gap asymptotics both to sublinear penalties
($W\ge c t^{-1/2-\sigma}$, including the regime $W\ll t^{-1}$ where
fourth-order two-field terms exceed the cubic mass and must be absorbed
into the displaced Dirac cones) and to
general periodic textures across a broad amplitude window
$W^{-2+\epsilon}\le t\le W^{1/2-\epsilon}$; for the $(1,1,0)/(0,1,1)$
texture, every Y-star vanishes while one chain survives per site, giving
a leading gap of $3\sqrt3\,Jt^3/W^2$.

\subsection{Key ideas of the proof}
Four technical ideas recur across the proofs:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Plane-limit reflection positivity in equilateral chambers
(Section~\ref{sec:mass}).}
To extract a uniform energy cost \emph{per vortex} at $K=0$, one would
like to tile the lattice with reflected copies of a single defect. On
the honeycomb lattice, bond-bisecting mirrors meet at $120^\circ$, so no
single finite torus accommodates all three reflection families
simultaneously~\cite{franklieb}, while site-bisecting mirrors break
fermionic positivity~\cite{jaffejanssens}. Instead, we reflect along one
bond direction at a time on a direction-adapted periodic cover, then
pass to stationary probability laws on the infinite plane; there all
three reflection inequalities act on the same space and force a
minimizing law supported on reflected tilings in equilateral chambers
(Lemma~\ref{lem:chess}). Returning to a finite torus without losing the
$O(1)$ pair energy uses a Hermite-$4$ polynomial sandwich: the $O(E^2)$
integrated density of states near the Dirac points improves the local
approximation error from $O(R^{-1})$ to the summable rate $O(R^{-3})$
(Lemma~\ref{lem:cusp}).

\item \emph{Single-reversed-bond Krylov reduction for $\mathcal K_3$
(Section~\ref{sec:fixedW}).}
At $J_W=0$, the intermediate exchange resolvent in the third-order
effective Hamiltonian acts on a two-vortex sector that is unitarily
equivalent, after site-Majorana conjugation, to the flat exchange with a
single reversed bond. Extracting the quadratic Dirac mass via a
Grassmann zero-mode shift reduces $\mathcal K_3$ to inner products of
two resolvent vectors $w_a,z_a$ of this rank-two defect. In the
quasiparticle basis, the defect couples exclusively to two orthogonal
one-particle channels whose charge difference is conserved, turning the
2D many-body resolvent into a pair of 1D Jacobi chains. Full-space
residual bounds and one projection onto the two other bonds at the
triangle center give $\mathcal K_3>289.20$ (Proposition~\ref{prop:zerocubic}).

\item \emph{Double energy filtering and intermediate-scale phase-space
suppression (Section~\ref{sec:protected}).}
Without a bare plaquette penalty, many soft Dirac excitations can
combine to match the energy of a vortex pair, so a single
energy-transfer filter cannot isolate low-energy flat states from
vortical sectors. Splitting the matched quadratic reference
$H_R=H_l+H_>$ into its soft part below $b$ and its hard complement $H_>$
separates the two mechanisms: every flat state with no hard particles
above $b$ is an exact vacuum of $H_>$, whereas every vortical state
retains positive $H_>$ energy (Proposition~\ref{prop:reference}).
Filtering spin flips simultaneously with respect to $H_R$ and $H_l$
therefore eliminates flux-changing transitions out of the entire flat
hard-empty space (Lemma~\ref{lem:secondfilter}). Two further
flux-conserving rotations then lower the cutoff first to $s=t^{3/5}$---where
the $O(s^2)$ cone phase space pushes $O(t^2)$ quartic scattering below
the $O(t^3\varpi)$ Dirac mass---and finally down to $m_R$.

\item \emph{Auxiliary fermion doubling and gauge-covariant Wick
attenuation (Sections~\ref{sec:double} and \ref{sec:protected}).}
Cutting a chiral Ising ground state ($c_-=\pm1/2$) into open boxes
introduces gapless edge modes along the boundary. Keeping the torus
closed, we localize the \emph{observable} instead: on a vortex-free
collar, positive spin compressions lift to gauge-independent even
matter operators (Lemma~\ref{lem:clean}), tested against empty modes
via Hastings' opposite-chirality doubling~\cite{hastings} in the gapped
case and via an explicit scale-resolved Fock isometry in the gapless
case (Lemmas~\ref{lem:lowwindow} and \ref{lem:hardslots}). To impose
smooth spectral cutoffs on Wick legs uniformly across vortical sectors
with Majorana zero modes, Wick attenuation is realized as a
gauge-covariant contraction $\mathcal D_\chi$ coupled to an auxiliary
vacuum fermion that leaves $\ker h_u$ untouched
(Lemma~\ref{lem:auxchannel}).
\end{enumerate}

\paragraph{Organization of the paper.}
Section~\ref{sec:physical} sets up the Majorana gauge reduction, torus
parity rule, and flat chiral dispersion used throughout. The remaining
sections are grouped into four parts, summarized with their dependencies
in Table~\ref{tab:roadmap}. Part~I (\S\S\ref{sec:mass}--\ref{sec:closure})
proves the uniform per-vortex cost at $J_W=0$, full-spin stability of the
static chiral model, and the strong-chirality $\pi$-flux crystal
instability. Parts~II and~III (\S\S\ref{sec:wick}--\ref{sec:micro})
analyze the microscopic Zeeman field at large and sublinear plaquette
penalty, where the leading intermediate-pair energy is $2J_W$: Part~II
establishes the $+52\%$ Y-star mass enhancement and the joint
field--volume limit, while Part~III treats sublinear penalties and
periodic field textures. Part~IV
(\S\S\ref{sec:fixedW}--\ref{sec:protected}) removes the plaquette penalty
altogether to prove Theorem~\ref{thm:unpenalized}, and
Section~\ref{sec:sharp} lists open problems.
Parts~II and~III--IV deploy two complementary renormalization schemes
dictated by the order of limits: scaling the field and torus size
jointly down to $L\gtrsim g^{-1}\log^3(2/g)$ in Part~II requires an
all-order convergent constructive renormalization group to keep
finite-size splittings and error bounds uniform in volume, whereas
taking the thermodynamic limit $L\to\infty$ first in Parts~III--IV
admits finite-order planar normal forms that handle general periodic
field textures, sublinear penalties, and the unpenalized model $J_W=0$.
Readers focusing on Theorem~\ref{thm:unpenalized} need only the
dependency path in the final row of Table~\ref{tab:roadmap}.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}p{.29\linewidth}p{.46\linewidth}p{.17\linewidth}@{}}
\toprule
Part \& main results & Required inputs & Proof \\
\midrule
Part~I: Static chiral stability \& crystal
(Thms.~\ref{thm:main}, \ref{thm:zero}, \ref{thm:crystal}) &
Parity and flat bands (\S\ref{sec:physical}) &
\S\S\ref{sec:mass}--\ref{sec:closure} \\[3pt]
Part~II: Large-$J_W$ joint limit \& Y-star
(Thms.~\ref{th:coeff}, \ref{thm:rg_gap}, \ref{thm:full_zeeman}) &
Parity, vortex bounds, and doubling
\mbox{(\S\ref{sec:physical}, \S\ref{sec:mass}, \S\ref{sec:double})} &
\S\S\ref{sec:wick}--\ref{sec:full_zeeman} \\[3pt]
Part~III: Sublinear $J_W$ \& periodic fields
(Thm.~\ref{thm:micro}, Cor.~\ref{cor:signfield}) &
Parity, doubling, and third-order expansion
\mbox{(\S\ref{sec:physical}, \S\S\ref{sec:double}--\ref{sec:wick})} &
\S\ref{sec:micro} \\[3pt]
Part~IV: Weak field at $J_W=0$
(Thm.~\ref{thm:unpenalized}, Prop.~\ref{prop:zerocubic}) &
Parity (\S\ref{sec:physical}), $K=0$ vortex cost (\S\ref{sec:mass_anal},
Lem.~\ref{lem:cusp}), doubling and flow (\S\S\ref{sec:double}--\ref{sec:transport}),
$\kappa(0)$ moments (Lem.~\ref{lem:moment}), and matter rotations
(Lem.~\ref{lem:polyloss}, \eqref{eq:twomasses},
\S\S\ref{sec:plane-rotation}--\ref{sec:shrinking}; Cor.~\ref{cor:signfield}
for sign patterns) &
\S\S\ref{sec:fixedW}--\ref{sec:protected} \\
\bottomrule
\end{tabular}
\caption{Roadmap through the four parts. Appendix~\ref{app:verify}
records the exact-arithmetic and interval-arithmetic certificates, and
Appendix~\ref{app:classes} lists the three-band commutator bounds.}\label{tab:roadmap}
\end{table}

\section{Gauge reduction, torus parity, and flat chiral bands}\label{sec:physical}
The energy of a free Majorana vacuum need not be an eigenvalue of the
spin Hamiltonian. The missing information is the fermion parity selected
by the gauge constraints. We track it for each of the four boundary
conditions on the vortex-free torus.
Introduce four Majorana operators $b_i^x,b_i^y,b_i^z,c_i$ at each site $i$ and
represent the Pauli matrices by $\sigma_i^a=i b_i^a c_i$ on the joint $+1$
eigenspace of the commuting site involutions $G_i=b_i^x b_i^y b_i^z c_i$
\cite{kitaev}. Each projection $(1+G_i)/2$ reduces the four-dimensional local
fermion space to $\CC^2$. Orienting every nearest-neighbor bond from $A$ to $B$,
the $3N$ link operators $u_{ij}=i b_i^a b_j^a=-u_{ji}$ act on disjoint pairs of
bond Majoranas, hence commute pairwise with independent eigenvalues $\pm1$. On
the physical subspace,
\begin{equation}
 B_{ij}=-i u_{ij}c_i c_j,\qquad
 T_{j,ab}=-i B_{j n_a(j)}B_{j n_b(j)}=-i u_{j n_a(j)}u_{j n_b(j)}c_{n_a(j)}c_{n_b(j)},
 \label{eq:maj_ops}
\end{equation}
while for the star operator \eqref{eq:triples}, since $(\sigma_j^z)^2=\id$,
\begin{equation}
 Y_j=T_{j,xy}B_{j n_z(j)}=-u_{j n_x(j)}u_{j n_y(j)}u_{j n_z(j)}\,
     c_j c_{n_x(j)}c_{n_y(j)}c_{n_z(j)},                    \label{eq:star_maj}
\end{equation}
where $u_{j,n_a(j)}=-u_{n_a(j),j}$ denotes the link sign oriented outward from
center $j$ (reversing both link orientation and Majorana order leaves
$B_{ij}=-i u_{j,n_a(j)}c_j c_{n_a(j)}$ invariant across both sublattices). In
any fixed link assignment $u=\{u_e\}$ (stored from $A$ to $B$), $H_{\rm K}$
reduces to the quadratic matter Hamiltonian
\[
 H_u=\frac{i}{4}\,c^\top A_u c=\frac14\,c^\top h_u c,\qquad h_u=iA_u,
\]
where the real skew-symmetric $2N\times 2N$ matrix $A_u$ has nearest-neighbor
entries $+2J u_e$ from $A$ to $B$ and next-nearest-neighbor entries $+2K u_e u_{e'}$
for ordered cyclic pairs around a center, minus their transposes; Schur's test
gives $\|h_u\|\le M:=6J+12|K|$.

Around any even loop of length $2\ell$, multiplying $B_{ij}$ cancels all matter
Majoranas and pairs $(-i)^{2\ell}$ against the $\ell$ reversed edge orientations,
yielding $W_p=\prod_{e\in\partial p}u_e$ on hexagons (hence $\prod_p W_p=\id$)
and analogously on the two primitive Wilson loops. Acting with $G_i$ flips the
three link signs at site $i$. Since the $N$ hexagon boundaries satisfy the
single relation $\sum_p\partial p=0$ over $\mathbb F_2$ and complete with two
primitive loops to the cycle dimension $3N-2N+1=N+1$, two link configurations
have the same $(w,\eta)$ if and only if they are related by vertex gauge flips.

\begin{lemma}[Physical parity and torus spin structures]\label{lem:parity}
Order the $2N$ sites as $A_0,B_0,A_1,B_1,\dots$ in $x$-fast cell order. In any
link representative $u$ of sector $(w,\eta)$, the physical subspace is
isometrically identified with the $2^{N-1}$-dimensional matter parity eigenspace
\begin{equation}
 P_c:=(-i)^N\prod_{i=1}^{2N}c_i=(-1)^{N+L_1+L_2}\prod_e u_e.\label{eq:par}
\end{equation}
The projection rule holds for all $K$. In the standard flat seam gauge
($\eta_i=+1$ periodic, $\eta_i=-1$ antiperiodic), for $K\ne0$ the
unconstrained Fock vacuum is unique in each twist and has physical parity
in $(-1,-1)$, $(-1,+1)$, and $(+1,-1)$, and opposite parity in $(+1,+1)$,
regardless of the parities of $L_1,L_2$.
\end{lemma}
\begin{proof}
Vertex gauge transformations act transitively on the $2^{2N-1}$ link
representatives of $(w,\eta)$ with stabilizer $\{\id,\prod_i G_i\}$, so
normalized orbit averaging identifies the physical sector with the $+1$
eigenspace of $\prod_{i=1}^{2N} G_i$ at fixed $u$ \cite{kells,parity}.
To rewrite $\prod_{i=1}^{2N} b_i^x b_i^y b_i^z c_i$ in terms of the link
operators $u_{ij}=i b_i^a b_j^a$ ($A\to B$) and $P_c=(-i)^N\prod_{i=1}^{2N}c_i$,
track the three successive reorderings:
\begin{enumerate}[label=(\roman*)]
\item Moving all $2N$ matter Majoranas $c_i$ past the bond triples
$b_k^x b_k^y b_k^z$ ($k>i$) requires $3\sum_{i=1}^{2N}(2N-i)=3N(2N-1)$
transpositions, contributing $(-1)^{3N(2N-1)}=(-1)^N$.
\item Pairing the $6N$ bond Majoranas into oriented $A$-to-$B$ pairs
ordered by color produces $(-1)^N$ from separating the $A_r$ and $B_r$
triples inside each cell, multiplied by
$(-1)^{(L_1-1)L_2+(L_2-1)L_1}=(-1)^{L_1+L_2}$ from the $x$- and
$y$-bonds that wrap across the torus seams.
\item Substituting $b_i^a b_j^a=-i u_{ij}$ on all $3N$ edges and
$\prod_{i=1}^{2N} c_i=i^N P_c$ contributes $(-i)^{3N}i^N=i^{2N}=(-1)^N$.
\end{enumerate}
Multiplying the three factors yields
$\id=(-1)^{N+L_1+L_2}(\prod_e u_e)P_c$, proving \eqref{eq:par}.

Whenever $\det A_u\ne0$, orthogonal reduction of $A_u$ to positive $2\times 2$
skew blocks shows that the Fock vacuum has parity $\sgn\Pf A_u$. Starting from
isolated $z$-dimers ($J_z=J$, $J_x=J_y=0$, where $\Pf A_u=(2J)^N>0$ in the
standard flat seam gauge with $u_z\equiv+1$), switching on $K\ne0$ keeps
$E^2\ge 4J^2>0$. Interpolating $J_x=J_y=\tau J$ ($\tau\in[0,1]$) gives Bloch
entries $2iJ(1+\tau e^{ik_1}+\tau e^{ik_2})$ off-diagonal and
$\mp 4K\zeta(k_1,k_2)$ diagonal, where
$\zeta(k_1,k_2):=\sin(k_1-k_2)+\sin k_2-\sin k_1$. Any gap closing requires
$1+\tau e^{ik_1}+\tau e^{ik_2}=0$ and $\zeta(k_1,k_2)=0$, forcing $k_2=-k_1$,
$\cos k_1=-1/(2\tau)$, and $2\sin k_1(\cos k_1-1)=0$. Thus the unique closing
on $\tau\in[0,1]$ is the single real skew block at $(k_1,k_2)=(\pi,\pi)$,
$\tau=1/2$, which reverses $\sgn\Pf A_u$ once if and only if $(\pi,\pi)$ lies
on the $\eta$-twisted grid---namely $\eta_1=(-1)^{L_1}$ and $\eta_2=(-1)^{L_2}$.
Hence
\[
 \sgn\Pf A_u=(-1)^{\id_{\{\eta_1=(-1)^{L_1},\,\eta_2=(-1)^{L_2}\}}},
 \qquad
 (-1)^{N+L_1+L_2}\prod_e u_e=(-1)^{N+L_1+L_2}\eta_1^{L_2}\eta_2^{L_1}.
\]
Checking the four parity classes of $(L_1,L_2)\bmod 2$ directly verifies
that the two signs agree in $(-1,-1)$, $(-1,+1)$, and $(+1,-1)$, and
disagree in $(+1,+1)$.

At $K=0$ the same vacuum parity follows by continuity on any grid missing
the two Dirac points $\pm(2\pi/3,-2\pi/3)$. Both points lie on the grid
precisely for $(+1,+1)$ with $3\mid L_1$ and $3\mid L_2$, in which case
changing the occupation of a zero mode reverses parity at no energy cost
so the unprojected ground space contains both parities.
\end{proof}

\begin{proposition}[Flat dispersion window and Chern number]\label{prop:disp}
With $f(k_1,k_2):=1+e^{ik_1}+e^{ik_2}$ and $\zeta(k_1,k_2)=\sin(k_1-k_2)+\sin k_2-\sin k_1$,
the flat squared symbol $h_{\flatf}(k_1,k_2)^2=E(k_1,k_2)^2 I_2$ satisfies
\begin{equation}
 E(k_1,k_2)^2=4J^2|f(k_1,k_2)|^2+16K^2\zeta(k_1,k_2)^2,     \label{eq:disp}
\end{equation}
with exact global extrema on $\mathbb T^2$:
\begin{equation}
 m:=\min_{\mathbb T^2}E=\min\{2J,6\sqrt3|K|\},\qquad
 \max_{\mathbb T^2}E=\max\{6J,6\sqrt3|K|\}.                 \label{eq:window}
\end{equation}
For $K\ne0$ the negative-energy line bundle has Chern number $\sgn K$.
\end{proposition}
\begin{proof}
Setting $c=\cos((k_1-k_2)/2)\ge0$ (after a common sign flip if needed) and
$w=\cos((k_1+k_2)/2)$ gives $|f|^2=1+4c(c+w)$ and $\zeta^2=4(1-c^2)(c-w)^2$;
for $w<-c<0$, putting $z=-w/c>1$, subtracting $1$ and dividing by
$4c^2>0$, and using $1-c^2\ge 1-1/z^2$ (since $c\le 1/z$) reduces
$|f|^2+\frac{4}{27}\zeta^2\ge 1$ to the AM--GM inequality $4(z+1)^3\ge 27z^2$,
attained at $(\pi,0)$ and $\pm(2\pi/3,-2\pi/3)$. For the maximum, let
$\omega=e^{2\pi i/3}$ and $Z_r=e^{ik_1}+\omega^r e^{ik_2}+\omega^{2r}$
($r=0,1,2$). Discrete $\ZZ_3$ Parseval gives $\sum_{r=0}^2|Z_r|^2=9$ and
$|Z_1|^2-|Z_2|^2=2\sqrt3\,\zeta$, whence $3\zeta^2\le(9-|f|^2)^2$. Convexity of
$4J^2 v+\frac43 K^2(9-v)^2$ in $v=|f|^2\in[0,9]$ places its maximum at the
endpoints $v\in\{0,9\}$, giving \eqref{eq:window}.

At $K=0$ the bands touch at the two Dirac points, so the negative-energy
line bundle is not defined over the whole torus. For $K\ne0$, writing
$h_{\flatf}=\boldsymbol d\cdot\boldsymbol\sigma$ with $h_{12}=2iJf$ and
$h_{11}=-4K\zeta$, the two Dirac zeros $\pm(2\pi/3,-2\pi/3)$ of $(d_x,d_y)$ have
opposite Jacobian signs and opposite masses $d_z=\pm 6\sqrt3 K$, giving lower-band
Chern number $\frac{1}{2\pi i}\int_{\mathbb T^2}\Tr(P_-[\partial_{k_1}P_-,\partial_{k_2}P_-])\,dk_1\,dk_2
=-\frac{1}{4\pi}\int_{\mathbb T^2}\hat{\boldsymbol d}\cdot(\partial_{k_1}\hat{\boldsymbol d}\times\partial_{k_2}\hat{\boldsymbol d})\,dk_1\,dk_2=\sgn K$.
\end{proof}

For fixed $K\ne0$, the positive dispersion $E$ extends analytically to a
complex strip. Its Fourier coefficients decay exponentially, so the four
unconstrained flat vacuum energies
$-\frac12\sum_{k\in\mathrm{BZ}_\eta}E(k)$ agree up to $O(N e^{-cL})$ (exact
threefold degeneracy holds on equal-period tori by the $120^\circ$ lattice-color
rotation cycling $(-1,-1),(-1,+1),(+1,-1)$). By Lemma~\ref{lem:parity},
the lowest physical state in $(+1,+1)$ costs at least $m$ above its
unprojected vacuum, while even excitations above a compatible vacuum cost
at least $2m$.

\newpage
\part{Vortex mass and stability of the static chiral phase}\label{part:static}

\section{Extensive vortex mass at zero plaquette penalty}\label{sec:mass}
When two vortices sit on a growing torus, an $o(N)$ error in the vacuum
energy can easily swamp their $O(1)$ excitation cost, so proving
Theorem~\ref{thm:zero} requires controlling the energy difference
\emph{per vortex} uniformly down to the dilute limit. Throughout this
section we set $J=1$, $\tau=|K|/J$, and $q=\tau^2$.

Different physical mechanisms make this per-vortex cost visible across
$0\le\tau\le 2/5$. At $\tau=0$, reflection positivity on direction-adapted
periodic covers converts any dilute configuration into a periodic array of
equilateral chambers (Section~\ref{sec:mass_anal}), while the $O(E^2)$
integrated density of states near the Dirac points sharpens a local
polynomial approximation error at distance $R$ from $O(R^{-1})$ to the
summable rate $O(R^{-3})$ when we
return to the finite torus (Lemma~\ref{lem:cusp}); together these two
steps supply the zero-field input to Theorem~\ref{thm:unpenalized}. At
moderate chirality ($\tau\in[7/40,2/5]$), the cost of a vortex is already
visible locally in the constructive $JK$-path interference around a single
hexagon (Sections~\ref{sec:mass_mom}--\ref{sec:mass_ros}). Between these
regimes, the square-root singularity near the Dirac points spoils uniform
exponential locality, so Section~\ref{sec:mass_bridge} isolates the
singular part in a shifted exchange problem controlled by the reflection
bound and combines it with the off-diagonal unpinching gain.

\subsection{Single-mirror reflection positivity and equilateral chambers}\label{sec:mass_anal}
The flux-phase theorems of Lieb~\cite{liebflux} and Macris and
Nachtergaele~\cite{macris} show that the vortex-free sector minimizes
the energy. To extract a cost per defect, one would like to reflect a
single defect repeatedly until its copies occupy a positive fraction
of the lattice. Two perpendicular families of mirrors allow this
construction on the square lattice~\cite{goller,bachmann}. On the honeycomb
lattice the bond mirrors meet at $120^\circ$. A torus adapted to cutting
and reflecting in one direction need not admit the other cuts
\cite{franklieb}, and mirrors through sites spoil the fermionic positivity
argument~\cite{jaffejanssens}. We use a different periodic cover for each
direction. In the plane limit the three inequalities act on the same
probability laws of flux configurations, and the reflected copies tile
the plane in equilateral triangles.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_analytic_reflection.pdf}
\caption{(a)~Single-mirror reflection $\theta_s$ across $z$-bonds on the
rectangular honeycomb cover: copying the retained half $L$ with negated
hoppings $-h_L$ preserves interior vortices $w_q=-1$ while turning every cut
hexagon into $+1$ flux, reducing the average vortex count when a vortex is cut.
(b)~Per-vortex log-determinant excess $D(\omega)/d(w)$ at $K=0$: single-mirror
reflection ensures $D(\omega)\ge 0$ for all $\omega>0$, while for
$\omega\ge\frac{2(1-2a^2)}{a}J\approx 7.37J$ ($a=6/25$) the signed Ihara--Bass
loop expansion yields $D(\omega)/d(w)\ge 2y(\omega)^6$.}\label{fig:refl}
\end{figure}

At $K=0$, conjugating the $B$-sublattice by $-i$ turns $h_u$ into $2S_u$, where
$S_u$ is the real symmetric signed nearest-neighbor adjacency matrix. By
bipartiteness, eigenvalues of $2S_u$ pair as $\pm\lambda$, so
$\det(\omega I+2iS_u)=\det(\omega^2 I+h_u^2)^{1/2}>0$ for every $\omega>0$. For
any link field $u$ on $\Lambda=\ZZ/L_1\ZZ\times\ZZ/L_2\ZZ$, lift $u$
periodically to the rectangular cover $\Lambda_{P,R}:=\ZZ^2/\langle(P,P),(R,-R)\rangle$
with $P,R$ multiples of $L_1 L_2$ ($\Lambda_{P,R}$ contains $2PR/(L_1 L_2)$
copies of $\Lambda$). Normalizing by the copy count and sending $P,R\to\infty$
defines at each $\omega>0$ the infinite-cover periodic functional
\[
 D(\omega):=\frac12\Tr_*\big[\log(\omega^2+h_{\flatf}^2)-\log(\omega^2+h_u^2)\big],
\]
where $\Tr_*$ is the trace over one fundamental $L_1\times L_2$ supercell on the
infinite periodic lift (polynomials agree by finite propagation, and uniform
polynomial approximation of $\frac12\log(\omega^2+x^2)$ on $[-6,6]$ passes to
the limit, independent of exterior twists).

\begin{lemma}[Fixed-frequency single-mirror positivity and loop gain]\label{lem:ihara}
At $K=0$, every periodic link field $u$ satisfies $D(\omega)\ge 0$ for all
$\omega>0$, and for $0<y\le a:=6/25$ with $\omega=2(1-2y^2)/y$,
\begin{equation}
 D(\omega)\ge 2y^6\,d(w),\qquad
 \frac{1}{2\pi}\int_0^\infty D(\omega)\,d\omega
 \ge\frac{2}{\pi}\left(\frac{a^5}{5}+\frac{2a^7}{7}\right)d(w)
 \ge 1.096\times 10^{-4}\,d(w),                              \label{eq:k0bulk}
\end{equation}
with strict inequality whenever $d(w)>0$.
\end{lemma}
\begin{proof}
On $\Lambda_{P,R}$, the involution $\theta_s(A_{i,j})=B_{s-j,s-i}$ ($s\in\ZZ$)
respects both periods $(P,P)$ and $(R,-R)$. Ordering sites with height
$(3(i+j-s)+1-2b)\bmod 6P<3P$ ($b=0$ on $A$, $b=1$ on $B$) as the left half $L$
and $R=\theta_s(L)$ as the right half, $x$- and $y$-bonds have endpoints at
heights $3k+1,3k+2$ and never cross $0$ or $3P$, whereas $z$-bonds cross at
$i+j\equiv s\pmod{2P}$ and $i+j\equiv s+P\pmod{2P}$ and are paired with
themselves by $\theta_s$ (using period $(P,P)$ on the second cut). Gauging all
cut $z$-bonds to $+1$ gives $\omega I+2iS_u=\bigl(\begin{smallmatrix}A&iT\\iT&B\end{smallmatrix}\bigr)$
with symmetric invertible blocks $A=\omega+2iS_L$, $B=\omega+2iS_R$ and diagonal
$T\ge 0$. Factoring $\det A\,\det B\,\det(I+B^{-1}TA^{-1}T)$ and applying
Cauchy--Binet together with Jacobi's complementary-minor identity (whose two
$(-1)^{\Sigma(I)+\Sigma(H)}$ signs cancel, while $B^\top=B$) yields
\[
 \det(\omega I+2iS_u)=\sum_{|I|=|H|}t_I t_H\det A_{I^c,H^c}\det B_{I^c,H^c}.
\]
By Cauchy--Schwarz, $\det(\omega I+2iS_u)^2$ is bounded by the product of the
determinants of $\bigl(\begin{smallmatrix}A&iT\\iT&\overline A\end{smallmatrix}\bigr)$
and $\bigl(\begin{smallmatrix}\overline B&iT\\iT&B\end{smallmatrix}\bigr)$.
These correspond to copying one half with negated reflected hoppings
(Figure~\ref{fig:refl}a): uncut hexagons keep $(-1)^6 w_q=w_q$, while every cut
hexagon has flux $(+1)^2 u_1 u_2(-u_1)(-u_2)=+1$, so the two reflected vortex
counts sum to $2(d_{\rm cov}-d_{\rm cross})$. Among global maximizers of $\det(\omega I+2iS)$ on $\Lambda_{P,R}$, choose one minimizing
$d_{\rm cov}$; slicing any vortex gives $d_{\rm cross}\ge 1$ and yields a
maximizer with fewer vortices, forcing $d_{\rm cov}=0$. Sending $P,R\to\infty$
gives $D(\omega)\ge 0$ for all $\omega>0$.

For the walk expansion use the signs of the \emph{real symmetric}
adjacency: $\epsilon(e)=(S_u)_{o(e),t(e)}=\epsilon(\mathrm{rev}(e))$.
On the $6N$-dimensional space of oriented bonds, define $U_{ev}=\id_{t(e)=v}$,
$V_{ve}=\epsilon(e)\id_{o(e)=v}$, and $R_{eb}=\epsilon(b)\id_{b=\mathrm{rev}(e)}$, so the signed
nonbacktracking matrix is $B_u=UV-R$ with $R^2=I$, $VU=S_u$, $VRU=3I$, and
$\det(I+zR)=(1-z^2)^{3N}$. Eliminating oriented edges gives the signed
Ihara--Bass identity $\det(I-zB_u)=(1-z^2)^N\det((1+2z^2)I-zS_u)$. Setting
$z=-iy$ ($0<y<1/2$) and $\omega=2(1-2y^2)/y$ cancels prefactors in the cover
limit and yields the convergent series
$D(\omega)=\sum_{k\ge 1}\frac{(-iy)^k}{k}\Tr_*(B_u^k-B_{\flatf}^k)
=\sum_{m\ge 1}\frac{(-1)^{m+1}y^{2m}}{2m}A_{2m}$, where
$A_k:=\Tr_*(B_{\flatf}^k-B_u^k)\ge 0$ counts planar cyclically nonbacktracking
closed walks enclosing odd flux. Lengths $2,4,8$ do not exist on the honeycomb
lattice (any simple $8$-cycle has seven $60^\circ$ turns of one sign, closing a
hexagon early), while $A_6=24\,d(w)$ contributes $+4y^6 d(w)$ and every
$2m\equiv 2\pmod 4$ enters with positive sign. The mod-$2$ edge support of a
planar walk of length $k$ is a union of disjoint simple cycles enclosing at most
$k^2/32$ hexagons by the Euclidean isoperimetric inequality
($\frac{1}{6\pi\sqrt3}<\frac{1}{32}$); with $\le 6\cdot 2^{k-1}$ rooted walk
shapes per cell, $A_k\le\frac{3}{16}k^2 2^k d(w)$. Summing adverse terms
$4\mid k$ ($k\ge 12$) at $0<y\le a=6/25$ gives
$\sum_{j\ge 3}\frac{y^{4j}}{4j}A_{4j}\le\frac94 d(w)\frac{(2y)^{12}}{1-\frac43(2y)^4}<2y^6 d(w)$,
so $D(\omega)\ge 2y^6 d(w)$. Using $\int_0^\infty\log(1+s^2/\omega^2)\,d\omega=\pi|s|$,
$|d\omega/dy|=2(y^{-2}+2)$, $D(\omega)\ge 0$ outside $y\le a$, and $\pi<22/7$
gives \eqref{eq:k0bulk}.
\end{proof}

The loop expansion gets its strict gain from high frequencies. To use
the low frequencies as well, we reflect entire strips of the lattice.
Let $h_0^{\rm real}:=2S_u$ denote the real signed
nearest-neighbor adjacency obtained from the physical Majorana matrix $h_0$
($\overline{h_0}=-h_0$) after conjugating the $B$-sublattice by $-i$, and set
$A:=(h_0^{\rm real})^2=h_0^2$ (the sublattice unitary is diagonal on $A\oplus B$,
so the block-diagonal square $A$ agrees in both bases). For $\mu\ge 0$, let $e_\mu(u)$ be the energy per unit cell
computed with $-\frac14\sqrt{A+\mu^2}$ (well defined for periodic fields and,
as mean diagonal energy, for stationary probability laws). Substituting
$\omega\mapsto\sqrt{\omega^2+\mu^2}$ in the logarithmic representation of
Lemma~\ref{lem:ihara} extends the finite single-mirror inequality to every
$\mu\ge 0$ and, by color symmetry, to all three bond directions: reflecting
across any bond-bisecting cut turns every bisected plaquette flat, copies all
other plaquette signs, and cannot raise the average energy of the two reflected
copies above the original.

Index each hexagon $(i,j)\in\ZZ^2$ by its $A$-vertices
$(i,j),(i+1,j),(i,j+1)$ and $B$-vertices $(i+1,j),(i,j+1),(i+1,j+1)$. In these
dual face coordinates, the three bond-mirror families lie on the integer lines
of constant $i$, $j$, and $i+j$. Fix an integer chamber side length
$m_{\rm c}\ge 3$ and tile the dual plane into equilateral chambers bounded by
the wall lines $i,j,i+j\equiv 0\pmod{m_{\rm c}}$. Each chamber contains
$n=(m_{\rm c}-1)(m_{\rm c}-2)/2$ strictly interior faces (a fraction
$2n/m_{\rm c}^2$ of all faces). Coloring the coarse vertices
$(m_{\rm c}i,m_{\rm c}j)$ by $i-j\bmod 3$ assigns three distinct colors to the
vertices of every chamber and is preserved by every generating wall reflection;
barycentric coordinates ordered by color therefore identify all chambers
canonically. For any nonempty pattern $P$ of vortices strictly inside the base
chamber $\{i,j>0,\ i+j<m_{\rm c}\}$, let $u_P$ denote its reflected
dissemination to all chambers with all wall faces flat.

\begin{lemma}[Equilateral-chamber chessboard bound]\label{lem:chess}
For every $\mu\ge 0$ and every periodic link field $u$ of vortex density $d/N$,
\begin{equation}
 e_\mu(u)-e_\mu(\flatf)\ge
 \frac{d}{N}\min_{P\ne\varnothing}\frac{n}{|P|}\,\big[e_\mu(u_P)-e_\mu(\flatf)\big].
 \label{eq:chess}
\end{equation}
For $m_{\rm c}=5$ ($n=6$, $19$ nonempty patterns modulo vertex-color permutations),
evaluating \eqref{eq:chess} on $\mu\in[0,0.86]$ (Appendix~\ref{app:verify})
yields $e_0(u)-e_0(\flatf)>0.0417\,d/N$ whenever $d>0$.
\end{lemma}
\begin{proof}
\emph{Step 1: Single-direction strip bound on finite covers.}
Fix one family of parallel walls, say along $i+j\equiv 0\pmod{m_{\rm c}}$, and
consider a direction-aligned rectangular torus with periods $(P,P)$ and $(R,-R)$
where $P,R$ are arbitrarily large multiples of $3m_{\rm c}$ (containing an even
number of width-$m_{\rm c}$ strips and preserving the coarse $3$-coloring). For
any strict interior strip pattern $S$, let $b(S)$ be the minimum finite energy
per cell over holonomies of its mirrored dissemination across the torus with
wall faces flat. We claim that every link field on this torus obeys
\begin{equation}
 e_\mu^{\rm tor}(u)\ge \operatorname{avg}_S b(S).           \label{eq:strip}
\end{equation}
Indeed, among all link fields minimizing $e_\mu^{\rm tor}(u)-\operatorname{avg}_S b(S)$,
choose one minimizing the secondary defect count equal to the number of wall
vortices plus the number of adjacent strip pairs whose strict interior patterns
fail to be mirror images across their shared wall. Reflecting across a wall
carrying either defect preserves $\operatorname{avg}_S b(S)$ upon averaging the
two copies, keeps both copies minimal, and strictly decreases the mean secondary
defect count (every defect on the two cut walls vanishes while interior counts
are copied). Hence a minimizer is already a mirrored strip dissemination, for
which \eqref{eq:strip} holds by definition of $b(S)$; single-direction
reflections alone suffice on each finite cover.

\emph{Step 2: Passage to $3m_{\rm c}\ZZ^2$-invariant planar laws.}
Pass to the compact space of $3m_{\rm c}\ZZ^2$-invariant probability laws on
planar plaquette signs (averaging local densities over the
$3m_{\rm c}\times 3m_{\rm c}$ phase torus). By uniform polynomial approximation
of $\sqrt{x+\mu^2}$ on $[0,36]$, the mean energy $e_\mu$ is weakly continuous.
Let $I$ denote the density of vortices strictly inside chambers, and let $T$
denote the density of wall vortices plus the density of adjacent chamber pairs
carrying different canonically labeled interior patterns. Given any invariant
law and any one of the three wall directions, restrict a sample to a growing
rectangle aligned with that direction and periodize its links (in any planar
gauge the boundary seam contributes $o(1)$ to every fixed local observable).
Selecting a strip uniformly, repeating it by reflection with a minimizing
holonomy, and averaging over $3m_{\rm c}\ZZ^2$ translations produces a sequence
of laws whose weak limit, by \eqref{eq:strip}, has no higher energy, preserves
the interior vortex density $I$, and reduces $T$ by the density of wall vortices
and cross-wall mismatches in the chosen direction.

\emph{Step 3: Choosing the reflection direction after minimizing.}
Because all three reflection inequalities act on the same space of planar laws,
we may pick the direction \emph{after} minimizing. Among all
$3m_{\rm c}\ZZ^2$-invariant laws minimizing $e_\mu-\lambda I$, select one of
minimal $T$. If $T>0$, at least one of the three wall directions carries
positive defect density, and applying Step~2 in that direction produces another
minimizer with strictly smaller $T$, a contradiction. Thus $T=0$: almost surely
every wall is flat and adjacent chambers match up to reflection, so the
minimizing law is a convex combination of the finitely many disseminated
patterns $u_P$ and the flat field. Setting
$\lambda=\min_{P\ne\varnothing}(e_\mu(u_P)-e_\mu(\flatf))\,m_{\rm c}^2/(2|P|)$
therefore ensures $e_\mu-\lambda I\ge e_\mu(\flatf)$ for every
$3m_{\rm c}\ZZ^2$-invariant law; averaging over the $m_{\rm c}^2$ translates of
the tiling gives $I=(2n/m_{\rm c}^2)d/N$ and proves \eqref{eq:chess}.

At $m_{\rm c}=5$, each chamber contains six interior faces and $25$ honeycomb
sites (none on a wall), and the $63$ nonempty patterns reduce to $19$ orbits
under $S_3$. On the grid $\mu\in\{0,0.02,\dots,0.86\}$, degree-$39$ Hermite
upper bounds at $20$ doubled Chebyshev nodes on $[0,36]$ paired with cell-wise
Jensen lower bounds on the flat diagonal yield $e_0(u)-e_0(\flatf)>0.0417\,d/N$
for $d>0$, while convexity in $\mu$ and $\av{1/(2|f|)}\le 4/\sqrt{37}<1$ limit
the inter-node interpolation loss per vortex to $6(0.02)^2/16$
(Appendix~\ref{app:verify}).
\end{proof}

\subsection{Local operator concavity and fourth-moment loop interference}\label{sec:mass_mom}
To reach $O(1)$ chiral couplings $\tau=|K|/J\in[7/40,2/5]$, we bound $(|h_u|)_{xx}$
directly from finite balls. For any finite site set $S\ni x$ with orthogonal projection $P_S$ and any
$\omega>0$, put $B=h_u^2+\omega^2\succ 0$ and $z=(P_S B P_S)^{-1}\delta_x\in\operatorname{ran}P_S$.
Expanding $0\le\|B^{1/2}(B^{-1}\delta_x-z)\|^2=(B^{-1})_{xx}-((P_S B P_S)^{-1})_{xx}$
and integrating against $\frac{2}{\pi}\omega^2\,d\omega$ via
$\sqrt{s}=\frac{2}{\pi}\int_0^\infty\frac{s}{s+\omega^2}\,d\omega$ ($s\ge 0$)
yields the monotone local upper bound
\begin{equation}
 (|h_u|)_{xx}\le d_S(x):=\Big[\sqrt{P_S h_u^2 P_S}\Big]_{xx}.\label{eq:dir-upper}
\end{equation}
In the antiperiodic flat reference gauge, $\alpha_L:=(|h_{\flatf}|)_{xx}$ is
site-independent because $h_{\flatf}(k)^2=E(k)^2 I_2$ is scalar. Since physical
parity projection satisfies $E^p_{w,\eta}\ge E^v_u=-\frac14\Tr|h_u|$, any site
neighborhood choice $S(x)\ni x$ gives
\begin{equation}
 E^p_{w,\eta}-\ee(L)\ge\frac14\sum_{x\in\Lambda\times\{A,B\}}\big(\alpha_L-d_{S(x)}(x)\big).
 \label{eq:sitegain}
\end{equation}

The shortest paths sensitive to plaquette flux connect opposite vertices
of a hexagon via one exchange hop and one chiral hop along either side.
In zero flux the two routes carry opposite cyclic orientations and
cancel, whereas inserting a vortex reverses their relative sign so that
their amplitudes add constructively, leaving a direct local signature in
the fourth moment of $h_u$. Let $\sigma_p=(1-w_p)/2$
mark vortices, let $F_{\rm inc}(x)$ be the three hexagons containing $x$, and
let $F_{\rm cor}(x)$ be the three hexagons containing a nearest neighbor of $x$
without containing $x$ itself.

\begin{proposition}[Fourth-moment loop interference]\label{prop:fourth}
For every link field $u$, every site $x$ on a torus with $L=\min(L_1,L_2)\ge 5$,
and all $J,K\in\RR$, we have $(h_u^2)_{xx}=12J^2+24K^2$ and
\begin{equation}
 (h_u^4)_{xx}-(h_{\flatf}^4)_{xx}
 =64 K^2\Big[(6J^2-3K^2)\sum_{p\in F_{\rm inc}(x)}\sigma_p
             -K^2\sum_{p'\in F_{\rm cor}(x)}\sigma_{p'}\Big],\label{eq:h4}
\end{equation}
where $(h_{\flatf}^4)_{xx}=240J^4+192J^2K^2+1440K^4$.
\end{proposition}
\begin{proof}
Because each hop of $h_u$ changes either axial cell coordinate by at most one,
no four-step closed walk can wind around the torus when $L\ge 5$. Each site has
three nearest neighbors (entries $\pm 2J$) and six next-nearest
neighbors (entries $\pm 2K$), so $(h_u^2)_{xx}=\sum_y|(h_u)_{xy}|^2=12J^2+24K^2$.
By cell inversion we may set $x=A_0$ and sum $|(h_u^2)_{xy}|^2$ over the five
shells reached in two steps of $h_u=iA_u$:
\begin{enumerate}[label=(\roman*)]
\item $y=x$ ($1$ site): $(12J^2+24K^2)^2=144J^4+576J^2K^2+576K^4$.
\item Opposite $B$-vertices across $p\in F_{\rm inc}(x)$ ($3$ sites,
Figure~\ref{fig:rosette}a): two clockwise three-bond $JK$-paths around $p$ add
to $\pm 8JK$, while the two counterclockwise paths carry opposite cyclic
orientation at $w_p=+1$, giving amplitude $\pm 8JK(1-w_p)$ and square
$256J^2K^2\sigma_p$ (nearest-neighbor $B$-entries vanish identically because
backtracking $JK$-hinges cancel in cyclic pairs).
\item Next-nearest $A$-sites ($6$ sites, two along each $p\in F_{\rm inc}(x)$):
combining the two-bond $J^2$-walk, the four-bond $K^2$-walk around $p$, and the
flux-independent backtracking $K^2$-walk through their shared $B$-neighbor gives
$\pm(4J^2-4K^2(1+w_p))$, with square $16J^4-64(J^2K^2-K^4)(1-\sigma_p)$.
\item Rhombus-diagonal $A$-sites ($6$ sites, one across each
$p\in F_{\rm inc}(x)\cup F_{\rm cor}(x)$): the two four-bond $K^2$-halves around
$p$ give $\pm 4K^2(1+w_p)$ and square $64K^4(1-\sigma_p)$.
\item Collinear two-step $A$-sites ($6$ sites): unique walk of square $16K^4$.
\end{enumerate}
Summing (i)--(v) yields $(h_{\flatf}^4)_{xx}$ and \eqref{eq:h4}.
\end{proof}

At $K=0$, four exchange hops cannot enclose a hexagon. For
$0<|K|/J<\sqrt2$, a vortex incident to $x$ increases the local variance
of $h_u^2$ at fixed mean. In the fully vortical state the negative
$K^4$ terms outweigh the $J^2K^2$ contribution once $|K|/J>\sqrt{3/2}$.

\begin{remark}[From fourth-moment interference to vacuum energy]
The concavity of the square root suggests why this interference can
raise the vacuum energy $-\frac14\Tr\sqrt{h_u^2}$. For example, the
even majorant $P_3(v^2)=v+(v-3)^2(v-5)^2((v+8)^2+15)/15360\ge|v|$
has a negative $v^4$ coefficient, so increasing the fourth moment lowers
its contribution to the upper bound on $\Tr|h_u|$. The $v^6$ term also
changes. To determine the sign of the energy difference we bound the
square root itself, using small neighborhoods near vortices and larger
ones as the distance to the nearest vortex grows.
\end{remark}

\subsection{Hexagonal rosette complexes and moderate-chirality window}\label{sec:mass_ros}
\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_rosette.pdf}
\caption{(a)~A vortex reverses the relative sign of the two routes
across the hexagon. Their $JK$ amplitudes now add
(Proposition~\ref{prop:fourth}); one of the two hop orderings ($JK$ or
$KJ$) on each side is shown. (b)~Nested
rosette complexes $F_3\subset F_4$ around $A_0$ (Lemma~\ref{lem:rosette}),
colored by the four $D_3$ face orbits $c_1,c_2,c_3,c_4$ of Table~\ref{tab:mass},
with the $19$-site ball $S_3(A_0)$ marked.}\label{fig:rosette}
\end{figure}

To evaluate a local compression, we identify the fluxes seen by pairs of hops
reaching a common endpoint: bonds traversed by both hops cancel, and the
remaining bonds enclose the hexagonal rosette of Figure~\ref{fig:rosette}b.
Let $S_r$ be the nearest-neighbor graph ball of radius $r$ around $A_0$. Writing
$P_{S_r}h_u^2 P_{S_r}=X X^\top$, where $X$ restricts rows of $A_u$ to $S_r$, let
$E_r$ be the union over all target columns of symmetric differences of bond sets
of pairs of hops reaching that column, and let $F_r$ be the hexagons whose six
edges lie in $E_r$, using the face coordinates $(i,j)$ of
Section~\ref{sec:mass_anal}.

\begin{lemma}[Hexagonal rosette complexes]\label{lem:rosette}
On the infinite honeycomb lattice (and injectively on any torus with $L>2r+4$),
for every $k\ge 1$ we have
\[
 F_{2k}=\{(i,j)\in\ZZ^2:|i|\le k,\ |j|\le k,\ -k-1\le i+j\le k-1\},\qquad
 |F_{2k}|=3k(k+1).
\]
Both for $r=2k$ ($k\ge 1$) and for $r=3$ (where the counts of sites in $S_r$,
reachable columns, active vertices, active edges, and enclosed faces are
$(19,46,37,48,12)$ at $r=3$ and $(31,64,52,69,18)$ at $r=4$), we have
$E_r=\bigcup_{p\in F_r}\partial p$, and $\{\partial p:p\in F_r\}$ freely spans
the $\mathbb F_2$ cycle space of the active graph.
\end{lemma}
\begin{proof}
Two bond steps from $A_z$ add $\delta_a-\delta_b$ ($\delta_0=e_1,\delta_1=e_2,\delta_2=0$),
generating the triangular norm $\|z\|_\triangle:=\max(|i|,|j|,|i+j|)$. Thus
$S_{2k}=\{A_z:\|z\|_\triangle\le k\}\cup\{B_{z+\delta_a}:\|z\|_\triangle\le k-1,\,0\le a\le 2\}$.
A hexagon $p=(i,j)$ contains a $B$-site of $S_{2k}$ if and only if at least two
of its $A$-vertices obey $\|\cdot\|_\triangle\le k$, which is equivalent to the
displayed inequalities $|i|\le k$, $|j|\le k$, $-k-1\le i+j\le k-1$.

For any such $p$, pick $b\in p\cap B\cap S_{2k}$; its two adjacent $A$-vertices
$a_1,a_2$ on $p$ also lie in $S_{2k}$ and reach $b$ by one-bond hops and the
opposite $A$-vertex of $p$ by two-bond hops, whose symmetric differences cover
all six edges of $\partial p$, giving $\bigcup_{p\in F_{2k}}\partial p\subset E_{2k}$.
Conversely, consider any two hops from $S_{2k}$ reaching a common target:
\begin{enumerate}[label=(\roman*)]
\item For a target $B_w$: two one-bond hops from $A_{z_1},A_{z_2}\in S_{2k}$ lie
on the unique hexagon containing $A_{z_1},B_w,A_{z_2}$ ($\in F_{2k}$). Any hop
starting at $b\in B\cap S_{2k}$ stays inside the three hexagons incident to $b$
(all in $F_{2k}$), while in a mixed one-/two-bond pair $(A_{z'}\to B_w,\,
b\to A_z\to B_w)$ the intermediate site $A_z$ lies in $S_{2k}$, so the terminal
bond $A_z B_w$ either cancels $A_{z'}B_w$ ($z'=z$) or forms with it a two-$A$
hinge in $F_{2k}$.
\item For a target $A_w$: any one-bond hop starts at $b\in B\cap S_{2k}$ and
lies in $F_{2k}$. For a pair of two-bond hops from $A_{z_1},A_{z_2}\in S_{2k}$, if
$\|w\|_\triangle\le k$, each hop $A_{z_m}\to B_{w_m}\to A_w$ lies on the unique
hexagon containing $A_{z_m},B_{w_m},A_w$, which has two $A$-vertices in $S_{2k}$
and hence belongs to $F_{2k}$ whether or not $B_{w_m}$ lies in $S_{2k}$; if
$\|w\|_\triangle=k+1$, inspecting the six triangular neighbor directions shows
that $\{z_1,z_2,w\}$ forms an elementary $A$-triangle, which is either a single
$B$-star (cancelling the shared final bond and leaving an interior hinge in
$F_{2k}$) or the three $A$-vertices of a single hexagon (which already has two
$A$-vertices $A_{z_1},A_{z_2}\in S_{2k}$ and therefore belongs to $F_{2k}$).
\end{enumerate}
Hence $E_{2k}=\bigcup_{p\in F_{2k}}\partial p$. For each $j\in[-k,k]$,
$[-k,k]\cap[-k-1-j,k-1-j]$ has length $2k+1-|j+1|$, summing over $j\in[-k,k]$
to $3k(k+1)$. As the intersection of three convex axial strips on the dual
triangular lattice, $F_{2k}$ is connected with no enclosed complementary holes,
so planar Euler counting gives $|E_{2k}|-|V_{2k}|+1=|F_{2k}|$; finite inspection
settles $r=3$, and $2r+4\le 2L/3+4<L$ for $r\le 2\lfloor L/6\rfloor$ and $L>12$.
\end{proof}

By Lemma~\ref{lem:rosette}, $d_{S_r}(x)$ depends solely on the local fluxes
$w|_{F_r(x)}$ up to site-sign gauge conjugation, and every flux pattern on $F_r$
is realized. Cell inversion relates $B$-centers to $A$-centers, while color
permutations $S_3\cong D_3$ combined with sublattice sign conjugation
$h_u(J,-K)=-\Gamma h_u(J,K)\Gamma$ ($\Gamma=\operatorname{diag}(+1_A,-1_B)$)
organize $F_3$ into three face orbits of sizes $3,6,3$ and
$F_4\setminus F_3$ into one orbit of size $6$, reducing all dirty flux
masks on $F_3$ and $F_4\setminus F_3$ to finitely many symmetry classes
(Figure~\ref{fig:rosette}b, Appendix~\ref{app:verify}).

The compression radius is chosen differently near and far from vortices:
near a vortex, a small rosette keeps the number of local flux patterns
finite, whereas far from all vortices, taking the largest available clean
rosette prevents small per-site errors from accumulating across the torus.
Fix $s_L=\lfloor L/6\rfloor$. Set $S(x)=S_3(x)$ if $F_3(x)$ contains a vortex
(case~A), $S(x)=S_4(x)$ if $F_3(x)$ is clean and $F_4(x)\setminus F_3(x)$ is
dirty (case~B), and otherwise $S(x)=S_{2k}(x)$ for the largest $k\in\{2,\dots,s_L\}$
with $F_{2k}(x)$ clean. Writing $e_k:=\frac14(d_{S_{2k}}^{\flatf}-\alpha_L)\ge0$
and $g_m:=\frac14(\alpha_L-d_{S_r}(m))$, suppose dihedral orbit weights
$c_1,c_2,c_3,c_4\in\mathbb Q$ satisfy
\begin{equation}
 g_m\ge n_1 c_1+n_2 c_2+n_3 c_3+6\max(c_4,0)\quad\text{(case A)},\qquad
 g_m\ge n_4 c_4\quad\text{(case B)},                        \label{eq:dirtyAB}
\end{equation}
where $n_i$ counts vortices of mask $m$ in orbit $i$. Since every center $x$
whose $F_4(x)$ contains a vortex $p$ belongs to case~A or~B, summing dirty sites
contributes at least $G\,d(w)$ with $G=6c_1+12c_2+6c_3+12c_4$. Charging each
clean site stopping at $k<s_L$ to a vortex in $F_{2k+2}(x)\setminus F_{2k}(x)$
assigns at most $2(|F_{2k+2}|-|F_{2k}|)=12(k+1)$ sites per vortex at shell $k$,
so \eqref{eq:sitegain} gives
\begin{equation}
 E^p_{w,\eta}-\ee(L)\ge
 \left(G-\sum_{k=2}^{s_L-1}12(k+1)e_k\right)d(w)-2N e_{s_L}.\label{eq:netmass}
\end{equation}

On $\tau\in[7/40,2/5]$, Proposition~\ref{prop:disp} places the spectra
of both $h_{\flatf}^2$ and $P_{S_{2k}}h_{\flatf}^2 P_{S_{2k}}$ in
$[\frac{144}{49},36]$, where they share central moments through degree
$k$. Because the spectrum is uniformly separated from the square-root
singularity at the origin, rational polynomial approximation on
$[\frac{144}{49},36]$ forces the clean-shell loss $e_k$ to decay
exponentially with $k$ (Figure~\ref{fig:phase}b), leaving a finite-volume
error $2Ne_{s_L}=O(Ne^{-cL})$. On the finite list of dirty $F_3$ and
$F_4$ symmetry orbits, exact matrix majorants verify the discharging
inequalities \eqref{eq:dirtyAB} across $[7/40,2/5]$
(Appendix~\ref{app:verify}, Table~\ref{tab:mass}), showing that the dirty
gain $G$ strictly exceeds the summed clean-shell loss.
Because \eqref{eq:sitegain} bounds $E^v_u-\ee(L)$ before parity
projection, the same lower bound holds for $E^p_{w,\eta}-\ee(L)$, and
applying Theorem~\ref{thm:main} at $J_W=0$ yields the moderate-chirality
assertion of Theorem~\ref{thm:zero}.\qed

\subsection{Local energy comparison near the Dirac points}\label{sec:mass_bridge}
As $\tau$ approaches zero, the lower edge of $h_{\flatf}^2$ moves toward the
square-root singularity at the origin, so the exponential clean-shell bound
loses uniformity. We separate the singular low-energy contribution by first
dropping the off-diagonal sublattice blocks of $h_u^2$, leaving the pinched
operator $Q_\tau:=A+\tau^2 V_u^2$ (where $V_u$ is the chiral hopping matrix at
unit coupling). Replacing $V_u^2$ by its uniform upper bound $108I$ produces
precisely the shifted square $A+108\tau^2 I$ controlled by the equilateral-chamber
reflection bound of Lemma~\ref{lem:chess}, while the difference $108I-V_u^2$
admits a finite-range Gram factorization. Write
$h_0^{\rm real}=2\sum_{a=0}^2 T_a$ in terms of the three real signed color matchings
$T_a=T_a^*=T_a^{-1}$ ($a\in\{0,1,2\}$), and let $\epsilon_{ab}=+1$ for
$b\equiv a+1\pmod 3$, $-1$ for $b\equiv a-1\pmod 3$, and $0$ otherwise, so up
to overall sign $V_u=2i\sum_{a,b}\epsilon_{ab}T_aT_b$.

\begin{proposition}[Sharp chiral norm, Gram shift, and unpinching gain]\label{prop:shift}
In every flux sector $u$, $\|V_u\|\le 6\sqrt3$. Putting $W:=108I-V_u^2\succeq 0$,
$\mu:=\sqrt{108q}$, and $H_s:=A+108qI-sqW$ ($s\in[0,1]$, $Q=Q_\tau=H_1$):
\begin{enumerate}[label=(\roman*)]
\item $W$ admits a finite-range Gram factorization $W=\sum_\alpha D_\alpha^* D_\alpha$
with four row families whose vectors $d_{\alpha,x}:=D_\alpha^*\delta_x$ are
supported in $S_2(x)$ and obey $0\le W_{\flatf}\le 27 A_{\flatf}$ (also after
any orthogonal compression). On the infinite periodic lift---and on every torus
with $L\ge 5$---these vectors have exact total squared norm
$\sum_\alpha\|d_{\alpha,x}\|^2=84$.
\item On the periodic lift, the pinched vacuum energy difference satisfies
\begin{equation}
 \frac14\Tr_*(\sqrt{Q_{\flatf}}-\sqrt Q)
 =\frac14\Tr_*(\sqrt{A_{\flatf}+\mu^2}-\sqrt{A+\mu^2})
  +\frac{q}{8}\int_0^1\sum_x\big[L_x(s)-\alpha(q,s)\big]\,ds,
 \label{eq:shiftid}
\end{equation}
where $L_x(s)=\sum_\alpha\langle d_{\alpha,x},H_s^{-1/2}d_{\alpha,x}\rangle$ and
$\alpha(q,s)=\av{w_{\rm ch}/\sqrt{a+108q-sqw_{\rm ch}}}$ (with $a=4|f|^2$ and
$w_{\rm ch}=108-16\zeta^2$).
Compressing $H_s$ to $S_r(x)$ ($r\ge 2$) yields a local lower bound
$L_{x,r}(s)\le L_x(s)$ depending only on $w|_{F_r(x)}$.
\item On any sufficiently large finite torus in any twist $\eta$, retaining the
off-diagonal sublattice block $B$ of $h_u^2$ improves the pinched vacuum energy
by at least
\begin{equation}
 \frac14\Tr(\sqrt{Q}-|h_u|)\ge \frac{48\,q\,d(w)}{(12+108q)^{3/2}}.
 \label{eq:unpinch}
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Let $C$ be the block column $(T_0,T_1,T_2)^\top/\sqrt3$ ($C^*C=I$) and
$U=i\epsilon/\sqrt3$ on $\CC^3$ ($U^2=I-\mathbf1\mathbf1^\top/3$). Then
$V_u=6\sqrt3\,C^*UC$, so $\|V_u\|\le 6\sqrt3$ universally (attained at flat
Dirac points). Expanding $I-(C^*UC)^2=C^*(I-U^2)C+C^*U(I-CC^*)UC$ gives
$W=\sum_\alpha D_\alpha^* D_\alpha$ with one row family $2\sqrt3\sum_a T_a$ and
three row families $2\sqrt3\,i\sum_{a,b}(\delta_{ja}-\frac13)\epsilon_{ab}T_aT_b$
($j=0,1,2$), all supported inside $S_2(x)$; on the periodic lift (and for
$L\ge 5$, where $S_2(x)$ contains no wrapping short cycles), distinct
two-step walks from $x$ remain linearly independent and yield total squared
norm $84$. By Proposition~\ref{prop:disp}, $a+16\zeta^2/27\ge 4$, so
$w_{\rm ch}=108-16\zeta^2\le 27a$.

At $q=0$, \eqref{eq:shiftid} is immediate. For $q>0$, regularizing
$H_s\mapsto H_s+\epsilon I$ ($\epsilon>0$), differentiating
$\Tr_*\sqrt{H_s+\epsilon I}$ cyclically on $[0,s_0]$ ($s_0<1$), letting
$\epsilon\downarrow 0$ (as $H_s\succeq(1-s)108q I>0$ for $s<1$), and then
sending $s_0\uparrow 1$ by monotone convergence yields \eqref{eq:shiftid}; since
$x^{-1/2}$ is a positive mixture of resolvents $(x+\omega^2)^{-1}$, the
resolvent variational principle gives $L_{x,r}(s)\le L_x(s)$ for every $r\ge 2$.
For \eqref{eq:unpinch}, Proposition~\ref{prop:fourth} gives
$\|B\|_F^2=768qd(w)$. Each column of $B$ is supported on opposite hexagon
vertices $2\delta_b-\delta_0-\delta_1-\delta_2$, no two of which are nearest
neighbors on the same sublattice, so $\Tr(B^*A_A B)=12\|B\|_F^2$ (and similarly
on $B$); using $V_A^2\preceq 108I$ gives $\Tr(B^*Q_A B)\le(12+108q)\|B\|_F^2$.
Retaining $-\log\det(I-R_B^{1/2}B^*R_A B R_B^{1/2})\ge\Tr(R_A B R_B B^*)$ with
$R_j=(\omega^2+Q_j)^{-1}$, applying Jensen's inequality to the jointly convex
function $((\omega^2+x)(\omega^2+y))^{-1}$ weighted by $|B_{ij}|^2$, and
integrating against $d\omega/(4\pi)$ proves \eqref{eq:unpinch}.
\end{proof}

On any clean shell $F_{2k}(x)$ ($k\ge 2$), the resolvent variational principle
transfers any flat scalar trial multiplier $g(k,\omega)$ whose action on
$d_{\alpha,x}$ lies inside $S_{2k}(x)$ to bound the clean-site loss
$\alpha(q,s)-L_{x,2k}(s)$ directly by the flat integral
\begin{equation}
 \frac{2}{\pi}\int_0^\infty\av{\frac{w_{\rm ch}}{(1-\xi)L}\,|1-(1-\xi)Lg|^2}\,d\omega,
 \qquad L=a+\mu^2+\omega^2,\ \ \xi=\frac{sqw_{\rm ch}}{L}\le 27sq,     \label{eq:massless}
\end{equation}
which involves only the flat dispersion.

To pass from the periodic lift $\Tr_*$ back to any finite torus $\Lambda$ in an
arbitrary twist $\eta$, set $Y_\tau:=\sqrt{Q_\tau}/9$ for $0\le \tau\le 1/4$,
so $0\le Y_\tau\le I$ and $\Tr|h_u|\le\Tr\sqrt{Q_\tau}$ by concavity of
$\Tr\sqrt{\cdot}$. At the Dirac points the fraction of states below
energy $E$ is of order $E^2$. This gives an extra two powers of distance
in the local approximation error, enough to sum it over two-dimensional
shells around a vortex.

\begin{lemma}[Hermite-$4$ Dirac-cusp locality and analytical weak-chirality bound]\label{lem:cusp}
Let $b(x)$ be the $\ell^\infty$ cell distance from site $x$ to the nearest
lower-left cell index of a vortical hexagon, and set $U(x):=\min(b(x),L/4)$ on
$\Lambda$ (or $U(x):=b(x)$ on the periodic lift). Uniformly for
$0\le \tau\le 1/4$ and all flux sectors,
\begin{equation}
 \big|(Y_\tau)_{xx}-(Y_{\tau,\flatf}^\infty)_{xx}\big|\le\frac{16000}{(1+U(x))^3}.
 \label{eq:cusploc}
\end{equation}
Consequently, the $m_{\rm c}=3$ chamber of Lemma~\ref{lem:chess} and
Proposition~\ref{prop:shift} give the following analytic lower bounds
per vortex on sufficiently large tori, in units of $J$: $1.5\times10^{-3}$
on $[0,1.6\times10^{-3}]$, $8\times10^{-3}$ on $[0,10^{-3}]$, and
more than $0.0125$ at $\tau=0$.
\end{lemma}
\begin{proof}
An even polynomial of degree $n$ in $Y_\tau$ is a polynomial of degree $n/2$ in
$Q_\tau$ moving cell coordinates by at most $n$; counting gauge-frame paths with
a two-cell margin, $((Y_\tau)^n)_{xx}$ matches the infinite flat value whenever
$n+2<U(x)$ (and matches between $\Lambda$ and its periodic lift whenever $n<L$).
On $\mathbb T^2$, $E(k)\ge 2|1+e^{ik_1}+e^{ik_2}|$; for $|1+e^{ik_1}+e^{ik_2}|\le\epsilon\le 3/4$,
the map $(k_1,k_2)\mapsto e^{ik_1}+e^{ik_2}$ is at most $2$-to-$1$ with Jacobian
$|\sin(k_1-k_2)|=r\sqrt{1-r^2/4}\ge 1/5$ ($r\in[1/4,7/4]$), bounding the flat
site spectral distribution of $Y_\tau$ by $F_{\flatf}(s)\le 36 s^2$.

For odd $m_{\rm H}\ge 3$, define $W_{m_{\rm H}}(s):=\sin(m_{\rm H}\arcsin\sqrt{s})/(m_{\rm H}\sqrt{s})$, a
polynomial of degree $(m_{\rm H}-1)/2$ with $W_{m_{\rm H}}(0)=1$ and simple positive roots
$s_j=\sin^2(j\pi/m_{\rm H})$ ($1\le j\le (m_{\rm H}-1)/2$). Let $P_+$ interpolate $\sqrt{s}$ to
multiplicity $4$ at each $s_j$ ($\deg P_+\le 2(m_{\rm H}-1)-1$), and let $P_-$ also
interpolate at $s=0$ ($\deg P_-\le 2(m_{\rm H}-1)$). For each $u>0$, interpolating
$s/(s+u^2)=1-u^2/(s+u^2)$ via the exact rational remainders
$-u^2 D(s)/[(s+u^2)D(-u^2)]$ for $D=W_{m_{\rm H}}^4$ and $D=sW_{m_{\rm H}}^4$ and integrating
against $\frac{2}{\pi}\,du$ shows that $P_-(s)\le\sqrt{s}\le P_+(s)$ on $[0,1]$
with $P_+(s)-P_-(s)=A_{m_{\rm H}} W_{m_{\rm H}}(s)^4$, where
$A_{m_{\rm H}}=\frac{2}{\pi}\int_0^\infty W_{m_{\rm H}}(-u^2)^{-4}\,du\le\frac{5\sqrt6}{16\sqrt{m_{\rm H}^2-1}}\le\frac1{m_{\rm H}}$
via $W_{m_{\rm H}}(-u^2)\ge 1+(m_{\rm H}^2-1)u^2/6$. Because $|W_{m_{\rm H}}(s)|\le\min(1,1/(m_{\rm H}\sqrt{s}))$,
layer cake against $F_{\flatf}(s)\le 36 s^2$ yields
$\langle W_{m_{\rm H}}(Y_{\tau,\flatf}^2)^4\rangle_x\le\int_0^1 36/(m_{\rm H}^2\sqrt{v})\,dv=72/m_{\rm H}^2$.
Whenever $4(m_{\rm H}-1)+2<U(x)$, both $P_\pm(Y_\tau^2)_{xx}$ match the infinite flat
values, trapping $(Y_\tau)_{xx}$ and $(Y_{\tau,\flatf}^\infty)_{xx}$ in a common
interval of width $\le 72/m_{\rm H}^3$. Choosing the largest admissible odd $m_{\rm H}\ge(1+U)/6$
for $U>24$ (and using $\|Y_\tau\|\le 1$ for $U\le 24$) proves \eqref{eq:cusploc}.

Uniformly for $0\le \tau\le 1/4$, comparing the pinched energy on $\Lambda$ (in any
twist $\eta$) against $\Tr_*$ via $P_\pm$ at odd $m_{\rm H}\asymp L/8$ on the
$\le 2(2R+1)^2 d(w)$ sites with $b(x)\le R$ (width $\le 1/m_{\rm H}=O(1/L)$ using
$|W_{m_{\rm H}}|\le 1$) and via \eqref{eq:cusploc} on rings $j>R$ ($\le 16j$ sites per
vortex ring) bounds the finite-minus-periodic difference by
$CJ(d(w)R^2/L+d(w)/R+N/L^3)$, which at $R=\lfloor L^{1/3}\rfloor$ is $o(J\,d(w))$
uniformly as $L\to\infty$ since $N\le\rho_0^2 L^2$ and $d(w)\ge 2$.

To prove the analytical weak-chirality bound on
$0\le \tau\le 1.6\times 10^{-3}$, we combine the single-orbit $m_{\rm c}=3$ case of
Lemma~\ref{lem:chess} with Proposition~\ref{prop:shift}(i)--(ii) at
$\mu=\sqrt{108}\,\tau$ and $q=\tau^2$. At $m_{\rm c}=3$, each equilateral chamber
contains $n=(3-1)(3-2)/2=1$ strictly interior face, so \eqref{eq:chess} has a
unique nonempty pattern $P=\{(1,1)\}$. Its periodic dissemination $u_P$ has
exact rational moments $\av{A_P^r}$ for $0\le r\le 9$ (beginning
$1,12,240,\frac{17344}{3},\frac{457984}{3},\frac{12737536}{3}$, matching
$A_{\flatf}$ through $r=2$ and differing by $-\frac{512}{3}$ at $r=3$). Let
$P_9$ be the unique degree-$9$ Hermite interpolant to $\sqrt{x}$ with doubled
perfect-square nodes $s^2$ at $s\in\{1,\frac{11}{4},\frac{17}{4},\frac{16}{3},6\}$.
Because $\frac{d^{10}}{dx^{10}}\sqrt{x}<0$ on $(0,\infty)$, $P_9(x)\ge\sqrt{x}$
on all $[0,\infty)$ (by continuity at $x=0$). Hence for every $0\le\mu^2\le U$,
\[
 \sqrt{A_P+\mu^2}\le\sqrt{A_P+U}\le P_9(A_P+U).
\]
Together with $\sqrt{A_{\flatf}+\mu^2}\ge\sqrt{A_{\flatf}}$ and the exact
rational lower bound $\av{\sqrt{A_{\flatf}}}=6\kappa(0)>3.1417258$
from the binomial moments in Lemma~\ref{lem:moment}, \eqref{eq:chess}
yields the uniform shifted baseline
\[
 \frac14\Tr_*(\sqrt{A_{\flatf}+\mu^2}-\sqrt{A+\mu^2})
 \ge\frac12\bigl(6\kappa(0)-\av{P_9(A_P+U)}\bigr)\,d(w)
\]
for all $0\le\mu^2\le U$. Evaluating the exact rational polynomial average at
$U=108(1.6\times 10^{-3})^2$, $U_1=108(10^{-3})^2$, and $U=0$ gives bulk
baselines $>0.01253\,d(w)$ on $[0,1.6\times 10^{-3}]$, $>0.01255\,d(w)$ on
$[0,10^{-3}]$, and $>0.01257\,d(w)$ at $\tau=0$.

We next bound the chiral debit in \eqref{eq:shiftid}. First, since
$w_{\rm ch}\le 27a$ (Proposition~\ref{prop:shift}(i)) and $\av{w_{\rm ch}}=84$,
Cauchy--Schwarz gives
\[
 \alpha(q,s)\le\alpha(0,0)=\av{\frac{w_{\rm ch}}{\sqrt{a}}}
 =\av{\sqrt{w_{\rm ch}}\,\sqrt{\frac{w_{\rm ch}}{a}}}
 \le\sqrt{27}\,\av{\sqrt{w_{\rm ch}}}\le\sqrt{27\cdot 84}=18\sqrt7<47.63.
\]
Second, we prove the elementary distribution bound
$F_{\flatf}(a\le u)\le u/6$ for all $u>0$. Setting $k_1-k_2=2\alpha$
($\alpha\in[-\pi/2,\pi/2]$) and $k_1+k_2=2\beta$ ($\beta\in[-\pi,\pi]$) gives
$a=4|f|^2=4(2\cos\alpha+\cos\beta)^2+4\sin^2\beta$, with Haar density
$d\alpha\,d\beta/(2\pi^2)$. For $u\le 2$ ($r:=\sqrt{u}/2\le 1/\sqrt2$), the
half-torus $\cos\beta\ge 0$ satisfies $a\ge 4>2$; on $\cos\beta<0$,
$|\sin\beta|\le r$ forces $\cos\alpha\le(1+r)/2<0.854$ and $|\sin\alpha|>0.52$,
whence integrating $2\sqrt{r^2-y^2}/0.52$ against $dy/\sqrt{1-y^2}\le\sqrt2\,dy$
over $[-r,r]$ gives $F_{\flatf}(a\le u)\le\frac{\sqrt2}{8\pi\cdot 0.52}u<0.109u<u/6$
(and on $u\le 37/100$, where $r<0.305$, $\sqrt{1-y^2}>0.95$ and
$|\sin\alpha|>0.75$, the same integral gives $F_{\flatf}(a\le u)<0.056u<\frac{4}{37}u$).
At $u=4$, $a-4=16\cos\alpha(\cos\alpha+\cos\beta)$, so outside the
null set $\cos\alpha=0$, $a\le4$ forces $\cos\beta<0$ and $\cos\alpha\le|\cos\beta|$
(equivalently $|\alpha|\ge\min(|\beta-\pi|,|\beta+\pi|)$ on $[-\pi/2,\pi/2]\times[-\pi,\pi]$),
of measure $\frac14$, so $F_{\flatf}(a\le u)\le\frac14\le u/8<u/6$ on $[2,4]$. At $u=8$,
$\cos\beta\ge 0$ and $a\le 8$ force $4\cos^2\alpha\le 1$, i.e.\
$|\alpha|\ge\pi/3$ (measure $\frac13$ of the half-torus), so the measure of
$\{a\le 8\}$ is at most $\frac12+\frac12\cdot\frac13=\frac23\le u/6$ on $[4,6]$,
while $F_{\flatf}(a\le u)\le 1\le u/6$ for $u\ge 6$.

Dropping $L_x(s)\ge 0$ on all sites with $F_{14}(x)$ dirty
($\le 2|F_{14}|=336$ sites per vortex) costs at most
$336\cdot\frac{47.63}{8}q<2001q\,d(w)$. On every remaining site stopping at
clean shell $k\ge 7$, set $m_{\rm H}=2\lfloor(k+1)/4\rfloor+1\ge 5$ and
$\nu=\mu^2+\omega^2$, and insert into \eqref{eq:massless} the polynomial trial
\[
 g_H=\frac{1-z_H}{a-sqw_{\rm ch}+\nu},\qquad
 z_H=\frac{W_{m_{\rm H}}((a-sqw_{\rm ch})/36)^2}{W_{m_{\rm H}}(-\nu/36)^2},
\]
which has degree $m_{\rm H}-2$ in $a-sqw_{\rm ch}$ and support radius
$4(m_{\rm H}-2)+2=4m_{\rm H}-6\le 2k$ when acting on $d_{\alpha,x}$. Using
$W_{m_{\rm H}}(-\nu/36)\ge 1+c\nu$ with $c=(m_{\rm H}^2-1)/216$,
$w_{\rm ch}/(a-sqw_{\rm ch}+\nu)\le 27/(1-27q)$, and layer cake against
$F_{\flatf}(a\le u)\le u/6$ gives per-site clean loss, after the $1/8$ factor,
at most $\frac{405}{32(1-27q)^2 m_{\rm H}^2\sqrt{c}}$. Summing the four indices
$k\in\{2m_{\rm H}-3,\dots,2m_{\rm H}\}$ of each odd $m_{\rm H}\ge 5$ yields
$\sum_{k=2m_{\rm H}-3}^{2m_{\rm H}}12(k+1)=96m_{\rm H}-24<96m_{\rm H}$, and
telescoping via $m_{\rm H}\sqrt{m_{\rm H}^2-1}>(m_{\rm H}-1)(m_{\rm H}+1)$ gives
\[
 \sum_{k=7}^\infty\frac{12(k+1)\cdot 405}{32(1-27q)^2 m_{\rm H}^2\sqrt{c}}
 <\frac{405\cdot 96\cdot 6\sqrt6}{32(1-27q)^2}\sum_{\substack{m_{\rm H}\ge 5\\ m_{\rm H}\text{ odd}}}\frac{1}{(m_{\rm H}-1)(m_{\rm H}+1)}
 =\frac{7290\sqrt6}{8(1-27q)^2}<2240
\]
for $\tau\le 1.6\times 10^{-3}$. Hence the total chiral debit in
\eqref{eq:shiftid} is less than $4250\,\tau^2\,d(w)$, leaving bulk excess
$>1.65\times 10^{-3}\,d(w)$ for $\tau\le 1.6\times 10^{-3}$ and
$>8.30\times 10^{-3}\,d(w)$ for $\tau\le 10^{-3}$. Combined with the uniform
finite-torus transfer above, this proves the stated bounds.
\end{proof}

Across the remaining interval $0\le\tau\le 7/40$, the physical mechanism
that dominates the vortex cost shifts smoothly from reflection positivity
at $\tau=0$ to local $JK$-loop interference once the Dirac gap is
established. Combining the $m_{\rm c}=5$ chamber baseline of
Lemma~\ref{lem:chess} with the Gram-shift identity and off-diagonal
unpinching gain of Proposition~\ref{prop:shift} covers the entire
crossover uniformly.

\begin{lemma}[Uniform vortex cost for $0\le |K|/J\le 7/40$]\label{lem:bridge}
On each interval of Table~\ref{tab:bridge} (Appendix~\ref{app:verify}), the
periodic-lift vortex cost obeys the lower bound listed there, with uniform
minimum exceeding $0.00110850\,J\,d(w)$ across $[0,7/40]$. Passing to
bounded-aspect finite tori completes Theorem~\ref{thm:zero}.
\end{lemma}
\begin{proof}
Set $\bar\alpha(q):=\int_0^1\alpha(q,s)\,ds$ and recall the elementary rational
minorant (equal to $x^{-1/2}(1-r^{2p})/(1+r^{2p})$ with $r=(2-\sqrt x)/(2+\sqrt x)$)
\begin{equation}
 \frac{1}{\sqrt{x}}\ge\sum_{j=0}^{p-1}\frac{(4+z_j)/(2p)}{x+z_j},\qquad
 z_j=4\tan^2\!\left(\frac{(2j+1)\pi}{4p}\right).             \label{eq:invsqrtmin}
\end{equation}
We establish the periodic-lift bound across three overlapping physical
regimes (full arithmetic details are collected in Appendix~\ref{app:verify},
Table~\ref{tab:bridge}):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Near-massless reflection regime ($0\le\tau\le 0.025$).}
The $m_{\rm c}=5$ equilateral-chamber bound of Lemma~\ref{lem:chess} supplies
the dominant positive baseline, while the chiral debit in \eqref{eq:shiftid}
stays $O(q)$. Dirty $S_3/S_4$ centers are controlled via \eqref{eq:invsqrtmin},
and clean shells via orthogonal-polynomial trials matched onto the Hermite
tail $g_H$ of Lemma~\ref{lem:cusp}, keeping the clean debit uniformly summable
down to $\mu=0$.
\item \emph{Dirac crossover regime ($0.025\le\tau\le 0.080$).}
As $q=\tau^2$ grows, the off-diagonal unpinching gain \eqref{eq:unpinch}
reinforces the chamber baseline against the Gram-shift debit. Using
operator convexity of $x^{-1/2}$ ($\int_0^1 H_s^{-1/2}\,ds\succeq H_{1/2}^{-1/2}$)
on an adaptive $(F_4,F_6)$ rosette rule, isolated vortices are resolved on
the larger rosette $F_6$ to capture $JK$-loop interference while clusters
already gain strongly inside $F_4$.
\item \emph{Direct rosette-discharging regime ($0.080\le\tau\le 0.175$).}
Once the Dirac gap is well formed, local discharging on the adaptive
$(F_4,F_6)$ and $F_4$ rosettes bounds $[\sqrt{P_S h_u^2 P_S}]_{00}$
directly with exponentially decaying clean-shell tails, joining smoothly
onto Section~\ref{sec:mass_ros} at $\tau=7/40$.
\end{enumerate}

\emph{Uniform finite-torus transfer.}
For $0\le \tau\le 0.080$, transfer only the pinched trace from the periodic
lift to $\Lambda$ in any twist $\eta\in\{\pm1\}^2$: within cell distance
$R=\lfloor L^{1/3}\rfloor$ of vortices ($O(d(w)R^2)$ sites), matching moments
to degree $O(L)$ via the Hermite-$4$ sandwich for $\sqrt{Q}/9$ of width
$O(1/L)$ (built from $W_{m_{\rm H}}^4$, $m_{\rm H}\asymp L/8$) contributes $O(d(w)R^2/L)$, while
sites at distance $>R$ contribute $O(d(w)/R+N/L^3)$ by \eqref{eq:cusploc},
and the flat reference contributes $O(N/L^3)$; since $N\le\rho_0^2 L^2$ and
$d(w)\ge 2$, the total transfer error is $o(d(w))$ uniformly over
$\tau\in[0,0.080]$ and all twists $\eta$. Adding the finite-torus unpinching
gain \eqref{eq:unpinch} (or pinching on $[0,0.025]$) preserves the strict
margin above $0.001J\,d(w)$. On $[0.080,0.175]$, applying local compressions
directly on $\Lambda$ up to maximal even radius $2\lfloor L/6\rfloor$ leaves
terminal clean and flat-reference errors $O(Ne^{-cL})=o(d(w))$ uniformly.
Combining Table~\ref{tab:bridge} with Theorem~\ref{thm:main} at $J_W=0$
completes Theorem~\ref{thm:zero}.
\end{proof}

\section{Clean spin compressions and auxiliary fermion doubling}\label{sec:double}
Generic spin perturbations mix flux sectors, whereas standard stability
arguments for gapped phases inspect the ground space of a Hamiltonian
restricted to an open box~\cite{bhm,bh,mz,xu_qdm,hxz_dg}. Because the
chiral Ising phase carries chiral central charge $c_-=\pm1/2$, cutting
the lattice into an open box introduces gapless edge modes along the
boundary. We therefore keep the torus closed and localize the
\emph{observable} instead.

To control how sensitive a local spin measurement $T$ is to distant
vortices, note that even when $T$ creates a vortex pair, its squared
norm on a state $\xi$ equals the expectation of the positive operator
$T^*T$ in the original state. Whenever a collar around $\operatorname{supp}T$
is vortex-free, the compression of $T^*T$ admits a single Majorana
representation independent of all exterior fluxes, allowing us to
compare its expectation directly with the flat vacuum value. Any vortex
entering the collar is penalized by $D$, while bulk matter excitations
are controlled by $\ex$, defined in each sector as $H_u-E^v_u\ge0$.
We first verify that $H$ dominates both costs whenever $J_W>\mu(J,K)$.

\begin{lemma}[Static-flux energy dominance]\label{lem:trace}
For every $J>0$ and $K\ne 0$, uniformly in $u$,
$E^v_u\ge\ee(L)-C_v(J,K)d(w)-O(L^{-\infty})$. Consequently, whenever
$J_W>\mu(J,K)$, there exist $\alpha,\beta>0$ such that on $\HH$,
\begin{equation}
 H-\ee(L)\ge\alpha\ex+\beta D-O(L^{-\infty})\,\id.          \label{eq:dom}
\end{equation}
\end{lemma}
\begin{proof}
Convolving $|v|$ on $[-M,M]$ with a smooth even unit-mass mollifier supported in
$(-m/2,m/2)$ produces $f(v)=\sum_{n\ge0}a_n T_n(v/M)\ge|v|$ equal to $|v|$ for
$|v|\ge m$, with $|a_n|\le C M(1+M/m)^3 n^{-4}$ ($n\ge 1$) by four integrations
by parts and superalgebraic decay $|a_n|=O_p(n^{-p})$ at fixed $J,K$ from higher
derivatives. Since $(T_n(h_u/M))_{xx}=(T_n(h_{\flatf}/M))_{xx}$ whenever an
$O(n)$-box around $x$ encloses no vortices, at most $C(n+1)^2 d(w)$ sites differ
for $n<cL$, while $4N\sum_{n\ge cL}|a_n|=O(L^{-\infty})$, giving
$\Tr|h_u|-\Tr|h_{\flatf}|\le\Tr f(h_u)-\Tr f(h_{\flatf})\le 4 C_v d(w)+O(L^{-\infty})$
and $H-\ee(L)\ge\ex+(J_W-C_v)D-O(L^{-\infty})$. Combining a small multiple of
this bound with $H-\ee(L)\ge\frac12(J_W-\mu)D-O(L^{-\infty})$ yields \eqref{eq:dom}.
\end{proof}

In a product vacuum, projecting the modes inside a box onto their empty
states collapses any observable in that box to its vacuum expectation.
Because a single Chern band admits no local Wannier basis, we adjoin an
auxiliary copy of opposite chirality so that the total Chern number
vanishes and a quasi-local orthogonal rotation maps the doubled vacuum
onto an on-site product state, while the physical observable acts solely
on the first copy.
For a gapped flat matrix $h=iA$, write $S=\sgn h=h(h^2)^{-1/2}$. On doubled
Majorana operators $(c,c')$, Hastings' real orthogonal transformation
\cite[\S III]{hastings}
\begin{equation}
 O=\frac{1}{\sqrt2}\begin{pmatrix}1&iS\\iS&1\end{pmatrix}
  =\exp\!\left[\frac{\pi}{4}\begin{pmatrix}0&iS\\iS&0\end{pmatrix}\right],\qquad
 O^\top\begin{pmatrix}h&0\\0&-h\end{pmatrix}O
  =\begin{pmatrix}0&i|h|\\-i|h|&0\end{pmatrix}               \label{eq:double}
\end{equation}
is implemented by an even Fock unitary $U$ (with $U^*(c,c')^\top U=O(c,c')^\top$)
mapping the empty state of
$a_j=(c_j+ic'_j)/2$ onto the tensor product of the Fock vacua of $h$ and $-h$,
conjugating the doubled Hamiltonian to $\sum_{ij}a_i^\dagger|h|_{ij}a_j-\frac12\Tr|h|$.
Because $S=\sgn h$ has matrix entries decaying as
$|S_{ij}|\le C(1+|i-j|)^{-2}e^{-cm|i-j|}$, for any operator $O_Y$ supported on
$Y=B_{n/4}(x)$ ($|Y|\le Cn^2$) the truncated column isometry
$V_2=\operatorname{polar}(P_{B_n(x)}O^\top|_Y)$ satisfies
$\|O^\top|_Y-V_2\|_{\rm tr}\le\sqrt{|Y|}\,\|O^\top|_Y-V_2\|_{\rm HS}\le C'ne^{-\frac12 cmn}$.
Extending $V_2(O^\top|_Y)^\top$ to an orthogonal matrix $R$ with
$\|R-I\|_{\rm tr}\le 2C'ne^{-\frac12 cmn}$ yields a Fock unitary $U(R)$ with
$\|U(R)-\id\|\le\frac{\pi}{4}\|R-I\|_{\rm tr}$ such that
$U(R)(U^* O_Y U)U(R)^*$ is supported in $B_n(x)$, giving the mass-explicit
free-fermion truncation bound
\begin{equation}
 \inf_{\operatorname{supp}\widetilde O\subset B_n(x)}\|U^* O_Y U-\widetilde O\|
 \le C n\,e^{-\frac12 c m n}\,\|O_Y\|                        \label{eq:double_trunc}
\end{equation}
(two flat fields agreeing on a width-$R$ collar around $Y$ yield rotations
differing by $C|Y|\,\|O_Y\|e^{-c'mR}$). Throughout Sections~\ref{sec:double} and
\ref{sec:closure}, $J$ and $K$ are fixed, and $O(L^{-\infty})$ denotes
$O_m(L^{-\infty})$ with $(J,K)$-dependent constants; mass-explicit
dependences are tracked in Section~\ref{sec:full_zeeman}.

\begin{lemma}[Positive clean compression]\label{lem:clean}
Let $T$ be a spin operator in $B_r(x)$ ($1\le r\le c_0 L$), and let $C_{\rm cl}$
project onto sectors that are vortex-free inside $B_{br}(x)$ for a fixed
geometric constant $b$. Then $C_{\rm cl}T^*T C_{\rm cl}$ is diagonal in
$(w,\eta)$ and, in any gauge trivial on $B_{br}(x)$, equals the physical-parity
restriction of a single positive, parity-even matter operator $M_T$ supported in
$B_{br}(x)$, independent of exterior fluxes and obeying $\|M_T\|\le\|T\|^2$
(and similarly for $C_{\rm cl}T C_{\rm cl}$ without positivity, norm $\le\|T\|$).
\end{lemma}
\begin{proof}
Twirling over all face operators $W_p$ leaves $C_{\rm cl}T^*T C_{\rm cl}$
invariant and annihilates every Pauli word anticommuting with any face. Each
surviving word flips a $\Ztwo$ link cochain supported near $B_r(x)$ with zero
curl around every hexagon; choosing representatives of both primitive torus
cycles outside $B_{br}(x)$ shows that its periods vanish as well, so it is the
coboundary of vertex signs equal to $+1$ on the connected exterior of $B_{br}(x)$.
Multiplying by the corresponding local product of $G_i=\id_{\HH}$ removes all
bond Majoranas and leaves a gauge-independent even matter polynomial $M_T$ in
$B_{br}(x)$. Testing in a compatible flat sector and using an exterior Majorana
$c_k$ to intertwine the two Fock parities gives $0\le M_T\le\|T\|^2\id$ on the
full Fock space.
\end{proof}

Place the Wilson seams a distance of order $L$ from $B_{br}(x)$,
with $r\le c_1 L$ and $c_1$ small. Lemma~\ref{lem:clean} makes the
compressed observable independent of the twist. Writing $P_0$ for the
unperturbed rank-three ground projection of $H$, the rotations
\eqref{eq:double} then give the same vacuum expectation up to their
exponentially small tails:
$\inf_z\|P_0 T P_0-zP_0\|\le C\|T\|e^{-cL}$.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_doubling_collar.pdf}
\caption{(a)~The outer box $B_{b_0 n}(x)$ contains no vortices or Wilson
seams $\gamma_1,\gamma_2$, so the link signs can be chosen flat there.
The inner box $B_{n/4}(x)$ supports $M_T$. The space between it and
$B_n(x)$ allows us to truncate the rotated operator before testing for
empty modes.
(b)~The filter $q$ vanishes below $m/2$, including at vortex zero modes.
The inequality $q(\varepsilon)^2\le(2/m)\max(\varepsilon,0)$ bounds the
filtered occupation by $(4/m)(H_u-E^v_u)$ (Lemma~\ref{lem:cost}).}\label{fig:collar}
\end{figure}

To control flux-flipping operators across vortical sectors, we work one anchor
$x$ at a time using the nested collar geometry of Figure~\ref{fig:collar}a. For
each $x$ and each sector $\lambda=(w,\eta)$, fix a spanning-tree gauge
$u_\lambda^x$ rooted at $x$ that agrees inside $B_{cd_x}(x)$
($d_x=\min(\dist(x,\text{vortices}),L/8)$) with the antiperiodic flat tree gauge
$u_{\flatf}^x$, and write $h_x:=h_{u_{\flatf}^x}$ for its one-particle
Majorana matrix. Let $I_x:\HH\to\bigoplus_\lambda\mathcal F$ be the isometry of
Lemma~\ref{lem:parity} with parity projections $P_\lambda^p$, adjoin an
auxiliary Fock space $\mathcal F'$ with vacuum $\Omega'_x$ of $-h_x$, and set
$\widehat{\HH}_x=\bigoplus_\lambda(\mathcal F\otimes\mathcal F')$,
$\iota_x\xi=(I_x\xi)\otimes\Omega'_x$, and $\widetilde Z^x=(I_x Z I_x^*)\otimes\id$.
With $U_x$ the rotation \eqref{eq:double} for $h_x$ and $C_{x,n}$ the indicator
that $B_{b_0 n}(x)$ is vortex-free ($1\le n\le n_*:=\lfloor c_* L\rfloor$, with
$c b_0\ge 2$ and $b_0 n_*\le L/8$ so every $j\in B_n(x)$ retains a clean buffer
of radius $\asymp d_x$),
define the commuting reverse-nested projections
\begin{equation}
 Q_{x,n}:=C_{x,n}\,U_x\prod_{j\in B_n(x)}(1-a_j^\dagger a_j)\,U_x^*.\label{eq:q}
\end{equation}

\begin{lemma}[Bad-patch occupation bound]\label{lem:cost}
For every $\xi\in\HH$ and $1\le n\le n_*$,
\begin{equation}
 \sum_x\langle\iota_x\xi,(1-Q_{x,n})\iota_x\xi\rangle
 \le C(n+1)^2\langle\xi,(\ex/m+D)\xi\rangle+(n+1)^2 O(L^{-\infty})\|\xi\|^2.
 \label{eq:bad}
\end{equation}
\end{lemma}
\begin{proof}
Dirty boxes ($C_{x,n}=0$) contribute at most $C(n+1)^2 d(w)$. On clean boxes,
$U_x a_j U_x^*=[(P_+^x c)_j+i(P_-^x c')_j]/\sqrt2$ ($P_\pm^x=(1\pm\sgn h_x)/2$),
whose second term annihilates $\Omega'_x$. Choose a smooth cutoff
$q:[-M,M]\to[0,1]$ vanishing on $[-M,m/2]$ and equal to $1$ on $[m,M]$. Then
$q(h_x)=P_+^x$, while for $h=h_{u_\lambda^x}$ the operators $b_j^u:=(q(h)c)_j$
have zero weight on exact Majorana zero modes and satisfy
$\sum_j b_j^{u\dagger}b_j^u\le(4/m)(H_u-E^v_u)$. Because each local
expectation $\|b_j^u\xi_\lambda^x\|^2$ is gauge-invariant under changing the
anchor gauge $u_\lambda^x$ (a vertex sign transformation $u_e\mapsto s_i u_e s_j$,
$c_i\mapsto s_i c_i$ maps $(q(h)c)_j\mapsto s_j(q(h)c)_j$ with $s_j^2=1$),
summing over $x$ and $j\in B_n(x)$ yields at most
$C(n+1)^2\sum_j\|b_j^{u_\lambda}\xi_\lambda\|^2\le C'(n+1)^2(4/m)\langle\xi_\lambda,(H_{u_\lambda}-E^v_{u_\lambda})\xi_\lambda\rangle$.
Smooth Chebyshev approximation between $q(h)$ and $q(h_x)$ inside clean boxes
bounds $\|(P_+^x c)_j\xi_\lambda^x\|^2\le 2\|b_j^u\xi_\lambda^x\|^2+C_p(1+m d_x)^{-p}\|\xi_\lambda^x\|^2$
for every $p>2$; summing over $j\in B_n(x)$ and $x$ charges the tail to actual
vortices, contributing $C(n+1)^2 m^{-2}d(w)+(n+1)^2 O_p(N(mL)^{-p})$ and
giving \eqref{eq:bad}. Choosing
$q$ in the Gevrey-$2$ class sharpens the per-anchor tail to
$C e^{-c(m d_x)^{1/2}}$ and the finite-volume error to $CN e^{-c'(mL)^{1/2}}$.
\end{proof}

\begin{lemma}[Relative form bound for transported anchors]\label{lem:form}
If $Z_x=Z_x^*$ on $\HH$ satisfies $\|Z_x\|\le\tau$, $\|Z_x P_0\|\le\tau O(L^{-\infty})$,
and has spin approximants in $B_r(x)$ within $C_p\tau(1+r)^{-p}$ for every
$p>0$, then
\begin{equation}
 -C\tau(\ex/m+D)-\tau O(L^{-\infty})\,\id
 \le\sum_x Z_x\le C\tau(\ex/m+D)+\tau O(L^{-\infty})\,\id.   \label{eq:form}
\end{equation}
\end{lemma}
\begin{proof}
Approximate $Z_x$ by $T$ in $B_{\lfloor\delta n\rfloor}(x)$, choosing
$\delta$ so that $M_T$ of Lemma~\ref{lem:clean} lies in $B_{n/4}(x)$.
Positivity and parity evenness give
$C_{x,n}\widetilde{(T^*T)}^x C_{x,n}\le M_T\otimes\id$. Rotate by $U_x$
and truncate to $B_n(x)$ with error $C\tau^2 e^{-cn}$. Between empty-mode
projections the truncated operator acts by its vacuum expectation.
Up to the same error this is
\[
 \langle\Omega_x,M_T\Omega_x\rangle
 =\|T\Omega_{\flatf}^{\rm spin}\|^2
 \le(\|T-Z_x\|+\|Z_x P_0\|)^2 .
\]
Hence $\|\widetilde Z_x^x Q_{x,n}\|\le C_p\tau(1+n)^{-p}+\tau O(L^{-\infty})$.

Set $Y_n=(1-Q_{x,n})\widetilde Z_x^x(1-Q_{x,n})$. By nesting,
$Y_{n+1}-Y_n$ is supported on $1-Q_{x,n+1}$ on both sides and has norm
at most $2\|\widetilde Z_x^x Q_{x,n}\|$. Thus the $O(n^2)$ cost of
Lemma~\ref{lem:cost} is summable against the decay with $p=4$.
Telescoping from $1$ to $n_*$ gives \eqref{eq:form}.
\end{proof}

\section{Stability of the ground band and competition with the flux crystal}\label{sec:closure}

\subsection{Transporting the ground band}\label{sec:transport}
We follow the three lowest levels for as long as the gap above them
stays open. In the frame that transports these levels back to $P_0$,
the perturbation is a sum of local terms to which Lemma~\ref{lem:form}
applies. Its relative bound will keep the gap open along the whole path.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $\kappa>0$ small enough after the geometric enlargement constant $b$ of
Lemma~\ref{lem:clean} that $b\kappa\le 1/8$.
With $\alpha,\beta$ from Lemma~\ref{lem:trace}, set $g_{\rm in}=\min(\alpha m,2\beta)>0$,
so $E_4(0)-E_3(0)>g_{\rm in}/2$ at large $L$. On the maximal interval
$[0,s_*]\subset[0,1]$ where $E_4(s)-E_3(s)\ge g_{\rm in}/8$, fix a real even
Schwartz filter $w$ with $\widehat w(0)=1$ and $\operatorname{supp}\widehat w\subset(-g_{\rm in}/16,g_{\rm in}/16)$,
and evolve $P_s=T_s P_0 T_s^*$ by exact quasi-adiabatic continuation \cite{bh,hastings,nsyloc}:
\[
 \mathcal W_s(B)=\int_{\RR}w(t)\tau_t^{H_s}(B)\,dt,\qquad
 k_s=-\int_{\RR}w(t)\int_0^t\tau_z^{H_s}(V)\,dz\,dt,\qquad
 \frac{d}{ds}T_s=-ik_s T_s,\quad T_0=\id.
\]
Writing $V=\sum_x v_x$ with $\|v_x\|\le Cj$, the transported centered anchors
$X_x(s)=\int_0^s T_u^*\mathcal W_u(v_x)T_u\,du$ and
$Z_x(s)=X_x(s)-\frac13\Tr(P_0 X_x(s))\id$ commute with $P_0$, admit ball
approximants of error $C_p j(1+r)^{-p}$, and satisfy
$\|Z_x(s)P_0\|\le jO(L^{-\infty})$ by flat-torus indistinguishability. By
Lemmas~\ref{lem:trace} and \ref{lem:form},
\[
 T_s^* H_s T_s-\ee(L)-\frac13\sum_x\Tr(P_0 X_x(s))
 \ge(\alpha-Cj/m)\ex+(\beta-Cj)D-O(L^{-\infty})\,\id
\]
on $P_0^\perp$ while having norm $O(Ne^{-cL})+jO(L^{-\infty})$ on $P_0$.
Because $P_s=T_s P_0 T_s^*$ is a spectral projection of $H_s$, the
transported operator $T_s^* H_s T_s$ commutes with $P_0$ and is block
diagonal between $P_0$ and $P_0^\perp$. Taking
$j_*$ small and $L_0$ large therefore keeps $E_4(s)-E_3(s)>g_{\rm in}/4:=\Delta_0$,
forcing $s_*=1$ by continuity. Local indistinguishability of $P_s=T_s P_0 T_s^*$
and strong thermodynamic convergence of the spectral flow follow from
quasi-locality of $T_s$ \cite[\S\S5--6]{nsyloc}. For any local observable $O$
and finite-volume ground state $\Omega_L$, local indistinguishability gives
$\|P_s O\Omega_L\|^2=|\langle\Omega_L,O\Omega_L\rangle|^2+o(1)$, while
$(\id-P_s)O\Omega_L$ has spectral support in $[E_1(s)+\Delta_0,\infty)$; passing
to the limit of local dynamical correlations shows that the GNS energy measures
have no weight in $(0,\Delta_0)$.

Conversely, for $J_W<\mu(J,K)$ choose $0<\delta<\mu(J,K)-J_W$.
By \eqref{eq:threshold}, along a subsequence some sector satisfies
$E^p_{w,\eta}+J_W d(w)\le\ee(L)-\delta d(w)$. Since $d(w)\ge2$, this
gain exceeds the exponentially small splitting of the flat vacua.
\end{proof}

\begin{corollary}[Flux-conserving perturbations at arbitrary $K\ne 0$]\label{cor:flat}
For all $J>0$ and $K\ne 0$, restricting $H_{\rm K}+\overline V$ to $P_{\rm flat}\HH$
preserves the rank-three band, uniform gap, $O(L^{-\infty})$ splitting, and
local indistinguishability of Theorem~\ref{thm:main} for every sufficiently weak
exponentially local termwise flux-conserving perturbation $\overline V=\sum_x\overline v_x$
(and under stretched-exponential weights $e^{a_0\diam(X)^\theta}$, $0<\theta<1$,
via reproducing weights $(1+r)^{-p}e^{-a'_0 r^\theta}$).
\end{corollary}
\begin{proof}
Each local term $\overline v_x$ commutes with all $W_p$ (for the flat
compression of a general $V$, twirl each local term over incident face
operators), so the full spin dynamics $H_{\rm K}+s\overline V$ leaves
$P_{\rm flat}\HH$ invariant; Lemma~\ref{lem:form} applies to $Z_x(s)$ on $\HH$,
while $D=0$ and $H_{\rm K}-\ee(L)\ge\ex-O(Ne^{-cL})$ on $P_{\rm flat}\HH$ close
the bootstrap directly.
\end{proof}

\subsection{Energy of the fully vortical crystal}
Establishing stability of the chiral spin liquid required bounding the
energy of every flux configuration against the vortex-free vacuum. To
demonstrate that stability breaks down at strong chirality, a single
competitor suffices: placing one vortex on every hexagon doubles the
unit cell in one direction and reduces the bulk energy to an explicit
four-band Bloch problem.

At $K=0$, the excess energy per cell of this $\pi$-flux crystal is also
its cost per vortex, $e_{\rm c}(J,0)-e_{\flatf}(J,0)\in(0.0607J,0.0731J)$,
less than twice our uniform lower bound $0.0417J$. As the
next-nearest-neighbor chiral coupling grows, the fourth-moment balance
in Proposition~\ref{prop:fourth} tilts from the positive $J^2K^2$ loop
interference toward the negative $K^4$ terms, and the $\pi$-flux crystal
eventually undercuts the vortex-free ground state
(Figure~\ref{fig:phase}a), showing that the unpenalized chiral Ising
phase cannot extend to arbitrarily large $|K|/J$.

\begin{theorem}[Strong-chirality instability against the $\pi$-flux crystal]\label{thm:crystal}
On even square tori, the limiting ground-state energy per unit cell of the
fully vortical $\pi$-flux crystal ($w_p\equiv -1$) admits the exact closed-form
representation
\begin{equation}
 e_{\rm c}(J,K)=-\frac{1}{\sqrt2}\av{\sqrt{3J^2+K^2(v+3)
  +\sqrt{K^4(v+3)^2+J^2K^2(18-10v)+J^4 v}}},                 \label{eq:ec_exact}
\end{equation}
where $v=|1+e^{ik_1}+e^{ik_2}|^2\in[0,9]$. The crystal has lower
energy density than the flat state, $e_{\rm c}(J,K)+J_W<e_{\flatf}(J,K)$,
in either of the following ranges:
\[
 |K|/J\ge1.31,\quad 0\le J_W<0.002\,|K|
 \qquad\text{or}\qquad
 |K|/J\ge2,\quad 0\le J_W<0.11\,|K|.
\]
For each fixed choice of
these couplings the crystal lies below every vortex-free sector on all
sufficiently large even square tori, and
$\mu(J,K)\ge e_{\flatf}(J,K)-e_{\rm c}(J,K)>J_W$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:crystal}]
By spin time reversal $\sigma_i^a\mapsto -\sigma_i^a$ we may take $K>0$; rescale
so $K=1$ and set $j=J/K\ge 0$. In the period-two full-vortex gauge
$u_z(r)=(-1)^{r_1}$, $u_x=u_y=1$ ($w_p\equiv -1$), folding the $r_1$-period
into a two-cell unit cell with Bloch momenta $(q_1,q_2)\in\mathbb T^2$ produces
the $4\times 4$ Hermitian Bloch matrix
\[
 H_4(q_1,q_2;j)=\begin{pmatrix} V_A & 2ijS\\ -2ijS^* & V_B\end{pmatrix},
 \qquad S=T_0+T_1+T_2,
\]
where $T_0=\bigl(\begin{smallmatrix}0&1\\e^{iq_1}&0\end{smallmatrix}\bigr)$,
$T_1=e^{iq_2}I_2$, $T_2=\mathrm{diag}(1,-1)$,
$V_A=2i\sum_{a,b}\epsilon_{ab}T_a T_b^*$, and
$V_B=2i\sum_{a,b}\epsilon_{ab}T_a^* T_b$. Real-space skew symmetry gives
$H_4(-q_1,-q_2;j)^\top=-H_4(q_1,q_2;j)$. To see the pairing at
\emph{fixed} momentum, expand in the shifted variables $k_1=q_1$, $k_2=2q_2+\pi$
(so $v=|f(k_1,k_2)|^2=3+2(\cos k_1+\cos k_2+\cos(k_1-k_2))\in[0,9]$).
The characteristic polynomial is
\[
 \det(\lambda I_4-H_4)
 =\lambda^4-8(3j^2+v+3)\lambda^2+16\bigl[(v+3)^2+j^2(18-10v)+j^4 v\bigr].
\]
In particular, $\Tr(H_4)=\Tr(H_4^3)=0$ at every fixed $q$,
$\tfrac12\Tr(H_4^2)=8(3j^2+v+3)$, and
$\det H_4=16[(v+3)^2+j^2(18-10v)+j^4 v]$. Hence the four
eigenvalues of $H_4$ pair as $\pm E_1,\pm E_2$ with
$E_1+E_2=\sqrt{\frac12\Tr(H_4^2)+2\sqrt{\det H_4}}$, and dividing $-\frac12(E_1+E_2)$
by the two cells in the motif gives the exact closed-form energy \eqref{eq:ec_exact}:
\[
 -e_{\rm c}(j,1)=\av{g_{\rm c}(v;j)},\qquad
 g_{\rm c}(v;j):=\frac{1}{\sqrt2}\sqrt{3j^2+v+3+\sqrt{(v+3)^2+j^2(18-10v)+j^4 v}}.
\]
Meanwhile $-e_{\flatf}(j,1)=\av{\sqrt{j^2 v+4\zeta^2}}$, and parity projection
on even tori shifts energies by $O(1/N)$ in density.

\emph{A polynomial comparison for $|K|/J\ge 2$.}
Because $j\mapsto\Tr|h_{\rm c}(j,1)|$ is convex and even (sublattice sign
conjugation $\Gamma$ flips $j\mapsto -j$), $j\mapsto -e_{\rm c}(j,1)$ is
nondecreasing on $j\ge 0$, so $-e_{\rm c}(j,1)\ge -e_{\rm c}(0,1)=\av{\sqrt{v+3}}$;
likewise $-e_{\flatf}(j,1)\le -e_{\flatf}(1/2,1)$ across $j\in[0,1/2]$. Consider
the two explicit rational cubics
\[
 Q_3(x):=\frac{32x^3-1108x^2+18381x+24100}{41405},\qquad
 P_3(y):=\frac{y^3-48y^2+1200y+2816}{3456}.
\]
Direct polynomial factorization verifies for all $t\in[1,4]$ and all $t\ge 0$
the exact identities
\begin{align*}
 t-Q_3(t^2)&=\frac{(4-t)(t-1)(2t-5)^2(8t^2+80t+241)}{41405}\ge 0,\\
 P_3(t^2)-t&=\frac{(t-2)^2(t-4)^2(t^2+12t+44)}{3456}\ge 0.
\end{align*}
Hence $Q_3(x)\le\sqrt{x}$ on $x=v+3\in[3,12]\subset[1,16]$, while
$P_3(y)\ge\sqrt{y}$ on $y=\frac14 v+4\zeta^2\ge 0$. From the exact torus
moments $\av{v}=3,\av{v^2}=15,\av{v^3}=93$ (so $\av{x}=6,\av{x^2}=42,\av{x^3}=336$)
and $\av{y}=\frac{27}{4},\av{y^2}=\frac{1503}{16},\av{y^3}=\frac{110349}{64}$
(evaluated by constant terms of Laurent polynomials), we obtain for all
$0\le j\le 1/2$:
\[
 e_{\flatf}(j,1)-e_{\rm c}(j,1)
 \ge\av{Q_3(v+3)}-\av{P_3(\tfrac14 v+4\zeta^2)}
 =\frac{14086}{5915}-\frac{520397}{221184}
 =\frac{37449569}{1308303360}>0.0286.
\]
Adding the plaquette penalty $J_W$ per cell establishes the rational bound on
$|K|/J\ge 2$ for $0\le J_W<0.0286\,|K|$.

\emph{Extension to $|K|/J\ge 131/100$.}
Partition $[0,100/131]$ into eight subintervals $[j_r,j_{r+1}]$
(Appendix~\ref{app:verify}). By monotonicity of both $-e_{\rm c}(j,1)$ and
$-e_{\flatf}(j,1)$, on each subinterval $[j_r,j_{r+1}]$ we have
$e_{\flatf}(j,1)-e_{\rm c}(j,1)\ge(-e_{\rm c}(j_r,1))-(-e_{\flatf}(j_{r+1},1))$.
At each left endpoint $j_r$, interpolating $x\mapsto g_{\rm c}(9x;j_r)$ on
$[0,1]$ by a degree-$14$ Chebyshev polynomial $p_r(x)$, bounding the uniform
approximation error in interval arithmetic, and evaluating $\av{p_r(v/9)}$
against the exact rational binomial moments $M_s$ of Lemma~\ref{lem:moment}
bounds $-e_{\rm c}(j_r,1)$ from below. At each right endpoint $j_{r+1}$,
cell-wise Jensen's inequality for $\sqrt{\cdot}$ paired with the exact
$10$-mode Fourier average of $j_{r+1}^2 v+4\zeta^2$ bounds
$-e_{\flatf}(j_{r+1},1)$ from above. Evaluating all eight subintervals in
$100$-bit Arb (Appendix~\ref{app:verify}) yields
$e_{\flatf}(J,K)-e_{\rm c}(J,K)>0.0023\,|K|$ across $|K|/J\ge 131/100$ and
$>0.113\,|K|$ across $|K|/J\ge 2$.

For fixed couplings the shifted Bloch sums in all four twists converge
to the same integral for each pattern. Parity projection costs at most
one bounded one-particle energy. Thus the strict density comparison
holds for the physical energies once the even square torus is large
enough. On this subsequence the crystal has $d(w)=N$, so its contribution
to \eqref{eq:threshold} tends to $e_{\flatf}-e_{\rm c}$.
\end{proof}

At $J_W=0$, Theorems~\ref{thm:zero} and~\ref{thm:crystal} establish
vortex-free stability through $|K|/J\le 2/5$ and instability against
the $\pi$-flux crystal for $|K|/J\ge 1.31$, bracketing the breakdown
of the zero-flux phase inside $2/5<|K|/J<1.31$.

\part{Large-penalty joint field--volume limit and Y-star mass enhancement}\label{part:joint}

\section{Weak-\texorpdfstring{$[111]$}{[111]}-field expansion and Wick mass enhancement}\label{sec:wick}
On the dual triangular lattice, each spin flip $\sigma_i^a$ reverses the
plaquette fluxes at the two endpoints of a dual edge. Returning to zero flux in
two steps therefore forces the walk to retrace a single dual edge, whereas at
three steps the walk can close an elementary dual triangle surrounding a primal
site $j$. That triangle fixes the three bond colors $x,y,z$ incident to $j$,
while leaving the freedom to choose either endpoint on each bond---producing
both the three-spin chain $T_{j,ab}$ and the Y-star $Y_j$ with identical
amplitude in \eqref{eq:coeff}.

For $H_{\rm Z}(h)=J_W D+T_{\rm ex}-hF$ of \eqref{eq:zeeman}, with
$T_{\rm ex}=-J\sum_e B_e$ and $F=\sum_{i,a}\sigma_i^a$, write
$P=P_{\rm flat}=\id_{\{D=0\}}$ and $Q=\id-P$ throughout Sections~\ref{sec:wick}--\ref{sec:protected}.

\begin{theorem}[Canonical third-order weak-field Hamiltonian]\label{th:coeff}
Let $J_W>0$. Expanding $H_{\rm Z}(h)$ around $J_W D$ with $T_{\rm ex}$ and $-hF$
assigned formal degree one, the canonical Kato--Bloch effective Hamiltonian on
$P_{\rm flat}$ through total degree three is, for all $L\ge 4$, the compression
to $P_{\rm flat}$ of
\begin{equation}
 -\frac{3Nh^2}{J_W}
 -\left(J+\frac{h^2}{J_W}-\frac{2Jh^2}{J_W^2}\right)\sum_e B_e
 -K_*\left(\sum_{j,(a,b)}T_{j,ab}+\sum_j Y_j\right),\qquad
 K_*=\frac{3h^3}{2J_W^2}.                                   \label{eq:coeff}
\end{equation}
In particular, no four-Majorana interaction arises at order $h^2/J_W$, while at
order $h^3/J_W^2$ the three-spin chiral chains and Y-stars appear with identical
coupling $K_*$.
\end{theorem}

\subsection{Flux-restoring flip sequences}
Since $D$ takes integer values, $D$-sectors can be decoupled using the
plaquette gap $J_W$ alone via the off-diagonal inverse commutator
\[
 \mathcal K(X)=\frac{1}{2\pi}\int_0^{2\pi}i(t-\pi)e^{itD}Xe^{-itD}\,dt
 =\sum_{d\ne d'}\frac{P_d X P_{d'}}{d-d'},\qquad
 [D,\mathcal K(X)]=X-\mathcal E(X),
\]
where $\mathcal E(X)$ is the $D$-diagonal projection and $\|\mathcal K(X)\|\le\frac{\pi}{2}\|X\|$.
Because all $W_p$ commute, $\mathcal K(X)$ enlarges the support of $X$ by at
most one plaquette collar.

Each single-site Pauli operator $\sigma_i^a$ anticommutes with precisely the two
hexagons sharing the $a$-bond at $i$, so
\begin{equation}
 PFP=0,\qquad DFP=2FP.                                      \label{eq:two}
\end{equation}
Writing $V_{\rm Z}=T_{\rm ex}-hF$ and $R=Q(J_W D|_Q)^{-1}Q$, the canonical
isometric Kato--Bloch effective Hamiltonian on $P$, obtained by normalizing the
invariant graph $(P+X)(P+X^*X)^{-1/2}$ of $(J_W D+V_{\rm Z})(P+X)=(P+X)PV_{\rm Z}(P+X)$,
has homogeneous terms of total degrees one, two, and three given by
\begin{equation}
 PV_{\rm Z}P,\qquad
 -PV_{\rm Z}RV_{\rm Z}P,\qquad
 PV_{\rm Z}RV_{\rm Z}RV_{\rm Z}P
 -\frac12\big\{PV_{\rm Z}R^2 V_{\rm Z}P,\,PV_{\rm Z}P\big\}. \label{eq:kato}
\end{equation}
Since $[T_{\rm ex},P]=0$, the degree-two and degree-three contributions reduce via
\eqref{eq:two} to the three operators
\begin{equation}
 -\frac{h^2}{2J_W}PF^2 P,\qquad
 -\frac{h^3}{4J_W^2}PF^3 P,\qquad
 -\frac{h^2}{8J_W^2}P[F,[F,T_{\rm ex}]]P,                   \label{eq:reduced}
\end{equation}
where the anticommutator in \eqref{eq:kato} folds $PFT_{\rm ex}FP-\frac12\{PF^2P,T_{\rm ex}\}$
into $-\frac12 P[F,[F,T_{\rm ex}]]P$, cancelling all disconnected volume terms.

\begin{proof}[Proof of Theorem~\ref{th:coeff}]
Each spin flip $\sigma_i^a$ corresponds on the triangular dual lattice to the
dual edge separating the two reversed hexagons. A product of flips preserves $P$
if and only if its multiset of dual edges has even degree at every dual vertex.
For $L\ge 4$, closed dual walks of length at most three cannot wrap around the
torus.

At length two, a closed walk traverses one dual edge twice: choosing the same
endpoint spin twice yields $6N\id$, while choosing opposite endpoints of a primal
bond in either order yields $2\sum_e B_e$, so $PF^2P=P(6N+2\sum_e B_e)P$.

At length three, a closed walk forms a dual triangle surrounding a primal vertex
$j$, using one Pauli operator on each of the three incident edges of colors
$x,y,z$. Choosing all three outer endpoints gives $3!=6$ commuting orderings
summing to $6Y_j$; choosing one operator at center $j$ and two at outer
endpoints likewise gives six commuting orderings summing to $6T_{j,ab}$. If two
operators sit at center $j$, swapping their order negates their product while
commuting with the third outer operator; if all three sit at $j$, the six
permutations cancel in alternating pairs. Hence
$PF^3 P=6P(\sum_{j,(a,b)}T_{j,ab}+\sum_j Y_j)P$.

Finally, for $S_i=\sigma_i^x+\sigma_i^y+\sigma_i^z$ we have
$[S_i,[S_i,\sigma_i^a]]=4(3\sigma_i^a-S_i)$. In $[F,[F,B_e]]$, acting twice on
the same endpoint of $e$ contributes $8B_e$ per endpoint ($16B_e$ total) plus
wrong-color terms, while acting once on each endpoint leaves distinct primal
bond syndromes that vanish under $P(\cdot)P$ for $L\ge 4$. Thus
$P[F,[F,T_{\rm ex}]]P=-16J P\sum_e B_e P$. Substituting all three evaluations
into \eqref{eq:reduced} yields \eqref{eq:coeff}.
\end{proof}

For $L\in\{2,3\}$, noncontractible dual walks of length two or three can wind
around a short period and flip a Wilson loop; for $L\ge 4$, only contractible
walks occur and the expansion is purely local as in \eqref{eq:coeff}.

\subsection{Exact Wick contractions of the star and mass enhancement}
In \eqref{eq:coeff}, the three-spin chain $T_{j,ab}$ and the Y-star $Y_j$
appear with the same bare amplitude, so the leading third-order effective
Hamiltonian on $P_{\rm flat}$ keeps both terms with a common coupling $K$:
\begin{equation}
 H_3=-J_b\sum_e B_e-K\left(\sum_{j,(a,b)}T_{j,ab}+\sum_j Y_j\right),\qquad
 g:=\frac{|K|}{J_b},\quad J_b>0.                            \label{eq:H3}
\end{equation}
\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_zeeman_star.pdf}
\caption{(a)~Both choices of spin flips trace the same triangle of fluxes,
$D:0\to2\to2\to0$. Moving the central flip to the outer endpoint changes
the chain $T_{j,ab}$ into the star $Y_j$ and leaves the amplitude
$K_*=3h^3/(2J_W^2)$ unchanged (Theorem~\ref{th:coeff}).
(b)~Contracting the center of the Majorana star with one neighbor
(Proposition~\ref{pr:wick}) leaves the other two neighbors coupled by
$+\kappa(K):T_{j,ab}:$, reinforcing the chiral coupling to
$|K_R|=|K|(1+\kappa(K))>1.52\,|K|$ at small $|K|/J_b$, whereas contracting a
chiral leaf pair shifts $J_b$ to $J_R$.}\label{fig:zeeman}
\end{figure}

Although $Y_j$ acts on three spins away from $j$, its Majorana
representation contains $c_j$ itself. Pairing this Majorana with a leaf
is what produces the extra chiral hopping. For $H_3$ in \eqref{eq:H3}, write
$c_0=c_j$, $c_a=c_{n_a(j)}$, and $u_a=u_{j,n_a(j)}$ in \eqref{eq:maj_ops}--\eqref{eq:star_maj},
so $Y_j=-u_x u_y u_z c_0 c_x c_y c_z$. Let $\av{\cdot}=(2\pi)^{-2}\int_{[-\pi,\pi]^2}(\cdot)\,d^2k$,
and let colons $:\cdot:$ denote Wick ordering with respect to the
translation-invariant infinite-volume Fock vacuum of the quadratic chiral
Hamiltonian $-J_b\sum_e B_e-K\sum_{j,(a,b)}T_{j,ab}$, with expectations
$b_a=\langle B_{j,n_a(j)}\rangle$ and $t_{ab}=\langle T_{j,ab}\rangle$.

\begin{proposition}[Wick decomposition of the Y-star]\label{pr:wick}
As an exact operator identity on the flat Fock space,
\begin{equation}
 Y_j=\ :Y_j:+\sum_{\rm cyc}\big(b_c:T_{j,ab}:+t_{ab}:B_{j,n_c(j)}:+b_c t_{ab}\big).
 \label{eq:wick}
\end{equation}
In the isotropic infinite-volume vacuum, $b_c=\kappa(K)$ and $t_{ab}=t_{\rm ch}(K)$
are given in terms of $d_0(k):=(J_b^2|f(k)|^2+4K^2\zeta(k)^2)^{1/2}=\frac12 E(k)$ by
\begin{equation}
 \kappa(K)=\frac13\av{\frac{J_b|f|^2}{d_0}},\qquad
 t_{\rm ch}(K)=\frac{2K}{3}\av{\frac{\zeta^2}{d_0}},\qquad
 0\le\kappa(0)-\kappa(K)\le\frac{2|K|}{J_b}.                \label{eq:kappa}
\end{equation}
Consequently, Wick ordering $-K\sum_j Y_j$ shifts the quadratic couplings of
$H_3$ to $J_R=J_b+2Kt_{\rm ch}(K)$ and $K_R=K(1+\kappa(K))$.
\end{proposition}
\begin{proof}
In the ordered monomial $-u_x u_y u_z c_0 c_x c_y c_z$, contracting $c_0$ with
$c_x,c_y,c_z$ carries Pfaffian permutation signs $+,-,+$ and uses
$\langle c_0 c_c\rangle=i u_c b_c$, leaving $b_c:T_{j,ab}:$ in all three cyclic
cases. Contracting a leaf pair $(c_a,c_b)$ via $\langle c_a c_b\rangle=i u_a u_b t_{ab}$
likewise leaves $t_{ab}:B_{j,n_c(j)}:$, and double contractions sum the three
pairings $b_c t_{ab}$. Planar $C_3$ rotation and sublattice inversion of the
infinite-volume flat vacuum equate
all three directions; each chain belongs to a unique center $j$, while each bond
connects two centers, giving $2Kt_{\rm ch}(K)$. Differentiating the vacuum
energy density $-\av{d_0}$ with respect to $J_b$ and $K$ yields the integral
formulas in \eqref{eq:kappa}, and the elementary inequality
$0\le x-x^2/\sqrt{x^2+y^2}\le|y|$ ($x\ge 0$) gives the Lipschitz bound.
\end{proof}

\begin{lemma}[Binomial moment enclosure of $\kappa(0)$]\label{lem:moment}
The zero-chirality bond expectation $\kappa(0)=\frac13\av{|f|}$ admits the exact
binomial moment representation
\[
 M_r:=\av{\big(|f|^2/9\big)^r}=9^{-r}\sum_{l=0}^r\binom{r}{l}^2\binom{2l}{l},
 \qquad u_j:=\av{(1-|f|^2/9)^j}=\sum_{r=0}^j(-1)^r\binom{j}{r}M_r,
\]
and satisfies $0.52362<\kappa(0)<0.52560$. In particular, $1+\kappa(K)>1.52$
whenever $g=|K|/J_b\le 1/2048$.
\end{lemma}
\begin{proof}
Expanding $(1+e^{ik_1}+e^{ik_2})^r(1+e^{-ik_1}+e^{-ik_2})^r$ and retaining zero
Fourier mode pairs gives $\sum_{l=0}^r\binom{r}{l}^2\sum_{m=0}^l\binom{l}{m}^2
=\sum_{l=0}^r\binom{r}{l}^2\binom{2l}{l}$ (for example $M_0=1$, $M_1=1/3$,
$M_2=5/27$). Writing $\sqrt{1-U}=1-\sum_{j\ge 1}a_j U^j$ on $U=1-|f|^2/9\in[0,1]$,
where $a_1=1/2$, $a_{j+1}=a_j(2j-1)/(2j+2)>0$, and $\sum_{j\ge 1}a_j=1$,
monotonicity $U^j\le U^{65}$ ($j\ge 65$) brackets $\kappa(0)=\av{\sqrt{1-U}}$
between the exact rational sums $A-\big(1-\sum_{j=1}^{64}a_j\big)u_{65}$ and
$A:=1-\sum_{j=1}^{64}a_j u_j$, which evaluate inside $(0.52362,0.52560)$.
Combining with \eqref{eq:kappa} gives $1+\kappa(K)>1.52$ for $g\le 1/2048$.
\end{proof}

With an independent star coupling $-\lambda\sum_j Y_j$,
Proposition~\ref{pr:wick} yields a first-order renormalized chiral
coupling $K+\kappa(0)\lambda$, so reversing the sign of $\lambda$ would
weaken the Dirac mass. The Zeeman expansion \eqref{eq:coeff} selects
$\lambda=K$ and therefore reinforces Kitaev's bare three-spin mass by
the universal factor $1+\kappa(0)>1.5236$.

Because the normal-ordered quartic remainder $-K\sum_j :Y_j:$ still has
local strength $\Theta(|K|)$ comparable to the Dirac mass itself, the
generic small-perturbation bound of Corollary~\ref{cor:flat} cannot
establish stability at this scale. The following example illustrates this: canceling the quadratic chiral mass and
rotating the gapless exchange by disjoint stars produces a
flux-conserving perturbation of local strength $O(|K|)$ whose spectrum
remains completely gapless.

\begin{proposition}[Gapless unitary star perturbations of strength $\Theta(|K|)$]\label{pr:comp}
For every $J>0$, small $|K|/J$, and tori $\Lambda$ with $6\mid L_1,L_2$, there
exists a translation-periodic, flux-conserving, bounded-range spin perturbation
$V_*$ of local strength $O(|K|)$ (combining a quadratic mass cancellation with a
four-Majorana interaction of strength $\Theta(|K|)$) such that on
$P_{\rm flat}\HH$ the lowest eigenvalues $E_1\le E_2\le E_3\le E_4$ of
$(H_{\rm K}+V_*)|_{P_{\rm flat}\HH}$ satisfy $E_4-E_1\le 16\pi J/L$.
\end{proposition}
\begin{proof}
On tori with $6\mid L_1,L_2$, select sublattice centers $A_r$ with both
coordinates divisible by $6$ so the star operators $Y_j$ have pairwise disjoint
supports touching no common bonds, and set $U_\theta:=\prod_j e^{i\theta Y_j}$
with $\theta=K/J$. Because $[Y_j,W_p]=0$, $U_\theta$ preserves $P_{\rm flat}\HH$,
and the local flux-conserving perturbation $V_*:=U_\theta T_{\rm ex}U_\theta^*-H_{\rm K}$
has bounded range, local norm $O(|K|)$, and transforms each bond $B$
anticommuting with $Y_j$ into $\cos(2\theta)B+i\sin(2\theta)Y_j B$, where
$iY_j B$ reduces on $P_{\rm flat}$ to a Hermitian four-Majorana monomial of
strength $J|\sin(2K/J)|=\Theta(|K|)$ on distinct four-site supports. Thus
$(H_{\rm K}+V_*)|_{P_{\rm flat}\HH}$ is unitarily equivalent to
$T_{\rm ex}|_{P_{\rm flat}\HH}$. Choose a twist $\eta_*\in\{\pm1\}^2$ attaining
$E_1(T_{\rm ex}|_{P_{\rm flat}\HH})$ with physical ground occupation
$S_*\subset\mathrm{BZ}_{\eta_*}$ in $-\frac12\sum_k\epsilon_k+\sum_{k\in S_*}\epsilon_k$
($\epsilon_k=2J|f(k)|$). On $\mathrm{BZ}_{\eta_*}$, the $2\times 2$ mesh block
closest to $k_{\rm D}=(2\pi/3,-2\pi/3)$ supplies four distinct wavevectors
$k_1,\dots,k_4$ satisfying $|k_m-k_{\rm D}|_\infty\le 2\pi/L$, hence
$\epsilon_{k_m}\le 2J(|k_{m,1}-k_{\rm D,1}|+|k_{m,2}-k_{\rm D,2}|)\le 8\pi J/L$.
As $P$ ranges over $\emptyset$ and the $\binom{4}{2}=6$ two-element subsets of
$\{k_1,\dots,k_4\}$, the symmetric differences $S_*\triangle P$ are seven
distinct subsets of the same cardinality parity as $S_*$, producing seven
orthogonal physical eigenstates in $(\id,\eta_*)$ of energies at most
$E_1+16\pi J/L$; in particular, $E_4-E_1\le 16\pi J/L$.
\end{proof}

\subsection{Separating vortex numbers while retaining vortex motion}
Away from zero flux, a dual edge can link an occupied plaquette to an empty
one, so $[D,\sigma_i^a]=\sigma_i^a(W_p+W_q)$ vanishes on $W_p=-W_q$ and allows
vortices to hop resonantly within $D\ge 2$ at order $O(h)$. We leave these
total-$D$-preserving hops inside the block-diagonal Hamiltonian and apply a
fixed-order homogeneous Schrieffer--Wolff transformation~\cite{dffr} around
$J_W D$, so that every denominator is an integer multiple of $J_W$. For a local spin
interaction $X=\sum_A x_A$ indexed by finite connected vertex sets $A$, define
the exponential interaction norm
$\|X\|_\kappa:=\sup_i\sum_{A\ni i}e^{\kappa\diam A}\|x_A\|$ ($\kappa>0$); for a
flat Majorana interaction $W=\sum_x w_x$ written as a sum of rooted even
Majorana monomials $w_x=\sum_S c_{x,S}\gamma_S$, define its anchored coefficient
norm $w_{\rm anc}(W):=\sup_x\sum_S|c_{x,S}|$.
To avoid noncontractible holes when lifting flat compressions, reindex each
bounded cluster $A$ of diameter $\le r_M$ by a minimal filled contractible
plaquette box $\widetilde A$ containing every plaquette incident to $A$ as well
as all local gauge-restoration paths (diameter $\le r'_M=O(M)$, bounded
overlap $C_M$), set $D_{\widetilde A}:=\sum_{p\in\widetilde A}\frac{1-W_p}{2}$,
and let $C_{\widetilde A}:=\id_{\{D_{\widetilde A}=0\}}=\prod_{p\in\widetilde A}\frac{1+W_p}{2}$.

\begin{proposition}[Fixed-order total-$D$ Schrieffer--Wolff and clean-collar split]\label{prop:ls_block}
Fix any exponent $\alpha_W>1$ and integer $M:=\lceil 24+35/\alpha_W\rceil$.
There exist constants $\kappa_0,h_0,C_1,C_M,r'_M,p_{\max}(M)>0$ (depending only
on $\alpha_W$) such that whenever $J>0$, $0<|h|/J\le h_0$,
$J_W/J\ge C_1(J/|h|)^{\alpha_W}$, and $L\ge 4r'_M+4$, there is a finite-range
anti-Hermitian spin generator $S=\sum_{n=1}^M S_n$ (support
diameter $\le r'_M$, $\|S\|_{\kappa_0}\le C_M|h|/J_W$) such that
$U_*:=e^{-S}$ satisfies on $\HH=(\CC^2)^{\otimes 2N}$:
\begin{equation}
 \widetilde H:=U_*^* H_{\rm Z}(h) U_*=e^S H_{\rm Z}(h)e^{-S}
 =J_W D+H_D+V_{\rm off},                                    \label{eq:ls_decomp}
\end{equation}
where (setting $K_*=3h^3/(2J_W^2)$, $J_b=J+h^2/J_W-2Jh^2/J_W^2=J(1+O(h^2/(JJ_W)))$,
$g=|K_*|/J_b$, bare Dirac mass $m_{\rm bare}=6\sqrt3|K_*|$,
$\varepsilon_*=J^2/(|h|J_W)$, and $\lambda_{\rm even}=h^2 J^2/J_W^3\le J\varepsilon_* g$):
\begin{enumerate}[label=(\roman*)]
\item $H_D$ has finite range (diameter $\le r'_M$), commutes with total
vortex number ($[H_D,D]=0$), and is the periodization on $\Lambda$ of a planar
interaction invariant under translations, $C_3$ color-rotation, sublattice
inversion, and spin time reversal $\mathcal T:\sigma_i^a\mapsto -\sigma_i^a$
(with $h\mapsto -h$).
\item The finite-order BCH remainder $V_{\rm off}$ is exponentially local with
\begin{equation}
 \frac{\|V_{\rm off}\|_{\kappa_0/2}}{J}
 \le C_M\frac{|h|}{J}\left(\frac{J}{J_W}\right)^M
 \le\left(\frac{m_{\rm bare}}{J}\right)^{12}.              \label{eq:voff_bound}
\end{equation}
\item On $P_{\rm flat}=\id_{\{D=0\}}$, $H_{\rm flat}:=H_D|_{P_{\rm flat}}$
agrees with Theorem~\ref{th:coeff} through total degree three and
decomposes around the finite-range quadratic reference
$H_R(\flatf)=H_R^{(0)}(\flatf)+\delta H_{\rm quad}(\flatf)$ (with $H_R^{(0)}$
carrying the matched one-loop parameters $J_R,K_R$ of Proposition~\ref{pr:wick}
and renormalized gap $m_0=6\sqrt3|K_R|$) as
\begin{equation}
 H_{\rm flat}=E_{\rm sc}+H_R(\flatf)+W_{\rm int}(\flatf),\qquad
 W_{\rm int}(\flatf)=W_3^{\rm star}+W_{\rm even}^{(\ge 4)}+W_{\rm odd}^{(\ge 4)},
 \label{eq:hdiag_flat}
\end{equation}
where $E_{\rm sc}=-3Nh^2/J_W+6NK_*\kappa(K_*)t_{\rm ch}(K_*)+
E_{\rm sc}^{(\ge 4)}$ includes the scalar from the star in
\eqref{eq:wick}, and $E_{\rm sc}^{(\ge 4)}$ collects scalars from
the higher-degree terms of the spin expansion.
Here
$\delta H_{\rm quad}=\delta H_{\rm even}^{(2)}+\delta H_{\rm odd}^{(2)}$
collects the quadratic part of the higher-degree terms after Wick
ordering in the $K=0$ plane vacuum. Its one-particle matrix obeys
$\|\delta h_{\rm quad}\|_{\rm op}\le C_M(\lambda_{\rm even}+|K_*|(J/J_W+h^2/J_W^2))\ll m_0$
and the full off-diagonal entry $f_{\rm even}$ of $h_R$ vanishes
at $k_{\rm D}$. The star $W_3^{\rm star}=-K_*\sum_j:Y_j:$ uses the
$(J_b,K_*)$ vacuum of Proposition~\ref{pr:wick}. In these respective
Wick orderings, every term of $W_{\rm int}(\flatf)$ has
$4\le p\le p_{\max}(M)$ uncontracted legs. The anchored norms obey
\begin{equation}
 w_{\rm anc}\bigl(W_{\rm even}^{(\ge 4)}\bigr)\le C_M\lambda_{\rm even},\qquad
 w_{\rm anc}\bigl(W_{\rm odd}^{(\ge 4)}\bigr)
 \le C_M|K_*|\left(\frac{J}{J_W}+\frac{h^2}{J_W^2}\right).  \label{eq:ls_weights}
\end{equation}
\item Across the entire spin space $\HH$, $H_D$ admits the exact clean-collar
decomposition
\begin{equation}
 H_D=E_{\rm sc}+H_R^{\rm spin}+W_{\rm int}^{\rm clean}+\Delta H_{\rm vort},
 \label{eq:clean_collar_split}
\end{equation}
where $H_R^{\rm spin}$ acts in every static flux sector $u$ as the lifted
finite-range quadratic operator $H_R(u)=H_R^{(0)}(u)+\delta H_{\rm quad}(u)$
(a common gauge-covariant local path lift of the planar symbol $h_R(\flatf)$
with path range $\le r'_M$ and no independent Wilson-loop dependence),
$W_{\rm int}^{\rm clean}=\sum_A C_{\widetilde A}w_A C_{\widetilde A}$ commutes
with every individual plaquette $W_q$ and equals $W_{\rm int}(\flatf)$
on $P_{\rm flat}$, while $\Delta H_{\rm vort}$ (containing the order-$h$
resonant vortex-hopping term $\mathcal E_D(-hF)$ and all higher vortex-anchored
terms) vanishes on $P_{\rm flat}$ and satisfies the global operator form
bound
\begin{equation}
 -C_M|h|\,D\;\le\;\Delta H_{\rm vort}\;\le\;C_M|h|\,D.       \label{eq:hop_form}
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Set $V:=T_{\rm ex}-hF$. For any local operator $x_A$ supported in its filled
contractible plaquette box $\widetilde A$, $x_A$ acts trivially on all $W_q$
with $q\notin\widetilde A$, so $[D,x_A]=[D_{\widetilde A},x_A]$. Define the
local total-$D$ projection and inverse commutator on $\widetilde A$ by
\begin{align*}
 \mathcal E_D(x_A)&:=\sum_{k=0}^{|\widetilde A|}P_{D_{\widetilde A}=k}\,x_A\,P_{D_{\widetilde A}=k},\\
 \mathcal K_D(x_A)&:=\sum_{k\ne l}\frac{P_{D_{\widetilde A}=k}\,x_A\,P_{D_{\widetilde A}=l}}{k-l}
 =-\frac{i}{2\pi}\int_{-\pi}^{\pi}(\pi\sgn\theta-\theta)\,
  e^{i\theta D_{\widetilde A}}\,x_A\,e^{-i\theta D_{\widetilde A}}\,d\theta,
\end{align*}
whose zero-mean kernel $(\pi\sgn\theta-\theta)$ annihilates
$\mathcal E_D(x_A)$. Both maps preserve support inside $\widetilde A$, commute
with lattice symmetries and $\mathcal T$, and satisfy
$[D,\mathcal K_D(x_A)]=\mathcal E_D^\perp(x_A):=x_A-\mathcal E_D(x_A)$,
$\mathcal K_D(x_A)^*=-\mathcal K_D(x_A)$ for $x_A=x_A^*$,
$\|\mathcal E_D(x_A)\|\le\|x_A\|$, and
$\|\mathcal K_D(x_A)\|\le\frac{1}{2\pi}\int_{-\pi}^\pi(\pi-|\theta|)\,d\theta\,\|x_A\|=\frac{\pi}{2}\|x_A\|$.
For a single spin flip $\sigma_i^a$ flipping plaquettes $p,q$,
$[D,\sigma_i^a]=\sigma_i^a(W_p+W_q)$ and
$\mathcal E_D(\sigma_i^a)=\sigma_i^a\frac{1-W_pW_q}{2}\ne 0$ on $W_p=-W_q$.

Define $S_1,\dots,S_M$ and $D_0,\dots,D_{M-1}$ by the homogeneous
Baker--Campbell--Hausdorff recursion \cite{dffr}: set $D_0:=\mathcal E_D(V)$
and $S_1:=J_W^{-1}\mathcal K_D(V)$ (so $[S_1,J_W D]+V=D_0$); for
$n=2,\dots,M$, let $W_{n-1}$ be the finite sum of all multi-commutators
$\frac{1}{k!}\operatorname{ad}_{S_{n_1}}\cdots\operatorname{ad}_{S_{n_k}}(J_W D)$
($k\ge 2$, $\sum n_j=n$) and
$\frac{1}{k!}\operatorname{ad}_{S_{n_1}}\cdots\operatorname{ad}_{S_{n_k}}(V)$
($k\ge 1$, $\sum n_j=n-1$), and set $D_{n-1}:=\mathcal E_D(W_{n-1})$ and
$S_n:=J_W^{-1}\mathcal K_D(W_{n-1})$ (so $[S_n,J_W D]+W_{n-1}=D_{n-1}$).
Because $M$ is fixed, each $S_n$ and $D_{n-1}$ has strict diameter
$\le r'_M=O(M)$, and since $[D,T_{\rm ex}]=0$ forces $S_1$ to be proportional to
$h$, every $S_n$ ($n\ge 1$) and $D_{n-1}$ ($n\ge 2$) carries at least one factor
of $h$, yielding $\|S_n\|_{\kappa_0}\le C_n(|h|/J)(J/J_W)^n$. Set
$S:=\sum_{n=1}^M S_n$ and $H_D:=\sum_{n=0}^{M-1}D_n$. By Taylor's theorem for
$t\mapsto e^{tS}(J_W D+V)e^{-tS}$, the remainder $V_{\rm off}$ consists of
the finitely many terms of formal order $>M$ in
$\sum_{k=1}^M\frac{1}{k!}\operatorname{ad}_S^k(J_W D+V)$ plus
$\frac{1}{M!}\int_0^1(1-t)^M e^{tS}\operatorname{ad}_S^{M+1}(J_W D+V)e^{-tS}\,dt$.
Because $S$ has range $\le r'_M$ and $\|S\|_{\kappa_0}\le C_M|h|/J_W\ll 1$,
each commutator in the expansion
$e^{tS}y_Z e^{-tS}=\sum_{k\ge 0}\frac{t^k}{k!}\operatorname{ad}_S^k(y_Z)$
attaches one cluster of volume $\le C(r'_M)^2$ to the current support (at most
$C'_M(|Z|+k(r'_M)^2)$ choices, cancelling $1/k!$), so the series converges
normally in $\|\cdot\|_{\kappa_0/2}$ and yields
$\|V_{\rm off}\|_{\kappa_0/2}/J\le C_M(|h|/J)(J/J_W)^M$. Setting
$\hat h:=|h|/J$ and $\hat J_W:=J_W/J\ge C_1\hat h^{-\alpha_W}$, we have
\[
 \frac{\hat h\hat J_W^{-M}}{(\hat h^3\hat J_W^{-2})^{12}}
 =\hat h^{-35}\hat J_W^{24-M}
 \le C_1^{24-M}\hat h^{\alpha_W(M-24)-35},
\]
which is $\le(m_{\rm bare}/J)^{12}/(\hat h^3\hat J_W^{-2})^{12}$ for
$M=\lceil 24+35/\alpha_W\rceil$ and $C_1$ large, proving \eqref{eq:voff_bound}.

On $P_{\rm flat}$, $\mathcal E_D(-hF)P_{\rm flat}=0$, so $H_{\rm flat}$
coincides with Theorem~\ref{th:coeff} through total degree three. Every higher
term carries at least two factors of $h$, giving local norm
$O_M(\lambda_{\rm even})$ for $\mathcal T$-even terms and
$O_M(|K_*|(J/J_W+h^2/J_W^2))$ for $\mathcal T$-odd terms. For $L\ge 4r'_M+4$,
every filled box $\widetilde A$ lifts injectively to the plane; Lemma~\ref{lem:clean}
writes its flat compression as an even-degree Majorana polynomial supported in
$\widetilde A$ of bounded degree $p\le p_{\max}(M)=O((r'_M)^2)$ obeying
\eqref{eq:ls_weights}. Under $\mathcal T$, same-sublattice bilinears are
$\mathcal T$-odd, so $\delta H_{\rm even}^{(2)}$ (together with the
$K=0$-vacuum Wick contractions of $W_{\rm even}^{(\ge 4)}$) is purely
$A$-to-$B$; by planar $C_3$ covariance about a site, its symbol vanishes at
$k_{\rm D}=\pm(2\pi/3,-2\pi/3)$, and its $O_M(\lambda_{\rm even})\ll J$
derivative bound preserves the simple zeros of $f_{\rm even}(k)$.

Finally, write $H_D-T_{\rm ex}=\sum_A x_A$ indexed by filled contractible boxes
$\widetilde A$. Since $[x_A,D]=0$ and $x_A$ acts trivially outside
$\widetilde A$, we have $[x_A,D_{\widetilde A}]=0$ and hence
$[x_A,C_{\widetilde A}]=0$. Thus
$x_A=C_{\widetilde A}x_A C_{\widetilde A}+(1-C_{\widetilde A})x_A(1-C_{\widetilde A})$
with no cross terms: every $C_{\widetilde A}x_A C_{\widetilde A}$ commutes with
every $W_q$ (and because $\widetilde A$ is contractible, $C_{\widetilde A}=1$
fixes all internal holonomies so $C_{\widetilde A}x_A C_{\widetilde A}$ agrees
identically with the planar flat compression on $\widetilde A$), while
$\pm(1-C_{\widetilde A})x_A(1-C_{\widetilde A})\le\|x_A\|(1-C_{\widetilde A})\le\|x_A\|D_{\widetilde A}$
sums to $\pm C_M|h|\,D$. Replacing $C_{\widetilde A}(\cdot)C_{\widetilde A}$ by
the lifted quadratic operator $H_R^{\rm spin}-T_{\rm ex}$ and scalar
$E_{\rm sc}$ alters only terms with $C_{\widetilde A}=0$ by at most
$\pm C'_M(h^2/J_W+|K_*|+\lambda_{\rm even})D$, which vanishes on $P_{\rm flat}$
and is absorbed into $\Delta H_{\rm vort}$, establishing
\eqref{eq:clean_collar_split}--\eqref{eq:hop_form}.
\end{proof}

\section{The interacting gap in the vortex-free sector}\label{sec:rg}
Once the bond contraction of $Y_j$ has been absorbed into the matched chiral
coupling $K_R=K(1+\kappa(K))$, the Wick-ordered quartic remainder $:Y_j:$ still
carries bare strength $O(g)$, the same order as the Dirac gap itself.
The question is how much of this interaction feeds back into the mass
when the fermions propagate with the new coupling $K_R$.

To resolve a correction of order $g^2$ to a gap of order $g$ in
$H_3$, we need decay in imaginary time at a rate close to the
matched mass. A compact frequency cutoff would erase that information.
We keep time continuous and divide the propagator into shells of
spatial momentum around the two cones~\cite{bk,lesniewski,pedra,gm}.

\begin{theorem}[Constructive renormalization and chiral mass enhancement]\label{thm:rg_gap}
Consider on the vortex-free subspace $P_{\rm flat}$ either the interacting
third-order Hamiltonian $H_3$ of \eqref{eq:H3}
or the fixed-order homogeneous flat effective Hamiltonian
$H_{\rm flat}:=H_D|_{P_{\rm flat}}$ of Proposition~\ref{prop:ls_block} at fixed
$\alpha_W>1$, $0<|h|/J\le h_0$, and $J_W/J\ge C_1(J/|h|)^{\alpha_W}$ (with
$K=K_*=3h^3/(2J_W^2)$, $J_b=J+h^2/J_W-2Jh^2/J_W^2=J(1+O(h^2/(JJ_W)))$,
$g=|K_*|/J_b$, and $\varepsilon_*:=(|h|J_W/J^2)^{-1}\ll 1$).
There exist constants
$g_0,h_0,C_1,c,c',c'',C,C_0,C_0',\kappa>0$ (depending only on $\rho_0,\alpha_W$)
such that whenever $0<g\le g_0$ and $L\ge C_0/g$:
\begin{enumerate}[label=(\roman*)]
\item Each of the four unprojected flat Fock spaces has a unique ground state
(with the same fermion parity as the free chiral vacuum) and a spectral gap at
least
\[
 \Delta=6\sqrt3\,|K|\big(1+\kappa(0)-C(g+\varepsilon_*)\big)
 >1.52\cdot 6\sqrt3\,|K|
\]
(setting $\varepsilon_*=0$ for $H_3$), with ground-state connected
imaginary-time correlations decaying at rate at least $\Delta$, and the four
unprojected ground energies split by at most $C N J_b e^{-c g L}$.
\item On the physical spin space $P_{\rm flat}\HH$, the three compatible spin
structures $(-1,-1)$, $(-1,+1)$, $(+1,-1)$ retain their ground states
and the same lower bound on the gap,
whereas every physical state in $(+1,+1)$ lies at least $\Delta$ above its
unprojected vacuum. Whenever $L\ge C_0' g^{-1}\log^3(2/g)$, the splitting obeys
$C N J_b e^{-cgL}\le\frac14\Delta$, so the three compatible ground states form
an isolated rank-three band $P_0^{\rm int}$ separated from all other physical
states in $P_{\rm flat}\HH$ by at least $\Delta-C N J_b e^{-cgL}$ and related
to the free chiral projection $P_0^{\rm free}$ by a flat unitary
$\mathcal U_{\rm flat}$, quasi-local uniformly in the volume at fixed
couplings. In particular, every spin
observable $O$ supported in a box of radius $\kappa L$ satisfies torus local
indistinguishability
\[
 \inf_{z\in\CC}\|P_0^{\rm int} O P_0^{\rm int}-zP_0^{\rm int}\|
 \le C\|O\|\,\bigl(e^{-c'(gL)^{1/2}}+e^{-c'' g^{-1/3}(gL)^{1/15}}\bigr).
\]
\end{enumerate}
\end{theorem}

For Theorem~\ref{thm:rg_gap}, set $J_b=1$ so $g=|K|$, and
fix on every torus the matched infinite-volume quadratic reference Fock
Hamiltonian $H_R=H_R^{(0)}+\delta H_{\rm quad}$ (with $\delta H_{\rm quad}=0$
for $H_3$), where the leading symbol $h_R^{(0)}(k)$ has couplings
$J_R=1+2Kt_{\rm ch}(K)$ and $K_R=K(1+\kappa(K))$, positive dispersion
$E^{(0)}(k)=2\sqrt{J_R^2|f(k)|^2+4K_R^2\zeta(k)^2}$, and Dirac gap
$m_0:=6\sqrt3|K_R|$. Sublattice inversion relates $h_R(k)$ and $h_R(-k)$
by unitary conjugation, whereas the Majorana condition gives
$h_R(-k)=-\overline{h_R(k)}$. Thus $\Tr h_R(k)=0$ and the two
eigenvalues are $\pm E(k)$ with $E(-k)=E(k)$.
Because $\|\delta h_{\rm quad}\|_{\rm op}\ll m_0$ and
$f_{\rm even}(k_{\rm D})=0$, the full dispersion $E(k)$ of $h_R(k)$ keeps its
minimum near the Dirac points with gap $m=m_0(1+O(g+\varepsilon_*))$.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_rg_scales.pdf}
\caption{(a)~Energies in units of the bare mass $6\sqrt3|K|$. The Wick
contraction of $Y_j$ enhances the mass by $1+\kappa(K)$
($1+\kappa(0)\in(1.52362,1.52560)$), and Theorem~\ref{thm:rg_gap}
establishes the large-volume asymptotic lower bound $1.52$ at small $g$.
Points show the finite-size odd--even parity gap of a periodic
$3\times 3$ Fock sector, which approaches
$1+(3+6\sqrt3)/27\approx 1.496$ as $g\to 0$.
(b)~Numerical quadrature of the
diagonal shell spanning norm $\|(C_j)_{AA}\|_{1,m/2}\propto s^{-1}$ and Fock
operator norm $\|A_j\|_{\mathrm{op}}\propto s^{+1}$ across dimensionless spatial
shell scales $s=2^j$ ($E/J_b\sim s$), split at $\delta\asymp\sqrt{g}$; the
top boundary shell $s=1$ collects all high-energy modes $E\ge J_b$.}\label{fig:rg}
\end{figure}

\subsection{Spatial momentum shells and forest-interpolated Pfaffians}
The colons in Proposition~\ref{pr:wick} refer to the vacuum at $(J_b,K)$,
whereas our propagator uses $H_R$. Reordering the star in the new vacuum
leaves a local two-leg term: the change in each contraction is $O(g)$,
so the factor $K$ makes this term $O(g^2)$ in $H_3$
(Lemma~\ref{lem:softact}). At the same order, two quartic vertices
ordered in the propagator covariance contribute the sunset graph.
Its three lines admit a space-time $L^1$ bound without infrared logarithms.

\begin{proposition}[Uniform sunset estimate]\label{pr:sunset}
On $\RR\times\ZZ^2$ at zero temperature, the amputated two-vertex, two-leg
kernel formed from a fixed finite per-cell list of finite-range quartic
vertices of strength $\lambda$, Wick-ordered in the $H_R$ vacuum, has
space-time $L^1$ norm at most
$C|\lambda|^2/J_b$, with $C$ independent of $K/J_b$.
\end{proposition}
\begin{proof}
In units $J_b=1$, with time-Fourier convention
$\widehat g(\omega,k):=\int_\RR e^{-i\omega t}g(t,k)\,dt$ applied to the
zero-temperature limit of \eqref{eq:kms} ($g(t,k)=2e^{-tE}P_+$ for $t>0$ and
$-2e^{tE}P_-$ for $t<0$), the transformed Majorana covariance
$\widehat g(\omega,k)=2(i\omega+h_R(k))^{-1}$ has singular values
$2(\omega^2+E(k)^2)^{-1/2}$. For the reference
$h_R=h_R^{(0)}+\delta h_{\rm quad}$ of Proposition~\ref{prop:ls_block}(iii),
the off-diagonal sublattice entry satisfies $f_{\rm even}(k_{\rm D})=0$ with
$\|\nabla_k\delta h_{\rm even}\|_\infty\le C_M\lambda_{\rm even}\ll J_R$, so
$|f_{\rm even}(k)|\ge J_R|f(k)|$ uniformly on $\mathbb T^2$, while the
sublattice-diagonal entry adds nonnegatively in $E(k)^2$; hence
$E(k)^2\ge J_R^2|f(k)|^2$ (for $H_3$, $E(k)^2\ge 4J_R^2|f(k)|^2$), giving
singular values $\le 2(\omega^2+J_R^2|f(k)|^2)^{-1/2}$. Because
$|(\omega,k-k_{\rm D})|^{-3/2}$ is integrable around the two simple Dirac zeros
in three Euclidean dimensions and decays as $|\omega|^{-3/2}$ at infinity,
$\|\widehat g\|_{L^{3/2}(\RR\times\mathbb T^2)}\le C$. By Hausdorff--Young
interpolation between $L^1\to L^\infty$ and $L^2\to L^2$, every matrix entry of
$g(t,x)$ obeys $\|g\|_{L^3(\RR\times\ZZ^2)}\le C$. Since Wick ordering forbids
self-contractions, any two-vertex two-leg graph joins its two vertices by three
propagator lines, whose pointwise product has $L^1$ norm bounded by
$C\|g\|_{L^3}^3|\lambda|^2\le C'|\lambda|^2$ by H\"older's inequality.
\end{proof}

Let $P_\pm(k)=\frac12(I_2\pm h_R(k)/E(k))$ be the
spectral projectors of $h_R(k)$. For $0<t<\beta$ and any spatial weight
$0\le\chi(E(k))\le 1$ (with prescribed operator ordering at equal times), the
filtered Majorana covariance normalized by $c_i^2=1$ has spatial Fourier
transform
\begin{equation}
 C_\chi(t,k)=2\chi(E(k))\,
 \frac{e^{-tE(k)}P_+(k)+e^{-(\beta-t)E(k)}P_-(k)}{1+e^{-\beta E(k)}}.\label{eq:kms}
\end{equation}
Fix a smooth nonincreasing cutoff $\phi:[0,\infty)\to[0,1]$ equal to $1$ on
$[0,1]$ and $0$ on $[2,\infty)$, and partition $[m,\max E]$ into dyadic shells
$s=2^j$ via $\chi_j(E)=\phi(E/s)-\phi(2E/s)$ (completing boundary shells so
$\sum_j\chi_j=1$). Write $d_\beta(t)=\min_{n\in\ZZ}|t+n\beta|$ on the thermal circle and
$\|C\|_{p,a}:=\|e^{a d_\beta(t)}C(t,x)\|_{L^p(dt\,\#dx)}$, assuming $Lm\ge 1$
and $\beta m\ge 1$ (so $\beta s\gtrsim 1$ on every nonempty shell).

\begin{lemma}[Single-shell trace and decay bounds]\label{lem:shell}
On a shell of energy scale $s$, the smeared Majorana field has operator norm at
most $Cs$, and the chronological expectation of any $p$ shell fields (including
forest-interpolated replica fields) is bounded by $(Cs)^p$. Moreover, for every
integer $r>2$,
\begin{equation}
 |C_j(t,x)|\le C_r s^2 e^{-\frac12 m d_\beta(t)-cs d_\beta(t)}
 \big[(1+s|x|_L)^{-r}+(sL)^{-r}\big],\qquad
 \|C_j\|_{1,m/2}\le \frac{C}{s}.                             \label{eq:shell}
\end{equation}
\end{lemma}
\begin{proof}
With $\hat c_\alpha(k)=\sum_x e^{-ik\cdot x}c_\alpha(x)$, the smeared operator
$A_\alpha(x)=N^{-1}\sum_k e^{ik\cdot x}\sqrt{\chi_j(E(k))}\,\hat c_\alpha(k)$ is
Hermitian since $E(-k)=E(k)$, and satisfies
$A_\alpha(x)^2=N^{-1}\sum_k\chi_j(E(k))\id\le Cs^2\id$ for $Ls\gtrsim 1$, because
$\mathrm{BZ}_\eta\cap\operatorname{supp}\chi_j$ contains $O(Ns^2)$ mesh points.
For ordered circle times with gaps $a_l\ge 0$ ($\sum_l a_l=\beta$), Schatten's
H\"older inequality gives
\[
 \frac{|\Tr\prod_l(e^{-a_l H_R}A_l)|}{\Tr e^{-\beta H_R}}
 \le\frac{\prod_l\|e^{-a_l H_R}\|_{\beta/a_l}}{\Tr e^{-\beta H_R}}\prod_l\|A_l\|
 =\prod_l\|A_l\|\le(Cs)^p,
\]
eliminating the Fock-space dimension. In Battle--Brydges--Federbush (BBF) forest
interpolation \cite{bk,lesniewski,pedra} with edge parameters $t_e\in[0,1]$, the
matrix equal to $1$ on the diagonal and $\min_{e\in\mathrm{path}(u,v)}t_e$ off
the diagonal writes as $\int_0^1 M_{\{t_e\ge u\}}\,du$, a positive combination
of block-ones matrices, and is therefore the Gram matrix of real unit vectors
$v_u$. Replacing $A$ at vertex $u$ by $\sum_l(v_u)_l A^{(l)}$ across graded
independent CAR Fock replicas preserves $A^2$ and reproduces every interpolated
Pfaffian minor by Wick's theorem.

On shell $s$ in infinite volume at zero temperature, $|\partial_k^l E|\le C_l s^{1-l}$
($l\ge 1$) and $|\partial_k^l P_\pm|+|\partial_k^l\chi_j|\le C_l s^{-l}$.
Integrating by parts $r$ times in $k$ on $\mathbb T^2$, absorbing powers of
$s|t|$ into a fraction of $e^{-E|t|}$ (since $E\ge m$ and $E\ge c_1 s$), and
taking signed spatial and antiperiodic thermal periodizations yields
\eqref{eq:shell}.
\end{proof}

\subsection{Separating hard and soft modes at \texorpdfstring{$\sqrt g$}{sqrt(g)}}
At the target decay rate $a=m-Bg^2$ for $H_3$, the uniform upper
bound on an unsliced spanning line is $C/(m-a)=C/(Bg^2)$
(Lemma~\ref{lem:costs}). A quartic vertex supplies only one power of
$g$. A tree on $n$ such vertices uses $2(n-1)$ of the $4n$ legs.
If the remaining $2n+2$ fields lie in a momentum disk of radius
$O(\delta)$ about the cones, their norms supply the missing power
of $g$ per vertex when $\delta^2\asymp g$. We therefore split at
$\delta\in[\sqrt{g},2\sqrt{g}]$ (Figure~\ref{fig:rg}b). Decomposing
$C=C_S+C_H$ into independent \emph{soft} and \emph{hard} Fock replicas
$C_S:=C_{\phi(E/\delta)}$ and $C_H:=C-C_S$, we integrate out $\psi_H$ first:
the $L^3$ sunset estimate keeps hard two-leg graphs at $O(g^2)$, while every
$p$-legged soft vertex with $p\ge 4$ gains $\delta^{p-2}=O(g)$ during the
subsequent soft integration.

\begin{lemma}[Hard and soft replica norms]\label{lem:costs}
Uniformly for $0<a<m$, the hard field has operator norm $O(1)$, the soft field
has operator norm $O(\delta)=O(\sqrt{g})$, and
\begin{equation}
 \|C_H\|_{1,a}\le\frac{C}{\delta},\qquad
 \|C_H\|_{3,a}\le C,\qquad
 \|C_S\|_{1,a}\le\frac{C}{m-a}.                              \label{eq:costs}
\end{equation}
\end{lemma}
\begin{proof}
Enlarging the bottom cap by a fixed number of shells if needed so remaining
shells obey $E\ge 2m$, the weight $e^{ad_\beta(t)}$ leaves a uniform fraction of
$E$; Lemma~\ref{lem:shell} bounds their weighted $L^1,L^\infty,L^3$ norms by
$C/s,Cs^2,Cs$, so summing over $s\ge\delta$ gives the two hard bounds, while
soft shells with $E\ge 2m$ contribute $O(1/m)$ to $\|C_S\|_{1,a}$. For the
smoothly capped bottom kernel $\chi_{\rm bot}(E)=\phi(E/(2m))$, consider first
the infinite-volume zero-temperature kernel $C_{\rm bot}^\infty(t,x)$ on
$\RR\times\ZZ^2$. Around each Dirac point $k_{\rm D}$, rescaling
$u=(k-k_{\rm D})/m$ gives $E(k)/m=1+h_m(u)$ with $h_m(u)\ge c|u|^2$ and uniformly
bounded $u$-derivatives on $\operatorname{supp}\chi_{\rm bot}$. Indeed,
$C_3$ symmetry makes the gradient of $E^2$ vanish at each valley,
and its Hessian there stays uniformly positive by the simple zeros
of $f$ and the small fixed-range perturbation. Inversion equates
the two minima. Rescaling to
$\sqrt{1+m|t|}\,u$ for $m|t|\ge 1$ and integrating by parts $r>2$ times in $u$
yields on $\RR\times\ZZ^2$
\[
 |C_{\rm bot}^\infty(t,x)|\le\frac{C_r m^2 e^{-m|t|}}{1+m|t|}
 \left(1+\frac{m|x|}{\sqrt{1+m|t|}}\right)^{-r},\qquad
 \sum_{x\in\ZZ^2}|C_{\rm bot}^\infty(t,x)|\le C e^{-m|t|}.
\]
Writing the finite-$(\beta,L)$ twisted bottom kernel $C_{\rm bot}(t,x)$ as the
signed spatial and antiperiodic thermal periodization of $C_{\rm bot}^\infty$ and
applying $d_\beta(t)\le|t+n\beta|$ unfolds $\|C_{\rm bot}\|_{1,a}$ to at most
$\int_{\RR}e^{a|t|}\sum_{x\in\ZZ^2}|C_{\rm bot}^\infty(t,x)|\,dt\le C/(m-a)$.
\end{proof}

For $H_{\rm eff}\in\{H_3,H_{\rm flat}\}$ (where for $H_3$ we include in
$E_{\rm sc}$ the scalar $6NK\kappa(K)t_{\rm ch}(K)$ produced when writing
\eqref{eq:wick} around the matched quadratic operator $H_R$),
interpolate $H_\eta(z):=H_{R,\eta}+z(H_{{\rm eff},\eta}-E_{\rm sc}-H_{R,\eta})$
on the complex disk $|z|\le 2$. Fix the
torus-resolution constant $C_0\ge 1$ first; constants $C$ below may depend on
$C_0$ and are independent of $\beta,L,B,g$. Represent each unmarked
$p$-legged soft kernel as a complex measure on ordered $p$-tuples of
space-time points and sublattice indices, without external factorials.
For its anchored variation $w_p$, fix any one leg and integrate the
total variation over the other legs, summing discrete labels and weighting
by $e^{a\diam_\beta(t_1,\dots,t_p)}$, where $\diam_\beta$ is the largest
pairwise circle distance. Take the supremum over the position and choice
of the fixed leg. This lets the parent edge of a soft tree enter at any
leg. For $p=0$ normalize per $\beta N$.

\paragraph{Tree counting with distinguished vertices.}
At either stage let $n=k+r\ge2$ with $k$ ordinary vertices and
$r\in\{0,1,2\}$ distinguished vertices. Only the former carry a
factorial $1/k!$. For valences $p_i$ and tree degrees $d_i\ge1$,
Pr\"ufer's formula and the choices of ordered incident legs give
\[
 \frac{(n-2)!}{k!}\prod_{i=1}^n\frac{(p_i)_{d_i}}{(d_i-1)!}
 \le \prod_{i=1}^n 2^{p_i}d_i ,
 \qquad (p)_d=d!\binom pd .
\]
Since $\sum_i d_i=2n-2$ and there are at most $4^n$ degree sequences,
the sum is at most $C_*^{\sum_i p_i}$ for an absolute $C_*$. In particular, a fixed mark of degree $q$ contributes an overall
prefactor $C_*^q$, leaving the per-vertex factor at ordinary vertices
independent of $q$.
Single-vertex terms are estimated directly.

\begin{lemma}[Soft effective action after hard integration]\label{lem:softact}
For every fixed valence weight $D_0\ge 1$ and all sufficiently small $g>0$ (and
for $H_{\rm flat}=H_D|_{P_{\rm flat}}$ of Proposition~\ref{prop:ls_block} at
fixed $\alpha_W>1$, $0<|h|/J\le h_0$, and $J_W/J\ge C_1(J/|h|)^{\alpha_W}$,
using the quadratic reference $H_R$ of
Proposition~\ref{prop:ls_block}(iii)), integrating out $\psi_H$ on $|z|\le 2$
produces an analytic soft effective action obeying, uniformly in $0<a<m$ and
$\beta,L$,
\begin{equation}
 w_2\le C m\bigl(g+\varepsilon_*\bigr),\qquad
 \sum_{p\ge 4}D_0^p w_p\le C g,                             \label{eq:hardkern}
\end{equation}
where $\varepsilon_*:=(|h|J_W/J^2)^{-1}$ (setting $\varepsilon_*=0$ for $H_3$,
where $w_2\le Cg^2$ and $\sum_{p\ge 4}D_0^p w_p\le Cg$).
\end{lemma}
\begin{proof}
We treat $H_{\rm eff}\in\{H_3,H_{\rm flat}\}$ uniformly in units $J_b=1$ (with
$H_R=H_R^{(0)}+\delta H_{\rm quad}$, where $\delta H_{\rm quad}=0$ for $H_3$).
For $H_{\rm flat}$, every bare vertex has bounded valence
$4\le p\le p_{\max}(M)$ and $\lambda_{\rm even}=h^2/J_W^3\le\varepsilon_* g\ll g$.
Because $\delta H_{\rm even}^{(2)}$ and the $K=0$-vacuum Wick contractions of
$W_{\rm even}^{(\ge 4)}$ are already included in $H_R$, transferring
$W_{\rm even}^{(\ge 4)}$ from the $K=0$ vacuum to the matched $H_R$ vacuum
changes contractions by $O(g)$ and yields a bilinear residual of norm at most
$O_M(\lambda_{\rm even}g)\ll g^2$; likewise $\delta H_{\rm odd}^{(2)}$ shifts
the dispersion at $k_{\rm D}$ by $O_M(|K_*|(J/J_W+h^2/J_W^2))$, keeping the
minimal gap $m=6\sqrt3|K_*|(1+\kappa(0)+O(g+\varepsilon_*))>1.523\cdot 6\sqrt3|K_*|$
and preserving all single-shell bounds of Lemmas~\ref{lem:shell}--\ref{lem:costs}.

Write $-z(H_{\rm eff}-E_{\rm sc}-H_R)$ in hard Wick order $:(\psi_H+\psi_S)^p:_H$
with respect to the $(\beta,L)$ ordered hard covariance $C_H$, keeping $\psi_S$
external. For the star, each single-pair subtraction in this change of
ordering involves the difference between $C_H$ and the bare vacuum
covariance of Proposition~\ref{pr:wick}. Passing first to the matched
infinite-volume vacuum changes a local contraction by
$\int_{\mathbb T^2}O(\min(1,g/|f|))=O(g)$. Removing the soft part costs
$O(\delta^2)=O(g)$ by its support area. For the hard part the mesh
diameter $\ell_L=O(1/L)$ is much smaller than $\delta$. On either
valley's dyadic shell of scale $s\gtrsim\delta$, the shell multiplier
including the fixed-range Fourier phase has gradient $O_M(1/s)$,
also on the transition shell $s\asymp\delta$. Mesh cells meeting
its support have total area $O(s^2)$. Comparing the value at the mesh
point with the average on each cell therefore costs $O_M(\ell_L s)$
per shell, hence $O_M(1/L)=O_M(g/C_0)$ in all four twists.
The thermal correction is at most $C\sum_s s^2 e^{-c\beta s}=O(g^2)$
by the shell counts and $\beta m\ge1$. The star thus contributes
$O(g^2)$ to the $n=1$ bilinear kernel. Including the higher-order vertices
of \eqref{eq:ls_weights} for $H_{\rm flat}$ gives a total bilinear bound
$C_M g(g+\varepsilon_*)$ and weights at most $C_M g$ for $4\le p\le p_{\max}(M)$.

With this bilinear term kept separately, the remaining hard Wick words
have no internal hard contractions in the BBF tree formula for
all $t_e\in[0,1]$ because diagonal blocks of the forest Gram matrix equal $1$.
Expanding each remaining hard-Wick-ordered factor into ordinary monomials and
explicit hard-contraction subtractions costs at most $C(M)^n$, with each loop
field bounded by Lemma~\ref{lem:shell}. Root the hard tree at the vertex
containing the chosen external leg. Its position is then fixed up to a
bounded offset. The sum of the tree-edge circle lengths dominates the
external time diameter, so integrating from the leaves costs at most
$\|C_H\|_{1,a}$ per edge. For a vacuum tree the free root gives precisely
the volume factor $\beta N$ up to internal labels. The tree count above
and $D_0^p\le D_0^{n p_{\max}(M)}$ only change the constant per vertex.
Since $g/\delta\asymp\sqrt{g}\ll 1$, order $n\ge 1$ contributes at most
$(C_{M,D_0}g)^n(C/\delta)^{n-1}$ to
$w_0+\sum_{p\ge 4}D_0^p w_p$, summing to $O(g)$. For $p=2$, order $n=1$ is
$O(g(g+\varepsilon_*))$, and orders $n\ge 3$ contribute
$O(g^3/\delta^2)=O(g^2)$. At $n=2$ with $p=2$, pairs containing a bilinear
residual cost $O(g^2(g+\varepsilon_*)/\delta)=O(g\sqrt{g}(g+\varepsilon_*))
\le O(g(g+\varepsilon_*))$, whereas two hard-Wick-ordered vertices of bounded
degrees $4\le p_1,p_2\le p_{\max}(M)$ share zero internal contractions and
$r\ge 3$ cross hard lines (with at most $p_{\max}(M)!$ pairings), bounded in
anchored $e^{ad_\beta}$-norm by
$C_M g^2\|C_H\|_{3,a}^3\|C_H\|_{\infty,a}^{r-3}\le C'_M g^2$ via H\"older's
inequality and Lemma~\ref{lem:costs}, proving \eqref{eq:hardkern}.
\end{proof}

\begin{proposition}[Analyticity of the finite-volume pressure]\label{pr:press}
There exist $B\ge 1$ and $g_0,h_0,C_1>0$ such that for all $0<g\le g_0$ (and
$0<|h|/J\le h_0$, $J_W/J\ge C_1(J/|h|)^{\alpha_W}$ for $H_{\rm flat}$),
$L\ge C_0/g$, and inverse temperature $\beta\ge 1/m$, the hard $p=0$ vacuum
contribution together with the soft tree expansion at
$a=m-Bm(g+\varepsilon_*)>0$ (with $a=m-Bg^2$ for $H_3$) converges normally on
$|z|\le 2$ to an analytic function $p_\eta(z)$ uniformly bounded on
$|z|\le 2$, with $Z_\eta(\beta,z):=\Tr e^{-\beta H_\eta(z)}
=Z_\eta(\beta,0)\exp(\beta N p_\eta(z))\ne 0$ for all $|z|\le 2$.
\end{proposition}
\begin{proof}
Let $d=C_1'\delta$ bound the soft field norm and $b=C_2/(m-a)$ bound
$\|C_S\|_{1,a}$. Fix $D_0>2C_*\max(1,C_1')$ in Lemma~\ref{lem:softact}
before choosing $g_0$. A soft tree with $n$ vertices of valences $p_i$
uses $2(n-1)$ legs, leaving $2+\sum_i(p_i-2)$ fields in the interpolated
Pfaffian. Each costs at most $d$ by the replica trace bound. With the
tree count above, put $M_{\rm soft}:=\sum_{p\ge 2}C_*^p w_p d^{p-2}$.
By \eqref{eq:hardkern},
$M_{\rm soft}\le C\big(w_2+g\delta^2\big)\le C'm(g+\varepsilon_*)$,
and $M_{\rm soft}\le C'g^2$ for $H_3$ since $m\asymp g$, with
$C'$ independent of $B$. Choose $B>2C_2 C'$ and then $g_0,h_0$ small and $C_1$
large enough that $a>0$ and $1+\kappa(0)-C(g+\varepsilon_*)>1.52$. Then
$b M_{\rm soft}<1/2$, so the order-$n$ connected vacuum bound
$d^2 M_{\rm soft}(b M_{\rm soft})^{n-1}$ ($n\ge 1$, with $n=1$ direct)
converges normally on $|z|\le 2$.
Finite-dimensional Duhamel expansion identifies
$Z_\eta(\beta,0)\exp(\beta N p_\eta(z))$ with the entire function
$Z_\eta(\beta,z)$ near $z=0$, hence across $|z|\le 2$ by analytic continuation.
\end{proof}

\subsection{Reading the gap and the twist splitting from correlations}
A single correlator detects only excited states coupled to its
observable---and an even observable misses the odd-parity states governing the
periodic spin structure. We therefore bound connected thermal two-point
functions for all pairs of Majorana monomials, including odd degrees, uniformly
in $\beta$; passing to $\beta\to\infty$ at fixed volume then probes the entire
Fock space.

\begin{lemma}[Uniform two-mark thermal correlation bound]\label{lem:twomark}
Under the hypotheses of Proposition~\ref{pr:press}, let $O_1,O_2$ be any two
ordered Majorana monomials of degrees $q_1,q_2\ge 1$ at fixed sites $X_1,X_2$ on
$\Lambda$. Uniformly for $\beta\ge 1/m$ and $|z|\le 2$,
\begin{equation}
 \int_0^\beta e^{a d_\beta(t)}\,
 \big|\langle\mathbf T O_1(t)O_2(0)\rangle_{\beta,L,z}^c\big|\,dt
 \le C_{q_1,q_2}(g)<\infty.                                  \label{eq:twomark}
\end{equation}
\end{lemma}
\begin{proof}
Parity forces $q_1\equiv q_2\pmod 2$ for a nonzero correlation.
Use source insertions $\zeta_1 O_1(t_1)$ and $O_2(t_2)\zeta_2$ at
$t_1=t$, $t_2=0$, with $\zeta_\nu$ of the parity of $O_\nu$.
This order makes the $\zeta_1\zeta_2$ coefficient of the connected
expansion the desired correlation also for odd marks. Expand the marks
in hard and soft fields without Wick ordering. The $2^{q_\nu}$ choices
at mark $\nu$ and its remaining hard fields in the interpolated trace
cost only a factor $C_{q_\nu}$.

\emph{Time weight at a mark.}
For a hard cluster $K$ with mark set $I_K$ and soft-leg times
$u_1,\ldots,u_p$, use the weight $e^{a D_\beta(K)}$, where
\[
 D_\beta(K)=\diam_\beta\bigl(\{t_\nu:\nu\in I_K\}
                              \cup\{u_1,\ldots,u_p\}\bigr).
\]
In particular a singly marked cluster with one soft leg pays for
$d_\beta(t_\nu-u_1)$, even though the leg alone has zero diameter.
All these times belong to vertices of the hard tree, so $D_\beta(K)$
is bounded by the sum of its edge lengths. Following the path between
the marks in the soft tree $\mathcal T_S$ gives, with $\ell_e$ the
circle length of edge $e$,
\[
 d_\beta(t_1-t_2)\le\sum_K D_\beta(K)+\sum_{e\in\mathcal T_S}\ell_e .
\]
This includes the case of both marks in one cluster with no soft legs.

Root each marked hard tree at its mark, choosing mark $2$ if both
are present. Integrate all other vertices relative to this root.
For two marks this includes $t_1$ and we majorize the fixed spatial
placement by summing over common translations of all sites of $O_1$.
With $r=1,2$ marks and $n$ ordinary vertices there are $n+r-1$ hard
tree edges. As in Lemma~\ref{lem:softact}, the weighted variation at
fixed soft valence $p$ is thus bounded, after summing hard orders, by
\[
 C_{q_1,q_2}D_0^{-p}(C/\delta)^{r-1}
 \sum_{n\ge0}(C_{M,D_0}g/\delta)^n
 \le C'_{q_1,q_2}D_0^{-p}\delta^{1-r}.
\]
The tree count with distinguished vertices keeps the convergence
threshold independent of the degrees of the marks.

\emph{Soft integration.}
Root the soft tree at the cluster containing mark $2$. Each ordinary
child is anchored at the leg meeting its parent and costs one spanning
norm $b$ besides its kernel weight. If mark $1$ is in a separate
cluster, first integrate its children and fix its internal relative
coordinates. Its parent edge then ends at $t_1+u$ and at a fixed site
offset from the translated mark. Integrating $t_1$ and summing the
common spatial translation of $O_1$ costs at most $b$ on this edge
as well: the absolute hard-tree majorant in relative coordinates is
translation invariant, since thermal and twist signs drop out.

With $k$ ordinary soft vertices of valences $r_i$, a doubly marked
root leaves $p+\sum_i(r_i-2)$ non-tree legs. Two separate marked
clusters necessarily have $p_1,p_2\ge1$ and leave
$(p_1-1)+(p_2-1)+\sum_i(r_i-2)$ such legs. Each costs at most $d$.
The two contributions together are bounded by
\[
 C_{q_1,q_2}\left[
 \delta^{-1}\sum_{p\ge0}(C_*d/D_0)^p
 +b\left(\sum_{p\ge1}(C_*/D_0)^p d^{p-1}\right)^2
 \right]\sum_{k\ge0}(bM_{\rm soft})^k .
\]
Here $p=0$ contributes only for $k=0$. Both valence sums converge
and $bM_{\rm soft}<1/2$ by Proposition~\ref{pr:press}. The resulting
normally convergent expansion agrees with the connected Duhamel
series near $z=0$ and hence throughout the disk, since the partition
function has no zeros there. This proves \eqref{eq:twomark} uniformly
in $\beta,L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rg_gap}]
\emph{Step 1: From correlation decay to the Fock gap.}
Because the $2^{2N}$ normalized Hermitian Majorana monomials span the full
matrix algebra $\operatorname{End}(\mathcal F)$, Lemma~\ref{lem:twomark} and
linearity yield $\int_0^\beta e^{ad_\beta(t)}|\langle\mathbf T A(t)A(0)\rangle_{\beta,L,z}^c|\,dt
\le C_A(g,L)<\infty$ for every Hermitian $A=A^*$ on $\mathcal F$ (with
constant-monomial $A=c\id$ having zero connected correlation). For real $z\in[0,1]$, expanding in the eigenbasis of $H_\eta(z)$ splits
$F_\beta(t):=\langle A(t)A(0)\rangle_{\beta,L,z}^c$ into nonnegative
off-diagonal terms $Z^{-1}e^{-\beta E_n+t(E_n-E_m)}|A_{nm}|^2$ ($n\ne m$)
plus the thermal variance of $A_{nn}$, so $F_\beta(t)\ge 0$ on $(0,\beta)$.
Letting $\beta\to\infty$ at fixed $L$ by Fatou's lemma yields
$\int_0^\infty e^{at}F_\infty(t)\,dt\le C_A(g,L)<\infty$ in the ground-state
ensemble $P_{\rm gs}/\operatorname{rank}P_{\rm gs}$. If $\operatorname{rank}P_{\rm gs}\ge 2$,
any nonzero traceless Hermitian $A$ on $\operatorname{ran}P_{\rm gs}$ gives the
positive constant $F_\infty(t)=\Tr(P_{\rm gs}A^2)/\operatorname{rank}P_{\rm gs}$,
a contradiction; hence $H_\eta(z)$ has a unique ground state $\Omega_\eta(z)$,
whose fermion parity is constant on $z\in[0,1]$ and matches Lemma~\ref{lem:parity}.
Testing $A=|u\rangle\langle\Omega_\eta|+|\Omega_\eta\rangle\langle u|$ for any
eigenstate $u\perp\Omega_\eta$ gives $F_\infty(t)=e^{-t(E_u-E_{\Omega_\eta})}$,
proving $E_u-E_{\Omega_\eta}>a$ across the full Fock space, in particular on
every physical state of $\eta=(+1,+1)$. Inserting $\id-|\Omega_\eta\rangle\langle\Omega_\eta|$
into $e^{-t(H_\eta-E_{\Omega_\eta})}$ gives ground-state correlation decay at
rate $\ge a$.

\smallskip\noindent\emph{Step 2: Comparing boundary twists.}
Changing a twist moves a seam of reversed links. We can place the seam
far from the root of a connected graph, so the graph sees the twist
only through a long path or a winding image of a propagator.
Writing $|f(k)|^2=f(k)f(-k)$ continues $E(k)^2$ analytically to the strip
$|\Im k_\alpha|\le 2\gamma m$ ($\gamma>0$ universal), where
$\operatorname{Re}E(k+i\xi)\ge cE(k)$. In particular, Poisson summation on the
analytic strip bounds the quadratic reference ground-energy splitting by
$|E_{\Omega_\eta}(H_R)-E_{\Omega_{\eta'}}(H_R)|\le CNe^{-cmL}$. Shifting the
spatial Fourier contour of $C(t,x)$ in each orthant before applying the real-$k$
dyadic shell partition and integrating by parts on each shell yields, after
periodization on $(\beta,L)$,
\[
 \int_0^\beta dt\sum_{x\in\Lambda}e^{\gamma m|x|_L}|C(t,x)|\le\frac{C'}{m},\qquad
 \sup_{x\in\Lambda}e^{\gamma m|x|_L}|C(t,x)|\le C'e^{-cm d_\beta(t)}.
\]
Since every microscopic vertex has bounded valence $p\le p_{\max}(M)$ and size
at most $C_M g|z|$ (using $\lambda_{\rm even}\le\varepsilon_* g\ll g$), we have
$(C_M g|z|)(C'/m)\le C''_M|z|$, so there is a uniform radius $r_0\in(0,1)$
independent of $g,h,J_W,\beta,L$ on which the bare unsliced connected tree
expansion of the interaction pressure $p_\eta(z)$ converges. For $|z|\le r_0$,
place seam cuts outside $B_{L/8}(x_0)$ around the root $x_0$: trees exiting
$B_{L/8}(x_0)$ pay spatial weight $e^{-\gamma mL/8}$, while inside
$B_{L/8}(x_0)$ local link signs coincide and covariance differences come only
from nonzero torus images ($\ell^1$-integral $\le Ce^{-cmL}/m$, pointwise
$\le Ce^{-cmL}$). Telescoping spanning lines and interpolating loop Pfaffians
linearly via twist replicas $\sqrt{1-u},\sqrt{u}$ (differentiating once over
at most $(p_{\max}n)^2$ pairs) gives
$\sup_{|z|\le r_0}|p_\eta(z)-p_{\eta'}(z)|\le Ce^{-c_1 mL}$. Combining with
Proposition~\ref{pr:press} via Hadamard's three-circles theorem at radii
$(r_0,1,2)$ and then applying the maximum modulus principle gives
$\sup_{|z|\le1}|p_\eta(z)-p_{\eta'}(z)|\le Ce^{-c_2 mL}$ with
$c_2=c_1\log 2/\log(2/r_0)$, uniformly as $\beta\to\infty$. Since
$E_{\Omega_\eta}(H_{\rm eff})=E_{\rm sc}+E_{\Omega_\eta}(H_R)
-N\lim_{\beta\to\infty}p_\eta(1)$ (with $E_{\rm sc}$ independent of $\eta$), we
obtain $|E_{\Omega_\eta}(H_{\rm eff})-E_{\Omega_{\eta'}}(H_{\rm eff})|\le CN e^{-c_2 mL}$.
The same bound holds along the entire interpolation $z=\sigma\in[0,1]$,
as used in \eqref{eq:e1_scalar} below.
Because $N\le\rho_0^2 L^2$, choosing $C_0'>0$ large enough so that
$L\ge C_0' g^{-1}\log^3(2/g)$ implies $C N e^{-c_2 mL}\le\frac14\Delta$ isolates
the three compatible ground states below every excited state across all four
spin structures. Macroscopic torus local indistinguishability of $P_0^{\rm int}$
follows from the mass-dependent locality bound for $\mathcal U_{\rm flat}$
constructed in Proposition~\ref{prop:vac_polish} below (whose proof uses
only part~\textup{(i)} of Theorem~\ref{thm:rg_gap}).
\end{proof}

\section{From the interacting vacuum to the spin gap}\label{sec:full_zeeman}
A vortex occupies one plaquette, but a mode bound to it can spread
over a disk of radius $1/m$ as the matter gap $m$ closes. If we
discard the interaction throughout that disk, the error per vortex
in exchange units is of order $g/m^2\asymp g^{-1}$. This can exceed
the penalty that was meant to keep vortices out of the ground band.

The extended mode still counts only once. We first bound the number
of modes well below the bulk gap by $5d(w)$ and use their spatial
profiles to compare the occupied bands. We then rotate the interacting
vacuum to a free one, carrying the rotation close enough to each vortex
that the remaining error is small compared with $J_W$. This comparison
lets us take the weak-field and large-volume limits together.

\begin{theorem}[Joint field--volume spin gap and gapped path to the chiral model]\label{thm:full_zeeman}
Fix $J>0$, an aspect bound $\max(L_1,L_2)/L\le\rho_0$, and any exponent
$\alpha_W>1$. There exist constants $h_0,C_1,C_0,c',c'',C,\kappa>0$ (depending
only on $\rho_0,\alpha_W$) such that whenever $0<|h|/J\le h_0$,
$J_W/J\ge C_1(J/|h|)^{\alpha_W}$, and $L\ge C_0 g^{-1}\log^3(2/g)$ (with
$K_*=3h^3/(2J_W^2)$, $g=|K_*|/J$, and $\varepsilon_*=(|h|J_W/J^2)^{-1}$), the
lowest four eigenvalues $E_1\le E_2\le E_3\le E_4$ of the full microscopic
spin Hamiltonian $H_{\rm Z}(h)=J_W D+T_{\rm ex}-hF$ on
$\HH=(\CC^2)^{\otimes 2N}$ satisfy
\begin{align*}
 E_4-E_3&\ge 6\sqrt3\,|K_*|\big(1+\kappa(0)-C(g+\varepsilon_*)\big)
  >1.52\cdot 6\sqrt3\,|K_*|,\\
 E_3-E_1&\le C J\,\bigl(e^{-c'(gL)^{1/2}}+e^{-c'' g^{-1/3}(gL)^{1/15}}\bigr).
\end{align*}
Moreover, the rank-three ground-band projection $P_{\rm gs}$ is connected
to the free ground projection $P_0^{\rm free}$
of the matched quadratic reference $H_R$ by a spin unitary quasi-local
uniformly in the volume at fixed couplings. The gap along the path is
at least $c|K_*|$ uniformly in the volume and path parameter, and the
path extends to Kitaev's solvable chiral model. The projection obeys
torus local indistinguishability: for every spin observable $O$ supported in a
box of radius $\kappa L$,
\[
 \inf_{z\in\CC}\|P_{\rm gs} O P_{\rm gs}-z P_{\rm gs}\|
 \le C\|O\|\,\bigl(e^{-c'(gL)^{1/2}}+e^{-c'' g^{-1/3}(gL)^{1/15}}\bigr).
\]
\end{theorem}

The volume threshold $L\ge C_0 g^{-1}\log^3(2/g)$ matches the inverse
chiral mass up to logarithmic factors: above this scale the momentum grid
resolves the massive Dirac cones and the splitting between twist vacua
decays below the enhanced gap, whereas on a fixed torus sending $h\to 0$
eventually leaves the gap controlled by finite-size momentum quantization.

\paragraph{Proof roadmap.}
The argument connects $H_{\rm Z}(h)$ to the matched quadratic reference
in four stages, whose scales are collected in Table~\ref{tab:sec8_scales}:
\[
 H_{\rm Z}(h)
 \xrightarrow[\text{Prop.~\ref{prop:ls_block}}]{U_*}
 H_0+V_{\rm off}
 \xrightarrow[\text{Prop.~\ref{prop:vac_polish}}]{\mathcal U_{\rm flat}}
 \text{flat rotation}
 \xrightarrow[\text{Prop.~\ref{prop:int_dom}}]{\mathcal U_{\rm spin}}
 \ex^{\rm sc}\!+\!J_W D\text{ bound}
 \xrightarrow[\text{flow}]{T_1}
 \text{gap}.
\]
Lemmas~\ref{lem:subgap_rank}--\ref{lem:pplus_pert} first bound the
$O(d(w))$ subgap modes of vortical sectors;
Proposition~\ref{prop:vac_polish} rotates the interacting flat vacuum
via $\nrot=45$ three-band rounds and moving-cone flow;
Proposition~\ref{prop:int_dom} extends this rotation into vortical
sectors down to core radius $R_0$ (Stage~A) and collar radii $M_k$
(Stage~B); and quasi-adiabatic continuation $T_1$ restores $V_{\rm off}$
and links $P_{\rm gs}$ to the solvable chiral model.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}p{.15\linewidth}p{.33\linewidth}p{.44\linewidth}@{}}
\toprule
Symbol & Scaling / value & Role in Section~\ref{sec:full_zeeman} \\
\midrule
$g$, $\varepsilon_*$ & $|K_*|/J$, $J^2/(|h|J_W)$ & Bare third-order coupling and higher-order ratio \\
$m_0$, $m$ & $6\sqrt3|K_R|\asymp g$ & One-loop and self-consistent flat Dirac gap \\
$\delta$ & $g^{1/6}$ ($\gamma=1/6$) & Three-band Gevrey-$2$ cutoff ($\phi_0,\phi_1,\phi_2$) \\
$\nrot$, $\tau$ & $45$, $Cg^{97/6}\operatorname{polylog}(2/g)$ & Vacuum-rotation rounds and final residual anchor norm \\
$\psi_g(r)$ & $\min(c'(mr)^{1/2},\,c''g^{-1/3}(mr)^{1/15})$ & Subadditive decay profile for $\mathcal U_{\rm flat}$ and $P_{\rm gs}$ \\
$R_0$, $R_m$ & $g^{-1/6}\log^2(2/g)$, $m^{-1}\log^3(2/g)$ & Stage~A core radius and Stage~B collar unit \\
$M_k$, $M_{\rm fin}$ & $(6+4k)R_m$, $190R_m$ & Nested exterior radii for clean vortex conjugations \\
\bottomrule
\end{tabular}
\caption{Scales and local notation for Section~\ref{sec:full_zeeman}.
In this section $\delta=g^{1/6}$ denotes the three-band cutoff (distinct
from the $\sqrt g$ replica split of Section~\ref{sec:rg}).}\label{tab:sec8_scales}
\end{table}

\subsection{Finite-rank subgap bound and spectral-projection comparison}
Proposition~\ref{prop:ls_block}(iv) bounds resonant vortex hopping by
$C_M|h|D$ in absolute form, so we can compare static sectors first.
The rank estimate below isolates the modes responsible for the
long-range disturbance. Summing the change in the positive spectral
projection then costs $O(m^{-1})$ per vortex (Lemma~\ref{lem:pplus_pert}).

\begin{lemma}[Universal finite-rank subgap bound]\label{lem:subgap_rank}
Let $h_R^{(0)}(u)=J_R h_0(u)+K_R V_u$ be the quadratic chiral Kitaev Majorana
matrix with $J_R>0$, $0<|K_R|/J_R\le 1/\sqrt{54}$, and $m_0:=6\sqrt3|K_R|$.
For every flux sector $u$ on $\Lambda$,
\begin{equation}
 \operatorname{rank}\id_{\{|h_R^{(0)}(u)|^2<\frac56 m_0^2\}}\le 5\,d(w).
 \label{eq:subgap_rank}
\end{equation}
Moreover, for any finite-range quadratic reference
$h_R(u)=h_R^{(0)}(u)+\delta h_{\rm quad}(u)$ with flat gap $m>0$ obeying
$\sqrt{4/5}\,m+\|\delta h_{\rm quad}(u)\|_{\rm op}\le\sqrt{5/6}\,m_0$ (which
holds uniformly whenever $m/m_0\to 1$ and $\|\delta h_{\rm quad}(u)\|_{\rm op}=o(m_0)$,
in particular for both the quadratic reference of Proposition~\ref{prop:ls_block}(iii)
and the self-consistent reference of Proposition~\ref{prop:vac_polish}), we have
$\operatorname{rank}\id_{\{|h_R(u)|^2<\frac45 m^2\}}\le 5\,d(w)$.
\end{lemma}
\begin{proof}
Rescale $J_R=1$ and write $\kappa_R=|K_R|$. Conjugating the $B$-sublattice by
$-i$ preserves singular values and spectral projection ranks while turning the
physical Majorana nearest-neighbor term $h_0(u)$ into the real symmetric matrix
$h_0^{\rm real}(u)=2(T_0+T_1+T_2)$, where $T_a$ ($a\in\{0,1,2\}$) is the
symmetric involutive color-$a$ signed bond hopping matrix ($T_a=T_a^\top$,
$T_a^2=I$). Thus on the $A$-sublattice
$A_u=4(T_0+T_1+T_2)^2|_A$ and
$V_{A,u}=2i\sum_{\rm cyc}(T_a T_b-T_b T_a)|_A$. Set $B_0:=I$,
$B_1:=T_0T_2|_A$, $B_2:=T_1T_2|_A$, $B_3:=T_1T_0|_A$, $B_4:=T_2T_0|_A$,
$B_5:=T_2T_1|_A$, and $B_6:=T_0T_1|_A$, and define the $7\times 7$ symmetric
integer Gram matrix $G$ by $G_{00}=54$, $G_{0a}=G_{a0}=27$ ($1\le a\le 6$), and
$G_{ab}=c_{d(a,b)}$ for $1\le a,b\le 6$ with
$d(a,b)=\min((a-b)\bmod 6,(b-a)\bmod 6)$ and $(c_0,c_1,c_2,c_3)=(34,23,4,-4)$.
In the discrete Fourier basis on $\{1,\dots,6\}$, $G$ block-diagonalizes into
eigenvalues $c_0+c_1-c_2-c_3=57$ (multiplicity $2$), $c_0-c_1-c_2+c_3=3$
(multiplicity $2$), $c_0-2c_1+2c_2-c_3=0$, and the $2\times 2$ block
$\bigl(\begin{smallmatrix}54&27\sqrt6\\27\sqrt6&84\end{smallmatrix}\bigr)$ of
trace $138$ and determinant $162>0$; thus $G\succeq 0$ and
$\sum_{a,b=0}^6 G_{ab}B_a^\top B_b\succeq 0$ in every flux sector $u$.

Reducing $(27A_u-W_u+18I)-\sum_{a,b=0}^6 G_{ab}B_a^\top B_b$
(where $W_u=108I-V_{A,u}^2$) in the free algebra modulo $T_a^2=I$
cancels every diagonal and outer-shell word in arbitrary gauges, leaving
\[
 (27A_u-W_u+18I)-\sum_{a,b=0}^6 G_{ab}B_a^\top B_b
 =\left.\left(27\sum_{a\ne b}T_a T_b
  -27\sum_{a,b,c\text{ distinct}}T_a T_b T_c T_a\right)\right|_A.
\]
On the honeycomb lattice, pairing each $2$-bond walk $T_a T_b$ between two
$A$-vertices of a hexagon $p$ with its complementary $4$-bond arc
$T_c T_b T_a T_c=w_p T_a T_b$ around $\partial p$ ($c\notin\{a,b\}$) gives the
operator identity
\[
 (27A_u-W_u+18I)-\sum_{a,b=0}^6 G_{ab}B_a^\top B_b
 =\sum_{p:\,w_p=-1}54\bigl(\id_{A(p)}-3|\phi_p\rangle\langle\phi_p|\bigr)
 \succeq -108\sum_{p:\,w_p=-1}|\phi_p\rangle\langle\phi_p|,
\]
where $A(p)=\{v_1,v_2,v_3\}$ are the three $A$-vertices of hexagon $p$ and
$|\phi_p\rangle$ is the normalized signed vector on $A(p)$ matching the three
$2$-bond signs $s_{12}s_{23}s_{13}=w_p=-1$ (the off-diagonal $3\times 3$ matrix
with sign product $-1$ has eigenvalues $-2,+1,+1$). For $\kappa_R\le 1/\sqrt{54}$
($1\ge 27\kappa_R^2$), we obtain on the $A$-sublattice
\[
 Q_{A,u}=A_u+108\kappa_R^2 I-\kappa_R^2 W_u\ge 90\kappa_R^2 I+\kappa_R^2(27A_u-W_u+18I)
 \ge 90\kappa_R^2 I-108\kappa_R^2\sum_{p:\,w_p=-1}|\phi_p\rangle\langle\phi_p|,
\]
with at most $d(w)$ eigenvalues below $90\kappa_R^2=\frac56 m_0^2$, and likewise at
most $d(w)$ on $B$. Meanwhile the off-diagonal block $B_u$ of $h_R^{(0)}(u)^2$
is supported strictly on the three $A$-to-$B$ opposite pairs of each vortical
hexagon (Proposition~\ref{prop:fourth}), so $\operatorname{rank}B_u\le 3d(w)$
and its Hermitian dilation $\bigl(\begin{smallmatrix}0&B_u\\B_u^*&0\end{smallmatrix}\bigr)$
has at most $3d(w)$ negative eigenvalues. Weyl's interlacing theorem yields
\eqref{eq:subgap_rank}. Finally, whenever
$\sqrt{4/5}\,m+\|\delta h_{\rm quad}(u)\|_{\rm op}\le\sqrt{5/6}\,m_0$, Weyl's
singular-value inequality ensures that every singular value of $h_R^{(0)}(u)$
at least $\sqrt{5/6}\,m_0$ remains at least $\sqrt{4/5}\,m$ under
$\delta h_{\rm quad}(u)$, giving
$\operatorname{rank}\id_{\{|h_R(u)|^2<\frac45 m^2\}}\le 5\,d(w)$.
\end{proof}

\begin{lemma}[Clean-gauge spectral-projection perturbation bound]\label{lem:pplus_pert}
Let $h_R(u)=h_R^{(0)}(u)+\delta h_{\rm quad}(u)$ be as in
Lemma~\ref{lem:subgap_rank}. Assume $\|h_R\|\le M_h$ and
$\sqrt{4/5}\,m+\|\delta h_{\rm quad}\|\le\sqrt{5/6}\,m_0$ in every
sector and on the flat plane, where $m$ denotes the plane gap.
Assume further that
$h_R(u)$ is a common gauge-covariant local path lift of a single planar symbol
$h_R(\flatf)$ (bounded path range $\le r'_M$ and identical planar hopping
coefficients in every sector $u$, with no independent Wilson-loop dependence).
For each site $x\in\Lambda$, let $u_x$ be a spanning-tree gauge rooted at $x$
agreeing with the flat antiperiodic gauge $\flatf$ on $B_{d_x/2}(x)$, where
$d_x:=\min(\dist(x,\text{vortices}),L/8)$. Write $P_+(u_x):=\id_{\{h_R(u_x)>0\}}$
and $P_{\rm sub}(u_x):=\id_{\{|h_R(u_x)|<0.85m\}}$ (which includes $\ker h_R(u_x)$).
Then (with constants depending only on $M_h,r'_M$)
\begin{equation}
 \sum_{x\in\Lambda}\Bigl(\big\|\big(P_+(u_x)-P_+(\flatf)\big)\delta_x\big\|_{\ell^2}
  +\big\|P_{\rm sub}(u_x)\delta_x\big\|_{\ell^2}\Bigr)
 \le\frac{C}{m}\,d(w)+C N e^{-c m L}.                        \label{eq:pplus_pert}
\end{equation}
\end{lemma}
\begin{proof}
Use $J_R$ as the energy unit in the proof. In these units $m_0\le\sqrt2$
and $\|\delta h_{\rm quad}\|\le\sqrt{5/6}\,m_0$, so the rescaled matrices
have a common absolute spectral bound (denoted again by $M_h$).
Writing $E^{(0)}(k)$ for the positive unperturbed dispersion,
Weyl's inequality gives
\[
 \dist(0,\operatorname{spec}h_R(\flatf;k))
 \ge (1-\sqrt{5/6})E^{(0)}(k)
 \ge c\big(m+|f(k)|\big),
\]
since $E^{(0)}\ge\max(m_0,2|f|)$ and $m\le (1+\sqrt{5/6})m_0$.
Thus a band with $|E|\le u$ at small $u$ lies in disks of radius
$Cu$ about the two simple zeros of $f$. Counting mesh points gives
$F_{\flatf,L}(|E|\le u)\le C(u+L^{-1})^2$ in every twist. In the
original units the energy argument here is $u/J_R$.

Because $0.85^2<4/5$, Lemma~\ref{lem:subgap_rank} gives
$\operatorname{rank}P_{\rm sub}(u_x)\le 5\,d(w)$. If $mL\le 1$ or
$L/8<r_{\min}:=64r'_M$, then $mL$ is bounded, so $CNe^{-cmL}$ covers the sum of the $O(1)$
projection bounds at all sites. Otherwise the $O_M(d(w))$ sites with
$d_x<r_{\min}$ contribute at most $C_M m^{-1}d(w)$. Fix $x$ with
$r:=d_x\ge r_{\min}$ and $k_0:=\lfloor r/(4r'_M)\rfloor\ge 16$; because
$h_R(u)$ is a common local path lift of $h_R(\flatf)$ with path range
$\le r'_M$, the matrix entries of $h_R(u_x)$ and $h_R(\flatf)$ coincide on
$B_{r/2-r'_M}(x)$, so $h_R(u_x)^k\delta_x=h_R(\flatf)^k\delta_x$ for all
$0\le k\le k_0$.

\emph{Subgap dyadic-ring bound.} Fix an orthonormal eigenbasis $\{\phi_\ell\}$ of
$\operatorname{ran}P_{\rm sub}(u)$ in one reference gauge $u$ and transport it
gauge-covariantly to every anchor gauge $u_x$ (so $|\phi_\ell(y)|^2$ is
independent of $x$, and $\sum_\ell|\phi_\ell(x)|^2=(P_{\rm sub}(u))_{xx}$).
For a smooth cutoff $\eta_x$ equal to $1$ on $B_{r/4}(x)$ and $0$ outside
$B_{r/2-r'_M}(x)$ (so $h_R(u_x)\eta_x=h_R(\flatf)\eta_x$ and
$\|[h_R(\flatf),\eta_x]\|\le C/r$), every eigenpair $(E_\ell,\phi_\ell)$ with
$|E_\ell|<0.85m$ (zero modes included) satisfies
$(h_R(\flatf)-E_\ell)(\eta_x\phi_\ell)=[h_R(\flatf),\eta_x]\phi_\ell$.
To estimate this resolvent, first shift the plane Fourier contour
by $i\xi$ in the direction of the displacement, with $|\xi|=\gamma m$.
The real-axis distance from $E_\ell$ to the bands is at least
$0.15\dist(0,\operatorname{spec}h_R(\flatf;k))$. Fixed range and the
uniform symbol bound give bounded derivatives, so for small $\gamma$
the shifted resolvent still has norm $O((m+|f|)^{-1})$ by a Neumann
series. Partition the real integration variables into smooth dyadic
shells $m+|f|\asymp s$, including a bottom disk. Each shell has area
$O(s^2)$; the localized resolvent has derivatives of order $j\le3$
bounded by $C_j s^{-1-j}$ by differentiating the inverse. At distance
$d$ the shell therefore contributes at most
$Cs(1+sd)^{-3}e^{-\gamma md}$. Summing and then periodizing with
the twist signs gives $C(1+d)^{-1}e^{-\gamma' md}$ in torus distance,
since $mL\ge1$. The commutator with $\eta_x$ is supported on a ring
of radii comparable to $r$ with $O(r^2)$ sites. The resolvent row
there has $\ell^2$ norm at most $Ce^{-\gamma' mr/4}$, decreasing
$\gamma'$ if necessary. Hence
$|\phi_\ell(x)|^2\le C r^{-2}e^{-\frac12\gamma' mr}\sum_{w\in B_{r/2}(x)}|\phi_\ell(w)|^2$.
On each uncapped ring $\mathcal A_k:=\{x:2^k\le d_x<2^{k+1},\;
r_{\min}\le d_x<L/8\}$ we have $|\mathcal A_k|\le C4^k d(w)$.
Each site $w$ belongs to $B_{d_x/2}(x)$ for at most $C4^k$ anchors
$x\in\mathcal A_k$; summing over $\ell$ and $x\in\mathcal A_k$ cancels $4^k$
and yields $\sum_{x\in\mathcal A_k}\|P_{\rm sub}(u_x)\delta_x\|_{\ell^2}^2
\le 5C\,d(w)e^{-\frac12\gamma' m 2^k}$. The same argument with
$r=L/8$ applies separately to the at most $2N$ capped sites.
Cauchy--Schwarz on each ring and summing over $k\ge 0$ gives
\[
 \sum_x\|P_{\rm sub}(u_x)\delta_x\|_{\ell^2}
 \le\frac{C''}{m}d(w)+C''\sqrt{N d(w)}\,e^{-\frac14\gamma' mL/8}.
\]

\emph{Local spectral measure and polynomial step approximants.}
Let $\mu_{u_x,x}(I):=\|\id_I(h_R(u_x))\delta_x\|_{\ell^2}^2$. For any
$s\in[r^{-1},M_h]$, let $\tilde m\ge 1$ be the largest odd integer with
$\tilde m\le\min(\lfloor k_0/4\rfloor,\lceil M_h/s\rceil)$ (so $\tilde m\asymp M_h/s$),
for which $W_{\tilde m}(v^2/M_h^2)^4$ of Lemma~\ref{lem:cusp} (degree
$\le 4\tilde m\le k_0$) obeys $W_{\tilde m}(v^2/M_h^2)^4\ge c_0>0$ on $[-s,s]$.
Exact local moment matching to $\flatf$ and layer cake against the finite-grid
flat distribution $F_{\flatf,L}(|E|\le u)\le C(u+L^{-1})^2$ (with
$L^{-1}\le r^{-1}$) yield
\[
 c_0\,\mu_{u_x,x}([-s,s])\le\big(W_{\tilde m}(h_R(u_x)^2/M_h^2)^4\big)_{xx}
 =\big(W_{\tilde m}(h_R(\flatf)^2/M_h^2)^4\big)_{xx}
 \le C\Bigl(\frac{1}{\tilde m}+L^{-1}\Bigr)^2\le C's^2,
\]
and monotonicity gives $\mu_{u_x,x}([-s,s])\le C'(s+r^{-1})^2$ for all
$s\ge 0$. For sites with $r_{\min}\le r<L/8$, let $\hat m\ge 1$ be the largest
odd integer with $6(\hat m-1)+1\le k_0$ (so $\hat m\asymp r$), define the
normalized nonnegative even polynomial kernel
$K_{\hat m}(v):=c_{\hat m}W_{\hat m}(v^2/(4M_h^2))^6$
($\int_{-2M_h}^{2M_h}K_{\hat m}(v)\,dv=1$,
$0\le K_{\hat m}(v)\le C\hat m(1+\hat m|v|)^{-6}$), and set
$Q_{k_0}(E):=\int_{-2M_h}^{E}K_{\hat m}(v)\,dv$ ($\deg Q_{k_0}\le k_0$). Then
$0\le Q_{k_0}\le 1$ on $[-M_h,M_h]$ and
$|\id_{\{E>0\}}-Q_{k_0}(E)|\le C(1+r|E|)^{-5}$. Since
$Q_{k_0}(h_R(u_x))\delta_x=Q_{k_0}(h_R(\flatf))\delta_x$, apply
$\mu_{u_x,x}([-s,s])\le C'(s+r^{-1})^2$ once to the low band
$0.85m\le |E|\le r^{-1}$ (empty when $0.85mr>1$) and sum dyadic shells
$s_j=2^j\max(0.85m,r^{-1})$ ($j\ge 0$, assigning $E$ at the threshold to the
first shell):
\[
 \int_{|E|\ge 0.85m}\frac{d\mu_{u_x,x}(E)}{(1+r|E|)^{10}}
 \le\frac{C'r^{-2}}{(1+mr)^8}\id_{\{0.85mr\le 1\}}
  +\sum_{j\ge 0}\frac{C'(2s_j)^2}{(1+r s_j)^{10}}
 \le\frac{C}{r^2(1+mr)^8},
\]
and likewise for $\flatf$, yielding
$\|(P_+(u_x)-P_+(\flatf))\delta_x\|_{\ell^2}\le\|P_{\rm sub}(u_x)\delta_x\|_{\ell^2}
+Cr^{-1}(1+mr)^{-4}$, whose two-dimensional sum over $d_x<L/8$ is at most
$(C/m)d(w)$.

On the capped exterior $d_x=L/8$ we have $k_0\asymp L$. For $mk_0<C_2$
the same bounded-$mL$ estimate applies. For $mk_0\ge C_2$, choose an odd integer
$\hat m_1\asymp M_h/m$ so the integrated kernel polynomial
$q(E):=\int_{-2M_h}^E K_{\hat m_1}(v)\,dv$ ($\deg q\le C_3/m$) satisfies
$q(E)\in[0,1]$ on all $[-M_h,M_h]$ and $|\id_{\{E>0\}}-q(E)|\le 1/8$ for all
$0.85m\le |E|\le M_h$. Let $n\asymp m k_0$ be the largest odd integer with
$n\deg q\le k_0$, and compose $q$ with the binomial-majority polynomial
\[
 Q_{k_0}^{\rm exp}(E):=B_n\bigl(q(E)\bigr),\qquad
 B_n(p):=\sum_{j=(n+1)/2}^{n}\binom{n}{j}p^j(1-p)^{n-j}.
\]
Then $\deg Q_{k_0}^{\rm exp}\le k_0$, $Q_{k_0}^{\rm exp}$ takes values in
$[0,1]$ throughout $[-M_h,M_h]$, and Hoeffding's inequality yields
\[
 \sup_{0.85m\le |E|\le M_h}\big|\id_{\{E>0\}}-Q_{k_0}^{\rm exp}(E)\big|
 \le e^{-2n(1/2-1/8)^2}=e^{-9n/32}\le Ce^{-cmL}.
\]
Because $Q_{k_0}^{\rm exp}(h_R(u_x))\delta_x=Q_{k_0}^{\rm exp}(h_R(\flatf))\delta_x$,
each exterior site contributes at most
$2\|P_{\rm sub}(u_x)\delta_x\|_{\ell^2}+2Ce^{-cmL}$, summing to
$(C/m)d(w)+CNe^{-cmL}$. Restoring units replaces $m$ here by $m/J_R$.
In the original units the flat symbol at $k=0$ gives
$M_h\ge(6-\sqrt{5/3})J_R$, so the prefactor $J_R$ and the decay
rate can be bounded in terms of $M_h$ as in \eqref{eq:pplus_pert}.
\end{proof}

\subsection{Quasi-local rotation of the interacting flat vacuum}
In Section~\ref{sec:rg} we placed hard and soft modes on independent
replicas; a unitary vacuum rotation, by contrast, must act on a single Fock
space. Splitting momentum space with only two
overlapping smooth cutoffs would let fields in the overlap contract with
either band; introducing an intermediate band $\phi_1$ separates the
infrared and ultraviolet bands so that $\{a_{x,0},a_{y,2}^\dagger\}=0$
and even words supported in opposite outer bands commute. Choosing the
cutoff $\delta=g^{1/6}$ balances the $m^{-1}$ and $\delta^{-1}$ inverse
Liouvillian denominators against the $O(\delta)$ norm of low-energy
fields. We construct an even unitary on each of the four unprojected
Fock spaces so that odd operators can be tracked cleanly before
restricting to physical parity.

\begin{proposition}[Local rotation of the flat vacuum and comparison of excitation energies]\label{prop:vac_polish}
Under the hypotheses of Theorem~\ref{thm:rg_gap} (for either $H_3$ or
$H_{\rm flat}$) with $L\ge C_0' g^{-1}\log^3(2/g)$, consider the family
$H_{\rm eff}(\sigma):=H_R(\flatf)+\sigma W_{\rm int}(\flatf)$ for
$\sigma\in[0,1]$ (with lowest eigenvalue $E_1(\sigma)$). For every
$\sigma\in[0,1]$, there exist a finite-range self-consistent quadratic
reference $H_R^{\rm sc}(\sigma)$ (obeying
$\|h_R^{\rm sc}(\sigma)-h_R\|_{\rm op}=O_M(g(g+\varepsilon_*))\ll m_0$) and a
flux-conserving quasi-local unitary $\mathcal U_{\rm flat}(\sigma)$ on
$P_{\rm flat}\HH$ (diagonal in $\eta$) such that
$\mathcal U_{\rm flat}(\sigma)P_0^{\rm free}(H_R^{\rm sc}(\sigma))\mathcal U_{\rm flat}(\sigma)^*=P_0^{\rm int}(\sigma)$.
For odd observables we use the even unitary on the full Fock space
of each twist before restricting to physical parity.
Set the concave subadditive decay profile
$\psi_g(r):=\min\bigl(c'(mr)^{1/2},\,c'' g^{-1/3}(mr)^{1/15}\bigr)$
(so $e^{-\psi_g(r)}\le e^{-c'(mr)^{1/2}}+e^{-c'' g^{-1/3}(mr)^{1/15}}$). Then
every operator $O_Y$ of definite fermion parity supported in a box
$Y=B_r(x_0)$ ($1\le r\le c_1 L$) admits an approximant in $B_{2r}(x_0)$ obeying
\begin{equation}
 \inf_{\operatorname{supp}\widetilde O\subset B_{2r}(x_0)}
  \big\|\mathcal U_{\rm flat}(\sigma)^* O_Y\mathcal U_{\rm flat}(\sigma)-\widetilde O\big\|
 \le C m^{-2}r^2(1+mr)^3\,e^{-\psi_g(r)}\|O_Y\|,             \label{eq:uflat_loc}
\end{equation}
and on $P_{\rm flat}\HH$
\begin{equation}
 \mathcal U_{\rm flat}(\sigma)^*\big(H_{\rm eff}(\sigma)-E_1(\sigma)\big)\mathcal U_{\rm flat}(\sigma)
 \ge\tfrac12\big(H_R^{\rm sc}(\sigma)-E_0(H_R^{\rm sc}(\sigma))\big)-C J\,e^{-\psi_g(L)}\,\id.
 \label{eq:flat_dom}
\end{equation}
Moreover, when $Y=B_{\kappa L}(x_0)$ ($b\kappa\le 1/8$) and Wilson seams are
placed outside $B_{L/3}(x_0)$, the four twist restrictions of
$\mathcal U_{\rm flat}(\sigma)^* M_O\mathcal U_{\rm flat}(\sigma)$ admit a
single twist-independent approximant $\widetilde M_O$ in $B_{L/4}(x_0)$ within
error $C\|O\|e^{-\psi_g(L)}$; consequently,
$\inf_z\|P_0^{\rm int}(\sigma)OP_0^{\rm int}(\sigma)-zP_0^{\rm int}(\sigma)\|\le C\|O\|e^{-\psi_g(L)}$,
completing Theorem~\ref{thm:rg_gap}(ii).
\end{proposition}

We break the proof of Proposition~\ref{prop:vac_polish} into three
self-contained lemmas: constructing the self-consistent quadratic
reference and three-band Gevrey-$2$ calculus (Lemma~\ref{lem:sc_hf_bands}),
iterating finitely many vacuum rotations until the residual is small
enough to pay for the final spectral flow (Lemma~\ref{lem:vac_rounds}),
and closing the moving-cone spectral flow in each twist sector
(Lemma~\ref{lem:moving_cone}). Throughout this subsection we work in
units $J_b=1$ at fixed $\sigma\in[0,1]$, with all constants uniform in
$\sigma$.

\paragraph{Decay rates in the joint limit.}
For fixed $0<\lambda\le1$, $\psi_g(\lambda R)\ge\sqrt\lambda\,\psi_g(R)$.
If $mR\ge c\log^3(2/g)$ with fixed $c>0$, then for fixed $p,q\ge0$
and $a>0$,
\[
 m^{-p}(1+R)^q e^{-a\psi_g(\lambda R)}
 \le C_{p,q,a,\lambda}e^{-a\sqrt\lambda\,\psi_g(R)/2}.
\]
Indeed, writing $v=mR$, both $\sqrt v$ and $g^{-1/3}v^{1/15}$ divided
by $\log(2/g)+\log(1+v)$ tend uniformly to infinity in this range,
and $m\asymp g$. Thus fixed collar ratios and polynomial prefactors
can be absorbed by decreasing the two rates in $\psi_g$. The resulting tail is smaller than any fixed power of $g$, and we apply
this absorption at radii satisfying $mR\ge c\log^3(2/g)$, including
fixed fractions of $L$.

\begin{lemma}[Self-consistent reference and three-band Gevrey-$2$ calculus]\label{lem:sc_hf_bands}
Under the hypotheses of Proposition~\ref{prop:vac_polish}, there exists a
unique translation-, inversion-, and planar-$C_3$-covariant finite-range
Bloch symbol $h_R^{\rm sc}(\sigma)$ (range $\le r'_M$) obeying
$\|h_R^{\rm sc}(\sigma)-h_R\|_{\rm op}\le C_M g(g+\varepsilon_*)\ll m_0$
and flat gap $m:=m_{\rm sc}(\sigma)=m_0(1+O_M(g+\varepsilon_*))\ge\frac34 m_0$
such that, in every flat twist $\eta$,
\[
 H_{\rm eff}(\sigma)=E_{\rm wick}^\flat(\sigma)\,\id+H_R^{\rm sc}(\sigma)
  +W_{\rm ann}^{(0)}+W_{\rm cr}^{(0)}+B_\eta^{(0)},
\]
where $E_{\rm wick}^\flat(\sigma)=\sum_x e_{{\rm wick},x}(\sigma)$ is
twist-independent ($|e_{{\rm wick},x}|\le C_M g$), $W_{\rm ann}^{(0)}$
and $W_{\rm cr}^{(0)}$ are the mixed and pure normal-ordered finite-vacuum
parts of the local plane polynomials $R_A^\infty$ (degrees $4\le p\le p_{\max}(M)$
and anchored coefficient sum $O_M(g)$), and $B_\eta^{(0)}=\sum_x b_{x,\eta}^{(0)}$
collects finite-minus-plane contraction differences with
$\|b_{x,\eta}^{(0)}\|\le C_M g e^{-cmL}$. Furthermore, partitioning
unity into the three smooth Gevrey-$2$ bands $\phi_0,\phi_1,\phi_2$ at
scale $\delta:=g^{1/6}$ defines four rooted Gevrey-$2$ norms
$(\mathsf S_0,\mathsf M_1,\mathsf H_m,\mathsf H_0)$ satisfying the
anchored operator tail, relative form bound \eqref{eq:hs_form},
commutator bounds of Appendix~\ref{app:classes}, and inverse-Liouvillian
bounds \eqref{eq:polish_gen} below.
\end{lemma}
\begin{proof}
\emph{Self-consistent Hartree--Fock fixed point.}
On the finite-dimensional space of translation-, inversion-, and planar
$C_3$-covariant finite-range (range $\le r'_M$) Bloch matrices $h(k)$ within
distance $C_0 g(g+\varepsilon_*)$ of $h_R(k)$ (where the gap stays $\ge\frac12 m_0$),
define $\mathcal T_\sigma(h)$ as the full quadratic symbol obtained from the
bare quadratic part of $H_{\rm eff}(\sigma)$ together with all quadratic terms
produced by re-Wick-ordering $\sigma W_{\rm int}(\flatf)$ (including multi-pair
contractions from degrees $p\ge 6$) in the infinite-volume Fock vacuum of $h$.
Because every term of $W_{\rm int}$ has strength $O_M(g)$ and fixed range
$\le r'_M$, and perturbing $h$ changes each local two-point function
$\langle c_i c_j\rangle_h$ by at most
$\int_{\mathbb T^2}\frac{2\|\delta h(k)\|}{E_h(k)}\frac{d^2k}{(2\pi)^2}\le C\sup_k\|\delta h(k)\|$
(integrable in two dimensions without infrared logarithms), $\mathcal T_\sigma$
maps the ball into itself and is a contraction with Lipschitz constant
$O_M(g)\ll 1$. Its unique fixed point $h_R^{\rm sc}(\sigma)$ defines
$H_R^{\rm sc}(\sigma)$ (hereafter written $H_R$ inside this proof) with
$\|h_R^{\rm sc}(\sigma)-h_R\|_{\rm op}\le C_M g(g+\varepsilon_*)\ll m_0$ and
uniform self-consistent gap
$m_{\rm sc}(\sigma):=\min_{k\in\mathbb T^2}E_{H_R^{\rm sc}(\sigma)}(k)=m_0(1+O_M(g+\varepsilon_*))$
(written simply $m$ throughout this proof and Proposition~\ref{prop:int_dom},
with $m\ge\frac34 m_0$).

There are two Wick orderings here. In the plane vacuum of the fixed
point, collect the scalar and quadratic terms in
$E_{\rm wick}^\flat(\sigma)$ and $H_R$, respectively. Denote the remaining
local polynomial in each box $A$ by $R_A^\infty$. It includes $\sigma$
and has Wick degrees $4\le p\le p_{\max}(M)$. Its subtractions are
numbers computed on the plane, so the polynomial in the original
$c_i$ is still supported in $A$.

On a flat torus write $R_{A,\eta}^\infty$ for this polynomial in a
gauge trivial on the box. Reordering it in the finite vacuum gives
\[
 R_{A,\eta}^\infty
 =w_{{\rm ann},A}^{(0),\eta}+w_{{\rm cr},A}^{(0),\eta}
   +b_{A,\eta}^{(0)},\qquad
 \|b_{A,\eta}^{(0)}\|\le C_M g e^{-cmL}.
\]
Here $b_{A,\eta}^{(0)}$ contains the scalar and two-leg terms. Each
contains at least one difference of finite and plane contractions,
bounded by $Ce^{-cmL}$ by periodizing the gapped projector. There are
only $O_M(1)$ rows per box. Split the degrees $p\ge4$ into mixed and
pure words (subscripts ${\rm ann}$ and ${\rm cr}$); their coefficient
sums are $O_M(g)$ per box. Their sum is a local polynomial even though the
individual projected fields are not. Grouping boxes by root $x$ and
suppressing $\eta$ gives
\[
 H_{\rm eff}(\sigma)=E_{\rm wick}^\flat(\sigma)\,\id+H_R+W_{\rm ann}^{(0)}+W_{\rm cr}^{(0)}+B_\eta^{(0)},
\]
where $E_{\rm wick}^\flat(\sigma)=\sum_{x\in\Lambda}e_{{\rm wick},x}(\sigma)$
is independent of the twist, $|e_{{\rm wick},x}(\sigma)|\le C_M g$, and
$B_\eta^{(0)}=\sum_x b_{x,\eta}^{(0)}$ has total norm at most
$C_M N g e^{-cmL}$. We carry it through the rotations in
\eqref{eq:wfin_rooted}.

\emph{Step 2: Three energy bands and norms for uncontracted fields.}
Write $c_i=a_i+a_i^\dagger$ with $a_i:=(P_+(\flatf)c)_i$
($\{a_i,a_j^\dagger\}=2(P_+)_{ij}$, $\sum_i a_i^\dagger a_i=2N_{\rm qp}$).
Throughout this subsection, fix the three-band cutoff $\delta:=g^{1/6}$
($\gamma:=1/6$) and a Gevrey-$2$ cutoff $\phi:[0,\infty)\to[0,1]$
($|\phi^{(l)}|\le C^{l+1}(l!)^2$, $\phi\equiv 1$ on $[0,1]$, $\phi\equiv 0$ on
$[2,\infty)$), and partition unity into three smooth Gevrey-$2$ bands:
\[
 \phi_0(E):=\phi(2E/\delta),\qquad
 \phi_1(E):=\phi(E/\delta)-\phi(2E/\delta),\qquad
 \phi_2(E):=1-\phi(E/\delta).
\]
Then $\operatorname{supp}\phi_0\subset[0,\delta]$,
$\operatorname{supp}\phi_1\subset[\delta/2,2\delta]$,
$\operatorname{supp}\phi_2\subset[\delta,M_h]$, and the infrared and
ultraviolet bands are disjoint:
\begin{equation}
 \phi_0(E)\,\phi_2(E)\equiv 0\quad\implies\quad
 \{a_{x,0},a_{y,2}^\dagger\}\equiv 0,                       \label{eq:disjoint_bands}
\end{equation}
where $a_{x,b}:=(P_{+,b}c)_x$ with $P_{+,b}(k)=\phi_b(E(k))P_+(k)$ ($b\in\{0,1,2\}$).
Because $(a+b)^{1/2}\le a^{1/2}+b^{1/2}$ is subadditive, we fix the universal
Gevrey-$2$ spatial weight $w_G(r):=e^{c_0(mr)^{1/2}}$ ($c_0>0$ small universal).
Decomposing each $\phi_b(E)P_+(k)$ into dyadic Gevrey-$2$ shells $s=2^j$
(area $O(s^2)$, derivative scale $s$, integrating by parts $l\asymp(s|y|)^{1/2}$
times gives $|\mathcal F[\chi_j P_+](y)|\le C s^2 e^{-c_2(s|y|)^{1/2}}$, whose
$w_G(|y|)$-weighted sum over $y\in\ZZ^2$ is $O(1)$ per shell) yields
\begin{equation}
 \sup_x\sum_y w_G(|x-y|)\big|(P_{+,b}P_{+,b'})_{xy}\big|\le C\log(2/m),
 \qquad
 \sup_{x,y}\big|(P_{+,b}P_{+,b'})_{xy}\big|\le C\delta^2\ \ ((b,b')\ne(2,2)),
 \label{eq:gevrey_cov}
\end{equation}
with $\|a_{x,0}\|,\|a_{x,1}\|\le C\delta$, $\|a_{x,2}\|\le\sqrt2$,
$\sum_i a_{i,0}^\dagger a_{i,0}\le(2/m)\ex^{\rm free}$, and
$\sum_i a_{i,b}^\dagger a_{i,b}\le(4/\delta)\ex^{\rm free}$ for $b\in\{1,2\}$.

For any normal-ordered even operator $W=\sum_x w_x$ carrying a distinguished
original root $x\in\Lambda$ ($w_x=\sum_{p_0,p_1,p_2}w_{x;p_0,p_1,p_2}$ of
bounded degree $p=p_0+p_1+p_2$ in $(a_0,a_1,a_2)$), define its rooted
Gevrey-$2$ $\ell^1$-kernel norm
\begin{align*}
 \|W_{p_0,p_1,p_2}\|_{1,G}:=\max\Biggl(
  &\sup_x\sum_{x_1,\dots,x_p}w_G\bigl(\diam(x,x_1,\dots,x_p)\bigr)\,|K_x(x_1,\dots,x_p)|,\\
  &\max_{1\le j\le p}\sup_{x_j}\sum_{x,\{x_l:l\ne j\}}
   w_G\bigl(\diam(x,x_1,\dots,x_p)\bigr)\,|K_x(x_1,\dots,x_p)|\Biggr).
\end{align*}
Attaching every contraction of $[a_x,b_y]$, including fully contracted scalars,
to the root $x$ of $a_x$ and preserving the root $x$ under \eqref{eq:polish_gen}
keeps the rooted diameter subadditive under $w_G$. Weight each component
uniformly by $\delta^{p_0+p_1-2}$ and partition into four classes:
\begin{align*}
 \|W\|_{\mathsf S_0}&:=\sum_{p_0\ge 2}\delta^{p_0-2}\|W_{p_0,0,0}\|_{1,G}, &
 \|W\|_{\mathsf M_1}&:=\sum_{p_1\ge 1,\,p_2=0}\delta^{p_0+p_1-2}\|W_{p_0,p_1,0}\|_{1,G},\\
 \|W\|_{\mathsf H_m}&:=\sum_{p_2\ge 1,\,p_0+p_1\ge 1}\delta^{p_0+p_1-2}\|W_{p_0,p_1,p_2}\|_{1,G}, &
 \|W\|_{\mathsf H_0}&:=\sum_{p_2\ge 2}\delta^{-2}\|W_{0,0,p_2}\|_{1,G}.
\end{align*}
Directly from these definitions:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Anchored operator norm and Gevrey tail:} every anchor $w_x$ obeys
$\|w_x\|_{\rm op}\le C_p\delta^2(\|W\|_{\mathsf S_0}+\|W\|_{\mathsf M_1}+\|W\|_{\mathsf H_m}+\|W\|_{\mathsf H_0})$,
with ball-approximant error in $B_r(x)$ multiplied by $e^{-c_0(mr)^{1/2}}$.
\item \emph{Global relative form bound for annihilating terms ($r\ge 1,s\ge 1$):}
pulling out $p-2$ middle legs in operator norm and applying Cauchy--Schwarz to
one creator and one annihilator (always picking a Band-$2$ leg when $p_2\ge 1$,
or a Band-$1$ leg when $p_2=0,p_1\ge 1$) yields
\begin{equation}
 \pm W_{\rm ann}\le C_p\Bigl(m^{-1}\|W_{\rm ann}\|_{\mathsf S_0}
  +(\delta m)^{-1/2}\|W_{\rm ann}\|_{\mathsf M_1}
  +\delta(\delta m)^{-1/2}\|W_{\rm ann}\|_{\mathsf H_m}
  +\delta\|W_{\rm ann}\|_{\mathsf H_0}\Bigr)\ex^{\rm free},
 \label{eq:hs_form}
\end{equation}
with $m^{-1}\asymp g^{-1}$, $(\delta m)^{-1/2}\asymp g^{-7/12}$,
$\delta(\delta m)^{-1/2}\asymp g^{-5/12}$, and $\delta=g^{1/6}$.
\item \emph{Four-class commutator bounds:}
in $[A,B]$, by \eqref{eq:disjoint_bands} only the seven contractions
$c_{00}$, $c_{01}$, $c_{10}$, $c_{11}$, $c_{12}$, $c_{21}$, and $c_{22}$ can
occur ($c_{02}=c_{20}=0$). Choosing a $(2,2)$-edge as the spanning edge whenever
$c_{22}\ge 1$ and bounding all non-spanning edges by \eqref{eq:gevrey_cov}
gives, by submultiplicativity of $w_G$, a gain $g^{\Delta\psi}$ with
\[
 \Delta\psi=2\gamma\,\id_{\{c_{22}\ge 1\}}+\gamma\,(c_{12}+c_{21})\ge 0
 \qquad(\gamma=1/6,\ \delta=g^\gamma).
\]
For example, a word in
$\mathsf S_0$ cannot contract with one in $\mathsf H_0$ at all.
If a word in $\mathsf M_1$ contracts with one in $\mathsf H_m$
and the output has only Band-$0$ legs, at least one Band-$2$ leg
must contract with Band~$1$. This gives a factor $\delta$, even
if that contraction is the spanning line. Appendix~\ref{app:classes}
lists the resulting bounds for every output class and for scalars.

\item \emph{Inverse Liouvillian in $w_G$:} for any pure-creation/annihilation
operator $W_{\rm cr}=W_++W_+^\dagger$ ($W_+$ containing only $a^\dagger$), set
\begin{equation}
 B:=\int_0^\infty e^{-tH_R}W_+ e^{tH_R}\,dt,\qquad
 S:=B^\dagger-B,                                            \label{eq:polish_gen}
\end{equation}
which converges absolutely, is anti-Hermitian, and satisfies
$[H_R,S]=-W_{\rm cr}$. Evolving $a_{x,b}^\dagger$ convolves with the scalar
Gevrey-$2$ multiplier $e^{-tE(k)}\tilde\chi_b(E(k))$ ($\tilde\chi_b\equiv 1$ on
$\operatorname{supp}\phi_b$, supported on $E\ge\delta/2$ for $b=2$,
$E\in[\delta/4,4\delta]$ for $b=1$, $E\le 2\delta$ for $b=0$); decomposing
$\tilde\chi_b$ into dyadic Gevrey-$2$ shells $s=2^j$ bounds its $w_G$-weighted
$\ell^1$ norm by $C\log(2/m)e^{-c_1 t\delta}$ for $b\in\{1,2\}$ and
$C\log(2/m)e^{-c_1 tm}$ for $b=0$. Integrating $t\ge 0$ yields
\[
 \|S\|_{\mathsf S_0}\le C_p\frac{\log^p(2/m)}{m}\|W_{\rm cr}\|_{\mathsf S_0},\qquad
 \|S\|_Z\le C_p\frac{\log^p(2/m)}{\delta}\|W_{\rm cr}\|_Z\quad(Z\in\{\mathsf M_1,\mathsf H_m,\mathsf H_0\}).
\]
\end{enumerate}
\end{proof}

\begin{lemma}[Successive vacuum rotations and CAR localization]\label{lem:vac_rounds}
In each flat twist $\eta$, let $H_R:=H_R^{\rm sc}(\sigma)$ and
$W_{\rm ann}^{(0)},W_{\rm cr}^{(0)},B_\eta^{(0)}$ be as in
Lemma~\ref{lem:sc_hf_bands}. There exist finitely many anti-Hermitian
generators $S^{(1)},\dots,S^{(\nrot)}$ (concretely $\nrot=45$, with
Taylor order $50$) such that $U_{\nrot}:=e^{S^{(1)}}\cdots e^{S^{(\nrot)}}$
satisfies
\[
 U_{\nrot}^* H_{\rm eff}(\sigma)U_{\nrot}
 =E_0^{(\nrot)}(\sigma)\,\id+H_R+W_{\rm ann}^{(\nrot)}+\sum_{x\in\Lambda}w_x^{\rm fin},
\]
where $E_0^{(\nrot)}(\sigma)=E_{\rm wick}^\flat(\sigma)+\sum_{k=1}^{\nrot}\sum_x e_x^{(k)}$,
$\pm W_{\rm ann}^{(\nrot)}\le Cg^{1/3}\ex^{\rm free}(\flatf)$, and the
rooted residual anchors $w_x^{\rm fin}$ in \eqref{eq:wfin_rooted} obey
$\|w_x^{\rm fin}\|\le\tau:=Cg^{97/6}\operatorname{polylog}(2/g)$ with
ball-approximant error $C\tau m^{-2}(1+mr)e^{-c_2(mr)^{1/2}}$ in $B_r(x)$.
Moreover, each elementary evolution $e^{-uS^{(k)}}$ ($u\in[0,1]$,
$1\le k\le\nrot$) obeys the parity-resolved CAR localization bound
\eqref{eq:qp_lr} and subadditivity \eqref{eq:car_subadd}.
\end{lemma}
\begin{proof}
Since $W_{\rm ann}^{(0)},W_{\rm cr}^{(0)}$ have degrees $4\le p\le p_{\max}(M)$
and strength $O_M(g)$, their initial four-class norms satisfy
$(\mathsf S_0,\mathsf M_1,\mathsf H_m,\mathsf H_0)\lesssim(g^{4/3},g^{4/3},g^{5/6},g^{2/3})$
(in particular $\pm W_{\rm ann}^{(0)}\le Cg^{1/3}\ex^{\rm free}$ by
\eqref{eq:hs_form}). Because each subsequent round of the inverse
Liouvillian followed by a commutator gains at least a factor $g^{1/3}$
against the initial mixed words, while the final spectral flow in
\eqref{eq:rooted_flow_cost} loses a fixed nine inverse powers of
$m\asymp g$, a fixed finite number of rounds drives the residual far
below what is needed to close the flow (specifically, an error
$o(g^{16})$ yields a generator norm $O(g^7)$). Concretely, we take
$\nrot=45$ rounds with Taylor remainder order $50$.
For $k=1,\dots,\nrot$, define $S^{(k)}$ from
$W_{\rm cr}^{(k-1)}$ via \eqref{eq:polish_gen}. Using the homological integral
identity
\[
 e^{-S^{(k)}}H_R e^{S^{(k)}}=H_R-\int_0^1 e^{-\theta S^{(k)}}W_{\rm cr}^{(k-1)}e^{\theta S^{(k)}}\,d\theta,
\]
expand both the integrand and $e^{-S^{(k)}}(W_{\rm ann}^{(k-1)}+W_{\rm cr}^{(k-1)})e^{S^{(k)}}$
to Taylor order $50$ in $\mathcal D:=\operatorname{ad}_{-S^{(k)}}=[\,\cdot\,,S^{(k)}]$
while tracking each distinguished root $x$. Retaining orders $0,\dots,49$
(starting from $w_{{\rm ann},x}^{(k-1)}$ at order zero) defines the rooted
finite-degree Taylor operators $W_{\rm ann}^{(k)},W_{\rm cr}^{(k)}$ and rooted
scalars $e_x^{(k)}$, while the $50$th-order integral remainder rooted at $x$ is
\begin{equation}
 r_{x,{\rm exact}}^{(k)}:=\int_0^1 e^{-\theta S^{(k)}}\!\left[
  \frac{(1-\theta)^{49}}{49!}\mathcal D^{50}\bigl(w_{{\rm ann},x}^{(k-1)}+w_{{\rm cr},x}^{(k-1)}\bigr)
  -\frac{(1-\theta)^{50}}{50!}\mathcal D^{50}w_{{\rm cr},x}^{(k-1)}\right]
  e^{\theta S^{(k)}}\,d\theta,                              \label{eq:r50_exact}
\end{equation}
which is carried unitarily without re-expanding into the final residual.

\emph{Induction on rounds and commutators.}
Record the four bounds in the order
$(\mathsf S_0,\mathsf M_1,\mathsf H_m,\mathsf H_0)$ by a vector of
exponents in units of $1/6$: an entry $a$ means
$O(g^{a/6}\operatorname{polylog}(2/g))$. Adding a number to a vector
shifts all four entries. Put
\[
 A=(8,8,5,4),\quad T=(8,8,5,5),\quad
 B_1=(2,7,4,3),\quad B_2=(4,9,6,6).
\]
Both initial interactions have bound $A$. The inverse in
Lemma~\ref{lem:sc_hf_bands}(4) subtracts $(6,1,1,1)$, so the first
generator has bound $B_1$. For input bounds $X,Y$, let $[X,Y]$
denote the componentwise minima of the exponents on the right sides
of Appendix~\ref{app:classes}, with the per-root scalar exponent
after the semicolon. Substitution gives
\[
\begin{array}{c|cc}
 & B_1 & B_2\\ \hline
 A & (10,10,7,7;\,11) & (12,12,9,9;\,14)\\
 T & (10,10,7,7;\,12) & (12,12,9,9;\,14).
\end{array}
\]
Suppose the mixed terms still obey $A$ and, for $k\ge2$, the previous
pure terms obey $T+2(k-1)$. Then $S^{(k)}$ has bound $B_2+2(k-2)$
for $k\ge2$. In every round $k\ge1$ the first row of the table gives
$T+2k$ for the nonconstant part of the first commutator. The second
row gives $T+2k l$ after $l\ge1$ commutators, since scalars drop out
of subsequent brackets. The zeroth-order pure terms cancel, so the
new pure terms and the mixed increment obey $T+2k$, preserving $A$
for the sum of mixed terms. In particular,
\[
 W_{\rm cr}^{(k)}\lesssim g^{(k-1)/3}
       (g^{5/3},g^{5/3},g^{7/6},g^{7/6}),\qquad 1\le k\le {\nrot} .
\]
The per-root operator norm gains two further units from $\delta^2$,
giving exponent $(7+2k)/6$ for the pure terms and $(7+100k)/6$
for the nonconstant part of the order-$50$ remainder. The scalar
exponents in the table give at least $(11+2k(l-1))/6$ at depth $l$,
and at least $(10+2k)/6$ for $k\ge2$. Thus the residual pure term
at $k=45$ and all integral remainders have exponents at least
$97/6$ and $107/6$, respectively. The sharper first-round scalar
estimate used near vortices is proved separately in
Lemma~\ref{lem:stage_ab}. For the mixed increments \eqref{eq:hs_form} gives
$\pm\Delta W_{\rm ann}^{(k)}\le Cg^{2/3}\operatorname{polylog}(2/g)\,\ex^{\rm free}$.

Set $U_j:=e^{S^{(1)}}\cdots e^{S^{(j)}}$
($U_0:=\id$) and $U_{k..{\nrot}}:=e^{S^{(k)}}\cdots e^{S^{({\nrot})}}$ with
$U_{{\nrot}+1..{\nrot}}:=\id$ (so $U_{\nrot}=U_k U_{k+1..{\nrot}}$). The rooted final residual anchors
\begin{equation}
 w_x^{\rm fin}:=w_{{\rm cr},x}^{({\nrot})}
  +\sum_{k=1}^{\nrot} U_{k+1..{\nrot}}^*\,r_{x,{\rm exact}}^{(k)}\,U_{k+1..{\nrot}}
  +U_{\nrot}^* b_{x,\eta}^{(0)}U_{\nrot}                                 \label{eq:wfin_rooted}
\end{equation}
combine $w_{{\rm cr},x}^{(45)}$ (norm $\le Cg^{97/6}\operatorname{polylog}(2/g)$),
each $r_{x,{\rm exact}}^{(k)}$ (norm $\le Cg^{107/6}\operatorname{polylog}(2/g)$),
and $b_{x,\eta}^{(0)}$ (norm $\le Cge^{-cmL}$), yielding
$\|w_x^{\rm fin}\|\le\tau:=C g^{97/6}\operatorname{polylog}(2/g)$ with
$U_{\nrot}^*H_{\rm eff}(\sigma)U_{\nrot}=E_0^{({\nrot})}(\sigma)+H_R+W_{\rm ann}^{({\nrot})}+\sum_x w_x^{\rm fin}$.

To localize $e^{-uS^{(k)}}O_Y e^{uS^{(k)}}$ ($u\in[0,1]$) for any operator
$O_Y$ of definite parity $\pi(O_Y)\in\{0,1\}$ supported on a box $Y$, use the
graded bracket $[A,O_Y]_\pm:=AO_Y-(-1)^{\pi(O_Y)}O_Y A$ for odd $A$ and define
\[
 C_Y(v,b,u):=\max\Bigl(\big\|[\tau_{-u}^{S^{(k)}}(a_{v,b}),O_Y]_\pm\big\|,\,
  \big\|[\tau_{-u}^{S^{(k)}}(a_{v,b}^\dagger),O_Y]_\pm\big\|\Bigr)
 \qquad(b\in\{0,1,2\}).
\]
At $u=0$, since $[c_w,O_Y]_\pm=0$ for all $w\notin Y$ in both parities, the
rescaled vector $\widetilde C_Y(v,b,u):=\delta^{-\id_{b\in\{0,1\}}}C_Y(v,b,u)$
satisfies $\widetilde C_Y(v,b,0)\le C\|O_Y\|\sum_{y\in Y}w_G(|v-y|)^{-1}$ by
\eqref{eq:gevrey_cov}. Differentiating in $u$ and applying the graded Leibniz
rule to the odd operator $[S^{(k)},a_{v,b}]$ gives
$\widetilde C_Y(u)\le\widetilde C_Y(0)+\int_0^u\widetilde M\widetilde C_Y(u')\,du'$.
Using $\delta^{2-i-j}\le 1$ ($i,j\in\{0,1\}$) across the seven allowed
contractions, its $w_G(|v-w|)$-weighted transfer matrix obeys
\begin{align*}
 \|\widetilde M_G\|_{\ell^\infty\to\ell^\infty}
 &\le C_p\log(2/m)\bigl(\|S^{(k)}\|_{\mathsf S_0}+\|S^{(k)}\|_{\mathsf M_1}
  +\|S^{(k)}\|_{\mathsf H_m}+\|S^{(k)}\|_{\mathsf H_0}\bigr)\\
 &\le C'g^{1/3}\operatorname{polylog}(2/g)\ll 1.
\end{align*}
By submultiplicativity of $w_G$, iterating the transfer bound preserves the initial
profile up to a factor $2$, giving for every exterior site $z\notin B_R(Y)$ and
$\alpha\in\{A,B\}$,
\[
 \big\|[e^{-uS^{(k)}}O_Y e^{uS^{(k)}},c_{z,\alpha}]_\pm\big\|
 =\big\|[O_Y,e^{uS^{(k)}}c_{z,\alpha}e^{-uS^{(k)}}]_\pm\big\|
 \le C\|O_Y\|\sum_{y\in Y}w_G(|z-y|)^{-1}.
\]
Applying the graded CAR conditional expectation onto $B_R(Y)$ (factoring over
single-generator averages
$\mathcal E_{z,\alpha}(A):=\frac12(A+(-1)^{\pi(A)}c_{z,\alpha}Ac_{z,\alpha})$,
which satisfy $\|A-\mathcal E_{z,\alpha}(A)\|=\frac12\|[A,c_{z,\alpha}]_\pm\|$
and commute with $[c_{z',\alpha'},\cdot]_\pm$ for $(z',\alpha')\ne(z,\alpha)$)
and summing $w_G(|z-y|)^{-1}$ over $z\notin B_R(Y)$ for each $y\in Y$ yields
the parity-resolved box-truncation bound
\begin{equation}
 \inf_{\operatorname{supp}\widetilde O\subset B_R(Y)}
  \big\|e^{-uS^{(k)}}O_Y e^{uS^{(k)}}-\widetilde O\big\|
 \le C m^{-2}|Y|(1+mR)\,e^{-\frac12 c_0(mR)^{1/2}}\|O_Y\|,   \label{eq:qp_lr}
\end{equation}
as well as the subadditivity bound for any finite set $W\subset\Lambda$ and
definite-parity $O_W$ on $W$:
\begin{equation}
 \big\|[O_W,A]_\pm\big\|=\big\|[O_W,A-\mathbb E_{W^c}(A)]_\pm\big\|
 \le\|O_W\|\sum_{w\in W,\,\alpha\in\{A,B\}}\big\|[c_{w,\alpha},A]_\pm\big\|.
 \label{eq:car_subadd}
\end{equation}
With $U_{\nrot}:=e^{S^{(1)}}\cdots e^{S^{({\nrot})}}$, we obtain
$U_{\nrot}^* H_{\rm eff}(\sigma)U_{\nrot}=E_0^{({\nrot})}(\sigma)+H_R+W_{\rm ann}^{({\nrot})}+W_{\rm cr}^{\rm fin}$,
where $\pm W_{\rm ann}^{({\nrot})}\le Cg^{1/3}\ex^{\rm free}(\flatf)$ and
$W_{\rm cr}^{\rm fin}=\sum_x w_x^{\rm fin}$ obeys $\|w_x^{\rm fin}\|\le\tau$
with ball-approximant error $C\tau m^{-2}(1+mr)e^{-c_2(mr)^{1/2}}$ in $B_r(x)$.
\end{proof}

\begin{lemma}[Moving-cone propagation and sector-wise spectral flow]\label{lem:moving_cone}
With $U_{\nrot}$ and $W_{\rm cr}^{\rm fin}=\sum_x w_x^{\rm fin}$ from
Lemma~\ref{lem:vac_rounds}, define the unconjugated interpolating path
$\widetilde H(s):=H_{\rm eff}(\sigma)-(1-s)\sum_x\widetilde w_x^{\rm fin}$
($s\in[0,1]$, $\widetilde w_x^{\rm fin}:=U_{\nrot}w_x^{\rm fin}U_{\nrot}^*$).
Then $\tau_u^{\widetilde H(s)}$ satisfies the moving-cone propagation
bound \eqref{eq:mc_lr}, the sector-wise quasi-adiabatic spectral flow
$\widetilde T_{\rm cr}^\eta(s)$ closes on all of $[0,1]$ in every twist
$\eta$ with generator norm \eqref{eq:rooted_flow_cost} and
Lieb--Robinson bound \eqref{eq:tcr_lr}, and the composed unitary
$\mathcal U_{\rm flat}^\eta(\sigma):=\widetilde T_{\rm cr}^\eta(1)U_{\nrot}^\eta
=U_{\nrot}^\eta T_{\rm cr}^\eta(1)$ satisfies \eqref{eq:uflat_loc},
\eqref{eq:flat_dom}, and the ground-energy identity \eqref{eq:e1_scalar}.
\end{lemma}
\begin{proof}
Although the rotations $U_{\nrot}$ have reduced the vacuum-coupling
residual to $\tau$, they have also spread it over many sites; we
therefore estimate real-time propagation in the unconjugated frame,
where the finite-range part $H_{\rm eff}(\sigma)$ has a velocity
independent of the mass:
\[
 \widetilde H(s):=U_{\nrot}\bigl(E_0^{({\nrot})}(\sigma)+H_R+W_{\rm ann}^{({\nrot})}+sW_{\rm cr}^{\rm fin}\bigr)U_{\nrot}^*
 =H_{\rm eff}(\sigma)+\widetilde B_s,\qquad
 \widetilde B_s:=-(1-s)\sum_x\widetilde w_x^{\rm fin},
\]
where by \eqref{eq:wfin_rooted} and $U_{\nrot}=U_k U_{k+1..{\nrot}}$ each unconjugated
rooted anchor is
\begin{equation}
 \widetilde w_x^{\rm fin}:=U_{\nrot} w_x^{\rm fin}U_{\nrot}^*
 =U_{\nrot} w_{{\rm cr},x}^{({\nrot})}U_{\nrot}^*
  +\sum_{k=1}^{\nrot} U_k r_{x,{\rm exact}}^{(k)}U_k^*
  +b_{x,\eta}^{(0)}.                                         \label{eq:wtilde_rooted}
\end{equation}
At $s=0$, $\widetilde H(0)$ has ground-state projection
$U_{\nrot} P_0^{\rm free}U_{\nrot}^*$ and gap $\ge\frac34 m$; at $s=1$,
$\widetilde H(1)=H_{\rm eff}(\sigma)$. By \eqref{eq:qp_lr} applied to each term
of \eqref{eq:wtilde_rooted}, $\|\widetilde w_x^{\rm fin}\|\le\tau$ with
ball-approximant tail $C\tau m^{-2}(1+mr)^3 e^{-c'_2(mr)^{1/2}}$, so
ball-lumping $\widetilde B_s$ in the reproducing weight
$F(d):=(1+d)^{-3}e^{-c_1(md)^{1/2}}$ ($\sqrt2 c_1<c'_2$, $C_{\rm rep}=O(1)$)
gives $\|\widetilde B_s\|_F\le C\tau m^{-8}\le Cg^8\operatorname{polylog}(2/g)$.

\emph{Moving-cone propagation.} We first prove an all-time propagation bound
for $\widetilde H(s)=H_{\rm eff}(\sigma)+\widetilde B_s$ directly from the
fixed-rate ballistic bound of $H_{\rm eff}(\sigma)$. Since $H_{\rm eff}(\sigma)$
has finite range $\le r'_M$, its evolution $\alpha_v:=\tau_v^{H_{\rm eff}}$
obeys a fixed-rate ($\mu_0=1$) fermionic Lieb--Robinson bound
\cite{fermlr,nsyloc} with velocity $v_0=O_M(J)$ independent of $m,g,L$:
$\|[\alpha_v(c_{x,\alpha}),O_Y]_\pm\|\le C_0\|O_Y\|\sum_{y\in Y}e^{-\mu_0(|x-y|-v_0|v|)_+}$.
Fix any definite-parity $O_Y$ ($\|O_Y\|=1$) supported on $Y$, and set
$f_Y(x,u):=\max_\alpha\|[\tau_u^{\widetilde H(s)}(c_{x,\alpha}),O_Y]_\pm\|$.
Differentiating $v\mapsto\tau_{u-v}^{\widetilde H(s)}(\alpha_v(c_{x,\alpha}))$
on $0\le v\le u$ (the case $u<0$ is identical) gives
\[
 \tau_u^{\widetilde H(s)}(c_{x,\alpha})
 =\alpha_u(c_{x,\alpha})
  +i\int_0^u\tau_{u-v}^{\widetilde H(s)}\!\Big([\widetilde B_s,\alpha_v(c_{x,\alpha})]\Big)\,dv.
\]
Setting $r_0(v):=\lceil 2v_0 v\rceil$, decompose $\alpha_v(c_{x,\alpha})$
by telescoping graded CAR expectations
$A_0(v):=\mathbb E_{B_{r_0(v)}(x)}(\alpha_v(c_{x,\alpha}))$ ($\|A_0\|\le 1$)
and, for $n\ge 1$,
\[
 A_n(v):=\mathbb E_{B_{r_0(v)+n}(x)}\bigl(\alpha_v(c_{x,\alpha})\bigr)
  -\mathbb E_{B_{r_0(v)+n-1}(x)}\bigl(\alpha_v(c_{x,\alpha})\bigr),
\]
which is supported in $B_{r_0(v)+n}(x)$ with
$\|A_n(v)\|\le C(r_0(v)+n)^2 e^{-\mu_0(v_0 v+n)}$. For each ball-lumped term
$\Phi_Z$ of $\widetilde B_s$, the commutator $[\Phi_Z,A_n(v)]$ vanishes unless
$Z$ meets $B_{r_0(v)+n}(x)$, in which case it is supported on
$Z\cup B_{r_0(v)+n}(x)$ with norm $\le 2\|\Phi_Z\|\|A_n(v)\|$. Applying
\eqref{eq:car_subadd} yields
\begin{align*}
 f_Y(x,u)&\le C_0\sum_{y\in Y}e^{-\mu_0(|x-y|-v_0 u)_+}\\
  &\quad+4\int_0^u\sum_{n=0}^\infty\|A_n(v)\|\sum_{Z\cap B_{r_0+n}(x)\ne\emptyset}\|\Phi_Z\|
   \sum_{w\in Z\cup B_{r_0+n}(x)}f_Y(w,u-v)\,dv.
\end{align*}
For every $z_0,y\in\Lambda$ and $\rho\ge 0$, splitting the sum over
$w\in\Lambda$ into $|w-y|\le\rho$ (area $O((1+\rho)^2)$) and $|w-y|>\rho$
(using subadditivity of $(m\cdot)^{1/2}$ with zero rate loss and
$\sum_{|w-y|>\rho}(1+|w-y|-\rho)^{-3}\le C(1+\rho)$) gives the moving-cone
convolution bound
\[
 \sum_{w\in\Lambda}F(|z_0-w|)\,F\bigl((|w-y|-\rho)_+\bigr)
 \le C(1+\rho)^2\,F\bigl((|z_0-y|-\rho)_+\bigr).
\]
Set $\Lambda(u):=\sup_{0\le t\le u}\sup_x f_Y(x,t)/\sum_{y\in Y}F((|x-y|-2v_0 t)_+)$.
For $w\in B_{r_0(v)+n}(x)$ (or $z_0\in Z\cap B_{r_0(v)+n}(x)$), since
$r_0(v)\le 2v_0 v+1$, subtracting $2v_0 u=2v_0(u-v)+2v_0 v$ from
$|x-y|\le|w-y|+2v_0 v+n+1$ gives
$(|x-y|-2v_0 u)_+\le(|w-y|-2v_0(u-v))_+ +n+1$.
Summing over $w\in B_{r_0+n}(x)$ and $z_0\in B_{r_0+n}(x)$ (applying the
moving-cone convolution at $\rho=2v_0(u-v)$ for $w\in Z$) and over $n\ge 0$
against $\|A_n(v)\|$ (since $c_1\sqrt{mn}\ll\mu_0 n$) yields
$\Lambda(u)\le C'_0+C_1(1+v_0 u)^4\|\widetilde B_s\|_F\int_0^u\Lambda(u-v)\,dv$.
By Gronwall's inequality on $[0,U]$, for all $u\in\RR$ and all $x,Y$,
\begin{equation}
 \big\|[\tau_u^{\widetilde H(s)}(c_{x,\alpha}),O_Y]_\pm\big\|
 \le C'_0\|O_Y\|\exp\!\Bigl(C'_1\|\widetilde B_s\|_F\bigl(|u|+|u|^5\bigr)\Bigr)
  \sum_{y\in Y}F\bigl((|x-y|-2v_0|u|)_+\bigr).              \label{eq:mc_lr}
\end{equation}

\emph{Sector-wise spectral flow.} Because $\widetilde H(s)$ is diagonal in the
four twists $\eta\in\{\pm 1\}^2$, we run the spectral-flow bootstrap separately
in each unprojected rank-one Fock sector $\eta$. Let
$\widetilde T_{\rm cr}^\eta(s)$ be the quasi-adiabatic spectral flow of
$\widetilde H^\eta(s)$ on the maximal interval $[0,s_*]\subset[0,1]$ where the
unprojected sector gap stays $\ge m/8$, with generator
$\widetilde k_s^{{\rm cr},\eta}=\sum_x\widetilde k_{s,x}^{{\rm cr},\eta}$
defined by
\[
 \widetilde k_{s,x}^{{\rm cr},\eta}
 :=-\int_\RR w(u)\int_0^u\tau_z^{\widetilde H^\eta(s)}(\widetilde w_x^{{\rm fin},\eta})\,dz\,du,
\]
with the untruncated Gevrey-$3/2$ filter $\widehat w$ supported in
$(-m/16,m/16)$, which obeys $|w(u)|\le Cme^{-c(m|u|)^{2/3}}$ and
$\int_{|u|>T}|u w(u)|\,du\le Cm^{-1}e^{-c(mT)^{2/3}}$ \cite{nsyloc}. For any
separation $R\ge 1$, split the $u$-integral at
\[
 T(R):=\min\!\left(\frac{R}{4v_0},\;
  \Bigl(\frac{c_1(mR)^{1/2}}{8C'_1\|\widetilde B_s\|_F}\Bigr)^{\!1/5}\right)
\]
(interpreting the second argument as $+\infty$ at $s=1$).
On $|u|\le T(R)$, \eqref{eq:mc_lr} has exponent
$\le\frac14 c_1\sqrt{mR}-c_1\sqrt{mR/2}\le-\frac13 c_1\sqrt{mR}$; on
$|u|>T(R)$, using $m^5/\|\widetilde B_s\|_F\ge cg^{-3}/\operatorname{polylog}(2/g)\ge c'g^{-5/2}$
gives $mT(R)\ge\min(c mR,c''g^{-1/2}(mR)^{1/10})$, so the filter tail is at
most $Ce^{-c(mT(R))^{2/3}}\le Ce^{-\psi'(R)}$ with the concave subadditive
profile $\psi'(r):=\min(c_3(mr)^{1/2},c_5 g^{-1/3}(mr)^{1/15})$. Truncating
$\widetilde w_x^{\rm fin}$ to $B_{R/2}(x)$, applying \eqref{eq:mc_lr} and
\eqref{eq:car_subadd} on $|z|\le|u|\le T(R/2)$, and integrating against
$|u w(u)|$ yields, for every $x$ and every $R\ge 1$,
\[
 \|\widetilde k_{s,x}^{\rm cr}\|\le C\frac{\tau}{m},\qquad
 \inf_{\operatorname{supp}\widetilde O\subset B_R(x)}
  \|\widetilde k_{s,x}^{\rm cr}-\widetilde O\|
 \le C\frac{\tau}{m}\,m^{-2}(1+mR)^3 e^{-\psi'(R/2)}.
\]

\emph{Returning to the rotated frame.}
Near a vortex we will have to truncate each generator term at a
different radius. We therefore estimate the individual anchors
$k_{s,x}^{\rm cr}:=U_{\nrot}^*\widetilde k_{s,x}^{\rm cr}U_{\nrot}$ before
summing them. Write $\mathbb E_{x,R}$ for the graded conditional
expectation onto $B_R(x)$. Suppose $A_x$ has norm at most $a_x$ and
\[
 \|A_x-\mathbb E_{x,R}A_x\|
 \le C a_x m^{-2}(1+mR)^3 e^{-c\psi'(R)} .
\]
First truncate at radius $r=\lfloor R/({\nrot}+1)\rfloor$. After each
of the ${\nrot}$ rotations truncate again, increasing the radius by $r$.
Each intermediate approximant has norm at most $a_x$ by contractivity.
The errors add, and \eqref{eq:qp_lr} costs at most
$C_{\nrot} a_x m^{-2}R^2(1+mR)e^{-c_0\sqrt{mr}/2}$ per step. Taking the
better of the sum and the trivial norm bound gives
\begin{align}
 \|U_{\nrot}^* A_x U_{\nrot}-\mathbb E_{x,R}(U_{\nrot}^* A_x U_{\nrot})\|
 &\le C_{\nrot} a_x\min\{1,m^{-4}(1+mR)^3e^{-c_{\nrot}\psi'(R)}\}\notag\\
 &\le C_{\nrot} a_x m^{-2}(1+mR)^3e^{-c_{\nrot}\psi'(R)/2}.
 \label{eq:rotated_anchor}
\end{align}
Here $\psi'(R/(2{\nrot}+2))\ge(2{\nrot}+2)^{-1/2}\psi'(R)$, small radii use
the trivial bound, and the last step uses $\min(1,v)\le\sqrt v$.

Apply \eqref{eq:rotated_anchor} with $A_x=\widetilde k_{s,x}^{\rm cr}$
and $a_x=C\tau/m$. Both frames now have the same anchor bound with
decay $e^{-\varphi(R)}$ for a fixed small multiple $\varphi$ of $\psi'$.
The bound persists for $\mathbb E_{x,r_x} k_{s,x}^{\rm cr}$ at arbitrary
radii $r_x$: the expectations on concentric balls are nested, and
site-sign changes are isometries on each ball. This also allows us to
omit any subset of anchors.

Use the reproducing weight
$\widetilde F(d)=(1+d)^{-3}e^{-\varphi(d/2)/2}$; subadditivity of
$\varphi$ gives a volume- and mass-independent convolution constant.
In the telescope of concentric expectations, a ball of integer radius
$R$ can contain two fixed sites only at distance $d\le 2R$, and there
are $O((1+R)^2)$ possible centers. Thus for any of these generators $k$,
\begin{equation}
 \|k\|_{\widetilde F}
 \le C_{\nrot}\frac{\tau}{m}m^{-2}
  \sum_{R\ge0}(1+R)^5(1+mR)^3 e^{-\varphi(R)/2}
 \le C_{\nrot}\tau m^{-9}\le C'g^7 .
 \label{eq:rooted_flow_cost}
\end{equation}
Indeed the sum is $O(m^{-6})$, since $\varphi(R)\ge c(mR)^{1/15}$
for $mR\ge1$, and $\tau m^{-9}=O(g^{43/6}\operatorname{polylog}(2/g))$.
The finite-time fermionic Lieb--Robinson bound \cite{fermlr,nsyloc}
therefore gives, for each corresponding flow $T$ on $[0,s_*]$ and
any disjoint finite sets
$X\cap Z=\emptyset$,
\begin{equation}
 \big\|[T(s)^*O_X T(s),O_Z]_\pm\big\|
 \le Cg^7\|O_X\|\|O_Z\|\sum_{x\in X,\,z\in Z}\widetilde F(|x-z|),
 \label{eq:tcr_lr}
\end{equation}
whose sum over $z\notin B_R(X)$ per site $x\in X$ is at most
$C(1+R)^{-1}e^{-\varphi(R/2)/2}$ in two dimensions.

By the frequency support of the filter, each transported anchor
\[
 \widetilde X_{x,\eta}^{\rm cr}(s)
 :=\int_0^s\widetilde T_{\rm cr}^\eta(u)^*
 \mathcal W_u(\widetilde w_x^{{\rm fin},\eta})\widetilde T_{\rm cr}^\eta(u)\,du
\]
preserves the line spanned by $U_{\nrot}^\eta\Omega_{R,\eta}$. Denote its
eigenvalue there by $\epsilon_{x,\eta}^{\rm cr}(s)$, of magnitude
at most $C\tau$. Subtracting this scalar and undoing the rotation gives
\[
 Z_{x,\eta}^{\rm cr}(s):=(U_{\nrot}^\eta)^*
  \big(\widetilde X_{x,\eta}^{\rm cr}(s)-\epsilon_{x,\eta}^{\rm cr}(s)\id\big)U_{\nrot}^\eta,
 \qquad Z_{x,\eta}^{\rm cr}(s)\Omega_{R,\eta}=0,\qquad
 \|Z_{x,\eta}^{\rm cr}(s)\|\le C\tau .
\]
The same time split as for
$\widetilde k_{s,x}^{\rm cr}$ gives the anchor bound for
$\mathcal W_u(\widetilde w_x^{\rm fin})$ with $a_x=C\tau$,
since there is no inner time integral. Truncate at $R/2$ before
transport by $\widetilde T_{\rm cr}$. By \eqref{eq:tcr_lr} the extra
error at radius $R$ is at most
$C\tau g^7(1+R)e^{-\varphi(R/4)/2}$. Applying
\eqref{eq:rotated_anchor} to the centered integral gives a tail
$C\tau m^{-2}(1+mR)^3 e^{-c\psi'(R)}$ for $Z_{x,\eta}^{\rm cr}(s)$.
In what follows we decrease the constants in $\psi'$ to absorb these
fixed rate losses and the fixed collar ratios.
Repeating Lemma~\ref{lem:form} in the single
unprojected sector $\eta$ with \eqref{eq:double_trunc} and Gevrey-$2$ cutoff
$q$ yields
\[
 \pm\sum_x Z_{x,\eta}^{\rm cr}(s)\le C\frac{\tau}{m^7}\,\ex^{\rm free}(\flatf,\eta)
 +C\tau m^{-2}N^2 e^{-\frac14\psi'(L/8)}\,\id,
\]
with $\tau/m^7=O(g^9\operatorname{polylog}(2/g))\ll 1$ and
$e^{-\frac14\psi'(L/8)}\ll m^{100}$ for $L\ge C_0' g^{-1}\log^3(2/g)$. Thus
$s_*=1$ in every twist $\eta$, and taking expectation in $\Omega_{R,\eta}$ of
$\mathcal U_{\rm flat}^\eta(\sigma)^* H_{\rm eff}^\eta(\sigma)\mathcal U_{\rm flat}^\eta(\sigma)
=E_0^{({\nrot})}(\sigma)\id+H_R^{\rm sc,\eta}(\sigma)+W_{\rm ann}^{({\nrot}),\eta}
+\sum_x(\epsilon_{x,\eta}^{\rm cr}(1)\id+Z_{x,\eta}^{\rm cr}(1))$
(with $E_0^{({\nrot})}(\sigma)=E_{\rm wick}^\flat(\sigma)+\sum_{k=1}^{\nrot}\sum_x e_x^{(k)}$)
gives the exact flat ground-energy accounting
\begin{equation}
 E_1(\sigma)=E_0\bigl(H_R^{\rm sc,\flatf}(\sigma)\bigr)+E_{\rm wick}^\flat(\sigma)
  +\sum_{k=1}^{\nrot}\sum_{x\in\Lambda}e_x^{(k)}
  +\sum_{x\in\Lambda}\epsilon_{x,\flatf}^{\rm cr}(1)
  +O(N e^{-c_2 mL}),                                        \label{eq:e1_scalar}
\end{equation}
using the twist ground-energy splitting
$|E_{\Omega_\eta}(H_{\rm eff}(\sigma))-E_{\Omega_{\eta'}}(H_{\rm eff}(\sigma))|\le CNe^{-c_2 mL}$
from Theorem~\ref{thm:rg_gap}(i). Combining the four
rank-one sector bounds at $s=1$ with this twist splitting yields
\eqref{eq:flat_dom}. With $T_{\rm cr}(s)=U_{\nrot}^*\widetilde T_{\rm cr}(s)U_{\nrot}$
generated by $\sum_x k_{s,x}^{\rm cr}$, the unitary is
$\mathcal U_{\rm flat}(\sigma)=\widetilde T_{\rm cr}(1)U_{\nrot}=U_{\nrot} T_{\rm cr}(1)$.
Splitting the available radius $r$ among these ${\nrot}+1$ evolutions and
adding the truncation errors from \eqref{eq:qp_lr} and \eqref{eq:tcr_lr}
gives \eqref{eq:uflat_loc}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vac_polish}]
Lemmas~\ref{lem:sc_hf_bands}--\ref{lem:moving_cone} construct
$H_R^{\rm sc}(\sigma)$ and $\mathcal U_{\rm flat}(\sigma)$ and establish
\eqref{eq:uflat_loc}--\eqref{eq:flat_dom}. It remains to construct a
single twist-independent local approximant across all four twists and to
connect $H_R^{\rm sc}(\sigma)$ back to Kitaev's uncorrected chiral model.

\emph{One local approximant for all four twists.} For any spin observable $O$ in
$Y=B_{\kappa L}(x_0)$ ($b\kappa\le 1/8$), place both Wilson seams outside
$B_{5L/12}(x_0)$ and lift $P_{\rm flat}OP_{\rm flat}$ to the single
twist-independent even operator $M_O$ in $B_{b\kappa L}(x_0)$
(Lemma~\ref{lem:clean}). Fix the reference twist $\eta_0:=(-1,-1)$ on the same
torus $\Lambda$ and compare each twist $\eta\in\{\pm 1\}^2$ directly against
$\eta_0$ (both full-torus dynamics obey \eqref{eq:qp_lr}, \eqref{eq:mc_lr}, and
\eqref{eq:tcr_lr} with identical uniform constants).
Inductively for $k=1,\dots,{\nrot}$, every rooted polynomial kernel
$S^{(k),\eta}$, $W_{\rm ann}^{(k),\eta}$, $W_{\rm cr}^{(k),\eta}$, and the
$50$th-order commutator polynomials inside \eqref{eq:r50_exact} agree with
their $\eta_0$ counterparts within $CL^2 e^{-c_k\sqrt{mL}}$ on $B_{L/3}(x_0)$,
because roots in $B_{L/3}(x_0)$ have a buffer of width $L/12$ to the
seams and every nonmatching image traverses a path of length $\ge cL$.
Comparing each torus
exponential $e^{\pm\theta S^{(k),\eta}}$ against $e^{\pm\theta S^{(k),\eta_0}}$
by Duhamel across ${\nrot}$ nested boxes shrinking from $B_{L/3}(x_0)$ to
$B_{7L/24}(x_0)$ via \eqref{eq:qp_lr} (bounding interior anchors in
$B_{L/3}(x_0)$ directly and exterior anchors outside $B_{L/3}(x_0)$ by their
Gevrey-$2$ tails) compares \eqref{eq:wtilde_rooted} term by term across all
$U_k r_{x,{\rm exact}}^{(k)}U_k^*$ and $b_{x,\eta}^{(0)}$, giving
$\|\widetilde w_x^{{\rm fin},\eta}-\widetilde w_x^{{\rm fin},\eta_0}\|\le CL^2 e^{-c'\sqrt{mL}}$
for every $x\in B_{7L/24}(x_0)$. Comparing $\tau_z^{\widetilde H^\eta(s)}$ and
$\tau_z^{\widetilde H^{\eta_0}(s)}$ on $|z|\le|u|\le T(L/96)$ by Duhamel
(summing exterior terms outside $B_{7L/24}(x_0)$ shell by shell via
\eqref{eq:mc_lr}) gives
$\|\widetilde k_{s,x}^{{\rm cr},\eta}-\widetilde k_{s,x}^{{\rm cr},\eta_0}\|
\le Ce^{-\frac14\psi'(L/96)}$ for all $x\in B_{13L/48}(x_0)$. A second
bounded-$s$ Duhamel comparison on $s\in[0,1]$ between $\widetilde T_{\rm cr}^\eta(1)$
and $\widetilde T_{\rm cr}^{\eta_0}(1)$ (summing exterior generator terms
outside $B_{13L/48}(x_0)$ shell by shell via \eqref{eq:tcr_lr}), combined with
the $U_{\nrot}^\eta$-vs-$U_{\nrot}^{\eta_0}$ comparison on $B_{L/4}(x_0)$, yields
\[
 \big\|(\mathcal U_{\rm flat}^\eta(\sigma))^* M_O\mathcal U_{\rm flat}^\eta(\sigma)
  -(\mathcal U_{\rm flat}^{\eta_0}(\sigma))^* M_O\mathcal U_{\rm flat}^{\eta_0}(\sigma)\big\|
 \le C\|O\|\,e^{-\psi_g(L)}
\]
upon choosing smaller universal constants $c',c''>0$ in
$\psi_g(r)=\min(c'(mr)^{1/2},c'' g^{-1/3}(mr)^{1/15})$ to absorb all box
shrinkages ($L/96$) and polynomial prefactors. Define the twist-independent
operator
\[
 \widetilde M_O:=\mathbb E_{B_{L/4}(x_0)}\!\Bigl(
  (\mathcal U_{\rm flat}^{\eta_0}(\sigma))^* M_O\mathcal U_{\rm flat}^{\eta_0}(\sigma)\Bigr),
\]
which is supported in $B_{L/4}(x_0)$ and approximates
$(\mathcal U_{\rm flat}^\eta(\sigma))^* M_O\mathcal U_{\rm flat}^\eta(\sigma)$
within $C\|O\|e^{-\psi_g(L)}$ across all four twists by \eqref{eq:uflat_loc}.
Applying local indistinguishability of $P_0^{\rm free}(H_R^{\rm sc}(\sigma))$ to
$\widetilde M_O$ proves macroscopic torus local indistinguishability.
Moving the seams back to any prescribed positions outside $B_{L/3}(x_0)$
is a site-sign change that can be chosen trivial on $B_{L/4}(x_0)$.
It fixes both $M_O$ and the common approximant.

To start at the uncorrected chiral model, first interpolate the
quadratic symbols linearly from $h_R^{(0)}$ to $h_R^{\rm sc}(\sigma)$.
Their difference is $o(m_0)$, so Weyl's inequality keeps the gap
above $m_0/2$. The spectral flow of this finite-range path in each
Fock space preserves parity and is quasi-local uniformly in volume at
fixed couplings. Composing it with the rotation just constructed gives
the connection in Theorem~\ref{thm:rg_gap}(ii).
\end{proof}

\subsection{Extending the rotation to vortical sectors}
Discarding the bare $O(g)$ interaction across an $O(1/m)$ disk around each
vortex would incur an $O(g/m^2)\asymp g^{-1}$ error per defect, large enough
to compete with $J_W$. Because the self-consistent reference $H_R^{\rm sc}$
absorbs every quadratic piece of $W_{\rm cr}^{(0)}$, however, the first
generator $S^{(1)}$ consists solely of four-body and higher words, whose
extra legs integrate out cleanly in imaginary time. This lets us extend the
vacuum rotation around each vortex in two concentric zones:
\begin{itemize}
\item \emph{Stage~A (inner core $R_0\sim g^{-1/6}\log^2(2/g)$):} excising
the bare interaction inside $d_x<R_0$ costs only
$O(g R_0^2)=O(g^{2/3}\operatorname{polylog}(2/g))$ per vortex, while the
first rotation $e^{S^{(1),{\rm clean}}}$ removes the leading pure-creation
terms across the transition ring $R_0\le d_x<M_1=10R_m$ at a commutator
cost of $O(\log^8(2/g))$ per vortex.
\item \emph{Stage~B (nested collars $M_k=(6+4k)R_m$, $R_m\sim m^{-1}\log^3(2/g)$):}
once Stage~A reduces the remaining pure terms to $O(g^{7/6})$, each
subsequent round $k=2,\dots,\nrot$ steps outward by a clean buffer $4R_m$,
paying $O(g^{11/6}\operatorname{polylog}(2/g))$ per interface anchor over an
$O(m^{-2}\log^6(2/g))$ ring---a total debit
$O(g^{-1/6}\operatorname{polylog}(2/g))\ll J_W$ per vortex.
\end{itemize}

\begin{proposition}[Global interacting energy and excitation dominance on $H_0(\sigma)$]\label{prop:int_dom}
Under the hypotheses of Proposition~\ref{prop:ls_block} and
Theorem~\ref{thm:full_zeeman}, consider the finite-range family
$H_0(\sigma):=J_W D+H_R^{\rm spin}+\sigma(W_{\rm int}^{\rm clean}+\Delta H_{\rm vort})$
for $\sigma\in[0,1]$ (with common scalar $E_{\rm sc}$ removed and lowest
flat-sector eigenvalue $E_1(\sigma)$), and let $H_R^{{\rm sc}}(u;\sigma)$ be
the common local path lift of the finite-range self-consistent reference of
Lemma~\ref{lem:sc_hf_bands}. Set $R_m:=C_m m^{-1}\log^3(2/g)$ and
$M_{\rm fin}:=(10+4{\nrot})R_m=190R_m$ (${\nrot}=45$). For every $\sigma\in[0,1]$ and every
static sector $\lambda=(w,\eta)$, there is a flux-conserving unitary
$\mathcal U_{\rm spin}(\lambda;\sigma)$ on $\mathcal F$ (agreeing with
$\mathcal U_{\rm flat}(\sigma)$ on $P_{\rm flat}$, with generator
anchors rooted in $B_{d_x/4}(x)$ agreeing in the local clean gauge
with their flat counterparts up to $Ce^{-\psi_g(d_x)}$ when
$d_x\ge 2M_{\rm fin}$) such that for every
$\xi=\bigoplus_\lambda\xi_\lambda\in\HH$,
\begin{align}
 \langle\xi,(H_0(\sigma)-E_1(\sigma))\xi\rangle
 &\ge\sum_\lambda\Big\langle\mathcal U_{\rm spin}(\lambda;\sigma)^*\xi_\lambda,
  \Big(\tfrac14\ex^{{\rm sc}}(\lambda;\sigma)+\tfrac12 J_W d(w_\lambda)\Big)
  \mathcal U_{\rm spin}(\lambda;\sigma)^*\xi_\lambda\Big\rangle\notag\\
 &\quad-C J\,e^{-\psi_g(L)}\|\xi\|^2.                        \label{eq:int_dom}
\end{align}
\end{proposition}

We organize the proof of Proposition~\ref{prop:int_dom} into two lemmas
covering the clean-collar propagation and quadratic baseline
(Lemma~\ref{lem:clean_prop_quad}) and the nested-radius clean
conjugations of Stages~A and~B (Lemma~\ref{lem:stage_ab}), followed by
the final spectral-flow comparison and global relative form bounds.
Throughout we work in units $J_b=1$ at fixed $\sigma\in[0,1]$.

\begin{lemma}[Clean-collar decomposition, physical-CAR propagation, and quadratic baseline]\label{lem:clean_prop_quad}
Under the hypotheses of Proposition~\ref{prop:int_dom}, lifting the
self-consistent correction $\delta h_R^{\rm sc}(\sigma):=h_R^{\rm sc}(\sigma)-h_R(\flatf)$
locally inside filled boxes yields
\[
 H_0(\sigma)\ge(J_W-C_M|h|)D+E_{\rm wick}^\flat(\sigma)\,\id
  +H_R^{\rm sc}(\sigma)+W^{(0),{\rm clean}},
\]
where $W^{(0),{\rm clean}}:=\sum_A C_{\widetilde A}R_A^\infty C_{\widetilde A}$
commutes with every plaquette $W_q$. In each vortical sector
$\lambda=(w,\eta)$ with $d(w)\ge 2$, the truncated clean generators
$S^{(1),{\rm clean}}:=\sum_{d_x\ge R_0}s_{x,r_x}^{(1)}$ and
$S^{(k),{\rm clean}}:=\sum_{d_x\ge M_{k-1}}s_{x,r_x}^{(k)}$
($2\le k\le\nrot$, $r_x:=\lfloor d_x/4\rfloor$, $M_k:=(6+4k)R_m$) obey
the physical-CAR localization bound \eqref{eq:clean_lr} uniformly in
$N,\lambda,\sigma$, and the quadratic vacuum energy satisfies
\[
 E_0\bigl(H_R^{\rm sc}(u)\bigr)-E_0\bigl(H_R^{\rm sc}(\flatf)\bigr)
 \ge -C d(w)-o(d(w))-C e^{-c'(mL)^{1/2}}.
\]
\end{lemma}
\begin{proof}
Define the common local path
lift $H_R^{\rm sc}(\sigma):=H_R^{\rm spin}+\delta H_R^{\rm sc}(\sigma)$ by
retaining the unmasked lift $H_R^{\rm spin}$ and lifting only the
$O_M(g(g+\varepsilon_*))$ self-consistent correction
$\delta h_R^{\rm sc}(\sigma):=h_R^{\rm sc}(\sigma)-h_R(\flatf)$ locally inside
each filled box $\widetilde A$. On every clean filled box ($C_{\widetilde A}=1$),
$C_{\widetilde A}(h_{R,A}^{\rm spin}+\sigma w_A)C_{\widetilde A}$ agrees with
the planar flat operator on $\widetilde A$ and therefore normal-orders in the
infinite-volume $H_R^{\rm sc}(\sigma)$ vacuum as
\[
 C_{\widetilde A}\bigl(h_{R,A}^{\rm spin}+\sigma w_A\bigr)C_{\widetilde A}
 =C_{\widetilde A}\Bigl(e_{{\rm wick},A}(\sigma)\,\id+h_{R,A}^{\rm sc}(\sigma)
  +R_A^\infty\Bigr)C_{\widetilde A},
\]
where $R_A^\infty$ is the local polynomial of
Lemma~\ref{lem:sc_hf_bands}, lifted in the clean gauge, and
$\sum_A e_{{\rm wick},A}(\sigma)=E_{\rm wick}^\flat(\sigma)$. Set
\[
 W^{(0),{\rm clean}}:=\sum_A C_{\widetilde A}R_A^\infty C_{\widetilde A}.
\]
Summing over all boxes leaves the dirty-box residue
\[
 \mathcal E_{\rm dirty}=\sum_A(1-C_{\widetilde A})\bigl(h_{R,A}^{\rm spin}
  -h_{R,A}^{\rm sc}(\sigma)-e_{{\rm wick},A}(\sigma)\,\id\bigr)(1-C_{\widetilde A}),
\]
where the $O(J)$ exchange cancels locally inside
$h_{R,A}^{\rm spin}-h_{R,A}^{\rm sc}(\sigma)=-\delta h_{R,A}^{\rm sc}(\sigma)$
(norm $O_M(g(g+\varepsilon_*))$), and at most $C_M d(w)$ boxes satisfy
$1-C_{\widetilde A}\ne 0$, giving $\|\mathcal E_{\rm dirty}\|_{\rm op}\le C_M g\,d(w)\ll C_M|h|\,d(w)$.
Combined with \eqref{eq:hop_form}, this gives the stated lower bound on
$H_0(\sigma)$, whose right-hand side commutes with every plaquette $W_q$.

Fix $u=u_\lambda$ with $d(w)\ge 2$ (dropping $\sigma$ from $H_R^{\rm sc}(u)$
when clear) and set $R_0:=C'_1 g^{-1/6}\log^2(2/g)$,
$R_m:=C_m m^{-1}\log^3(2/g)$ (with $e^{-\frac14 c_0(mR_m)^{1/2}}\le g^{30}$
and $e^{-\psi_g(R_m)}\le g^{30}$), and the nested exterior radii
\[
 M_k:=(6+4k)R_m\quad(1\le k\le {\nrot}=45),\qquad
 M_{\rm fin}:=M_{\nrot}+4R_m=190R_m.
\]
Increase the volume threshold constant so that $L/8\ge2M_{\rm fin}$
uniformly in $\sigma$, possible since $m\asymp g$.
For every site $x\in\Lambda$ set $r_x:=\lfloor d_x/4\rfloor$, so
$B_{r_x}(x)\subset B_{d_x/2}(x)$ is vortex-free and the anchor tree gauge $u_x$
matches $\flatf$ on $B_{d_x/2}(x)$. Given any rooted flat even operator $o_x$
anchored at $x$, denote by $o_x^{<r_x}(u)$ its physical-ball truncation to
$B_{r_x}(x)$ lifted to sector $u$ in the clean gauge $u_x$ (via
Lemma~\ref{lem:clean}, a gauge-invariant local even Majorana operator supported
in $B_{r_x}(x)$). For exact integral remainders and transported anchors
use $\mathbb E_{x,r_x}$ before lifting. For $k=0$ in Stage~A,
$w_{{\rm ann},x}^{(0),<r_x}(u)$ and
$w_{{\rm cr},x}^{(0),<r_x}(u)$ restrict every physical leg directly to the
common ball $B_{r_x}(x)$ (matching $s_{x,r_x}^{(1)}$ in Lemma~\ref{lem:stage_ab});
for each $k\ge 1$, construct $w_x^{(k),<r_x}(u)$ from the flat rooted polynomial
of Lemma~\ref{lem:vac_rounds} by truncating rooted tuples
$(x,x_1,\dots,x_p)$ to $\diam(x,x_1,\dots,x_p)\le r_x/2$ and each band field
$(P_{+,b}c)_{x_l}$ to $B_{r_x/2}(x_l)\subset B_{r_x}(x)$. Define the lifted
unitary $\mathcal U_{\rm spin}(\lambda;\sigma):=U_{1..{\nrot}}^{\rm clean}\,T_{\rm cr}^{\rm clean}$,
where $U_{1..k}^{\rm clean}:=e^{S^{(1),{\rm clean}}}\cdots e^{S^{(k),{\rm clean}}}$ with
\[
 S^{(1),{\rm clean}}:=\sum_{d_x\ge R_0}s_{x,r_x}^{(1)},\qquad
 S^{(k),{\rm clean}}:=\sum_{d_x\ge M_{k-1}}s_{x,r_x}^{(k)}\quad(2\le k\le {\nrot}),
\]
and $T_{\rm cr}^{\rm clean}:=T_{\rm cr}^{\rm clean}(1)$ is generated on
$s\in[0,1]$ by $k_s^{{\rm cr},{\rm clean}}:=\sum_{d_x\ge M_{\nrot}}k_{s,x,r_x}^{\rm cr}$.
Here we lift $\mathbb E_{x,r_x}k_{s,x}^{\rm cr}$ in $u_x$, so
\eqref{eq:rooted_flow_cost} applies in each sector with the same
constants. Notice that
$\operatorname{supp}S^{(k),{\rm clean}}\subset\{z:d_z\ge\frac34 M_{k-1}\}$
($k\ge 2$) and every generator anchor in $B_{d_x/4}(x)$ for $d_x\ge 2M_{\rm fin}$
satisfies $d_y\ge\frac34 d_x>M_{\nrot}$ and is active with $r_y\ge\frac18 d_x$.

\emph{Clean-generator physical-CAR propagation.}
Because the truncated generators $S^{(k),{\rm clean}}$ use root-dependent ball
restrictions in local anchor gauges rather than untruncated flat band fields,
we establish their propagation directly in the fixed global-gauge physical
Majorana basis (using only $\{c_w,c_{z,\alpha}\}=2\delta_{w,(z,\alpha)}$).
For any definite-parity $O_Y$ on $Y$ and $1\le k\le {\nrot}$, set
$C_Y^{\rm phys}(z,\alpha,u):=\|[\tau_{-u}^{S^{(k),{\rm clean}}}(c_{z,\alpha}),O_Y]_\pm\|$
($u\in[0,1]$), so $C_Y^{\rm phys}(z,\alpha,0)\le 2\|O_Y\|\id_{z\in Y}$.
Writing each clean generator monomial in physical row vectors $v_\ell$
(where neither ball restriction nor local gauge signs increase $|v_\ell(z)|$ or
$\|v_\ell\|_{\ell^2}$) and applying the graded Leibniz rule to
$[S^{(k),{\rm clean}},c_{z,\alpha}]$ yields
$\frac{d}{du}C_Y^{\rm phys}(z,u)\le\sum_{z'}M_{zz'}^{(k)}C_Y^{\rm phys}(z',u)$
with
\[
 M_{zz'}^{(k)}\le 4\sum_{y,I}|J_{y,I}|
  \sum_{\ell\ne j}|v_\ell(z)|\,|v_j(z')|\prod_{a\ne\ell,j}\sqrt2\|v_a\|_{\ell^2}.
\]
For $k=1$, the unsplit Yukawa bounds below give
$\prod_{a\ne\ell,j}\sqrt2\|v_a\|_{\ell^2}\le C(1+t)^{-2}e^{-mt}$ (from
$p-2\ge 2$ legs) and $w_G(r)e^{-\frac12\gamma mr}\le Ce^{-\frac14\gamma mr}$,
so summing over $z',y$ and integrating $t\ge 0$ gives
$\|M_G^{(1)}\|_{\ell^\infty\to\ell^\infty}\le C_M g\log^2(2/m)\ll 1$.
For $k\ge 2$, the $p-2$ remaining legs carry
$\delta^{\max(0,p_0+p_1-2)}$ (matching the four-class weight
$\delta^{p_0+p_1-2}$ for $p_0+p_1\ge 2$, with extra $\delta$ on $\mathsf H_m$
at $p_0+p_1=1$ and $\delta^2$ on $\mathsf H_0$), while each exposed row has
$w_G$-weighted $\ell^1$ norm $\le C\log(2/m)$ by \eqref{eq:gevrey_cov};
submultiplicativity of $w_G$ gives
\begin{align*}
 \|M_G^{(k)}\|_{\ell^\infty\to\ell^\infty}
 &\le C_p\log^2(2/m)\Bigl(\|S^{(k)}\|_{\mathsf S_0}+\|S^{(k)}\|_{\mathsf M_1}
  +\|S^{(k)}\|_{\mathsf H_m}+\delta^2\|S^{(k)}\|_{\mathsf H_0}\Bigr)\\
 &\le C'g^{2/3}\operatorname{polylog}(2/g)\ll 1.
\end{align*}
Iterating on $u\in[0,1]$ and applying the graded CAR conditional expectation
onto $B_R(Y)$ yields, uniformly in $N,\lambda,\sigma$ for every $1\le k\le {\nrot}$
and $u\in[0,1]$,
\begin{equation}
 \inf_{\operatorname{supp}\widetilde O\subset B_R(Y)}
  \big\|e^{\pm uS^{(k),{\rm clean}}}O_Y e^{\mp uS^{(k),{\rm clean}}}-\widetilde O\big\|
 \le C m^{-2}|Y|(1+mR)\,e^{-\frac12 c_0(mR)^{1/2}}\|O_Y\|.   \label{eq:clean_lr}
\end{equation}
In particular, propagating each $r_{x,{\rm exact}}^{(j),<r_x}(u)$ through the
fixed product $U_{j+1..{\nrot}}^{\rm clean}$ preserves its Gevrey-$2$ ball tail
$C\tau m^{-2}(1+mr)^3 e^{-c'_2(mr)^{1/2}}$ in $B_r(x)$ uniformly in $N$.

\emph{Quadratic baseline.} By Theorem~\ref{thm:zero},
$E_0(H_R^{(0)}(u))-E_0(H_R^{(0)}(\flatf))\ge -Cd(w)-o(d(w))$. Along
$h_s=h_R^{(0)}+s\,\delta h_{\rm quad}^{\rm sc}(\sigma)$ ($s\in[0,1]$, a common
local path lift of range $\le r'_M$), Feynman--Hellmann and
Lemma~\ref{lem:pplus_pert} bound the quadratic shift by
\[
 \frac14\left|\int_0^1\Tr\bigl(\delta h_{\rm quad}^{\rm sc}(u)\sgn h_s(u)
  -\delta h_{\rm quad}^{\rm sc}(\flatf)\sgn h_s(\flatf)\bigr)\,ds\right|
 \le C_M\frac{\|\delta h_{\rm quad}^{\rm sc}\|}{m}d(w)+C_M N\|\delta h_{\rm quad}^{\rm sc}\|e^{-cmL},
\]
which is $o(d(w))+O(e^{-c'(mL)^{1/2}})$.
\end{proof}

\begin{lemma}[Nested-radius clean conjugation (Stages~A and~B)]\label{lem:stage_ab}
In the setting of Lemma~\ref{lem:clean_prop_quad}, for every vortical
sector $u=u_\lambda$ ($d(w)\ge 2$) and every $1\le k\le\nrot=45$, the
accumulated clean conjugation $U_{1..k}^{\rm clean}$ satisfies the
rooted inductive identity \eqref{eq:stageb_ih} below with remainder
$\|\mathcal E^{(k)}\|_{\rm op}\le C_k g^{-1/6}\operatorname{polylog}(2/g)\,d(w)+C_k N e^{-\frac12\psi_g(L)}$.
\end{lemma}
\begin{proof}
\emph{Comparing anchored commutators and evolutions.}
We first explain how to sum errors without a factor $N$. Write
$\Phi(R)=\sqrt{mR}$ for the vacuum rotations and $\Phi(R)=\psi_g(R)$
when the final spectral flow is involved. In this comparison a tail
at radius $R$ means a bound of the form
$C m^{-p}(1+R)^p e^{-c\Phi(R)}$ for some fixed $p,c>0$.
The constants and $p$ may change after a fixed number of operations.
All bounds are in operator norm, in one gauge for the comparison at $x$.

Consider an anchor $A_x$ and a sum of even anchors $G=\sum_y G_y$,
and their flat counterparts. Suppose individual norms are polynomial
in $m^{-1}$, ball truncations have the indicated tails, and the two
versions of $A_x$ and of each $G_y$ for $\dist(x,y)\le R$ differ by
tails at $R$. A common root mask is allowed. For $[A_x,G]$ the near
roots cost $O((1+R)^2)$ times a tail. For $d=\dist(x,y)>R$, truncate
both inputs at $\lfloor d/3\rfloor$ in each commutator separately.
The cores commute, so the error in the comparison is bounded by
\[
 C m^{-p}\left[(1+R)^{p+2}e^{-c\Phi(R)}
   +\sum_{d>R}(1+d)^{p+1}e^{-c\Phi(d)}\right].
\]
This is again a tail at $R$: split the exponential in half and use
$\Phi(d)\ge c'(md)^{1/15}$ for $md\ge1$. No common gauge outside
the near region is required. The commutator itself has ball tails
of the same kind, by retaining roots within half the target radius
and truncating their inputs at half that radius.

For a unitary evolution of duration at most one, first charge the
difference of the two initial anchors by unitarity. Duhamel's formula
then integrates the commutator of the generator difference with the
flat-evolved anchor. The latter has the required tails by first
truncating the initial anchor at half the desired radius and applying
\eqref{eq:qp_lr}, \eqref{eq:clean_lr} or \eqref{eq:tcr_lr} in the
remaining buffer. The same near and far sums therefore apply, also
for time-dependent generators and fixed products of evolutions.

\emph{Stage A: Physical-ball truncation and first conjugation ($k=1$).}
For $d(w)\ge2$ use the flat antiperiodic torus as the comparison
vacuum. In each clean box subtract the local $b_{A,\flatf}^{(0)}$
of Lemma~\ref{lem:sc_hf_bands} in the same tree gauge as
$R_A^\infty$. Denote the resulting sum at root $x$ by $w_x^{(0)}(u)$.
The subtracted interaction has total norm at most $C_M N g e^{-cmL}$;
its unitary conjugate goes into $\mathcal E^{(k)}$ in
\eqref{eq:stageb_ih} at every stage. Thus on a clean neighborhood of
$x$ we lift the \emph{sum} of the finite-vacuum mixed and pure parts.
We separate them into individual projected rows only in the comparison
gauge, before restricting those rows to a common ball.

Because $H_R^{\rm sc}(\sigma)$ is self-consistent, $W_{\rm cr}^{(0)}$ has
degrees $4\le p\le p_{\max}(M)$ after the subtraction, and $S^{(1)}$
has no quadratic part. Each flat
anchor $w_x^{(0)}$ (range $\le r'_M$, already
including $\sigma$) has pure-annihilation part
$w_{-,x}^{(0)}=\sum_{i_1,\dots,i_p}J_{x;i_1\dots i_p}\psi_{0,i_1}\cdots\psi_{0,i_p}$
(summed over $B_{r'_M}(x)$) and unsplit generator $s_x^{(1)}=b_x-b_x^\dagger$
(where $b_x=B_x^\dagger$ in \eqref{eq:polish_gen}, so
$[H_R,b_x]=-w_{-,x}^{(0)}$ and $[H_R,s_x^{(1)}]=-w_{{\rm cr},x}^{(0)}$), with
\[
 b_x=\int_0^\infty dt\sum_{i_1,\dots,i_p\in B_{r'_M}(x)}J_{x;i_1\dots i_p}
  \psi_{t,i_1}\cdots\psi_{t,i_p},\qquad
 \psi_{t,i}:=\sum_{z\in\Lambda}K_t(i,z)c_z,
\]
and $K_t:=e^{-t h_R(\flatf)}P_+(\flatf)$ obeys the $3$-dimensional Yukawa
bound $|K_t(i,z)|\le C(1+t+|i-z|)^{-2}e^{-\frac12\gamma m(t+|i-z|)}$.
Indeed, the contour shift used for the twist comparison in
Section~\ref{sec:rg}, followed by four integrations by parts on scale
$s$, gives $Cs^2 e^{-cst-cm|i-z|}(1+s|i-z|)^{-4}$ before periodization.
Summing the dyadic scales and then the images gives the stated bound
for small $\gamma$, since $mL\ge1$. Define
$s_{x,r_x}^{(1)}:=b_{x,r_x}-b_{x,r_x}^\dagger$ by restricting every physical
site $z$ to $B_{r_x}(x)$, replacing $\psi_{t,i}$ by
$\psi_{t,i}^{<r_x}:=\sum_{z\in B_{r_x}(x)}K_t(i,z)c_z$.
On the finite twisted grid each shell has at most $CNs^2$ points by
the same cone count as in Lemma~\ref{lem:shell}. Thus
\[
 \frac1N\sum_k e^{-2tE(k)}
 \le C e^{-mt}\sum_{s\gtrsim m}s^2e^{-cst}
 \le C(1+t)^{-2}e^{-mt}.
\]
Restriction decreases the row $\ell^2$ norm, so Parseval and the CAR give
for all $r_x\ge1$ and $t\ge0$
\[
 \|\psi_{t,i}^{<r_x}\|_{\rm op}\le\sqrt2\|K_t(i,\cdot)\|_{\ell^2}
 \le\frac{C}{1+t}e^{-\frac12 mt},
\]
and the summed anticommutators obey
\begin{align*}
 \sum_y\big|\{c_w,\psi_{t,i(y)}^{<r_y}\}\big|&\le C\log(2/m)\,e^{-\frac14\gamma mt},\\
 \sum_y\big|\{\psi_{t',i'}^{<r_x},\psi_{t,i(y)}^{<r_y}\}\big|&\le C\log^2(2/m)\,e^{-\frac14\gamma m(t+t')}.
\end{align*}
On every site $d_x\ge R_0$, the commutator
$[H_R^{\rm sc}(u),s_{x,r_x}^{(1)}]$ is supported in $B_{r_x+r'_M}(x)\subset B_{d_x/2}(x)$
and equals $-w_{{\rm cr},x}^{(0),<r_x}(u)+r_{{\rm bdy},x}(u)$, where
$r_{{\rm bdy},x}$ places one leg on the boundary ring $\partial B_{r_x}(x)$
($O(r_x)$ sites with $|K_t|\le C(1+t+r_x)^{-2}$) and $p-1\ge 3$ interior legs
$\psi_{t,i}^{<r_x}$, yielding
$\|r_{{\rm bdy},x}\|_{\rm op}\le C g r_x^{-3/2}e^{-c_0(mr_x)^{1/2}}$ (summing
over $d_x\ge R_0$ to $O(\sqrt{g}\log(2/g))d(w)$).

Excising the core $d_x<R_0$ of $W^{(0),{\rm clean}}$ costs
$O(g R_0^2 d(w))=O(g^{2/3}\log^4(2/g))d(w)$. On the inner zone
$R_0\le d_x<M_1=10R_m$, write $w_x^{(0)}(u)=w_{{\rm ann},x}^{(0),<r_x}(u)+w_{{\rm cr},x}^{(0),<r_x}(u)+\delta_{x,{\rm tail}}^{(0)}$:
because $\|(P_+(\flatf)c)_i-(P_+(\flatf)c)_i^{<r_x}\|_{\rm op}\le C/r_x$ from
$|K_0(i,z)|\le C(1+|i-z|)^{-2}$, summing the physical-ball truncation error
over $R_0\le d_x<M_1$ (ring size $O(d_x d(w))$) gives
$\sum_{R_0\le d_x<M_1}\|\delta_{x,{\rm tail}}^{(0)}\|_{\rm op}\le C_M g M_1 d(w)=O(\log^3(2/g))d(w)$.
Using the exact integration-by-parts identity
\begin{equation}
 e^{-S}A e^S-\int_0^1 e^{-\theta S}A e^{\theta S}\,d\theta
 =\int_0^1 \theta\,e^{-\theta S}[A,S]e^{\theta S}\,d\theta   \label{eq:ibp_cancel}
\end{equation}
with $S=S^{(1),{\rm clean}}$ and $A=w_{{\rm cr},x}^{(0),<r_x}(u)$
cancels the two zeroth-order contributions $+A$ and $-A$
for $R_0\le d_x<M_1$. The first-order integral formula retains
$+w_{{\rm ann},x}^{(0),<r_x}(u)$ in the inner sum
\[
 W_{\rm ann}^{(0),{\rm inner}}(u):=\sum_{R_0\le d_x<M_1}w_{{\rm ann},x}^{(0),<r_x}(u).
\]
By the Leibniz rule and the CAR $\ell^2$ norm above (integrating $p'-1\ge 3$
free legs via $\int_0^\infty(1+t)^{-3}dt=\frac12$ and $p-2\ge 2$ legs via
$\int_0^\infty(1+t)^{-2}dt=1$), each inner anchor satisfies (including fully
contracted scalars)
\begin{align*}
 \big\|[w_{{\rm ann},x}^{(0),<r_x},S^{(1),{\rm clean}}]\big\|_{\rm op}&\le C_M g^2\log^2(2/m),\\
 \big\|[w_{{\rm cr},x}^{(0),<r_x},S^{(1),{\rm clean}}]\big\|_{\rm op}&\le C_M g^2\log^2(2/m),\\
 \big\|[r_{{\rm bdy},x},S^{(1),{\rm clean}}]\big\|_{\rm op}&\le C_M g^2\log^2(2/m)\,r_x^{-1}.
\end{align*}
The same estimates apply with both ball restrictions removed.
In the flat calculation $e_x^{(1)}$ is the vacuum expectation of
the first conjugation after the zeroth-order cancellation:
the mixed and pure Wick words have mean zero, and the exact Taylor
remainder is $O(g^{107/6}\operatorname{polylog}(2/g))$ per root.
Bounding the conjugated commutators by their norms thus gives
$|e_x^{(1)}|\le C_M g^2\log^2(2/m)$. Summing the inner integral remainders over
volume $O(M_1^2 d(w))=O(m^{-2}\log^6(2/g))\,d(w)$ costs
$O(\log^8(2/g))\,d(w)$, preserved by unitarity of $e^{-\theta S^{(1),{\rm clean}}}$.

On the exterior $d_x\ge M_1=10R_m$, apply the evolution comparison
above with $R=d_x/8$. For $y\in B_R(x)$, the distance function is
$1$-Lipschitz, so $d_y\ge7d_x/8$ and
$\dist(x,y)+r_y\le13d_x/32<d_x/2$. All near generators are active
and their balls lie in a common clean gauge. The Yukawa bound gives
the required tails for the differences from the untruncated flat
rows. Distant roots are controlled by the commutator estimate on the evolved
anchor.
Truncating the resulting flat Taylor outputs $w_{{\rm ann},x}^{(1)}$,
$w_{{\rm cr},x}^{(1)}$, and $r_{x,{\rm exact}}^{(1)}$ to $B_{r_x}(x)$ incurs
summable Gevrey-$2$ tails $\le Cm^{-2}(1+md_x)e^{-\frac14 c_0(md_x)^{1/2}}$;
summing over $d_x\ge M_1$ costs $O(g^{10}d(w))+CNe^{-c'(mL)^{1/2}}$.

\emph{Stage B: Nested-radius rooted induction for $U_{2..{\nrot}}^{\rm clean}$ and $T_{\rm cr}^{\rm clean}$.}
For each $1\le k\le {\nrot}$, define the accumulated kept annihilating operator on
$R_0\le d_x<M_k$ by
\[
 W_{\rm ann}^{{\rm keep},(k)}(u):=W_{\rm ann}^{(0),{\rm inner}}(u)
  +\sum_{j=1}^{k-1}\sum_{M_j\le d_x<M_{j+1}}w_{{\rm ann},x}^{(j),<r_x}(u)
\]
(empty sum at $k=1$). Stage~A establishes the $k=1$ case of the exact rooted
inductive identity ($1\le k\le {\nrot}$):
\begin{align}
 (U_{1..k}^{\rm clean})^*\bigl(H_R^{\rm sc}(u)+W^{(0),{\rm clean}}(u)\bigr)U_{1..k}^{\rm clean}
 &=H_R^{\rm sc}(u)+W_{\rm ann}^{{\rm keep},(k)}(u)+\sum_{j=1}^k\sum_{d_x\ge M_j}e_x^{(j)}\,\id\notag\\
 &\quad+\sum_{d_x\ge M_k}\Bigl(w_{{\rm ann},x}^{(k),<r_x}(u)+w_{{\rm cr},x}^{(k),<r_x}(u)\Bigr)\notag\\
 &\quad+\sum_{j=1}^k\sum_{d_x\ge M_k}(U_{j+1..k}^{\rm clean})^*r_{x,{\rm exact}}^{(j),<r_x}(u)U_{j+1..k}^{\rm clean}
  +\mathcal E^{(k)},                                         \label{eq:stageb_ih}
\end{align}
with $\|\mathcal E^{(k)}\|_{\rm op}\le C_k g^{-1/6}\operatorname{polylog}(2/g)\,d(w)+C_k N e^{-\frac12\psi_g(L)}$.

To advance \eqref{eq:stageb_ih} from $k-1$ to $k$ ($2\le k\le {\nrot}$), conjugate
by $e^{S^{(k),{\rm clean}}}$ (recalling $S^{(k),{\rm clean}}=\sum_{d_x\ge M_{k-1}}s_{x,r_x}^{(k)}$):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Homological commutator on $H_R^{\rm sc}(u)$.} For every active
anchor $d_x\ge M_{k-1}$, $[H_R^{\rm sc}(u),s_{x,r_x}^{(k)}]$ is supported in
$B_{r_x+r'_M}(x)\subset B_{d_x/2}(x)$ and equals
$-w_{{\rm cr},x}^{(k-1),<r_x}(u)+\delta_{{\rm trunc},x}^{(k)}(u)$.
To commute the omitted tail with $H_R^{\rm sc}$, telescope it in
balls about $x$. At radius $r$ only $O((1+r)^2)$ bounded finite-range
terms meet the ball, so Lemma~\ref{lem:sc_hf_bands}(1) gives, after
decreasing the rate,
$\|\delta_{{\rm trunc},x}^{(k)}\|_{\rm op}\le Ce^{-c(md_x)^{1/2}}$,
summable over all $d_x\ge M_{k-1}$ to $O(g^{20}d(w))+CNe^{-\frac12\psi_g(L)}$.
\item \emph{Kept inner annihilating terms $W_{\rm ann}^{{\rm keep},(k-1)}(u)$.}
Every anchor $x$ of $W_{\rm ann}^{{\rm keep},(k-1)}$ with $d_x<\frac35 M_{k-1}$
has support $B_{r_x}(x)\subset\{z:d_z<\frac34 M_{k-1}\}$, strictly disjoint
from $\operatorname{supp}S^{(k),{\rm clean}}\subset\{z:d_z\ge\frac34 M_{k-1}\}$,
so its commutator with $S^{(k),{\rm clean}}$ vanishes. Every anchor $x$ in the
collar $\frac35 M_{k-1}\le d_x<M_{k-1}$ satisfies
$r_x\ge\lfloor\frac3{20}M_1\rfloor\ge R_m$. Compare the commutator
with the flat one, retaining the mask $\id_{\{d_y\ge M_{k-1}\}}$
on both generator sums. Take $R=d_x/32$. For each near active root
$y$ we have $\dist(x,y)+r_y\le37d_x/128<d_x/2$ and $r_y\ge R$
for small $g$. The tuple and row truncations therefore differ from
the flat anchors in this common gauge by Gevrey-$2$ tails at $R$.
The near and far estimate at the start of the proof bounds the
whole commutator difference by $Cg^{15}$, since $R\ge3M_1/160$.
Because $0\le\id_{\{d_y\ge M_{k-1}\}}\le 1$ preserves the anchored
rooted $\ell^1$ norms, Lemma~\ref{lem:sc_hf_bands}(1),(3) and \eqref{eq:scalar_comm}
(with
$W_{\rm ann}^{(j)}\lesssim(g^{4/3},g^{4/3},g^{5/6},g^{2/3})$ and
$S^{(k)}\lesssim(g^{2/3},g^{3/2},g,g)\operatorname{polylog}(2/g)$ for all
$k\ge 2$) bound each such commutator in operator norm by
$Cg^{11/6}\operatorname{polylog}(2/g)$. Leaving $W_{\rm ann}^{{\rm keep},(k-1)}$
untouched and absorbing its $1$-term Duhamel integral over the collar (area
$O(M_{\nrot}^2 d(w))=O(m^{-2}\log^6(2/g))d(w)$) adds
$O(g^{-1/6}\operatorname{polylog}(2/g))d(w)$ to $\mathcal E^{(k)}$.
\item \emph{Interface ring $M_{k-1}\le d_x<M_k$.} Keep
$+w_{{\rm ann},x}^{(k-1),<r_x}(u)$ inside $W_{\rm ann}^{{\rm keep},(k)}(u)$,
absorbing its $1$-term Duhamel commutator ($\le Cg^{11/6}\operatorname{polylog}(2/g)$
per anchor, as in (2)) into $\mathcal E^{(k)}$. Pair
$+w_{{\rm cr},x}^{(k-1),<r_x}(u)$ with $-w_{{\rm cr},x}^{(k-1),<r_x}(u)$ from
(1) via \eqref{eq:ibp_cancel}: their zeroth-order terms cancel
identically, and by Lemma~\ref{lem:sc_hf_bands}(1),(3) applied to
$W_{\rm cr}^{(k-1)}$ and $S^{(k)}$ (with the same active-root mask),
\[
 \big\|[w_{{\rm cr},x}^{(k-1),<r_x},S^{(k),{\rm clean}}]\big\|_{\rm op}
 \le Cg^{13/6}\operatorname{polylog}(2/g).
\]
Each previous exact remainder
$(U_{j+1..k-1}^{\rm clean})^*r_{x,{\rm exact}}^{(j),<r_x}U_{j+1..k-1}^{\rm clean}$
on $M_{k-1}\le d_x<M_k$ has norm $\le Cg^{107/6}\operatorname{polylog}(2/g)$
and is absorbed directly into $\mathcal E^{(k)}$. Summing over the interface
ring adds $O(g^{-1/6}\operatorname{polylog}(2/g))\,d(w)$ to $\mathcal E^{(k)}$.
\item \emph{Deep exterior $d_x\ge M_k=M_{k-1}+4R_m$.} Put
$R_x:=\min(\frac18 d_x,\frac12(d_x-M_{k-1}))\ge R_m$. Every site
$y\in B_{R_x}(x)$ satisfies $d_y\ge\max(\frac78 d_x,\frac12(d_x+M_{k-1}))>M_{k-1}$,
so every generator anchor in $B_{R_x}(x)$ is active in $S^{(k),{\rm clean}}$
with $r_y\ge d_x/8$. As in Stage~A, their balls fit in the common
clean gauge and their truncation errors are tails at $R_x$. Applying
the evolution comparison with radius $R_x$ and
truncating the flat outputs of Lemma~\ref{lem:vac_rounds} to $B_{r_x}(x)$ transforms
\begin{align*}
 &e^{-S^{(k),{\rm clean}}}\bigl(w_{{\rm ann},x}^{(k-1),<r_x}+w_{{\rm cr},x}^{(k-1),<r_x}\bigr)e^{S^{(k),{\rm clean}}}
  -\int_0^1 e^{-\theta S^{(k),{\rm clean}}}w_{{\rm cr},x}^{(k-1),<r_x}e^{\theta S^{(k),{\rm clean}}}\,d\theta\\
 &\qquad=e_x^{(k)}\,\id+w_{{\rm ann},x}^{(k),<r_x}(u)+w_{{\rm cr},x}^{(k),<r_x}(u)
  +r_{x,{\rm exact}}^{(k),<r_x}(u)+O\bigl(m^{-2}R_x^2(1+mR_x)^2 e^{-c'(mR_x)^{1/2}}\bigr).
\end{align*}
Summing this tail over
$M_k\le d_x<2M_k$ (where $R_x\ge R_m$, area $O(M_{\nrot}^2 d(w))$) and $d_x\ge 2M_k$
(where $R_x=d_x/8$ grows linearly) yields $O(g^{20}d(w))+CNe^{-\frac12\psi_g(L)}$,
while the previous exact remainders on $d_x\ge M_k$ advance unitarily to
$(U_{j+1..k}^{\rm clean})^*r_{x,{\rm exact}}^{(j),<r_x}U_{j+1..k}^{\rm clean}$.
\end{enumerate}
Since ${\nrot}=45$ is a fixed universal constant, \eqref{eq:stageb_ih} holds at
$k={\nrot}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:int_dom}]
By Lemma~\ref{lem:clean_prop_quad}, it suffices to bound each static
sector $\lambda=(w,\eta)$ with $d(w)\ge 2$ separately ($d(w)=0$ is
\eqref{eq:flat_dom}). Applying Lemma~\ref{lem:stage_ab} at $k={\nrot}=45$,
define
\begin{align*}
 W_{\rm ann}^{\rm tot}(u)&:=W_{\rm ann}^{{\rm keep},({\nrot})}(u)+\sum_{d_x\ge M_{\nrot}}w_{{\rm ann},x}^{({\nrot}),<r_x}(u),\\
 w_x^{{\rm fin},{\rm clean}}(u)&:=w_{{\rm cr},x}^{({\nrot}),<r_x}(u)
  +\sum_{j=1}^{\nrot}(U_{j+1..{\nrot}}^{\rm clean})^*r_{x,{\rm exact}}^{(j),<r_x}(u)U_{j+1..{\nrot}}^{\rm clean},
\end{align*}
and for $s\in[0,1]$ put
\[
 K^{\rm clean}(s):=H_R^{\rm sc}(u)+W_{\rm ann}^{\rm tot}(u)+s\sum_{d_x\ge M_{\nrot}}w_x^{{\rm fin},{\rm clean}}(u).
\]
By \eqref{eq:clean_lr}, every anchor $w_x^{{\rm fin},{\rm clean}}(u)$
retains norm $\le C\tau$ and volume-uniform ball-approximant tail
$C\tau m^{-2}(1+mr)^3 e^{-c'_2(mr)^{1/2}}$ in $B_r(x)$. Because
$\frac{d}{ds}T_{\rm cr}^{\rm clean}(s)=-i k_s^{{\rm cr},{\rm clean}}T_{\rm cr}^{\rm clean}(s)$
with $k_s^{{\rm cr},{\rm clean}}=\sum_{d_x\ge M_{\nrot}}k_{s,x,r_x}^{\rm cr}$,
differentiating $s\mapsto T_{\rm cr}^{\rm clean}(s)^*K^{\rm clean}(s)T_{\rm cr}^{\rm clean}(s)$
gives the exact single-anchor identity
\begin{align*}
 (T_{\rm cr}^{\rm clean})^*K^{\rm clean}(1)T_{\rm cr}^{\rm clean}
 &=H_R^{\rm sc}(u)+W_{\rm ann}^{\rm tot}(u)\\
 &\quad+\sum_{d_x\ge M_{\nrot}}\int_0^1 T_{\rm cr}^{\rm clean}(s)^*\Bigl(
  w_x^{{\rm fin},{\rm clean}}(u)+i\bigl[k_{s,x,r_x}^{\rm cr},K^{\rm clean}(s)\bigr]
  \Bigr)T_{\rm cr}^{\rm clean}(s)\,ds.
\end{align*}
Split $d_x\ge M_{\nrot}$ at $M_{\rm fin}=M_{\nrot}+4R_m$:
\begin{itemize}
\item On the interface $M_{\nrot}\le d_x<M_{\rm fin}$, $\|w_x^{{\rm fin},{\rm clean}}\|\le C\tau$.
Splitting anchors $y$ of $W_{\rm ann}^{\rm tot}(u)$ and $w_y^{{\rm fin},{\rm clean}}(u)$
into $y\in B_{2r_x}(x)$ ($O(r_x^2)$ terms) and $y\notin B_{2r_x}(x)$ (summed via
their Gevrey-$2$ ball tails from \eqref{eq:clean_lr}, contributing $O(m^{-2})$)
gives uniformly in $N$
\[
 \big\|[k_{s,x,r_x}^{\rm cr},K^{\rm clean}(s)]\big\|
 \le C(r_x^2+m^{-2})\|k_{s,x,r_x}^{\rm cr}\|
 \le Cg^{13}\operatorname{polylog}(2/g),
\]
summing over area $O(M_{\rm fin}^2 d(w))$ to $O(g^{11}\operatorname{polylog}(2/g))\,d(w)$.
\item On the deep exterior $d_x\ge M_{\rm fin}$, put
$R_x:=\min(\frac18 d_x,\frac12(d_x-M_{\nrot}))\ge R_m$.
In comparing with \eqref{eq:wfin_rooted}, the flat summand
$U_{\nrot}^*b_{x,\flatf}^{(0)}U_{\nrot}$ is absent on the clean side. Its
contribution to the direct terms and the commutators in the preceding
integral, summed over $x$, is bounded by
$C_M N g e^{-cmL}(1+N\tau/m)$, using $\|k_{s,x,r_x}^{\rm cr}\|\le C\tau/m$.
This fits the finite-size error in \eqref{eq:stageb_ih}.
For $y\in B_{R_x}(x)$ one has $d_y\ge M_{\nrot}+R_x$.
In particular all earlier generators are active throughout
$B_{R_x/2}(y)$ and the truncated balls there fit in the clean gauge
at $x$: their centers are within $3d_x/16$ and their radii at most
$19d_x/64$. Apply the evolution comparison of
Lemma~\ref{lem:stage_ab} to the earlier rotations in
$w_y^{{\rm fin},{\rm clean}}$, dividing this buffer among the fixed
number of rotations. Apart from the omitted $b_{y,\flatf}^{(0)}$
term just estimated, these anchors and those of $W_{\rm ann}^{\rm tot}$
agree with the flat ones up to Gevrey-$2$ tails at $R_x$.

Write $K^\flatf(s)=H_R^{\rm sc}(\flatf)+W_{\rm ann}^{({\nrot}),\flatf}
 +s\sum_y w_y^{{\rm fin},\flatf}$. The flat identity is
\[
 w_x^{{\rm fin},\flatf}+i[k_{s,x}^{\rm cr},K^\flatf(s)]
 =\mathcal W_s^{K^\flatf(s)}(w_x^{{\rm fin},\flatf}).
\]
First compare its left side with the clean integrand before transport.
Use the commutator comparison of Lemma~\ref{lem:stage_ab} at $R_x/2$
with the slower profile $\Phi=\psi_g$, since the generator anchors
have only the tails of \eqref{eq:rotated_anchor}. Then apply the
evolution comparison at $R_x/4$ using \eqref{eq:tcr_lr} for both flows.
Truncating the flat result at $r_x$ gives
$\epsilon_{x,\flatf}^{\rm cr}(1)\id+Z_x^{{\rm cr},<r_x}(u)$ for the
$s$-integral up to a tail $C m^{-p}(1+R_x)^p e^{-c\psi_g(R_x)}$.
On $M_{\rm fin}\le d_x<2M_{\rm fin}$ there are
$O(M_{\rm fin}^2d(w))$ such roots with $R_x\ge R_m$; farther out
$R_x=d_x/8$. Summing over rings and treating $d_x=L/8$ separately
costs $O(g^{10}d(w))+CNe^{-c'\psi_g(L)}$.
\end{itemize}

\emph{Scalar matching and global relative form bounds.}
Collecting all scalars from $E_{\rm wick}^\flat(\sigma)$, $H_R^{\rm sc}(u)=E_0(H_R^{\rm sc}(u))+\ex^{\rm sc}(u)$,
$\sum_{k=1}^{\nrot}\sum_{d_x\ge M_k}e_x^{(k)}$, and
$\sum_{d_x\ge M_{\rm fin}}\epsilon_{x,\flatf}^{\rm cr}(1)$ and subtracting the
exact flat ground energy \eqref{eq:e1_scalar} cancels $E_{\rm wick}^\flat(\sigma)$
identically; the quadratic difference contributes $\ge -Cd(w)-o(d(w))-O(e^{-c'(mL)^{1/2}})$,
while the omitted inner anchors contribute at most
$CM_1^2 d(w)\cdot C_M g^2\log^2(2/m)=O(\log^8(2/g))\,d(w)$ at $k=1$,
$CM_{\nrot}^2 d(w)\cdot Cg^{7/3}\operatorname{polylog}(2/g)=O(g^{1/3}\operatorname{polylog}(2/g))\,d(w)$
for $2\le k\le {\nrot}$ (by \eqref{eq:scalar_comm}), and
$CM_{\rm fin}^2 d(w)\cdot C\tau=O(g^{14}\operatorname{polylog}(2/g))\,d(w)$ for
$\epsilon_{x,\flatf}^{\rm cr}(1)$.

To bound $W_{\rm ann}^{\rm tot}(u)$ relative to $\ex^{\rm sc}(u)$, treat its
${\nrot}+1$ disjoint clean rings separately:
\begin{itemize}
\item On $R_0\le d_x<M_1$, let $P_{\rm gap}(u):=\id_{\{|h_R^{\rm sc}(u)|\ge 0.85m\}}$,
$P_+^{\rm gap}(u):=P_+(u)P_{\rm gap}(u)$, and fix an even
Gevrey-$2$ cutoff $0\le\chi_{\rm soft}\le1$ equal to $1$ on
$[-2,2]$ and $0$ outside $[-4,4]$. Set
\begin{align*}
 a_{z,S}^{\rm gap}(u)&:=\bigl(\chi_{\rm soft}(h_R^{\rm sc}(u)/\delta)P_+^{\rm gap}(u)c\bigr)_z,\\
 a_{z,H}^{\rm gap}(u)&:=\bigl((1-\chi_{\rm soft}(h_R^{\rm sc}(u)/\delta))P_+^{\rm gap}(u)c\bigr)_z,
\end{align*}
and let $W_{\rm ann}^{(0),{\rm inner,gap}}(u)$ be obtained from
$W_{\rm ann}^{(0),{\rm inner}}(u)$ by replacing each truncated flat leg
$(P_+(\flatf)c)_z^{<r_x}$ with $a_{z,S}^{\rm gap}(u)+a_{z,H}^{\rm gap}(u)$. By
the $O(g/r_x)$ tail and Lemma~\ref{lem:pplus_pert},
\[
 \big\|W_{\rm ann}^{(0),{\rm inner}}-W_{\rm ann}^{(0),{\rm inner,gap}}\big\|_{\rm op}
 \le C\log^3(2/g)\,d(w)+CNe^{-cmL}.
\]
Because $\chi_{\rm soft}^2$ is smooth even Gevrey-$2$, clean-box Chebyshev
approximation at $d_z\ge R_0-r'_M\ge R_0/2$ gives
\[
 \|a_{z,S}^{\rm gap}(u)\|_{\rm op}^2
 \le 2\bigl(\chi_{\rm soft}(h_R^{\rm sc}(u)/\delta)^2\bigr)_{zz}
 \le C\delta^2
\]
(with tail $e^{-c\sqrt{\delta d_z}}\le g^{10}$), while
$\sum_z (a_{z,S}^{\rm gap})^\dagger a_{z,S}^{\rm gap}\le\frac{2}{0.85m}\ex^{\rm sc}(u)$
and $\sum_z (a_{z,H}^{\rm gap})^\dagger a_{z,H}^{\rm gap}\le\frac{2}{\delta}\ex^{\rm sc}(u)$.
Expanding each degree-$p\ge 4$ anchor in $(a_S^{\rm gap},a_H^{\rm gap})$ and
applying Cauchy--Schwarz to one creator and one annihilator gives
$\pm W_{\rm ann}^{(0),{\rm inner,gap}}(u)\le C_M g^{1/3}\ex^{\rm sc}(u)$ (using
$g\delta^2 m^{-1}\asymp g^{1/3}$ for all-$S$ terms and
$g(m\delta)^{-1/2}\asymp g^{5/12}\ll g^{1/3}$ whenever at least one $H$-leg appears).
\item On each ring $M_k\le d_x<M_{k+1}$ ($1\le k\le {\nrot}-1$) and on $d_x\ge M_{\nrot}$,
every retained rooted leg $x_l$ in $w_{{\rm ann},x}^{(k),<r_x}(u)$ satisfies
$|x_l-x|\le r_x/2\le d_x/8$ and hence lies in the clean buffer
$d_{x_l}\ge\frac78 d_x\ge 8.75R_m$. On the contractible clean ball $B_{r_x}(x)$,
passing from the root gauge $u_x$ to each leg gauge $u_{x_l}$ introduces only
relative vertex signs of modulus $1$, absorbed into the word coefficients
without altering any norm bound. Restoring the untruncated flat field
$(P_{+,b}(\flatf)c)_{x_l}$ in gauge $u_{x_l}$ costs summable Gevrey-$2$ tails.
For $b\in\{1,2\}$, $f_b(h):=\id_{\{h>0\}}\phi_b(|h|)$ vanishes on
$(-\infty,\delta/2]$ (hence on all subgap modes $|E|<0.85m\ll\delta/2$) and is
smooth Gevrey-$2$ on $\RR$, so clean-box Gevrey polynomial approximation gives
\[
 \big\|\bigl(f_b(h_R^{\rm sc}(u_{x_l}))-f_b(h_R^{\rm sc}(\flatf))\bigr)\delta_{x_l}\big\|_{\ell^2}
 \le Ce^{-c\sqrt{\delta d_{x_l}}}\ll g^{100}.
\]
Setting
\[
 P_{+,0}^{\rm gap}(u_z):=P_+(u_z)P_{\rm gap}(u_z)-f_1\bigl(h_R^{\rm sc}(u_z)\bigr)
  -f_2\bigl(h_R^{\rm sc}(u_z)\bigr)
\]
excludes all subgap modes $|E|<0.85m$ while transferring
Lemma~\ref{lem:pplus_pert} (via both $P_+(u_z)-P_+(\flatf)$ and
$P_{\rm sub}(u_z)$) to Band-$0$ legs: replacing one Band-$0$ leg in any term
with $p_0\ge 1$ ($\mathsf S_0,\mathsf M_1,\mathsf H_m$) carries factor at most
$C\delta(\|W_{\rm ann}^{(k)}\|_{\mathsf S_0}+\|W_{\rm ann}^{(k)}\|_{\mathsf M_1}+\|W_{\rm ann}^{(k)}\|_{\mathsf H_m})\le Cg\operatorname{polylog}(2/g)$,
multiplying the $O(d(w)/m)$ sum of Lemma~\ref{lem:pplus_pert} to
$O(\operatorname{polylog}(2/g))\,d(w)+CNe^{-c'(mL)^{1/2}}$. Applying
\eqref{eq:hs_form} on $|E|\ge 0.85m$ and summing over the fixed ${\nrot}=45$ pieces
gives
\[
 \pm W_{\rm ann}^{\rm tot}(u)\le C_{\nrot} g^{1/3}\operatorname{polylog}(2/g)\,\ex^{\rm sc}(u)
  +C_{\nrot}\operatorname{polylog}(2/g)\,d(w)+C_{\nrot} Ne^{-c'(mL)^{1/2}}.
\]
\end{itemize}
Finally, apply the empty-box test of Lemma~\ref{lem:form} to the
centered anchors on $d_x\ge M_{\rm fin}$. In the anchor gauge, first
restore the flat $Z_x^{\rm cr}$ on the full Fock space. The cost of
undoing the truncation, summed over roots, is at most
$C\tau m^{-4}d(w)+C e^{-\psi_g(L)/2}$: sum the tail
$C\tau m^{-2}(1+md_x)^3 e^{-c\psi'(d_x)}$ on rings containing
$O((1+d_x)d(w))$ sites, treating the cap $d_x=L/8$ separately.
The restored operator annihilates the flat vacuum in this gauge.
For a box of radius $n$ apply \eqref{eq:double_trunc} to the
radius-$n/4$ approximant of $(Z_x^{\rm cr})^*Z_x^{\rm cr}$.
Its vacuum expectation is bounded by the truncation error. Taking
the square root bounds the norm of $Z_x^{\rm cr}$ on the doubled
empty subspace by $C\tau m^{-2}(1+mn)^3 e^{-c\psi'(n)}$, decreasing
$c$ if necessary; on dirty boxes the test
projection is zero. Summing the occupation bound of
Lemma~\ref{lem:cost} over this subset of roots costs at most
$C(n+1)^2(\ex^{\rm sc}/m+m^{-2}d(w))$ plus the finite-size tail.
Since $\sum_{n\ge1}(n+1)^2(1+mn)^3e^{-c\psi'(n)}\le Cm^{-3}$,
the telescope and the truncation cost together bound
$\sum_{d_x\ge M_{\rm fin}}Z_x^{{\rm cr},<r_x}(u)$ in absolute form by
\[
 O\bigl(g^9\operatorname{polylog}(2/g)\bigr)\,\ex^{\rm sc}(u)
 +O\bigl(g^8\operatorname{polylog}(2/g)\bigr)\,d(w)+Ce^{-\frac12\psi_g(L)}.
\]
To absorb the vortex debit uniformly even for arbitrarily large
penalties, write $W=J_W/J$ and $t=|h|/J$. Since $W\ge C_1t^{-\alpha_W}$,
we have $t\ge(C_1/W)^{1/\alpha_W}$ and
$g\asymp t^3/W^2\gtrsim W^{-2-3/\alpha_W}$. For every fixed $p$,
\[
 \frac{g^{-1/6}\log^p(2/g)}{W}
 \le C_p W^{-2/3+1/(2\alpha_W)}(1+\log W)^p=o(1)
 \qquad(\alpha_W>1).
\]
Combining all bounds therefore gives
$(J_W-C_M|h|-Cg^{-1/6}\operatorname{polylog}(2/g))d(w)\ge\frac12 J_W d(w)$ and
establishes \eqref{eq:int_dom} (after slightly reducing the universal constants
in $\psi_g$).
\end{proof}

\subsection{Spectral flow for the full Zeeman Hamiltonian}
It remains to restore $V_{\rm off}$, which can change the vortex number.
The large coefficient $J_W$ would give a poor propagation bound if
treated as an ordinary interaction. In the interaction picture of
$J_W D$, the commuting plaquette rotations enlarge a support by at
most one collar, however long they act.
\begin{proof}[Proof of Theorem~\ref{thm:full_zeeman}]
Choose $\kappa>0$ so that $3\kappa$ is admissible in
Proposition~\ref{prop:vac_polish}. By Proposition~\ref{prop:ls_block},
$H_{\rm Z}(h)-E_{\rm sc}$ is unitarily equivalent via $U_*=e^{-S}$ to
$H_0+V_{\rm off}$, where $H_0=H_0(1)=J_W D+H_D-E_{\rm sc}$ commutes with total
$D$ and $\|V_{\rm off}\|_{\kappa_0/2}/J\le\epsilon/J\le(m_{\rm bare}/J)^{12}$.
Here $E_i(s)$ denote the eigenvalues of $H(s)=H_0+sV_{\rm off}$;
in particular $E_1(0)$ is the ground energy of $H_0(1)$ in the
notation of Proposition~\ref{prop:int_dom}. By
Theorem~\ref{thm:rg_gap} and Propositions~\ref{prop:vac_polish}--\ref{prop:int_dom},
$H_0$ has rank-three ground-band projection $P_0^{\rm int}\subset P_{\rm flat}$,
splitting $E_3(0)-E_1(0)\le C N J e^{-cmL}$, local indistinguishability on $B_{3\kappa L}$
with error $C\|O\|e^{-\psi_g(L)}$, and gap
$E_4(0)-E_3(0)\ge a:=6\sqrt3|K_*|(1+\kappa(0)-C(g+\varepsilon_*))>1.52\cdot 6\sqrt3|K_*|$.

Work in units $J=1$. Passing to the interaction picture of $J_W D$ (whose commuting
plaquette rotations $e^{iuJ_W D}(\cdot)e^{-iuJ_W D}$ enlarge any support by at
most one plaquette collar uniformly in $J_W u$) shows that the spin
Lieb--Robinson velocity of $H(s)$ is $O_M(J)$, independent of $J_W$ and $m$.
On the maximal interval $[0,s_*]\subset[0,1]$ where $E_4(s)-E_3(s)\ge a/8$,
evolve $P_s=T_s P_0^{\rm int}T_s^*$ as in Section~\ref{sec:transport}
with a Gevrey-$3/2$ Fourier filter $\widehat w$ supported in
$(-a/16,a/16)$, $\widehat w(0)=1$, and
$|w(u)|\le C m e^{-c(m|u|)^{2/3}}$ \cite{nsyloc}.

\emph{Locality of the full-spin flow.}
Write $V_{\rm off}=\sum_x v_x$ with exponentially localized anchors
of size $C\epsilon$. Let $k_{s,x}$ be the corresponding summand of
the flow generator. For a spin operator $A$ write $\mathrm{err}_{x,R}(A)$
for the distance in norm to operators supported in $B_R(x)$.
Truncate $v_x$ at $R/2$ and split the time integral at $c_1R$,
with $c_1$ below the inverse propagation velocity by a fixed factor.
The short-time error is exponentially small in $R$; the long-time
integrals of $|w(u)|$ and $|u w(u)|$ give, respectively,
\[
 \mathrm{err}_{x,R}(\mathcal W_s(v_x))
   +m\,\mathrm{err}_{x,R}(k_{s,x})
 \le C\epsilon e^{-c(mR)^{2/3}},\qquad
 \|\mathcal W_s(v_x)\|+m\|k_{s,x}\|\le C\epsilon .
\]
These estimates hold before transport by $T_s$. To control that
transport use $F_m(r)=(1+r)^{-3}e^{-c_2(mr)^{2/3}}$ with $c_2$
sufficiently small. Its convolution constant is uniform in $m$ by
subadditivity of $r^{2/3}$. Telescoping in concentric balls as in
\eqref{eq:rooted_flow_cost} gives
\[
 \|k_s\|_{F_m}
 \le C\frac{\epsilon}{m}\sum_{R\ge0}(1+R)^5e^{-c_3(mR)^{2/3}}
 \le C\epsilon m^{-7}=O(m^5).
\]
Truncate $\mathcal W_s(v_x)$ at $R/2$ before applying the flow.
The Lieb--Robinson bound for $T_s$ on $0\le s\le s_*\le1$ costs at most
$C\epsilon(\epsilon m^{-7})(1+R)e^{-c_4(mR)^{2/3}}$ outside $B_R(x)$:
the initial support has $O((1+R)^2)$ sites and the exterior sum of
$F_m$ costs $O((1+R)^{-1}e^{-c_4(mR)^{2/3}})$ per site.
Decreasing $c_4$ absorbs $1+R$ at cost $O(m^{-1})$, yielding a tail
$C\epsilon(\epsilon m^{-8})e^{-c'_4(mR)^{2/3}}\le C\epsilon e^{-c'_4(mR)^{2/3}}$
since $\epsilon=O(m^{12})$.

Define the transported anchors and their centered versions by
\[
 X_x(s)=\int_0^s T_v^*\mathcal W_v(v_x)T_v\,dv,\qquad
 Z_x(s)=X_x(s)-\tfrac13\Tr(P_0^{\rm int}X_x(s))\id .
\]
Differentiating the transported Hamiltonian gives
$T_s^*H(s)T_s=H_0+\sum_x X_x(s)$. Each $Z_x(s)$ has norm at most
$C\epsilon$ and approximation error at most
$C\epsilon e^{-c'(mR)^{2/3}}$ in $B_R(x)$. The frequency support
implies $[\mathcal W_v(v_x),P_v]=0$, hence $[Z_x(s),P_0^{\rm int}]=0$.
Applying Proposition~\ref{prop:vac_polish} at radius $\kappa L$
therefore controls the entire column, not just its compression:
$\|Z_x(s)P_0^{\rm int}\|\le C\epsilon e^{-c\psi_g(L)}$.

Fix each anchor $x\in\Lambda$ separately on the doubled space
$\widehat\HH_x=\bigoplus_\lambda(\mathcal F\otimes\mathcal F')$ of
Section~\ref{sec:double} (using the self-consistent quadratic reference
$H_R^{\rm sc}(1)$ and a Gevrey-$2$ spectral cutoff $q$ in Lemma~\ref{lem:cost}),
and define the commuting reverse-nested interacting clean-box projections
\[
 Q_{x,n}^{\rm int}:=C_{x,n}\,(\mathcal U_x^{\rm flat}\otimes\id_{\mathcal F'})\,
 U_x\prod_{j\in B_n(x)}(1-a_j^\dagger a_j)\,U_x^*\,
 (\mathcal U_x^{\rm flat}\otimes\id_{\mathcal F'})^*,
\]
where $\mathcal U_x^{\rm flat}:=\mathcal U_{\rm flat}(1)$ in the flat anchor
gauge $u_{\flatf}^x$ (with matrix $h_x$) is independent of $\lambda$ and $n$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Clean collapse.} Approximating $Z_x(s)$ by $T$ in
$B_{\lfloor\delta_0 n\rfloor}(x)$ gives
$C_{x,n}\widetilde{(T^*T)}^x C_{x,n}\le M_T\otimes\id$ with $M_T$ parity-even,
$\operatorname{supp}M_T\subset B_{n/8}(x)$ for $\delta_0$ small, and $\|M_T\|\le C\epsilon^2$
(Lemma~\ref{lem:clean}). Applying \eqref{eq:uflat_loc} to $M_T$ on
$Y=B_{n/8}(x)$ truncates $(\mathcal U_x^{\rm flat})^*M_T\mathcal U_x^{\rm flat}$
to $B_{n/4}(x)$ up to $C\epsilon^2 m^{-2}n^2(1+mn)^3 e^{-\psi_g(n/8)}$; then
\eqref{eq:double_trunc} truncates the $U_x$-rotation to $B_n(x)$ up to
$C\epsilon^2 n e^{-\frac12 cmn}$, collapsing it between empty-mode projections
to the expectation in the interacting flat vacuum, bounded by
$(\|T-Z_x\|+\|Z_x P_0^{\rm int}\|)^2$ since this vacuum belongs to
$\operatorname{ran}P_0^{\rm int}$. Hence, using the trivial bound for
bounded $n$,
\[
 \|\widetilde Z_x^x Q_{x,n}^{\rm int}\|
 \le C\epsilon\,m^{-1}n(1+mn)^{3/2}\,e^{-c\psi_g(n/8)}
 +C\epsilon\,e^{-c\psi_g(L)}.
\]
\item \emph{Interacting bad-patch occupation bound.} Take $C_0$ large enough
that $L/8\ge 2M_{\rm fin}$, $b_0\ge 16$, and $c_*$ sufficiently small. On a
clean box $C_{x,n}=1$ ($d_x\ge b_0 n\ge 16n$) in sector $\lambda$, boxes with
$d_x<2M_{\rm fin}$ number at most
$C M_{\rm fin}^2 d(w)=C' m^{-2}\log^6(2/g)\,d(w)$. For $d_x\ge 2M_{\rm fin}$
and $j\in B_n(x)\subset B_{d_x/16}(x)$, first localize the odd field
$(P_+^x c)_j$ to the clean ball $B_{d_x/8}(x)$ (margin $\ge d_x/16$) with error
$Ce^{-\frac1{16}\gamma m d_x}$ (from $|(P_+^x)_{jw}|\le C(1+|j-w|)^{-2}e^{-\gamma m|j-w|}$).
Compare the two evolutions by Duhamel in the clean gauge at $x$.
For roots in $B_{d_x/4}(x)$ use the anchor comparison of
Proposition~\ref{prop:int_dom}. For a root $y$ outside this ball,
truncate its generator at one third of its distance to $B_{d_x/8}(x)$.
The discarded tail is summable by the Gevrey row bounds and
\eqref{eq:rotated_anchor}; the retained operator is separated from
the initial field by at least two thirds of that distance.
The commutator bounds underlying \eqref{eq:qp_lr}, \eqref{eq:clean_lr}
and \eqref{eq:tcr_lr} thus give a summable tail also for these roots.
Explicitly, every resulting sum with fixed polynomial weights satisfies
$\sum_{r\ge d_x/8}(1+r)^p e^{-c\psi_g(r)}
\le C_p m^{-p-1}e^{-c'\psi_g(d_x)}$ by splitting the exponent in half.
Since $d_x\ge 2M_{\rm fin}$, a further fixed decrease of the rates
absorbs all polynomial losses. This gives
\[
 \big\|\mathcal U_x^{\rm flat}(P_+^x c)_j(\mathcal U_x^{\rm flat})^*
  -\mathcal U_{\rm spin}(\lambda;1)(P_+^x c)_j\mathcal U_{\rm spin}(\lambda;1)^*\big\|
 \le C m^{-2}d_x^2\,e^{-\frac12\psi_g(d_x)}.
\]
Applying Lemma~\ref{lem:cost} (with Gevrey-$2$ cutoff $q$) to the
gauge-invariant rotated vectors
$\eta_\lambda:=\mathcal U_{\rm spin}(\lambda;1)^*\xi_\lambda$ and inserting
Proposition~\ref{prop:int_dom} yields
\begin{align*}
 \sum_x\langle\iota_x\xi,(1-Q_{x,n}^{\rm int})\iota_x\xi\rangle
 &\le C(n+1)^2\Bigl(\frac{1}{m}\langle\xi,(H_0-E_1(0))\xi\rangle
  +\frac{\log^6(2/g)}{m^2}\langle\xi,D\xi\rangle\Bigr)\\
 &\quad+C(n+1)^2 N\,e^{-c\psi_g(L)}\|\xi\|^2.
\end{align*}
\end{enumerate}
Telescope $Y_n=(1-Q_{x,n}^{\rm int})\widetilde Z_x^x(1-Q_{x,n}^{\rm int})$
over $1\le n\le n_*=\lfloor c_*L\rfloor$. The sum of the occupation
weights against the first term of the clean bound costs
\[
 \sum_{n\ge1}(n+1)^2m^{-1}n(1+mn)^{3/2}e^{-c\psi_g(n/8)}
 \le C m^{-5},
\]
by splitting at $n=m^{-1}$. For the uniform centering error use the
trivial projection bound at each step, costing at most $CNn_*$ times
that error. The last truncation uses $n_*/8\ge c_*L/16$ and costs a
prefactor $C\epsilon N m^{-1}L(1+mL)^{3/2}$, while the finite-size
occupation error costs $C\epsilon N m^{-5}$. Since $N=O(L^2)$, for
some $c_5,c_6>0$ we obtain
\begin{align*}
 \pm\sum_x Z_x(s)
 &\le C\frac{\epsilon}{m^6}\big(H_0-E_1(0)\big)
  +C\frac{\epsilon\log^6(2/g)}{m^7}D
  +C\epsilon m^{-5} L^5 e^{-c_5\psi_g(c_*L/16)}\,\id\\
 &\le C' m^4\big(H_0-E_1(0)\big)+C' e^{-c_6\psi_g(L)}\,\id .
\end{align*}
Here \eqref{eq:int_dom} controls $J_W D$ by twice the excitation
energy up to a finite-size tail, and $\epsilon=O(m^{12})$ gives
$\epsilon m^{-7}\log^6(2/g)=O(m^4)$. Since
$\psi_g(c_*L/16)\ge\sqrt{c_*/16}\,\psi_g(L)$, the joint volume
threshold allows us to absorb the polynomial prefactors by choosing
$c_6$ sufficiently small.
On $(P_0^{\rm int})^\perp$,
\begin{align*}
 T_s^* H(s)T_s-E_1(0)-\frac13\sum_x\Tr(P_0^{\rm int}X_x(s))
 &\ge(1-C'm^4)\big(H_0-E_1(0)\big)-C' e^{-c_6\psi_g(L)}\,\id\\
 &\ge(1-C'm^4)a-C' e^{-c_6\psi_g(L)}.
\end{align*}
On $\operatorname{ran}P_0^{\rm int}$ the initial splitting and the
centered anchors bound the norm of the same operator by
\[
 CNe^{-cmL}+C\epsilon N e^{-c\psi_g(L)}\le C'e^{-c_6\psi_g(L)}\ll m
\]
after a further fixed rate reduction. Thus $s_*=1$ by continuity and
\[
 E_4-E_3\ge(1-C'm^4)a-2C'e^{-c_6\psi_g(L)}>1.52\cdot 6\sqrt3|K_*|.
\]
The relative loss $O(m^4)$ and the superpolynomial finite-size error
are absorbed by increasing $C$ in the stated $O(g+\varepsilon_*)$ correction.

To connect the ground projections, first remove the interaction at
fixed plaquette penalty. Along the path
$H_0(\sigma)=J_W D+H_R^{\rm spin}+\sigma(W_{\rm int}^{\rm clean}+\Delta H_{\rm vort})$
($\sigma\in[0,1]$), Theorem~\ref{thm:rg_gap} (whose weighted two-mark decay in
Lemma~\ref{lem:twomark} and spectral transfer in Step~1 of its proof yield the
real-coupling spectral gap uniformly across $\sigma\in[0,1]$) and
Proposition~\ref{prop:int_dom} (proved for every $\sigma\in[0,1]$) maintain a
uniform gap $\ge\frac12 a$ on all of $\HH$, with $J_W$-independent spin
velocity $O_M(J)$ in the interaction picture of $J_W D$;
its Gevrey quasi-adiabatic continuation $T_1^{\rm int}$ connects
$P_0^{\rm free}(H_R)$ to $P_0^{\rm int}$. Hence
$P_{\rm gs}=U_* T_1 T_1^{\rm int} P_0^{\rm free}(U_* T_1 T_1^{\rm int})^*$
connects $H_{\rm Z}(h)$ to the matched quadratic reference with
$J_W D$ retained. The last conjugation follows the isospectral path
$e^{-vS}(H_0+V_{\rm off})e^{vS}$, $0\le v\le1$.
For $O$ supported in $B_{\kappa L}$, truncate $U_*^* O U_*$
to $B_{2\kappa L}$ by the finite-range generator bound of
Proposition~\ref{prop:ls_block}, then its $T_1$-transport to
$B_{3\kappa L}$ by the $F_m$ bound above. The two errors are at most
$C\|O\|L^2(e^{-cL}+e^{-c(mL)^{2/3}})$. Applying local
indistinguishability of $P_0^{\rm int}$ on this last box gives the
claimed bound for $P_{\rm gs}$ with smaller rates $c',c''$.

It remains to turn off the quadratic correction. On the path
$h_R^{(0)}+v\,\delta h_{\rm quad}$,
$0\le v\le1$, the flat gap stays above $m_0/2$ by Weyl's inequality,
the parity is unchanged, and the twist splitting is $O(Ne^{-cm_0L})$
by the same strip estimate as in Section~\ref{sec:rg}. In every
vortical sector the quadratic baseline of
Lemma~\ref{lem:clean_prop_quad}, now with $\sigma=0$ and integrated
only up to $v$, bounds the vacuum energy from below by the flat
value minus $Cd(w)+O(Ne^{-cm_0 L})$. The penalty $J_W D$ dominates
this loss. This finite-range path reaches the solvable chiral model
and keeps a spin gap of at least $c|K_*|$ throughout.
\end{proof}

\part{Sublinear-penalty and periodic-field spin gaps}\label{part:micro}

\section{Sublinear-penalty and periodic-field spin gaps}\label{sec:micro}

Measuring the energy at the original Dirac point can give a poor
estimate of the gap. An anisotropic field can move the cone farther
in momentum than the width of its massive region. Even the fourth-order
term $t^2/W^3$ can exceed the cubic scale $t^3/W^2$ when $W<t^{-1}$.
The useful distinction is which terms move the cone and which open it.

We make two rotations. The first separates vortex numbers, with
denominators set by $J_W$. A cancellation along three-bond paths
then lets us include the entire two-field correction at fourth order
in the quadratic dispersion (Proposition~\ref{prop:fourfield}). The
second rotation uses the energies at the displaced cones. It removes
the terms that connect the vacuum to excited states, leaving scattering
terms whose size we can measure against $\ex$.

Set $K_{\mathbf h}:=3h_xh_yh_z/(2J_W^2)$. For a periodic field
$-Jt\sum_{i,a}r_{i,a}\sigma_i^a$ ($\max_{i,a}|r_{i,a}|=1$) of rectangular cell
period $d_1\times d_2$ ($d_i\mid L_i$) with at least one $d_i$ not divisible by
three (so the two unperturbed Dirac valleys remain distinct in the folded
Brillouin zone), put $D_c=d_1d_2$ and define for cyclic $(a,b,c)$ the scalar
chain and star weights
\begin{equation}
 x^r_{j,ab}=r_{n_a(j),a}r_{n_b(j),b}r_{j,c},\qquad
 y^r_j=\prod_a r_{n_a(j),a},\qquad
 p=\max_{j,a,b}\{|x^r_{j,ab}|,|y^r_j|\},                  \label{eq:texture}
\end{equation}
together with the two sublattice-averaged signed masses
\begin{equation}
 M_s=\frac1{D_c}\sum_{j\in s}
 \left(\frac13\sum_{\rm cyc} x^r_{j,ab}+\kappa(0)y^r_j\right)
 \quad(s=A,B),\qquad M_*=\min(|M_A|,|M_B|).                 \label{eq:texturemass}
\end{equation}
A chain centered on $A$ connects two $B$-sites and conversely. Thus the
two diagonal entries at one valley are proportional to $M_B$ and $-M_A$.
When $M_A M_B>0$ they straddle zero, and the nearer one sets the gap.

\begin{theorem}[Sublinear-penalty and periodic-field spin gaps]\label{thm:micro}
Fix $J>0$ and an aspect bound $\max(L_1,L_2)/L\le\rho_0$. In each regime below,
at fixed parameters the lowest three full-spin eigenvalues split by
$O_{t,W}(J L^{-\infty})$ and are locally indistinguishable as in
Theorem~\ref{thm:main}, with ground projection connected by a quasi-local spin
unitary to the free chiral model of sign $\sgn(h_xh_yh_z)$ in \textup{(i)} and
$\sgn M_A$ in \textup{(ii)}.
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform off-plane fields at sublinear penalty.} Fix $c,\sigma>0$
and $0<\gamma\le1$, and put $\lambda=|K_{\mathbf h}|/J$ and
$\theta=\min\{1/14,\sigma/(4+2\sigma)\}$. Whenever $0<t<t_0(c,\sigma,\gamma)$,
$\min_a|h_a|\ge\gamma Jt$, and $W\ge c\,t^{-1/2-\sigma}$, the full-spin
eigenvalues of $H_{\rm Z}(\mathbf h)$ in \eqref{eq:generalfield} obey
\begin{equation}
 \limsup_{L\to\infty}
 \left|\frac{E_4-E_3}{6\sqrt3\,|K_{\mathbf h}|}-(1+\kappa(0))\right|
 \le C_{c,\sigma,\gamma}\lambda^\theta ;                 \label{eq:microgap}
\end{equation}
in particular, $\liminf_{L\to\infty}(E_4-E_3)>1.52\cdot 6\sqrt3|K_{\mathbf h}|$
for sufficiently small $t$.
\item \emph{General periodic textures across an amplitude window.} Fix
$0<\epsilon<1/2$, $\gamma>0$, and an admissible period $(d_1,d_2)$, and write
$\lambda_0=3t^3/(2W^2)$ and $\lambda=\lambda_0 p$. For all sufficiently large
$W$, whenever
\begin{equation}
 W^{-2+\epsilon}\le t\le W^{1/2-\epsilon},\qquad
 p\ge W^{-\epsilon/2},\qquad M_A M_B>0,\qquad M_*\ge\gamma p ,
 \label{eq:fieldwindow}
\end{equation}
the full-spin eigenvalues satisfy
\begin{equation}
 \limsup_{L\to\infty}
 \left|\frac{E_4-E_3}{6\sqrt3\,J\lambda_0 M_*}-1\right|
 \le C_{\epsilon,\gamma,d_1,d_2}\lambda^{\epsilon/32},
 \label{eq:windowgap}
\end{equation}
with prefactor uniform over the allowed textures and amplitudes.
\end{enumerate}
\end{theorem}

For uniform fields, $M_A=M_B=(1+\kappa(0))r_xr_yr_z$, so \eqref{eq:fieldwindow}
admits arbitrary fixed amplitudes $0<t<\infty$ at large $W$ as well as field
directions as close to a coordinate plane as $|r_xr_yr_z|\ge W^{-\epsilon/2}$.

For $r_A=(1,1,0)$ and $r_B=(0,1,1)$, every star weight vanishes.
One chain survives at each site: $yz$ at an $A$-center and $xy$ at a
$B$-center. Thus $M_A=M_B=1/3$, and \eqref{eq:windowgap} gives a
leading gap of $3\sqrt3\,Jt^3/W^2$ (Figure~\ref{fig:field_regimes}b).

\begin{corollary}[Nonperiodic sign patterns and small field errors]\label{cor:signfield}
In Theorem~\ref{thm:micro}\textup{(ii)}, one may replace $Jtr_{i,a}$ by
\[
 h_{i,a}=Jt\,s_{i,a}r_{i,a}+b_{i,a},\qquad
 s_{i,a}=\pm1,\quad \prod_a s_{i,a}=1,\quad
 s_{i,a}=s_{n_a(i),a},
\]
with arbitrary sign patterns $s_{i,a}$ (yielding exact isospectrality at $b=0$)
and arbitrary perturbations $\max_{i,a}|b_{i,a}|/J\le\lambda^B$ for a
sufficiently large fixed $B$ depending only on the parameters of
Theorem~\ref{thm:micro}\textup{(ii)}.
\end{corollary}

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_field_regimes.pdf}
\caption{(a)~In the blue region the volume and field can be scaled
together (Theorem~\ref{thm:full_zeeman}). In the teal region
$W^{-2+\epsilon}\le t\le W^{1/2-\epsilon}$ and on the bottom strip
$J_W=0$, we take the thermodynamic limit first
(Theorem~\ref{thm:micro} and Corollary~\ref{cor:signfield}, and
Theorem~\ref{thm:unpenalized}, respectively).
(b)~Left: internal Majoranas telescope along a fourth-order three-bond path
into opposite-sublattice quadratic hopping $-iu_{e_1}u_{e_2}u_{e_3}c_{A_0}c_{B_3}$
with $A\to B$ link signs (Proposition~\ref{prop:fourfield}). Right: for the
planar texture $r_A=(1,1,0)$ and $r_B=(0,1,1)$, every star weight vanishes yet
the $yz$-chain at an $A$-center retains weight $x^r_{j,yz}=1$. The
leading gap is $3\sqrt3\,Jt^3/W^2$.}\label{fig:field_regimes}
\end{figure}

We prove parts~\textup{(i)} and \textup{(ii)} of Theorem~\ref{thm:micro}
together. Set $J=1$ and $F_r=\sum_{i,a}r_{i,a}\sigma_i^a$ using the notation
\eqref{eq:texture}--\eqref{eq:texturemass} (taking $d_1=d_2=1$, $r_{i,a}=h_a/t$,
and $p=|r_xr_yr_z|$ in part~\textup{(i)}). In both regimes,
$\lambda_0=3t^3/(2W^2)$ and $\lambda=\lambda_0 p$. Throughout this section we
use the local scaling exponent
\[
 \delta=2\theta=
 \begin{cases}
 \min\{1/7,2\sigma/(4+2\sigma)\}&\text{in Theorem~\ref{thm:micro}(i)},\\
 \epsilon/16 &\text{in Theorem~\ref{thm:micro}(ii)},
 \end{cases}
 \qquad \ell=1+|\log\lambda|,\quad \rho=\lambda^{-1/32}.
\]
Both regimes obey the common scale inequalities
\begin{equation}
 \frac{t^2}{W}+\frac{1+t}{Wp}+\frac1{tW^2p}\le C\lambda^\delta,
 \qquad C^{-1}\lambda^{-1/8}\le W\le C\lambda^{-2}.
 \label{eq:scales-mic}
\end{equation}
Indeed, in Theorem~\ref{thm:micro}(i), substituting $p\ge\gamma^3$ and
$W\ge c t^{-1/2-\sigma}$ places the worst ratio to $\lambda^\delta$ at the
lower endpoint of $W$, whereas in Theorem~\ref{thm:micro}(ii) we have
$C^{-1}W^{-8+5\epsilon/2}\le\lambda\le C W^{-1/2-3\epsilon}$, making the three
ratios $O(W^{-2\epsilon})$, $O(W^{-1/2-\epsilon/2})$, and $O(W^{-\epsilon/2})$
respectively. In particular, $1+t+\rho^2\ell^b=o(W)$ for every fixed $b$.
Constants may depend on the fixed period and theorem parameters, uniformly in
$W,t$, and the allowed textures; all local patch calculations below are
evaluated for $L$ sufficiently large at fixed $(t,W)$ so that every patch and
its collars are contractible. Table~\ref{tab:sec9_scales} summarizes the
scales and local symbols used throughout Section~\ref{sec:micro}.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}p{.22\linewidth}p{.26\linewidth}p{.44\linewidth}@{}}
\toprule
Symbol & Definition / scaling & Role in Section~\ref{sec:micro} \\
\midrule
$t$, $W$ & $\|\mathbf h\|_\infty/J$, $J_W/J$ & Dimensionless field amplitude and plaquette penalty \\
$\lambda_0$, $p$, $\lambda$ & $3t^3/(2W^2)$, $\max\{|x^r|,|y^r|\}$, $\lambda_0 p$ & Bare cubic scale, texture weight, and effective mass scale \\
$M_A,M_B,M_*$ & \eqref{eq:texturemass}, $\min(|M_A|,|M_B|)$ & Sublattice-averaged signed masses at the displaced valleys \\
$m_R$ & $6\sqrt3\,\lambda_0 M_*+O(\lambda^{1+\delta})\asymp\lambda$ & Flat Dirac gap of the matched reference $H_R$ \\
$\theta$, $\delta$ & $\theta=\delta/2$ (cf.~\eqref{eq:scales-mic}) & Local error exponent (distinct from $\delta$ in Part~II) \\
$\ell$, $\rho$ & $1+|\log\lambda|$, $\lambda^{-1/32}$ & Log factor and Chebyshev buffer multiplier ($r_s=\lceil\rho/s\rceil$) \\
\bottomrule
\end{tabular}
\caption{Scales and local notation for Section~\ref{sec:micro}.}\label{tab:sec9_scales}
\end{table}

\subsection{The rotation that separates vortex numbers}\label{sec:losses}

For a spin interaction use the norm
\[
 \|\Phi\|_a=\sup_i\sum_{X\ni i}|X|e^{a\sqrt{\diam X}}\|\Phi(X)\|,
\]
modulo scalars. We say an interaction satisfies a polynomial bound if
$\|\Phi\|_a\le C_q\lambda^{-b}$ at $a=\lambda^b$ for some fixed $b>0$
independent of the truncation order $q$, and is a small remainder of
order $A$ if $\|\Phi\|_a\le C_A\lambda^A$ at such a rate.

\begin{lemma}[Polynomial locality losses]\label{lem:polyloss}
An anchored sum with radius $\le C_q\lambda^{-2}$ and sum of norms per
anchor $\le C_q\lambda^{-1}$ has a polynomial bound. Conjugation for time
$|u|\le1$ by a generator with a polynomial bound maps interactions with a
polynomial bound to interactions with another such bound, and loses at most
a fixed power of $\lambda^{-1}$ on a small remainder. The same conclusions
hold for integrals of these conjugations with bounded total weight.
\end{lemma}
\begin{proof}
For the first assertion count $O_q(\lambda^{-4})$ anchors through a site
and as many sites per support, and take $a\le\lambda^2$. For the second,
the commutator iteration with the submultiplicative weight
$e^{a\sqrt r}$, followed by conditional expectation onto the $r$-neighborhood
of $X$, bounds the truncation error for $B_X$ by
\[
 C|X|\|B_X\|\min\{1,\exp(C\|\Phi\|_a |u|-a\sqrt r)\}.
\]
Indeed each chain of overlapping supports from $X$ to the exterior has
sum of square roots of diameters at least $\sqrt r$; summing successive
intersection sites costs the $|X|$ factor in the interaction norm
\cite{nsyloc}. Applying $e^{-a\sqrt r/2}$ for $r\ge R_0=(2+2C\|\Phi\|_a)^2/a^2$
and the trivial bound $1$ for $r<R_0$, we telescope conditional expectations in
integer $r$. At rate $a'\le\min(a/8,(1+R_0)^{-1/2}/4)$, the enlarged support
contributes at most $e^{a'\sqrt{\diam X}}e^{a'\sqrt{2r}}$, while polynomial
site and volume counts are absorbed into the remaining stretched exponential
with only a fixed polynomial loss.
\end{proof}

Write $T=T_{\rm ex}$ and $V=T-tF_r$. For any fixed $q\ge4$, there is an
anti-Hermitian local polynomial $S_D=\sum_{j=1}^q W^{-j}S_{D,j}$ such that
\begin{equation}
 e^{S_D}H_{\rm Z}e^{-S_D}
 = WD+\sum_{j=1}^q W^{1-j}Z_j+R_D,\qquad
 [Z_j,D]=0,\qquad \|R_D\|_{a_0}\le C_q W((1+t)/W)^{q+1}   \label{eq:firstrot}
\end{equation}
for a fixed $a_0>0$. Indeed, cancelling the off-diagonal coefficient $B_j$ at
order $u^j$ in $D+uV$ via $S_{D,j}=\mathcal K(B_j)$ and $Z_j=\mathcal E(B_j)$
(using $[\mathcal K(B_j),D]=-(B_j-\mathcal E(B_j))$ from
Section~\ref{sec:wick}) yields finite-range nested commutators homogeneous of
degree $j$ in $V$, resolving only the integer spectrum of $D$. Taylor's
integral remainder conjugates a finite-range $(q+1)$-fold bracket of per-cell
size $C_q W((1+t)/W)^{q+1}$ for time at most one, giving \eqref{eq:firstrot} by
Lemma~\ref{lem:polyloss}; since $(1+t)/W=O(W^{-1/2})$ throughout
\eqref{eq:scales-mic}, the remainder is $O_q(W^{-(q-1)/2})=O_q(\lambda^{(q-1)/16})$.

For a local $D$-diagonal term, subtract a local flux-preserving representative
of its value in a clean collar. To see this, twirl over incident plaquettes
and use Lemma~\ref{lem:clean}; an even matter word in a tree gauge lifts
back to spins by pairing its sites and multiplying bonds along connecting
paths, with the phases fixed by \eqref{eq:maj_ops}. Both operators have
the same action on a clean input: a $D$-diagonal operator cannot introduce
vortices there without removing one in its support. Their Hermitian
difference $B_x$ thus obeys $B_x=(1-C_x)B_x(1-C_x)$ with $C_x$ the clean
collar projection. Summation costs at most $C_q(1+t)D$ in absolute quadratic
form, since $\sum_x(1-C_x)\le C_q D$ and
$W^{1-j}(1+t)^j\le C_q(1+t)$. This also applies to scalar
representatives. Throughout, an absolute form bound by $A$ means the two
inequalities $-A\le B\le A$.

The clean block through degree three is the weighted version of
\eqref{eq:coeff}. Indeed the
diagonal blocks of $S_D$ vanish and $Pe^{-S_D}P$ is positive Hermitian
through order two as a series about the identity. Its polar unitary
therefore differs from the canonical graph convention only at order
three, which cannot change the block before degree four. Equivalently,
expanding the first two commutators gives \eqref{eq:kato}. Write
$v_e=r_{i,a}r_{j,a}$ on $e=ij$ of color $a$. A two-step walk using
opposite endpoints has weight $v_e$, while the six permutations of
each surviving triangle have the same weight as one another, even
for nonuniform fields. The cancellation at a repeated center remains
pairwise. In the folded double commutator a bond receives
$4\sum_{b\ne a}r_{k,b}^2$ from endpoint $k$. The chain and star
couplings are therefore $\lambda_0 x^r_{j,ab}$ and $\lambda_0 y_j^r$,
and the bond couplings are
\begin{equation}
 J_{b,e}=1+\frac{t^2 v_e}{W}
             -\frac{t^2}{2W^2}\sum_{k=i,j}\sum_{b\ne a}r_{k,b}^2 .
 \label{eq:anisobond}
\end{equation}

\begin{proposition}[Two-field path identity]\label{prop:fourfield}
The degree-four part of the clean block with exactly two field insertions
is $-t^2/W^3$ times the compression of
\begin{equation}
 \begin{split}
 \mathcal L_r={}&\sum_{i,a}r_{i,a}^2\id+
 \sum_e\left(2v_e-\tfrac12\sum_{b\sim e} v_b\right) B_e\\
 &+\sum_{\{e_1,e_2,e_3\}_{\rm path}}
 \frac{v_{e_1}+v_{e_3}}{2}\,B_{e_1}B_{e_2}B_{e_3}.
 \end{split}                                               \label{eq:pathfour}
\end{equation}
Here $b\sim e$ denotes a distinct bond sharing an endpoint with $e$, and the
last sum runs over unoriented nonbacktracking paths of length three,
with the bonds written in path order. In particular, apart from its
constant this term is purely quadratic, between opposite sublattices.
\end{proposition}
\begin{proof}
The first-order-in-$t$ generator from $P$ to $D=2$ solves the
Sylvester equation with denominator $2W+T_2\,\cdot-\cdot\,T_0$, where
$T_d=P_dTP_d$. In the $P$ block one takes half its commutator with
$-tF_r$: the generator at order $t^2$ is off-block and its commutator
with $WD+T$ has zero compression. Expanding the inverse \emph{formally}
to second order in the exchange difference gives
$-t^2 P\{F_r,[T,[T,F_r]]\}P/(16W^3)$.

For the inner flip $S=\sigma_i^a$ on $e=ij$ the outer flip must be
$S$ or $\sigma_j^a$. In the inner commutator only a bond $b\ne e$
incident at $i$ contributes. In the next commutator the bond must be
$b$, $e$, or a continuation $d\ne b$ at the far end of $b$: the third
bond at $i$ anticommutes with both $S$ and $B_b$. Taking the
anticommutator with the two possible outer flips gives, per inner
flip with its field weight,
\[
 16r_{i,a}^2\id+v_e\left(16 B_e-8\sum_{b\ni i,\,b\ne e}B_b
       +8\sum_{b,d} B_d B_b B_e\right).
\]
Summing over endpoints and dividing by $16$ gives \eqref{eq:pathfour}.
Path reversal has two anticommutations and preserves the product.
The two internal matter operators telescope by \eqref{eq:maj_ops}.
For uniform $r$ the bond coefficient becomes $3r_a^2-\sum_b r_b^2$;
it vanishes for $[111]$.
\end{proof}

All remaining clean terms contain either at least three fields at
degree four or at least two at degree five and above: $T$ alone needs
no rotation and one field has nonzero syndrome. Thus the remaining
per-cell coefficient sum is bounded by
\begin{equation}
 C_q\left(\frac{t^3(1+t)}{W^3}+\frac{t^2}{W^4}\right)
 \le C'_q\lambda^{1+\delta}.                              \label{eq:twofield}
\end{equation}
Indeed for three or more fields start at degree four and insert
additional factors bounded by $(1+t)/W$; for exactly two fields the
remaining insertions are exchange terms. The last inequality uses
\eqref{eq:scales-mic}.
Removing the $O(t^2/W^3)$ two-field contribution via \eqref{eq:pathfour} is
what lowers the penalty threshold below $W\sim t^{-1}$, where the ratio
$1/(tWp)$ to the mass scale is no longer small.

For Wick subtraction use the infinite-plane isotropic vacuum at
$J_b=1,K=0$ (the Dirac points have measure zero). In
\eqref{eq:wick} the nearest-neighbor contraction is $\kappa(0)$ and
the same-sublattice contraction is zero. Define the spin reference
$H_R$ in all sectors with bonds $J_{b,e}$, chains of strength
\begin{equation}
 K_{j,ab}^R=\lambda_0\left(x^r_{j,ab}+\kappa(0)y^r_j\right)   \label{eq:localmatch}
\end{equation}
and the extra term $-t^2\mathcal L_r/W^3$ without its constant.
Write $\ex$ for its excitation operator. The bonds and three-bond
paths connect opposite sublattices and differ from the unperturbed
exchange by $O(t^2/W)=O(\lambda^\delta)$ in each fixed Bloch derivative.
For example, write $2if_R$ for the off-diagonal symbol when $r_{i,a}=1$.
The three-step walks give $f|f|^2$; subtracting three backtracks at
each end and restoring their single overlap leaves $f(|f|^2-5)$.
The correction $(t^2/W^3)f(|f|^2-5)$ therefore changes the slope of
the cone but leaves its zero fixed in this symmetric case.

\subsection{The two signed masses in a periodic field}\label{sec:folded}
At a Dirac valley an $A$ plane wave samples the chains centered on $B$,
and a $B$ plane wave samples those centered on $A$. A periodic field
can give these two waves unequal energy shifts. We therefore need the
distance of the nearer band to zero, even when the center of the band
pair has moved. Let $h_R(k)$ be the $2D_c$-dimensional flat symbol of $H_R$ and
$m_R=\min_k\dist(0,\operatorname{spec}h_R(k))$. We claim
\begin{equation}
 m_R=6\sqrt3\,\lambda_0 M_*+O(\lambda^{1+\delta})\asymp\lambda .
 \label{eq:shiftcone}
\end{equation}
The reason the smaller of the two masses enters is visible in the
low-energy block. Near the displaced positive valley it has the form
\begin{equation}
 \begin{pmatrix}
  6\sqrt3\,\lambda_0 M_B & 2iF(k)\\
  -2i\overline{F(k)} & -6\sqrt3\,\lambda_0 M_A
 \end{pmatrix}
 +O(\lambda^{1+\delta}) .                                 \label{eq:twomasses}
\end{equation}
Here $F$ is the hopping amplitude between the two low bands before
we add the chains. For diagonal entries $a,-b$ with $ab>0$, the
distance of the displayed matrix without its error to zero is
\[
 \sqrt{(a+b)^2/4+4|F|^2}-|a-b|/2 .
\]
It takes its smallest value $\min(|a|,|b|)$ at $F=0$. We locate
this zero first, then justify the compression on the scale of the gap.

First omit the chains. In the folded momentum basis the unperturbed
symbol is the direct sum of the two-by-two blocks at $k+G$, where
$G=(2\pi j_1/d_1,2\pi j_2/d_2)$ modulo $2\pi$. The difference of the
two valleys is not a reciprocal vector of the period. Near either
valley exactly one pair of bands is close to zero; all other bands
are separated from zero by a fixed positive constant. For the perturbed
opposite-sublattice symbol, project onto this pair using a fixed
resolvent contour. The projection commutes with sublattice grading,
since it is a spectral projection of the squared symbol. In each
sublattice normalize the projection of the unperturbed valley plane
wave. The two resulting vectors differ from the original ones by
$O_j(\lambda^\delta)$ in $C^j$, by the resolvent identity. In this
frame the low block has zero diagonal and upper entry $2iF(k)$ with
$F(k)=f(k+G)+O_j(\lambda^\delta)$. The inverse function theorem
gives one simple zero $k_\pm'$ per neighborhood, displaced by
$O(\lambda^\delta)$, and $|F(k)|\ge c|k-k_\pm'|$ there after shrinking
the neighborhoods. Compactness excludes other small bands.

Restore \eqref{eq:localmatch}, of norm $O(\lambda)$. In a valley
neighborhood the low block, up to a uniform operator error $O(\lambda^2)$,
is the compression of the full symbol in the preceding frame. Indeed,
the graph of the perturbed spectral pair over the old pair has slope
$O(\lambda)$ by the same contour bound; its normalization changes the
compression only at second order, since the off-block is $O(\lambda)$.
The chain compression is diagonal. At the positive valley
$(2\pi/3,-2\pi/3)$ the original $A$ plane wave sees chains centered on
$B$; each of the three oriented sine factors is $-\sqrt3/2$ in
$\zeta$, with prefactor $-4$ on $A$. The plane-wave expectation
averages each coupling over the period. On $B$ the prefactor is $+4$
and the centers are on $A$. Within $O(\lambda)$ of $k_+'$, the
changes of frame and momentum are $O(\lambda^\delta)$, multiplying
the $O(\lambda)$ chain strength. This proves \eqref{eq:twomasses};
at the other valley the diagonal signs reverse. Testing at $k_\pm'$
gives an upper bound of order $\lambda$. The lower bound on $|F|$
and Weyl's inequality then confine any minimizer to these same
$O(\lambda)$ neighborhoods, proving \eqref{eq:shiftcone}.

Two consequences will be used below. First, turn off the corrections
to opposite-sublattice hopping while interpolating every chain strength
to the common value $\lambda_0\sgn(M_A) M_*$. The same proof applies
uniformly along this interpolation since the two averages keep their
sign and magnitude at least $M_*$. Hence the parity rule is unchanged.
The function $\Tr\sqrt{h_R(k)^2}$ is analytic in a strip at fixed
parameters by holomorphic functional calculus. Summing its Fourier
series on the twisted supercell grids gives vacuum energy differences
$O_{t,W}(N e^{-c_{t,W}L})$. Second, the normalized area on which any
band has absolute value $\le s$ is $O(s^2)$ uniformly: it is empty for
$s<m_R$, and otherwise $|F|\le C(s+\lambda)\le C's$ near either
valley for small $s$. This also bounds every site spectral distribution.

Modulo a scalar, \eqref{eq:firstrot} becomes
\begin{equation}
 WD+H_R+V_1+B_D+R_D,\qquad \pm B_D\le C_q(1+t)D .         \label{eq:start-matter}
\end{equation}
Here $V_1$ preserves flux and is a bounded-range lift of an even flat
interaction. In infinite-flat-vacuum Wick order for $H_R$ its degrees
$p\ge4$ have coefficient sum $O_q(\lambda)$ per cell and its degree two
has sum $O_q(\lambda^{1+\delta})$. Indeed \eqref{eq:wick} first cancels
the order-$\lambda$ bilinear in the bare vacuum. Passing to the matched
vacuum changes local contractions by $O(\lambda^\delta)$: the spectral
projection difference at momentum $k$ is bounded by
$C\min(1,\lambda^\delta/\min_G|f(k+G)|)$, integrable with integral
$O(\lambda^\delta)$ by the two simple zeros. This cost is multiplied
by a star coefficient of magnitude at most $\lambda$.
The valence is bounded at fixed $q$, and it is this $O(\lambda^{1+\delta})$
suppression of the matched bilinear that drives the second rotation.

\subsection{A finite-order matter rotation on the plane}\label{sec:plane-rotation}

A scattering process can exchange two particles of nearly equal
energy. Trying to eliminate it would introduce a small energy
\emph{difference} in the denominator. We leave such terms in place:
a mixed normal-ordered word annihilates the vacuum. For the pure
creation and annihilation words that we do eliminate, the denominator
is a \emph{sum} of positive energies. We construct this rotation first
on the plane, where momentum near the displaced cones is continuous.
The same inverse and the lift in Section~\ref{sec:lift-matter} will
also be used at $J_W=0$ in Section~\ref{sec:below}.

Choose a nonincreasing cutoff $\phi:[0,\infty)\to[0,1]$ equal to one
on $[0,1]$ and zero on $[2,\infty)$, with Gevrey-$2$ bounds
$\|\phi^{(l)}\|_\infty\le C^{l+1}(l!)^2$ for $l\ge0$.
For instance, on $1<v<2$ take the integral of $e^{-1/[u(1-u)]}$
from $v-1$ to $1$, normalized by its integral over $(0,1)$.
For $s=2^j m_R$, $j\ge0$, through the first $s$ above a uniform spectral
bound $M$, use $\chi_s(v)=\phi(v/s)-\phi(2v/s)$ on $v>0$, zero otherwise.
These sum to one on $[m_R,M]$. With $h_{\flatf}$ the matched flat
one-particle matrix, use the fields
\begin{equation}
 a^\pm_{s,u}(y)=\big(f^\pm_{s,u}(h_{\flatf})c\big)_y,\qquad
 f^\pm_{s,u}(v)=\chi_s(\pm v)e^{-u|v|},\quad u\ge0.          \label{eq:dyadlegs}
\end{equation}
Here $+$ annihilates and $-$ creates; at $u=0$ summing both signs and
all scales gives $c_y$. A multiplier row $k_{s,u}$ obeys
\begin{equation}
 \|k_{s,u}\|_1\le C e^{-c s u},\qquad
 \|k_{s,u}\|_2+\|a^\pm_{s,u}(y)\|\le Cs e^{-c s u}.         \label{eq:legbounds}
\end{equation}
Indeed the shell area is $O(s^2)$ by Section~\ref{sec:folded}, and
differentiating the matrix multiplier $j$ times costs
$C_j s^{-j}e^{-c s u}$. To avoid differentiating eigenvectors at
crossings, Fourier invert $v\mapsto f^\pm_{s,u}(sv)$; its Fourier
moments through order $j$ are $O_j(e^{-csu})$ by integration by
parts. Differentiating $e^{i\xi h_R(k)/s}$ by Duhamel costs at most
$C_j(1+|\xi|/s)^j$. The multiplier and its derivatives vanish off the
closed shell support.
Four integrations by parts give the first bound and Parseval and the CAR
give the second. A contraction summed in the relative displacement of
its two centers therefore costs $C$; at fixed displacement it costs
$Css'$ by Cauchy--Schwarz, in both cases retaining the time exponentials.
Hereafter displacements can be summed in supercells with a finite
internal site label. A root translation by a supercell preserves all
coefficients; every bound below is uniform in the internal labels.

We also record a finite-range implementation. On $[-M,M]$ the degree-$r$
Chebyshev truncation $f^{\pm,[r]}_{s,u}$ has error
\begin{equation}
 \|f^\pm_{s,u}-f^{\pm,[r]}_{s,u}\|_\infty
 \le C s^{-1}e^{-c\sqrt{sr}}e^{-c s u}.                    \label{eq:tailleg}
\end{equation}
The $j$th derivative in the cosine angle is bounded by
$C^{j+1}(j!)^2s^{-j}e^{-c s u}$ by the product rule, absorbing powers
of $su$ in the exponential. Integrating the Fourier coefficient of
index $n$ by parts $j=\lfloor c'\sqrt{sn}\rfloor$ times and summing
the tail proves the estimate with smaller $c$. It applies also to a
time derivative with a changed constant. An individual $T_n(h/M)$ row
has $\ell^2$ norm at most one, range $O(n)$ and $\ell^1$ norm $O(1+n)$
in every gauge. Thus cutting at $r_s=\lceil\rho/s\rceil$ costs less
than any power of $\lambda$ also in row $\ell^1$, including polynomial
spatial weights. We use the notation $O(\lambda^\infty)$ for such
bounds, always at fixed expansion orders.

Let $\mathcal P$ keep just the nonconstant pure creation and pure
annihilation words of a normal-ordered even interaction. For a pure
creation word replace every leg $a^-_{s,u}$ by $a^-_{s,u+v}$ and integrate
over $0\le v<\infty$; for pure annihilation use the negative of this
operation. Denote the map by $\mathcal I$. It yields an anti-Hermitian
generator on Hermitian input and
\[
 [\mathcal I\mathcal P A,H_R]=-\mathcal P A.
\]
This follows by differentiating in $v$: the denominator is a sum of
positive one-particle energies, so the integral costs $C/S$ in
\eqref{eq:legbounds}, where $S$ is the largest outgoing scale of the
word.

Use a formal variable $z$ to count copies of $V_1$, and define
$S(z)=\sum_{i=1}^n z^i S_i$. Recursively take $A_i$ to be the coefficient
of $z^i$ in
\[
 \exp\!\left(\operatorname{ad}_{\sum_{j<i} z^j S_j}\right)
 (H_R+zV_1),\qquad S_i=\mathcal I\mathcal P A_i ,
 \qquad \operatorname{ad}_X Y=[X,Y].
\]
Thus $A_1=V_1$ and the surviving coefficient is $A_i-\mathcal P A_i$.
In brackets ending in $H_R$ first replace $[S_j,H_R]$ by
$-\mathcal P A_j$. Every subsequent operation is a binary join
$[\,\mathcal I\mathcal P A,B\,]$ followed by normal ordering and
possibly a selection of words. Scalars do not enter further joins.

Although each denominator $1/S$ in $\mathcal I$ can reach $O(1/\lambda)$ at
the bottom shell $S\sim m_R\asymp\lambda$, every high-order tree still gains a
strict positive power of $\lambda$: each join with a hard top scale
$S\ge\sqrt\lambda$ directly gains $\sqrt\lambda$ in $\lambda/S$, while vertices
that avoid hard joins must carry soft external or nonspanning legs whose
operator norms supply the same factor $\sqrt\lambda$.

\begin{lemma}[Power count for finite trees]\label{lem:treepower}
For each fixed number $k$ of original vertices, root a word at one
original cell and sum absolute coefficients over all other cells,
scales and integral parameters, retaining the row exponentials of
\eqref{eq:legbounds}. With the external fields not yet charged their
norms, this sum is at most $C_k\ell^{b_k}\lambda$. For two outgoing legs
it is at most $C_k\ell^{b_k}\lambda^{1+\delta}$. With all external
operator norms included, it is at most
\begin{equation}
 C_k\ell^{b_k}\lambda^{1+\theta(k-1)},\qquad
 \text{and at most } C_k\ell^{b_k}\lambda^2
 \text{ if }k\ge2.                                        \label{eq:treepower}
\end{equation}
These estimates apply to individual bracket trees, without cancellation
between trees. A final application of $\mathcal I$ costs at most
$C/\lambda$.
\end{lemma}
\begin{proof}
The uncontracted product cancels in the commutator of even normal words.
At each join select one cross contraction as a spanning line. These
$k-1$ lines form a tree on the original cells. Sum their displacements
using the row $\ell^1$ bounds; all other pairs cost $Css'$ pointwise.
Each integral at a join costs $C/S$, even when its legs are contracted
higher in the tree: their time variables add in \eqref{eq:dyadlegs}.
There are finitely many patterns at fixed order and at most a power
of $\ell$ scale choices. Consequently, if $b$ original vertices are
bilinear, the bound before charging external legs is, up to these factors,
\begin{equation}
 \lambda^{1+\delta b}
 \prod_{\rm joins}\frac{\lambda}{S}
 \prod_{\rm nonspanning\ pairs}ss'.                        \label{eq:treecost}
\end{equation}
Every $\lambda/S$ is bounded. For two external legs and $b=0$, at least
one nonspanning pair is needed by valence counting. Its left leg costs
at most $S$ at its join and cancels the denominator there. This proves
the bilinear estimate. At the last join of any nontrivial tree at least
one left leg besides the spanning leg remains; it either participates
in an extra pair or is external. Including its norm again cancels $1/S$,
giving the second bound in \eqref{eq:treepower}.

For the order-dependent gain call a leg soft if $s<\sqrt\lambda$ and
let $d$ count joins with $S\ge\sqrt\lambda$. Each such join gains
$\sqrt\lambda$ in \eqref{eq:treecost}. At most $2d+1$ original vertices
can have a hard external leg or an endpoint of a hard--hard nonspanning
pair. To verify this count, assign each leaf except the rightmost one
to the first join at which its subtree is on the left (equivalently it
is the rightmost leaf of that left subtree). These assignments are
bijective. A hard leg surviving to the assigned join makes it one of
the $d$ joins. If instead the leg was used earlier in a hard--hard
pair, the leaf was then the rightmost leaf of the right child of one
of those $d$ joins. There is at most one such leaf per join, plus the
overall rightmost leaf.

Discard those vertices and the $b$ bilinears. Of the remaining endpoints
at least $H=[4(k-1-2d-b)-2(k-1)]_+$ are not spanning endpoints.
They are soft external legs or belong to pairs containing a soft leg.
They give at least $H/2$ factors $\sqrt\lambda$. Thus the gain in the
exponent is at least $\delta b+d/2+H/4\ge\theta(k-1)$, since
$2b+4d+H/2\ge k-1$ and $\delta\le1/7$. This proves the first bound.
\end{proof}

\subsection{Lifting the rotation without an area error}\label{sec:lift-matter}

The spatial spread of a word is set by its lowest-energy leg: excising
an $O(\lambda)$ first-order vertex across a disk of radius $\rho/\lambda$ around
a vortex would cost $O(\rho^2/\lambda)$ per defect---exceeding $W$ across part
of our parameter range---whereas an $O(\lambda^2)$ join excised on the same
disk costs only $O(\rho^2)$. We therefore track individual leg scales at first
order and lift plane Wick words to the spin space by parallel-transporting
\emph{unpaired} legs back to the root, since paired legs have already
contracted into numerical plane scalars.

\begin{lemma}[Transport of Wick words]\label{lem:wicklift}
Fix a contractible patch, a root $o$ and a reference flat gauge
$u^0$. For paths in the patch set
\[
 \tau_{oy}(u)=\prod_{e\in\gamma_{oy}}u_e/u^0_e .
\]
The ratio removes any convention for traversing an oriented edge
backwards. Let $F_i^u=(f_i(h_u)c)_{y_i}$ and write $F_i^0$ for
the plane fields. Put $C_{ij}=\langle F_i^0 F_j^0\rangle$ for
$i<j$, in the chosen plane vacuum. For even $p$ the lift of the
Wick word, before multiplying by its clean mask, is
\begin{equation}
 \mathcal L_o(:F_1^0\cdots F_p^0:)
 =\sum_{\pi}(-1)^{|\pi|}\epsilon(\pi)
     \prod_{(i,j)\in\pi} C_{ij}
     \prod_{k\notin V(\pi)}^{\longrightarrow}
            \big(\tau_{o y_k} F_k^u\big).
 \label{eq:wicklift}
\end{equation}
Here $\pi$ runs over partial pairings, $V(\pi)$ is the set of
paired indices and $\epsilon(\pi)$ is the sign of extracting
the oriented pairs, leaving all other indices in their original
order. Only \emph{unpaired} legs carry transport. The result is
gauge invariant and respects adjoints. On a common clean patch
containing the propagation paths of the polynomial rows it
intertwines products and commutators of even words, independently
of the choices of roots and paths.
\end{lemma}
\begin{proof}
Under a gauge change $g$, the field at $y$ transforms by $g_y$ and
$\tau_{oy}$ by $g_o g_y$, so each summand picks up
$g_o^{p-2|\pi|}=1$ while the scalar pair coefficients $C_{ij}$ remain
fixed. Reversing the word and conjugating $C_{ij}$ verifies compatibility
with adjoints.

On a clean patch write $u_{ij}/u^0_{ij}=g_i g_j$.
Then $\tau_{oy}=g_o g_y$ and for every row supported with
all its propagation paths in the patch,
\[
 \tau_{oy}(f(h_u)c)_y
      =\sum_z f(h_{u^0})_{yz}\,\tau_{oz} c_z ,
\]
including for path-dependent hoppings since intermediate signs
telescope. The substitution $c_z\mapsto\tau_{oz}c_z$ preserves the
CAR, fixes scalars, and acts isometrically on the local Clifford
algebra; applying it to the pair expansion of the plane Wick word
yields \eqref{eq:wicklift}. Changing the root multiplies every field
by a common sign and leaves even words unchanged. Thus two input
words and their join are intertwined by the same homomorphism on any
common clean collar, where each cross contraction eliminates both of
its transports.
\end{proof}

\begin{lemma}[Spin normal form]\label{lem:spin-normal}
For each prescribed $A>0$, uniformly for all sufficiently small $\lambda$
satisfying \eqref{eq:scales-mic} (in either regime of
Theorem~\ref{thm:micro}) and all sufficiently large tori $L\ge L_0(t,W)$, there
is a quasi-local spin unitary $U$ such that, up to a scalar,
\begin{equation}
 UH_{\rm Z}U^*=H_R+WD+\mathcal M+\mathcal B+\mathcal R,
 \quad
 \begin{cases}
  \pm\mathcal M\le C_A\lambda^\theta\ex,\\
  \pm\mathcal B\le C_A(1+t+\rho^2\ell^{b_A})D,\\
  \|\mathcal R\|_{\lambda^{b_0}}\le C_A\lambda^A .
 \end{cases}                                              \label{eq:normal}
\end{equation}
Here $\mathcal M$ preserves each flux and twist sector, $\mathcal B$
annihilates $P_{\rm flat}$, and $H_R+WD+\mathcal M+\mathcal B$ has interaction
norm at rate $\lambda^{b_0}$ at most $C_A\lambda^{-b_0}$, with $b_0>0$
independent of $A$.
\end{lemma}
\begin{proof}
\emph{Local representatives.}
A finite-range field can have a long-range vacuum contraction.
We use the frequency signs of the exact fields \emph{before} taking
polynomial approximations. For two such fields $F_i=k_i c$ and
$F_j=k_j c$, in that order, the only possible nonzero vacuum
contraction is an annihilator followed by a creator. In this case
\[
 \langle F_i F_j\rangle_0=\{F_i,F_j\}=2k_i k_j^\top .
\]
Use this last expression for each such numerical line in a tree
and zero for the other sign choices. Now replace $k_i$ by the
degree-$r_{s_i}$ Chebyshev row $\widetilde k_i$ of \eqref{eq:tailleg},
both on external legs and in these scalar products. Thus the
spanning line vanishes when the centers are farther apart than
$C(r_{s_i}+r_{s_j})$.

Writing $\Delta k_i=k_i-\widetilde k_i$ and using the uniform row
and column $\ell^1$ bounds over the finite list of internal labels,
the error summed over relative translations is at most
\[
 C\bigl(\|\Delta k_i\|_1\|k_j\|_1+
         \|\widetilde k_i\|_1\|\Delta k_j\|_1\bigr)
 =O(\lambda^\infty)e^{-c(s_i u_i+s_j u_j)} .
\]
The same estimate bounds the same-sign anticommutators of the
polynomial fields, since those of the exact fields vanish. On a
common clean patch, moving annihilation labels to the right thus
produces the prescribed lines up to this error. Inside the patch, the actual vacuum contractions of the polynomial
rows in \eqref{eq:wicklift} differ from the prescribed ones by
$O(\lambda^\infty)$, since the wrong-frequency component of each row
has norm at most $\|\Delta k_i\|_2$. At fixed order the tree
spans a ball of radius $R=C_{q,n}\rho/\lambda$ about the original root.
The number of positions in that ball and the time integrals cost
only fixed powers of $\lambda^{-1}$. Thus the errors are
$O_{\rm loc}(\lambda^\infty)$ and the bounds of
Lemma~\ref{lem:treepower} apply to the finite representatives.

Lift each remaining even ordered product by Lemma~\ref{lem:wicklift} using the
polynomial of $h_u$ at each center in sector $u$; expanding the polynomials as
paths represents the lift as a local spin operator by \eqref{eq:maj_ops}, whose
norm is bounded via the direct sum over gauges. Multiply by a clean projection
on a ball with a guard collar containing the patch, paths, and adjacent
reference bonds---of radius $C\rho/s_{\min}$ for one-vertex words (where
$s_{\min}$ is the smallest leg scale) and radius $CR$ for joins, carrying the
same mask on scalars from joins and on each pure word and its inverse under
$\mathcal I$, with adjoints paired throughout. All masks commute with these
lifts and with $H_R$, and on a clean input a tree gauge identifies every row
with its plane counterpart, keeping the leg norm bound \eqref{eq:legbounds} on
the full Fock space.

\emph{Initial decomposition.}
Expanding $V_1$ into these masked normal words plus a constant incurs a dirty
form error $C_q\rho^2\ell^{b_q}D$ and a small interaction of arbitrary order.
Impose cleanliness first on a fixed microscopic neighborhood (costing
$C_q\lambda D$), where Wick subtraction uses only the plane contractions. To
reconstruct the original local fields before imposing the larger masks, extend
the truncated plane rows by parallel transport along fixed center-to-endpoint
paths shared across all scales; summing over signs and scales recovers the
original point row up to $O(\lambda^\infty)$ in $\ell^1$, while each
transported row preserves its $\ell^2$ norm. Expanding each Wick word into its
numerical pair subtractions before summing signs and scales reconstructs the
original contractions up to $O(\lambda^\infty)$ by bilinearity. For each
assignment of signs and scales, the CAR and pointwise contraction bounds limit
each word to $C_q\prod_i s_i$ even off its clean ball, while each vortex
affects at most $C(\rho/s_{\min})^2$ root cells. Summing gives the sectorwise
bound
\begin{equation}
 C_q\ell^{b_q}\lambda\,
 \max_{s_{\min}}\frac{\rho^2}{s_{\min}^2}\prod_i s_i
 \le C'_q\ell^{b_q}\rho^2,                                \label{eq:initialdebit}
\end{equation}
since $s_{\min}\gtrsim\lambda$ and all remaining scales are bounded.

\emph{Compatibility with commutators.}
Denote a masked representative by a superscript $\natural$. For every pure
inverse, $[S_i^\natural,H_R]=-(\mathcal P A_i)^\natural+O_{\rm loc}(\lambda^\infty)$
in the interaction norm $\|\cdot\|_{\lambda^{b_0}}$, matching the time
derivative in \eqref{eq:dyadlegs} inside the clean collar and vanishing outside
it. For any subsequent join, we claim that
\begin{equation}
 [S_i^\natural,B^\natural]-([S_i,B])^\natural               \label{eq:joinerror}
\end{equation}
decomposes into $O_{\rm loc}(\lambda^\infty)$ plus a term bounded in absolute
form by $C_{q,n}\rho^2\ell^{b_{q,n}}D$. Root the join at a cell of its left
word. Whenever the enlarged ball of radius $C'R$ is clean, all paths trivialize
simultaneously and CAR reordering reproduces the plane join up to row
truncation errors. On the remaining $O(R^2)d(w)$ exceptional roots, masks and
path signs are scalars in any fixed gauge: expanding the spin commutator to a
single cross anticommutator bounds its sum over relative translations by the
convolution of absolute plane rows (costing $C$ with time exponentials
retained, since each input mask is individually clean). Because the pure left
input retains at least one additional leg of norm at most $CS$ (cancelling the
outer inverse $C/S$), Lemma~\ref{lem:treepower} bounds both the actual
commutator and the plane join by $C_{q,n}\lambda^2\ell^{b_{q,n}}$ per root,
including when the output is a masked scalar whose unmasking costs the same
$O(\rho^2\ell^{b_{q,n}})D$.

\emph{Finite expansion with controlled errors.}
Set $S=\sum_{i=1}^n S_i^\natural$ and conjugate by $e^S$, fixing $WD$.
Iterating $e^{vS}Xe^{-vS}=X+\int_0^v e^{uS}[S,X]e^{-uS}\,du$, substitute each
masked bracket representative and keep its error inside the remaining exact
conjugation, stopping a branch when its total number of original vertices first
exceeds $n$. Completed branches integrate to $1/j!$ and cancel all pure terms
through order $n$, while stopped words carry between $n+1$ and $2n$ vertices
and anchored norm sum at most $C_{q,n}\ell^{b_{q,n}}\lambda^{1+\theta n}$.
Because $[S,D]=0$, every error bounded by $D$ (including $B_D$) preserves both
its form bound and its vanishing on $P_{\rm flat}$ under the exact
conjugations. Since $S$ has anchored norm sum at most
$C_{q,n}\ell^{b_{q,n}}$ and radii at most $C_{q,n}\lambda^{-2}$,
Lemma~\ref{lem:polyloss} applies with universal exponents; choosing $q,n$ so
that $(q-1)/16$ and $1+\theta n$ exceed $A$ plus these fixed losses yields
\eqref{eq:normal} for $U=e^S e^{S_D}$.

\emph{Mixed words.}
What remains besides scalars consists of ordered words with both
creators and annihilators. In each choose a largest-scale creator and
a largest-scale annihilator and put them at the two ends; within each
sign this costs only a fermion sign and the negligible truncation error.
Write $\omega$ for the link assignment here to distinguish it from
the integration time $u$. Replace these two polynomial rows by the \emph{exact} multipliers
$f^\pm_{s,u}(h_\omega)$, retaining the masks and transports; using exact outer
multipliers enforces exact annihilation of the flat vacuum at every site so
that truncation residuals cannot accumulate extensively. This replacement
costs $O_{\rm loc}(\lambda^\infty)$ by telescoping Chebyshev polynomials past
$r_s$ in \eqref{eq:tailleg}.
Indeed a degree-$r$ term has support in a ball of radius $O(R+r)$,
norm bounded using $\|T_r(h_\omega/M)\|\le1$ and the direct sum over gauges,
and only polynomial site counts. The weight at rate $\lambda^2$ is
absorbed by $e^{-c\sqrt{sr}}$ for $s\gtrsim\lambda$. This argument
also implements paths longer than a period, with their actual holonomy.

For $b_y=(f^+_{s,u}(h_\omega)c)_y$ the spectral decomposition in any sector
gives
\begin{equation}
 \sum_y b_y^\dagger b_y\le C s^{-1}e^{-c s u}\ex .          \label{eq:outer}
\end{equation}
Only positive energies $\ge s/2$ occur, so zero modes cost nothing.
The corresponding creator is the adjoint (complex conjugation reverses
$h_\omega$). For each fixed pattern of relative displacements the two end
centers translate with the root. Cauchy--Schwarz in the root sum,
bounding the middle fields on their clean mask and using
\eqref{eq:outer} at both ends, therefore replaces the external norm
factors in \eqref{eq:treecost} by
\[
 C\,\frac{\prod_{\rm middle}s_i}{\sqrt{s_+s_-}},
\]
where $s_\pm$ are the two selected scales. The full row exponentials
may be retained with a smaller universal $c$. For $p=2$ the improved
coefficient bound gives $C_{q,n}\ell^{b_{q,n}}\lambda^\delta$ relative
to $\ex$. For $p\ge4$ put $S_*=\max(s_+,s_-)$. The other end has
scale at least $m_R$, and the middle product is at most $S_*^{p-2}$.
Thus the relative bound is at most
$C_{q,n}\ell^{b_{q,n}}\sqrt\lambda$. Both are $O_A(\lambda^\theta)$.
These sector estimates prove \eqref{eq:normal}, including in sectors
with vortex zero modes.
\end{proof}

\subsection{Stability at a shrinking matter gap}\label{sec:shrinking}

As the matter gap $m_R\asymp\lambda$ shrinks, the time scale and spatial range
of the spectral flow grow polynomially in $\lambda^{-1}$. Lemma~\ref{lem:quantclose}
fixes the resulting power loss in advance so that choosing the truncation order
$A$ of the preceding two rotations above a universal threshold closes the gap
bootstrap uniformly.

\begin{lemma}[Cost of spectral flow]\label{lem:quantclose}
Let $H_0=H_R+WD+\mathcal M+\mathcal B$ satisfy
\eqref{eq:normal} and its polynomial locality bound. For $A$ sufficiently
large depending only on $b_0$ and $\theta$, the spectral flow for
$H_0+v\mathcal R$, $0\le v\le1$, exists on the lowest three levels.
After transport back and subtraction of a scalar, its total change is
bounded in absolute form by
\begin{equation}
 \lambda^{1+\theta}(\ex/m_R+D)+O_{t,W}(L^{-\infty})\id .     \label{eq:quantclose}
\end{equation}
\end{lemma}
\begin{proof}
First, uniformly at small $\lambda$, $E^v_u\ge e_{\flatf,R}-Cd(w)$ for $d(w)>0$
on sufficiently large tori, where $e_{\flatf,R}$ is the matched flat
antiperiodic vacuum energy. The polynomial sandwich of Lemma~\ref{lem:cusp}
applies directly to $|h_u|/9$ for the matched couplings: powers of
$h_u^2$ have propagation at most six cells per power,
Section~\ref{sec:folded} gives flat site distribution $O(s^2)$ uniformly, and the
clean diagonal error (taking the interpolation degree a correspondingly
smaller fraction of the clean radius) is
$C(1+\min(b(x),L/4))^{-3}$. Summing costs $C(d(w)+N/L^3)$.
For $d=0$ the vacuum splittings are exponentially small at fixed
parameters. Since $(1+t+\rho^2\ell^{b_A})/W=o(1)$, we obtain
\begin{equation}
 H_0-e_{\flatf,R}\ge(1-C_A\lambda^\theta)\ex+\tfrac12 WD
                  -O_{t,W}(L^{-\infty})\id .               \label{eq:microdom}
\end{equation}
The three physical flat vacua are exact eigenvectors since $\mathcal M$
is sector preserving and bounded in form by $\ex$ and $\mathcal B$
vanishes there. Their projection is the free $P_0$. By parity the
initial gap is at least $m_R/2$ for small $\lambda$ and large $L$.

Bootstrap on the interval with gap at least $m_R/4$, using the filters
in Section~\ref{sec:closure} with $w(t')=m_R w_1(m_R t')$ for a fixed
Schwartz function with Fourier support in $(-1/8,1/8)$ and integral
one. We give the power bookkeeping for the locality estimates. For
each fixed $p$ the filtered anchors and the generator anchors, before
spectral transport, admit radius-$r$ approximants of error
\[
 C_{A,p}\lambda^{A-B_p}(1+r)^{-p},
\]
including a norm bound at $r=0$, with $B_p$ independent of $A$.
Indeed split the interaction into anchored shells, charging its
polynomial moments to the stretched exponential. For a shell inside
$r/2$, apply the commutator estimate of Lemma~\ref{lem:polyloss}
at times $|t'|\le c_A\lambda^{2b_0}\sqrt r$; beyond that use the
trivial bound and a fixed Schwartz moment of order $2p+4$. The extra
time integral in the generator costs at most one further time moment.
All losses are powers because $m_R\asymp\lambda$.

For transport by the generator itself it suffices first to use a
\emph{fixed} large moment. For example, an anchor bound with $p=50$
gives by dyadic telescoping a bounded interaction in the reproducing
weight $(1+r)^{-20}$ once $A>B_{50}+1$: at each radius $r$ the anchor
count and support volume cost at most $C(1+r)^4$. Commutator iteration
in this weight for $0\le v\le1$ has bounded time factor since
$\sum_y(1+|x-y|)^{-20}(1+|y-z|)^{-20}\le C(1+|x-z|)^{-20}$.
Summing outside a ball and splitting the original anchor at $r/2$
gives the transported centered anchors of Section~\ref{sec:closure}
with norm and radius-$r$ errors bounded respectively by
$\tau=C_A\lambda^{A-B}$ and $\tau(1+r)^{-8}$, for fixed $B$.
At fixed parameters, applying the same argument to arbitrarily high moments
yields $O_{t,W}(L^{-\infty})$ centering errors on $P_0$.

Finally Lemmas~\ref{lem:cost}--\ref{lem:form} lose only a fixed power
at these fixed moments. In Lemma~\ref{lem:cost} approximate the filter
$q$ at the scale $m_R$ by degree $r$ Chebyshev polynomials: eight
angle derivatives give row $\ell^2$ error
$C m_R^{-8}(1+r)^{-7}$. The sum of the squared errors over clean
anchors is bounded by a fixed power of $m_R^{-1}$ times the number
of vortices, using higher derivatives for the part cut off by $L$.
For Lemma~\ref{lem:form} the doubling rotation has a quadratic generator
with rows of $\sgn h_{\flatf}$ decaying as $C m_R^{-1}e^{-c m_R r}$.
Indeed shifting momentum by $i\xi$ with $|\xi|\le c m_R$ changes
the matrix by at most $m_R/4$, so a fixed rectangular contour around
the positive interval with left side on the imaginary axis has
resolvent norm $\le C/m_R$ by a Neumann series. Shift the Fourier
contour of this Riesz projection and periodize. Its interaction moments at
rate $c' m_R$ in the ordinary exponential weight are polynomial in
$m_R^{-1}$. The time-one argument of Lemma~\ref{lem:polyloss} thus
bounds the collar error by $C_p m_R^{-B'_p}(1+r)^{-p}$ for any fixed
$p$, absorbing the input volume as well. Taking $p=16$ before the
square root in Lemma~\ref{lem:form} gives a summable telescoping cost
$C m_R^{-B'}\sum_{r\ge1}(1+r)^{2-8}$. In these estimates terms at
distance proportional to $L$ can always use the fixed-parameter
superpolynomial bounds instead.

The absolute form cost of all transported anchors is therefore at
most $C_A\lambda^{A-B''}(\ex/m_R+D)+O_{t,W}(L^{-\infty})\id$ with
$B''$ independent of $A$. Fix $A>\max(B_{50}+1,B''+1+\theta)$,
then take $\lambda$ small. This gives \eqref{eq:quantclose}, and
\eqref{eq:microdom} keeps the gap strictly above $m_R/4$ on the
bootstrap interval, proving closure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:micro}]
Apply Lemmas~\ref{lem:spin-normal} and \ref{lem:quantclose} in turn with the
fixed $A$ chosen above. In the transported frame, the three-dimensional flat
vacuum band $P_0$ has width $O_{t,W}(L^{-\infty})$, while on $P_0^\perp$
estimates \eqref{eq:microdom} and \eqref{eq:quantclose} give the lower gap
$(1-C\lambda^\theta)m_R-O_{t,W}(L^{-\infty})$. Conversely, adjoining to $P_0$ a
single quasiparticle of the matched periodic $(+1,+1)$ vacuum at a momentum
nearest a positive-band minimizer (realizing $m_R$ since
$h_R(-k)=-\overline{h_R(k)}$) forms a physical four-dimensional trial space
(Lemma~\ref{lem:parity}) on which $D=0$ and $\ex\le m_R+C/L$. Min--max with the
upper bounds of \eqref{eq:normal} and \eqref{eq:quantclose} yields
$(1+C\lambda^\theta)(m_R+C/L)+O_{t,W}(L^{-\infty})$. Combining both bounds with
\eqref{eq:shiftcone} and restoring $J$ proves \eqref{eq:windowgap}, and
specializing to uniform fields ($\lambda_0 M_*=\lambda(1+\kappa(0))$) proves
\eqref{eq:microgap}. Local indistinguishability follows by transporting $P_0$
through the two rotations and final spectral flow as in
Section~\ref{sec:closure}, and along the quadratic interpolation of
Section~\ref{sec:folded} with $WD$ retained, spectral flow connects the matched
projection to the uniform chiral reference.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:signfield}]
At each site use the identity or a $\pi$ rotation around the one
unchanged axis. The product of these on-site unitaries sends
$\sigma_i^a$ to $s_{i,a}\sigma_i^a$ and fixes each $B_e$, hence also
every $W_p$. Equivalently, the negative bonds form an even subgraph;
boundaries of arbitrary sets of hexagons supply examples. After
undoing the signs the remaining error has the same amplitude bound.
Choose the remainder order $A$ of Lemma~\ref{lem:quantclose} first.
By Lemma~\ref{lem:polyloss} conjugation of this on-site interaction
by the two rotations of Lemma~\ref{lem:spin-normal} loses at most a
fixed power $\lambda^{-b'}$ in the local norm (enlarge $b_0$ there
before choosing $A$ if needed). Taking $B>A+b'$ absorbs the conjugated
perturbation into the small remainder $\mathcal R$ in \eqref{eq:normal},
since both the final spectral flow and its form estimate in
Lemma~\ref{lem:quantclose} depend only on the local interaction norm of
$\mathcal R$.
\end{proof}

\part{Zero-penalty weak-field spin gap}\label{part:zero}

\section{Low-energy reduction and cubic Dirac mass at zero penalty}\label{sec:fixedW}

Once the plaquette penalty $J_W$ is removed, the simple denominator
$2J_W$ disappears and the virtual-pair energy depends on how the matter
fermions evolve after the first spin flip. We therefore keep the full
exchange $T_{\rm ex}$ in the unperturbed Hamiltonian and expand in the
magnetic field alone.

At high excitation energies a state containing vortices can be resonant
with a vortex-free state, whereas near the flat vacuum
Theorem~\ref{thm:zero} keeps every vortical sector separated by a
uniform positive gap. Exploiting this separation precisely where it
holds, we eliminate transitions out of a low-energy window of the
vortex-free sector into the vortical sectors while leaving high-energy
resonant transitions untouched.

Use units $J=1$, let $0\le W\le W_{\max}<\infty$, and write
\[
 H_0=T_{\rm ex}+WD,\qquad H(t)=H_0+tV,\qquad V=-F_r,\qquad
 P=P_{\rm flat},\quad Q=\id-P .
\]
Here $\ex$ denotes the excitation energy of the massless exchange
in each gauge sector, extended to sectors with zero modes by
continuity of the vacuum energy. Fix $c_v=10^{-3}$, the lower bound
on the unprojected cost per vortex in Theorem~\ref{thm:zero}, and
choose $0<\omega_0<c_v/40$. Since vortices occur in pairs, for
sufficiently large tori
\begin{equation}
 QH_0Q\ge(\ee+4\omega_0)Q,\qquad
 \Pi=P\,\id_{(-\infty,\ee+\omega_0]}(H_0).
 \label{eq:lowwindow}
\end{equation}
The distance from $\Pi$ to the spectrum on $Q$ is at least $3\omega_0$.
The level spacing within $P$ at the upper edge of $\Pi$ can tend to zero.

\subsection{A local estimate for a gapless vacuum}

The local test in Section~\ref{sec:double} counted excitations at a
fixed cost $m$. Here a particle arbitrarily close to a Dirac point can
cost arbitrarily little. We count only modes above a threshold
$\delta_n\asymp n^{-1/2}$ in a clean box of radius $n$. The key is to
approximate the observable on a much smaller box. It then sees so few
independent low-energy modes that even filling them all costs less
than $\omega_0$. An operator annihilating $\Pi$ cannot detect them.

\begin{lemma}[Low-window annihilation]\label{lem:lowwindow}
Suppose $Z_x=Z_x^*$, $\|Z_x\|\le1$, $Z_x\Pi=0$, and $Z_x$ admits spin
approximants in $B_r(x)$ with errors $\le C_b(1+r)^{-b}$ for every $b$,
uniformly in $x,L,W$. Then
\begin{equation}
 \pm\sum_x Z_x\le C(\ex+D)+O(L^{-\infty})\id .             \label{eq:masslessform}
\end{equation}
\end{lemma}
\begin{proof}
\emph{An isometry common to all resolutions.}
Choose smooth real functions $q_s$ supported on $[s/2,2s]$, for dyadic
$s>0$, with $\sum_s q_s(v)^2=1$ for $v>0$ and
$\|\partial^j q_s\|_\infty\le C_j s^{-j}$ (obtained by normalizing the
squared sum of dilates of a smooth bump supported in $(1/2,2)$).
On a fixed finite torus only finitely many scales meet a positive
eigenvalue in any sector. Using the anchor gauges of
Section~\ref{sec:double}, in sector $u$ send each orthonormal positive
eigenvector $v_\nu$ of $h_u$ with energy $\epsilon_\nu$ to the
one-particle vector
\[
        \big(q_s(\epsilon_\nu)v_\nu(j)\big)_{s,j},
\]
and map zero-energy complex modes to separate slots by pairing their
real Majoranas arbitrarily. Second quantization defines a Fock
isometry with all unused modes empty; equivalently, in the enlarged
Fock space the image of the local Majorana $c_i$ is
\begin{equation}
 \sqrt2\sum_{s,j}(q_s(h_u))_{ij}a_{s,j}
       +\text{adjoint}+\text{zero-mode part},               \label{eq:slots}
\end{equation}
where $a_{s,j}$ are canonical annihilators and the real coefficient
rows in the associated Majorana basis are orthonormal. Compose this
isometry with the sector and physical parity inclusion and denote the
result by $I_x$, padding finite spaces with unused modes.

For dyadic $n$ up to $c_*L$, let $\delta_n$ be the dyadic rounding
down of $n^{-1/2}$, and define $Q_{x,n}$ to require a clean ball
$B_{b_0n}(x)$ and emptiness of all slots $(s,j)$ with $s\ge\delta_n$
and $j\in B_n(x)$. These projections decrease with $n$ because the
isometry is fixed. In each sector the pulled-back total occupation of
all slots $s\ge\delta_n$ is bounded by $2\ex/\delta_n$, since the
squared weights sum to at most one and vanish below $\delta_n/2$. A
gauge change only flips signs of site slots and leaves the pulled-back
number expectations unchanged. Counting boxes through a site or vortex
gives
\begin{equation}
 \sum_x I_x^*(1-Q_{x,n})I_x
       \le C n^2(D+\delta_n^{-1}\ex).                     \label{eq:slotcost}
\end{equation}

\emph{Comparison of clean compressions.}
Approximate $Z_x$ by $T$ of radius $\lfloor n^{1/8}\rfloor$ with error
$O(n^{-\infty})$. The positive operator $M_T$ of Lemma~\ref{lem:clean}
uses at most $k\le C n^{1/4}$ real Majorana rows. On a clean sector,
the squared norm of $I_x T I_x^*$ on $\operatorname{ran}Q_{x,n}$ is
bounded by the norm of the compression of $M_T$ to the specified empty
slots: $I_x^* I_x=\id$, and dropping the physical parity and
unused-mode projections can only increase this positive compression
since $M_T$ is even and acts solely on represented modes.

Compare with the flat antiperiodic gauge, trivial in the same ball,
requiring all slots $s\ge\delta_n$ there to be empty, including the
remote ones. Padding the specified empty slots in the first
representation with dummy empty slots in place of those remote slots,
the projections of each of the $k$ real rows onto the specified slots
agree up to $O(n^{-\infty})$ in Euclidean norm: degree-$cn$ Chebyshev
approximants to $q_s$ have uniform error at most
$C_b n^{1-b}s^{-b}$, agree by finite propagation, and vanish outside
$B_n(x)$ for small fixed $c$, and summing over $s\ge\delta_n$ uses
$n\delta_n\gtrsim\sqrt n$.

Agreement of these projected rows controls the operator norm of the
compression with only polynomial loss in $k$. Write $U\in\RR^{k\times D_{\rm emp}}$
for the matrix whose $k$ rows are the projections of the $k$ Majorana rows
onto the specified empty slots in real coordinates. The complementary
blocks on the unrestricted slots then have $k\times k$ Gram matrix
$I_k-UU^\top\succeq 0$; applying independent orthogonal transformations
supported purely on the unrestricted complement (which commute with the
empty-slot projection) represents those complementary blocks by the rows
of $(I_k-UU^\top)^{1/2}$ padded with zeros. By the square-root norm
inequality $\|(I_k-U_1U_1^\top)^{1/2}-(I_k-U_2U_2^\top)^{1/2}\|
\le\sqrt{2\|U_1-U_2\|}$, the resulting complete real row-orthonormal
frames $F,G\in\RR^{k\times D}$ ($FF^\top=GG^\top=I_k$) differ by
$O(n^{-\infty})$ in operator norm. On the ambient $D$-dimensional space,
the matrix
\[
 M:=G^\top F+(I-G^\top G)(I-F^\top F)
\]
satisfies $MF^\top=G^\top$, acts as the identity outside the
at-most-$2k$-dimensional joint span $\operatorname{ran}F^\top+\operatorname{ran}G^\top$,
and obeys $M^\top M=F^\top F+(I-F^\top F)(I-G^\top G)(I-F^\top F)$, so
$(M^\top M)^{-1/2}F^\top=F^\top$. Its orthogonal polar factor
$O:=M(M^\top M)^{-1/2}$ therefore maps the rows of $F$ to the rows of
$G$ ($FO^\top=G$) with $\|O-I\|=O(\|F-G\|)$ (and $\det O=+1$ for small
$\|F-G\|$). Summing rotation angles in dimension at most $2k$ shows
that its even Fock implementer $U(O)$ satisfies
$\|U(O)-\id\|\le Ck\|F-G\|$, whence
$\|M_T(G)-M_T(F)\|\le 2\|U(O)-\id\|\|M_T\|=O(n^{-\infty})$. Sandwiching
both operators by the empty-slot projection shows that the two
compressed norms of $M_T$ agree up to $O(n^{-\infty})$.

\emph{Testing the flat compression.}
With all high slots empty, the compressed even polynomial acts only
on the complex span of the low components of the $k$ rows in
\eqref{eq:slots}, of dimension at most $k$, so its norm is achieved on
a unit test vector $\Psi$ with all other low slots empty (hence at most
$k$ slot particles in total).

\emph{Spectator partial trace.}
Decomposing the enlarged one-particle space into the represented matter
subspace and its orthogonal spectator complement identifies
$\mathcal F_{\rm slots}\simeq\mathcal F_{\rm matter}
\widehat\otimes\mathcal F_{\rm spectator}$. Taking the partial trace
over spectators yields a reduced matter density matrix
$\rho_{\rm mat}=\operatorname{Tr}_{\rm spectator}|\Psi\rangle\langle\Psi|$
obeying $\langle\Psi,M_T^{\rm rep}\Psi\rangle=\operatorname{Tr}(\rho_{\rm mat}M_T)$.
Because every low-slot one-particle vector is orthogonal to the image of
all matter eigenvectors of energy $>2\delta_n$, and total particle
number splits additively as $N_{\rm mat}+N_{\rm spec}\le k$, the state
$\rho_{\rm mat}$ is supported on matter configurations with at most $k$
excitations, all of energy $\le 2\delta_n$.

\emph{Parity repair.}
Since $M_T$ is even, replacing $\rho_{\rm mat}$ by
$(\rho_{\rm mat}+P_c\rho_{\rm mat}P_c)/2$ preserves its expectation. On
the non-physical parity block, choose a unit real row in the spectral
subspace $|h_{\flatf}|\le\omega_0/3$ orthogonal to the $k=O(n^{1/4})$
local rows of $M_T$; such a row exists because a fixed disk about a
Dirac point lies below $\omega_0/3$ and contains at least
$c_{\omega_0}N$ mesh points. The associated Majorana commutes with $M_T$,
reverses parity, and changes excitation energy by at most $\omega_0/3$,
so it maps the non-physical block into physical states of excitation
energy below $2k\delta_n+\omega_0/3$. Because $2k\delta_n=O(n^{-1/4})$,
both parity components lie inside $\Pi$ for large $n$, bounding
$\operatorname{Tr}(\rho_{\rm mat}M_T)$ by $\|T\Pi\|^2=O(n^{-\infty})$.

Hence $\|(I_x Z_x I_x^*)Q_{x,n}\|=O(n^{-\infty})$. Telescoping
$(1-Q_{x,n})I_xZ_xI_x^*(1-Q_{x,n})$ over dyadic $n$ from a fixed
large initial scale costs a constant multiple of \eqref{eq:slotcost}
initially, a summable series against $n^{5/2}$ at intermediate scales,
and $O(NL^{-\infty})$ at the final truncation. Pulling back and
summing proves \eqref{eq:masslessform}.
\end{proof}

\subsection{Removing flux transitions out of the low-energy interval}
By \eqref{eq:lowwindow}, the energies of $Q$ lie at least $3\omega_0$ above
those of $\Pi$, so filtering a flux-changing operator to transfers in
$(-\omega_0,\omega_0)$ preserves resonant transitions at high energy while
killing every matrix element out of $\Pi$, bringing the retained remainder
under Lemma~\ref{lem:lowwindow}.

\begin{proposition}[Fixed-penalty low-window normal form]\label{prop:fixed}
For every fixed integer $q\ge1$ and bounded site fields $|r_{i,a}|\le1$,
there is a quasi-local spin unitary $U_q(t)$ such that
\begin{equation}
 U_q(t)H(t)U_q(t)^*
 =H_0+\sum_{j=1}^q t^j(A_j+B_j)+R_{q+1}(t),\qquad A_1=0,
 \label{eq:fixednormal}
\end{equation}
where $A_j$ commutes termwise with every plaquette,
$B_j\Pi=0$, and
\[
 \pm B_j\le C_q(\ex+D)+O_q(L^{-\infty})\id,\qquad
 \|R_{q+1}(t)\|_{\rm loc}\le C_q |t|^{q+1}.
\]
Here the interaction norm is $\sup_i\sum_{X\ni i}
|X|(1+\diam X)^b\|\Phi(X)\|$ for any fixed $b$, with constants
depending on $b$, uniformly for $0\le W\le W_{\max}$ and sufficiently
large tori.
\end{proposition}
\begin{proof}
Fix a real even Schwartz filter $w$ with $\widehat w(0)=1$ and
$\operatorname{supp}\widehat w\subset(-\omega_0,\omega_0)$. With
$\tau_s(X)=e^{isH_0}Xe^{-isH_0}$, set
\[
 \mathcal W(X)=\int w(s)\tau_s(X)\,ds,\qquad
 \mathcal G(X)=-i\int w(s)\int_0^s\tau_v(X)\,dv\,ds ,
\]
so that $[H_0,\mathcal G(X)]=X-\mathcal W(X)$. Let $\mathcal E_W$
denote the conditional expectation obtained by averaging over all
plaquette involutions $W_p$. For any anchored Hermitian term $Y_x$,
putting $X_x=(1-\mathcal E_W)Y_x$ gives $PX_xP=0$, and
$\mathcal W(X_x)\Pi=0$ by \eqref{eq:lowwindow} because every outgoing
energy differs from the input by at least $3\omega_0$.

At order $j$, decompose the current coefficient into $Y_x$ and
conjugate by $\exp(t^j\sum_x\mathcal G(X_x))$, retaining
$A_j=\sum_x\mathcal E_WY_x$ and $B_j=\sum_x\mathcal W(X_x)$. The
latter obeys Lemma~\ref{lem:lowwindow} after rescaling, and the
first-order twirl annihilates every single spin. Twirling preserves
support, and both time integrals preserve all polynomial spatial
moments by finite-range Lieb--Robinson bounds with uniform velocity on
$[0,W_{\max}]$. At fixed $q$, nested commutators retain all spatial
moments, and the Taylor remainders---integrals of bounded-time
conjugations of such commutators---preserve every fixed moment by the
reproducing-weight commutator bound of Lemma~\ref{lem:quantclose},
giving the local estimate on $R_{q+1}$.
\end{proof}

\subsection{Exact denominators and the cubic coefficient}
At second order the field creates and annihilates a virtual vortex
pair. The filter drops out between any two eigenvectors $a,b$ in
$\Pi$, even when their energies $E_a,E_b$ differ:
\begin{equation}
 \langle a|A_2|b\rangle=-\frac12
 \sum_{\nu\in Q} V_{a\nu}V_{\nu b}
 \left(\frac1{E_\nu-E_a}+\frac1{E_\nu-E_b}\right).         \label{eq:exactsecond}
\end{equation}
Indeed the first commutator contributes
$[\mathcal G(V),V+\mathcal W(V)]/2$ at order two, and the filtered
term vanishes between low-energy endpoints. Both denominators are
bounded below by $3\omega_0$ even at $W=0$, where the exchange
$T_{\rm ex}$ supplies the entire vortex gap.

At third order one vortex can hop before the pair annihilates.
We now take both endpoints at the same energy $E$, as in the
zero-mode calculation below. The intermediate difference $E_\nu-E_\mu$
may vanish, but both energies measured from $E$ stay bounded away
from zero. For an eigenprojection $P_E\le\Pi$ of $H_0$ and
$R_E=Q((H_0-E)|_Q)^{-1}Q$, the third-order coefficient of
\eqref{eq:fixednormal} for $q\ge3$ satisfies
\begin{equation}
 P_E A_3 P_E=P_E V R_E V R_E V P_E .                       \label{eq:exactthird}
\end{equation}
To verify the cancellation of resonant intermediate matrix elements,
write $S=\mathcal G(V)$ and $B=\mathcal W(V)$. After the first
rotation the cubic term is $[S,[S,V]]/3+[S,[S,B]]/6$; the second
rotation adds a commutator with $B$, which vanishes between $P_E$
endpoints since $BP_E=P_EB=0$, and the third adds a commutator with
$H_0$, which also vanishes there. For $a,b\in P_E$, $\nu,\mu\in Q$,
put $d_\nu=E_\nu-E$, so $S_{a\nu}=-V_{a\nu}/d_\nu$ and
$S_{\mu b}=V_{\mu b}/d_\mu$. In $S^2V+VS^2$ the middle factor is
\[
 (d_\mu^{-1}-d_\nu^{-1})S_{\nu\mu}
      =\frac{(V-B)_{\nu\mu}}{d_\nu d_\mu},
\]
which holds identically for all $\nu,\mu\in Q$, including resonant pairs
with $E_\nu=E_\mu$. In the expansion $\frac13[S,[S,V]]+\frac16[S,[S,B]]$,
the outer terms $\frac13(S^2V+VS^2)$ thus contribute
$\frac13(V-B)_{\nu\mu}/(d_\nu d_\mu)$, while the middle products
$-\frac23 SVS$ and $-\frac13 SBS$ contribute $\frac23 V_{\nu\mu}/(d_\nu d_\mu)$
and $\frac13 B_{\nu\mu}/(d_\nu d_\mu)$; summing cancels $B_{\nu\mu}$ and
yields \eqref{eq:exactthird}. Locality of $A_3$ in Proposition~\ref{prop:fixed}
bounds the norm of this compressed product by $CN$. Each intermediate
sector is one spin flip away from a flat endpoint and hence contains
two adjacent vortices. Between flips the exchange acts for the full
duration of the virtual process, through
$R_E=\int_0^\infty Q e^{-s(H_0-E)}Q\,ds$.

For uniform fields, a global $\pi$ spin rotation about any color axis
fixes every bond and acts as a scalar on each fixed gauge sector,
since the bonds on a connected graph generate the even matter algebra
irreducibly on a fixed parity. Because the recursion respects these
rotations, the flat-sector diagonal blocks of each homogeneous $A_j$
are invariant under flipping any two field components: at degree two
only $r_a^2$ occurs, and at degree three only $r_xr_yr_z$ survives. Determining
the sign and magnitude of the prefactor requires evaluating the exact
exchange resolvents in the virtual two-vortex sectors.

\subsection{The cubic mass from a single reversed bond}\label{sec:zerocubic}

Set $J=1$, $W=0$, and first take $r=(1,1,1)$. During the lifetime of the
virtual vortex pair created by a spin flip, the two reversed plaquettes
share a single bond, and a gauge-Majorana conjugation reduces the
modified exchange Hamiltonian to the vortex-free exchange with just that
one bond negated. Because the resulting plane quadratic Wick symbol
$h_3^{(2)}(k)$ is an infinite-volume quantity independent of the finite
boundary sequence, we extract its value at $k_{\rm D}=(2\pi/3,-2\pi/3)$
along periodic square tori with $3\mid L$, where both Dirac points lie
directly on the momentum grid. In the unprojected flat Fock
representation write $H=-\sum_e B_e$,
$E_0=\min\operatorname{spec}H$, $H_f=H-E_0$, and let $\Omega$ denote
the vacuum with zero modes half-filled in the tracial sense
(equivalently purified into a quasifree vacuum by adjoining
zero-energy spectator Majoranas).

Conjugating the exchange $T_{\rm ex}$ by a spin flip $\sigma_j^a$ creates an
adjacent pair of vortices by reversing the two bonds at $j$ of colors other
than $a$; conjugating once more by the site Majorana $c_j$ reverses all three
bonds incident to $j$, leaving only the $a$-bond reversed. Abbreviating
$S_a=\sigma_j^a$ and $B_a=B_{j,n_a(j)}$, the two flips on edge $a$ sum to
$S_a(1+B_a)$, and in the $S_a$ frame the shifted exchange is $H_a$:
\[
 x=c_j,\quad y_a=-i u_{j,n_a(j)}c_{n_a(j)},\quad B_a=xy_a,\qquad
 D_a=H_f+2B_a,\quad H_a=H_f+2\sum_{b\ne a}B_b=xD_a x ,
\]
where $x^2=1$ and $y_a^2=-1$. Measured from the flat vacuum, $D_a$ is the
exchange Hamiltonian with a single reversed bond; below we establish
$D_a\ge 1/4$ on the full Fock space for all sufficiently large tori in this
sequence.

The propagation after the first flip and its response to a change
in the zero modes are encoded by two vectors $w_a,z_a$. Both can
be obtained by solving equations with the same operator:
\begin{equation}
 D_a Y=(x+y_a)\Omega,\qquad w_a=xY,\qquad
 D_a z_a=\Omega+2w_a .                                    \label{eq:twosolves}
\end{equation}
Indeed $w_a=H_a^{-1}(1+B_a)\Omega$ since $x(1+B_a)=x+y_a$.
To see why $z_a$ enters the mass, we probe the two zero modes at
a Dirac point and calibrate their response against a chiral chain
of unit strength.

\paragraph{Measuring the quadratic Wick coefficient.}
For two real orthonormal zero-mode rows $u,v$ on sublattice $A$
(the normalized cosine and sine at the positive valley), substitute
\begin{equation}
 c_i\longmapsto c_i+u_i\xi_1+v_i\xi_2,\qquad
 \xi_\alpha\xi_\beta=-\xi_\beta\xi_\alpha,\quad
 \xi_\alpha c_i=-c_i\xi_\alpha .                           \label{eq:source}
\end{equation}
This preserves the CAR and leaves $H_f$ invariant. Let $\mathfrak d_A$
denote the $\xi_1\xi_2$ coefficient of the vacuum expectation; by
Wick's formula it contracts all internal legs and extracts the
quadratic Wick coefficient on $(u,v)$. Define $\mathfrak d_B$
analogously on sublattice $B$, and normalize by the response of
$C=-\sum_{j,ab}T_{j,ab}$, which is nonzero by \eqref{eq:disp}.

To fix the normalization, let $k_{\rm D}=(2\pi/3,-2\pi/3)$ and
$q_s=(u+iv)/\sqrt2$ on sublattice $s$, so
$q_s(r)=N^{-1/2}e^{ik_{\rm D}\cdot r}$ there. If the quadratic Wick
part of a translation-invariant $X$ is $\frac14 c^\top h_X^{(2)}c$
up to a scalar, substitution gives
\[
 \mathfrak d_s(X)=\tfrac12 u^\top h_X^{(2)}v,\qquad
 (h_X^{(2)}(k_{\rm D}))_{ss}
 =q_s^*h_X^{(2)}q_s=2i\mathfrak d_s(X).
\]
Indeed, after two source insertions every higher Wick word still
has a nonempty Wick product of mean zero. In particular
$\mathfrak d_A(C)=-3\sqrt3\,i$ and $\mathfrak d_B(C)=3\sqrt3\,i$
by the diagonal entries in Proposition~\ref{prop:disp}.

\begin{proposition}[Zero-penalty cubic Wick mass]\label{prop:zerocubic}
For the local flat lift of $A_3$ defined below, on both sublattices
the ratio $\mathfrak d_s(A_3)/\mathfrak d_s(C)$ converges as
$L\to\infty$ to a common limit satisfying
$\mathcal K_3>289.20>2\mathcal K_{\rm stat}$, with
$\mathcal K_{\rm stat}$ defined in \eqref{eq:staticpair}. For a
uniform field $h_a=Jtr_a$, the corresponding cubic chiral Wick
coefficient is $\mathcal K_3 h_xh_yh_z/J^2$.
\end{proposition}

We specify the flat lift directly on the unprojected Fock space. At
order three the flat twirl retains only triangles, since exchange
evolution preserves the flip syndrome and three dual edges have even
incidence only on a triangle for $L>3$. For each triangle, compute
the filtered products on four copies of the flat matter space indexed
by the frames $1,S_x,S_y,S_z$, with diagonal Hamiltonians
$H_f,H_x,H_y,H_z$: left multiplication by $S_a$ permutes the frames
with the Pauli phases, and a bond $B_a$ in frame $S_b$ carries the
extra sign $(-1)^{\mathbf1_{a\ne b}}$. These rules agree with the
physical representation by conjugation and equivalently extract the
term multilinear in the three edge variables in the recursion of
Proposition~\ref{prop:fixed}, using only local bond algebra.

In this four-frame representation take the endpoint projection
$P_*=\id_{\{0\}}(H_f)$ in the identity frame, including \emph{both}
parities. The other three frames have energies at least $1/4$ by the
bound on $D_a$ below. Every transfer of $V$ to or from $P_*$ therefore
has magnitude at least $1/4$, so any filter of width
$0<a_{\rm f}\le\omega_0$ gives $\mathcal W(V)P_*=P_*\mathcal W(V)=0$.
The commutator calculation of \eqref{eq:exactthird} therefore holds in
the full four-frame algebra with intermediate resolvents $H_a^{-1}$.
Put $W_a=H_a^{-1}(1+B_a)$. For each cyclic $(a,b,c)$, the ordering with
edge $b$ first, then $c$, then $a$ contributes
\begin{equation}
 i W_a^*(1-B_c)W_b                                        \label{eq:orderedtriangle}
\end{equation}
between the endpoints $P_*$, while the reverse ordering gives its adjoint
(since $S_a S_c S_b=-i$, $S_b B_c S_b=-B_c$, and $V=-F$).

Apply the source shift \eqref{eq:source} entrywise to this four-frame
identity. It fixes the frame labels and $H_f$, hence also $P_*$.
As a unital homomorphism into the graded tensor product with
$\Lambda(\xi_1,\xi_2)$, it sends $H_a^{-1}$ to the inverse of the
shifted Hamiltonian. Only centers on $B$
contribute to $\mathfrak d_A$, because at a center on $A$ all variations
are multiples of the single odd source there. For a center on $B$, put
$\xi_a=u_{n_a(j)}\xi_1+v_{n_a(j)}\xi_2$ and $d=-i u_{j,n_a(j)}x$
(independent of $a$ in the flat gauge). Then $\sum_a\xi_a=0$,
$d^2=-1$, and using $H_a^{-1}d=dD_a^{-1}$ and $\xi_a^2=0$ yields
\[
 B_a\mapsto B_a+d\xi_a,\quad H_a\mapsto H_a-2d\xi_a,\quad
 W_a\mapsto W_a+d Z_a\xi_a,\qquad Z_a=D_a^{-1}(1+2W_a),
\]
with $(H_a-2d\xi_a)^{-1}=H_a^{-1}+2H_a^{-1}d\xi_a H_a^{-1}$, while the
left factor varies by $Z_a^*d\xi_a$. Writing
$w_a=W_a\Omega$ and $z_a=Z_a\Omega$ as in \eqref{eq:twosolves},
the coefficient of $i\xi_a\xi_b$
from \eqref{eq:orderedtriangle} and its adjoint is $2\mathcal D_L$, where
\begin{equation}
 \mathcal D_L=\operatorname{Re}\left(
 \langle z_a,(1+B_c)z_b\rangle+\langle z_a,w_b\rangle+
 \langle w_a,z_b\rangle\right).                            \label{eq:Dscalar}
\end{equation}
Here the two terms differentiating $1-B_c$ enter with positive signs
because $\xi_c=-\xi_a-\xi_b$, and the two outer derivatives flip
$1-B_c$ to $1+B_c$ since $d$ anticommutes with $B_c$. Since the bare
$-T_{j,ab}$ contributes $i\xi_a\xi_b$, lattice rotations and
sublattice exchange give the same ratio $2\mathcal D_L$ on both
sublattices.

On the periodic torus put $\Delta_{{\rm bond},L}=\min\operatorname{spec}D_a$
and $\kappa_L=\langle\Omega,B_a\Omega\rangle$, independent of $a$ by
symmetry. For sufficiently large $L$,
$\|H_a^{-1}\|=\|D_a^{-1}\|=1/\Delta_{{\rm bond},L}$.
Replacing both resolvents by this scalar \emph{before} the source shift
gives $w_a^{\rm stat}=(1+B_a)\Omega/\Delta_{{\rm bond},L}$ and
$z_a^{\rm stat}=\Omega/\Delta_{{\rm bond},L}$. Thus \eqref{eq:Dscalar}
gives, in units $J=1$,
\[
 2\mathcal D_{{\rm stat},L}
 =\frac{6(1+\kappa_L)}{\Delta_{{\rm bond},L}^2}
 \longrightarrow \frac{6(1+\kappa(0))}{\Delta_{\rm bond}^2}
 =\mathcal K_{\rm stat},
\]
by the bond-energy convergence below and $\kappa_L\to\kappa(0)$.
Freezing the resolvents at their norms suppresses the dynamical variation
$\delta H_a^{-1}=-H_a^{-1}(\delta H_a)H_a^{-1}$, which supplies the extra
source $2w_a$ in \eqref{eq:twosolves}. Including it amplifies the vacuum
component of $z_a$ more than threefold (from $1/\Delta_{\rm bond}\approx 3.80$
to $z_0\approx 12$) and excites a transverse matter cloud $\zeta_a$ aligned
constructively with the other two bonds at the triangle center
($\operatorname{Re}\langle\Omega,B_c\zeta_a\rangle>0.42$ in the proof of
Proposition~\ref{prop:zerocubic} below), pushing $\mathcal K_3$ above
$2\mathcal K_{\rm stat}$.

\paragraph{From the zero modes to the plane symbol.}
The resolvents give the response on a particular sequence of tori.
To identify what they measure in the plane, return to the
\emph{filtered} triangle before compressing to $P_*$. Write $X_{j,L}$
for its flat block at center $j$, summed over orderings and endpoint
choices, so $A_3=\sum_j X_{j,L}$ in this lift. For $R$ larger than
the star and $R<L/4$, define $X_j^{[R]}$ by restricting the exchange
bonds in each time evolution to the box of radius $R$ about $j$.
Use the same filter throughout and no spectral projection of the box.
This is a single even local polynomial, independent of $L$: the common
energy shift cancels in the evolutions, and multiplication of the
frame matrices implements precisely the spin products on these bonds.
Equivalently, evolve the three flips with the restricted spin exchange,
twirl, and lift the neutral word in a trivial gauge. The two prescriptions
agree on physical parity by conjugation; an exterior Majorana intertwines
the parities of any even polynomial in this box.

For each fixed filter and every $p$,
\[
 \|X_{j,L}-X_j^{[R]}\|\le C_p(1+R)^{-p}
\]
on the full Fock space. In fact the four-frame generator is the common
free exchange plus a bounded matrix of bond terms at $j$. The frame
index is a finite auxiliary system at that site. In the finitely many
nested time integrals, restrict the sum of absolute evolution times to
$cR$ with $c$ below the inverse propagation velocity. The finite-range
Lieb--Robinson bound then gives exponentially small boundary error.
The complementary integral is $O_p(R^{-p})$ by the filter moments,
including the time factors from $\mathcal G$. The same argument
compares two successive box radii on the plane.

Write $\Delta_R X_j=X_j^{[R]}-X_j^{[R-1]}$ with the first box as the
initial term. A two-leg Wick coefficient is an expectation of two
graded derivatives $\partial_i X=(c_iX-(-1)^{|X|}Xc_i)/2$, each
contractive on homogeneous operators. There are $O((1+R)^4)$ row
pairs and $|u_i v_l-v_i u_l|\le 2/N$. Consequently
\[
 \sum_j|\mathfrak d_s(\Delta_R X_j)|
 \le C(1+R)^4\sup_j\|\Delta_R X_j\|.
\]
Choosing $p>5$ makes the bound summable uniformly in $L$.
The last difference from a
box of radius $\lfloor L/5\rfloor$ to the whole torus costs at most
$C_p L^{4-p}$ by the same count with all rows. At fixed $R$ the
covariance on the box converges by Riemann sums: the only discontinuities
are at the two valleys and the tracial zero-mode contribution is
$O(N^{-1})$ per entry. Translation of both external legs leaves
their determinant unchanged. Thus summing over centers cancels the
factor $N^{-1}$, and we may first pass to the plane at fixed $R$
and then sum the shells.

Let $h_3^{(2)}(k)$ denote the symbol of the resulting plane quadratic
Wick interaction. The same argument with an additional factor
$(1+R)^l$ controls every fixed momentum derivative of order $l$.
In particular,
\begin{equation}
 (h_3^{(2)}(k_{\rm D}))_{ss}
 =2i\lim_{\substack{L\to\infty\\3\mid L}}\mathfrak d_s(A_3)
 =\begin{cases}
    6\sqrt3\,\mathcal K_3,&s=A,\\
   -6\sqrt3\,\mathcal K_3,&s=B,
   \end{cases}
 \qquad \mathcal K_3=\lim_{\substack{L\to\infty\\3\mid L}}2\mathcal D_L .
 \label{eq:source_symbol}
\end{equation}
The right side is independent of the filter width because the endpoint
formula is independent of it on every sufficiently large torus.

\subsection{Lower bound for the one-bond denominator}
Reversing a single bond alters the one-particle matrix only on its two
endpoints, so the many-body vacuum-energy shift $\Delta_{\rm bond}$ reduces
to a $2\times 2$ determinant. Write $E=2|f|$ and $A(\omega)=\av{(\omega^2+E^2)^{-1}}$, with finite
periodic averages representing the corresponding finite-volume
quantities. Applying the matrix determinant lemma to the two
endpoints gives the ratio of flipped to flat determinants at
$i\omega$:
\begin{equation}
 R(\omega)=\frac{(1+2\omega^2 A)^2}{9}+16\omega^2 A^2,\qquad
 \Delta_{\rm bond}=-\frac1{2\pi}\int_0^\infty\log R(\omega)\,d\omega .
 \label{eq:bondratio}
\end{equation}
Indeed, by bond symmetry and the resolvent identity, the endpoint
resolvent has diagonal $-i\omega A$ and off-diagonal magnitude
$(1-\omega^2 A)/6$; in a basis with bond entry $+2$ the off-diagonal
resolvent is negative and the hopping change is $-4$, so integrating
the paired eigenvalues yields \eqref{eq:bondratio}. Because every term
of $A_L(\omega)$ satisfies $(\omega^2+E^2)^{-1}\le\omega^{-2}$, we have
$0\le\omega^2 A_L(\omega)\le 1$ and hence
$1/9\le R_L(\omega)\le 1+16/\omega^2$ for all $\omega>0$ as well as
$|1-R_L(\omega)|\le C/\omega^2$ for $\omega\ge 1$, uniformly in $L$
(including the $2/(N\omega^2)$ Dirac zero-mode contribution on
periodic $3\mid L$ tori). Since $|\log R_L(\omega)|$ is dominated by
an $L$-independent integrable envelope on $(0,\infty)$, dominated
convergence gives $\Delta_{{\rm bond},L}\to\Delta_{\rm bond}$
as $L\to\infty$.

Integrating out one angle with $q=\omega^2+4$,
$G=q\sqrt{q(\omega^2+36)}$, and $b=(q^2+16(\omega^2-4))/G$ gives
\[
 A=\frac{2}{\pi}\int_0^{\pi/2}
 \frac{du}{\sqrt{(q+16\cos^2 u)^2-256\cos^2 u}}
 =\frac{1}{\sqrt G\,\operatorname{AGM}(1,\sqrt{(1+b)/2})},
\]
after substituting $\tan u$, rescaling the quartic to $z^4+2bz^2+1$,
and setting $z=\tan v$. On each mesh interval $[l,h]$, monotonicity
of $A$ and $\omega^2 A$ bounds $R(\omega)$ above by
$(1+2h^2 A(h))^2/9+16h^2 A(l)^2$, while the omitted log integrals near
zero and infinity are bounded analytically by $a(\log(17/a^2)+2)$ and
$640/(3b_{\rm end}^3)$ (via $12/\omega^2-432/\omega^4\le 1-\omega^2 A\le 12/\omega^2$).
The interval-arithmetic quadrature in Appendix~\ref{app:verify} gives
$\Delta_{\rm bond}>0.2517$. By convergence, on all sufficiently
large tori in our sequence we have $\|D_a^{-1}\|\le 1/0.2517$ on the
full Fock space.

\subsection{Two channels for the single-bond resolvent}
The defect gap bounds the norm of the resolvent but does not tell us
how the response to reversing bond $a$ interferes with the two other
bonds. We compute the sign of this interference using the same two
one-particle channels that determine the vectors in \eqref{eq:twosolves}.

In the vacuum excitation basis, set $u=x\Omega$, $v=y_a\Omega$, and
$p_\pm=(u\pm v)/2$, so $x=b^\dagger(u)+b(u)$ and
$y_a=b^\dagger(v)-b(v)$. By sublattice Fourier transformation and
$H_f x\Omega=2\sum_a y_a\Omega$, the one-particle spectral measures
of $u$ and $v$ are both the distribution of $E$ while their cross
measure is $(E/6)\,d\mu(E)$, including in the half-filled zero modes.
Hence the two Krylov channels generated by $p_\pm$ are orthogonal at
every energy with measures $(1\pm E/6)\,d\mu(E)/2$, and the
finite-torus moments converge to the plane moments.

In this basis a finite trial space has only two exits, one at the end
of each channel. Including the amplitude through each exit lets us
bound the residual in the full Fock space.
Choose nine orthonormal polynomial orbitals in each channel (ordered
first $+$ then $-$) and write $P_\pm=\|p_\pm\|$. On the cyclic
one-particle space generated by $p_\pm$ the free matrix is the direct
sum of two Jacobi matrices. The orthogonal complement is invariant
and the defect uses only the first orbital of each chain, so the
complement stays empty in both solves. On this Fock subspace $H_f$
is the second quantization of the two Jacobi matrices, while in
terms of the first orbital annihilators $b_\pm$ the defect term
$2xy_a$ is
\[
 2(P_+^2-P_-^2)-4P_+^2 n_+ +4P_-^2 n_-
 -4P_+P_-(b_+^\dagger b_-^\dagger+b_- b_+).
\]
Thus $D_a$ conserves the occupation difference between channels: $Y$
lies in charge one, and $z_a$ in charges zero and two. For any trial
vector supported on these 18 orbitals, the squared full-space
residual equals the squared residual inside the 18-orbital subspace
plus $\sum_\pm \beta_{\pm,9}^2\langle n_{\pm,9}\rangle$, where
$\beta_{\pm,9}$ is the hopping from the ninth to the tenth orbital
and the two outgoing images are orthogonal.

For $m_j=\av{(E/6)^j}$, the even moments are given by Lemma~\ref{lem:moment}
and the odd moments by the exact Stieltjes recursion
\[
 m_{2r+1}=\frac1{3\pi}\int_0^\infty B_r(\omega)\,d\omega,\qquad
 B_0=1-\omega^2 A,\qquad B_{r+1}=m_{2r+2}-(\omega/6)^2B_r ,
\]
where $B_r=\av{(E/6)^{2r}E^2/(\omega^2+E^2)}$. Enclosing these moments in
high-precision interval arithmetic, extracting the two $9$-orbital Jacobi
matrices via Hankel systems, and checking the full-space occupation-basis
residuals of dyadic trial vectors $\bar Y,\bar z$ (including both outgoing
ninth-to-tenth links and parameter rounding; Appendix~\ref{app:verify})
establishes the strict inequalities ($\bar w=x\bar Y$)
\[
\begin{array}{c|ccc}
 &\text{residual in \eqref{eq:twosolves}}&
    \text{vacuum component}&\text{transverse norm}\\ \hline
 \bar Y\ \text{(components of $\bar w$)} & <0.040 & >2.04 & <1.76\\
 \bar z\ \text{(input $\Omega+2\bar w$)} & <0.090 & >11.98 & <5.05
\end{array}
\]

\paragraph{Projection onto the other two bonds.}
Set $B_{\perp a}=(B_b+B_c)/2$ for the two colors distinct from $a$.
Since $H_f u=2\sum_d y_d\Omega$, we have
\begin{equation}
 B_{\perp a}\Omega=x r,\qquad r=\tfrac14 H_f u-\tfrac12 v .
 \label{eq:otherbonds}
\end{equation}
Both $u$ and $v$ use only the first orbital of each channel, so $r$
uses only the first two. In particular this projection requires no
additional resolvent solve. Writing $\bar z_0=\langle\Omega,\bar z\rangle$,
the integer calculation in
Appendix~\ref{app:verify} gives $\bar z_0<12$ and
\begin{equation}
 \operatorname{Re}\langle (B_{\perp a}-\kappa_L)\Omega,\bar z\rangle
 >1.20 .                                                  \label{eq:trialcross}
\end{equation}
The limiting Hankel matrices are positive definite, so convergence of
the moments transfers all these strict trial bounds to sufficiently
large periodic square tori with $3\mid L$. By Lemma~\ref{lem:moment},
$0.52<\kappa_L<0.52560$ there. The two residuals give
\begin{equation}
 \|w_a-\bar w\|\le\frac{0.040}{0.2517}<0.16,\qquad
 \|z_a-\bar z\|\le
 \frac{0.090+2(0.040/0.2517)}{0.2517}<1.622 .             \label{eq:trialradius}
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:zerocubic}]
Decompose $w_a=w_0\Omega+\omega_a$ and $z_a=z_0\Omega+\zeta_a$ with
real vacuum components and $\omega_a,\zeta_a\perp\Omega$. Write
$s=\|\zeta_a\|$, independent of $a$ by symmetry. The trial bounds give
$w_0\ge1.88$, $\|\omega_a\|\le1.92$ and $z_0>0$.
Reflection fixing $a$ interchanges $b,c$ and preserves the exchange,
the defect and the tracial zero-mode state. Since $B_b$ and $B_c$
anticommute, $\|(B_{\perp a}-\kappa_L)\Omega\|=\sqrt{1/2-\kappa_L^2}<0.48$.
Thus \eqref{eq:trialcross}--\eqref{eq:trialradius} imply
\[
 \operatorname{Re}\langle\Omega,B_c\zeta_a\rangle
 =\operatorname{Re}\langle(B_{\perp a}-\kappa_L)\Omega,z_a\rangle
 >1.20-0.48\cdot1.622>0.42 .
\]
The same holds with $a,b$ exchanged. Expanding $\|\sum_a\zeta_a\|^2\ge0$
and using bond permutation symmetry gives
$\operatorname{Re}\langle\zeta_a,\zeta_b\rangle\ge-s^2/2$ for $a\ne b$.
Bounding $\langle\zeta_a,B_c\zeta_b\rangle$ and the two transverse
$w$-terms by Cauchy--Schwarz in \eqref{eq:Dscalar} now gives
\[
 \mathcal D_L\ge F(z_0,s):=1.52z_0^2+4.60z_0-\tfrac32s^2-3.84s ,
 \qquad 4.60=2(1.88+0.42).
\]

The vacuum deficit $d_0=(11.98-z_0)_+$ and the transverse excess
$d_\perp=(s-5.05)_+$ share a single error budget: by orthogonality
and the reverse triangle inequality,
$d_0^2+d_\perp^2\le\|z_a-\bar z\|^2<1.622^2$.
Since $F$ increases in its first argument and decreases in its second
on the positive quadrant, it suffices to evaluate it at
$(11.98-d_0,5.05+d_\perp)$. Adding and subtracting
$13(d_0^2+d_\perp^2)$ and completing both squares gives
\begin{align*}
 \mathcal D_L
 &\ge 215.613258-13\cdot1.622^2
    +14.52d_0^2-41.0192d_0+11.5d_\perp^2-18.99d_\perp\\
 &\ge 215.613258-13\cdot1.622^2
    -\frac{41.0192^2}{4\cdot14.52}-\frac{18.99^2}{4\cdot11.5}.
\end{align*}
Taking the limit in \eqref{eq:source_symbol} yields
$\mathcal K_3\ge150910520399/521812500>289.20$.
Uniform fields weight each triangle by $r_xr_yr_z$.

For the static comparison \eqref{eq:staticpair}, the plane bond
bound and Lemma~\ref{lem:moment} give, in units $J=1$,
\[
 2\mathcal K_{\rm stat}
 <\frac{12\cdot1.52560}{0.2517^2}<288.98<289.20<\mathcal K_3 .
\]
\end{proof}

The positive cross term in \eqref{eq:Dscalar} shows how the response
to one reversed bond reinforces the contribution from the other two
bonds. To show that this cubic mass sets the full spin gap, we must
still control the second-order interactions generated by two flips.

\section{Full-spin weak-field gap at zero penalty}\label{sec:protected}

For Theorem~\ref{thm:unpenalized}, set $J=1$, $W=0$, and
$h_a=tr_a$ with $\max_a|r_a|=1$ and $\varpi:=|r_xr_yr_z|\ge t^{1/20}$;
all small-field constants are uniform over this angular range, while
the volume threshold $L_0$ may depend on $t$ and $r$.

Dividing the second-order interaction directly by the Dirac mass would
produce $t^2/m_R\asymp 1/(t\varpi)$, which diverges as the field
weakens. We therefore stop the first low-energy rotation at an
intermediate scale $s$: below $s$, the allowed momenta around the two
cones occupy area $O(s^2)$, so a restricted local Majorana field has
operator norm $O(s)$, and in any quartic scattering term two fields
suffice to count the incoming and outgoing excitations while the other
two supply a small factor $s^2$.

How low should we take $s$? Lowering it suppresses soft scattering but
increases the cost of eliminating transitions above $s$. Writing
$s=t^x$ and bounding the post-reduction quartic strength by $u=t^{1.99}$
up to a constant, the estimates \eqref{eq:ivert} and \eqref{eq:middlecost}
balance three competing scales:
\[
\begin{array}{lcc}
 & s=t^x & x=3/5\\ \hline
 \text{soft quartic scattering} & u s^2=t^{1.99+2x} & t^{3.19}\\
 \text{bilinear from two quartics} & u^2/s=t^{3.98-x} & t^{3.38}\\
 \text{three-vertex bound} & u^3/s^4=t^{5.97-4x} & t^{3.57}
\end{array}
\]
At $x=3/5$ all three lie below $t^{3.15}$, leaving a margin of at least
$t^{1/10}$ relative to the mass $m_R\gtrsim t^{3.05}$ even in the least
favorable field direction; half this exponent suffices to absorb all
logarithms from the remaining momentum shells.

To reach this scale without introducing an extensive vacuum-energy error,
we first fold the quadratic terms of orders two and three into the
matched reference $H_R$, which displaces the cones and opens the mass
$m_R$, and measure all occupations in its vacuum. The resulting energy
hierarchy (Figure~\ref{fig:zero_scales}b) is
\[
 1\;\gg\; b=B\mu_0\;>\; \mu_0=t^\alpha\;\gg\; s=t^{3/5}
 \;\gg\; m_R\asymp t^3\varpi
 \qquad (0<\beta\ll\alpha\ll 1),
\]
where $B$ is a large fixed constant.

A state with no particles above $b$ can still accumulate enough
soft excitations to match the energy of a vortex pair, so a single energy
filter cannot prevent flux-changing transitions out of the flat
hard-empty space. We therefore filter each spin flip twice---once with
$H_R$ and once with its soft part $H_l$---so that their difference
$H_>=H_R-H_l$ still detects every vortex while assigning zero excitation
energy to modes below $b$, yielding a quadratic-form bound in terms of
$D$ and $N_{>b/2}$. Both subsequent rotations, from $\mu_0$ to $s$ and
from $s$ to $m_R$, commute with $D$ and $N_{>b/2}$ and bring the
Hamiltonian, up to a scalar, into the form
\[
 H_R+E+\mathcal R,\qquad E P_R=0,\qquad
 \pm E\le C t^{1/20}\ex^R+o(1)D+O_t(L^{-\infty})\id ,
\]
where $P_R$ projects onto the three physical flat vacua of $H_R$. Thus
$E$ perturbs excitation energies by at most a small fraction of their
cost, leaving only the locally tiny remainder $\mathcal R$ for the final
spectral flow.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_zero_penalty_scales.pdf}
\caption{(a)~The integral of $-\frac{1}{2\pi}\log R(\omega)$ in
\eqref{eq:bondratio} gives the plane cost of one reversed bond,
$\Delta_{\rm bond}\approx0.2634J$. The inset shows the unprojected
cost $\Delta_{{\rm bond},L}$ on periodic $L\times L$ tori with $3\mid L$.
The plane bound $\Delta_{\rm bond}>0.2517J$ and convergence give
$\|D_a^{-1}\|\le4$ for sufficiently large $L$ in units $J=1$.
The residual estimates for \eqref{eq:twosolves} then bound the cubic
coefficient (Proposition~\ref{prop:zerocubic}).
(b)~Energy scales at zero penalty. The last two rotations preserve the
occupation above $b/2$. Below $s=t^{3/5}$ two soft fields contribute
the factor $s^2$ that brings the quartic interaction below $m_R$.}\label{fig:zero_scales}
\end{figure}

\paragraph{Proof roadmap.}
After building the matched reference $H_R$ and its flattened complement
$H_>$ (\S\ref{sec:refcost}), the proof reduces $H_{\rm Z}(\mathbf h)|_{J_W=0}$
in four stages, with local notation collected in Table~\ref{tab:sec11_scales}:
\[
 H_{\rm Z}
 \xrightarrow[\text{Prop.~\ref{prop:interface}}]{\text{double filter}}
 H_R+V+Z
 \xrightarrow[\text{Lem.~\ref{lem:inter_rot}}]{U_{\rm int}\,(s=t^{3/5})}
 H_R+V_{\rm low}+E_{\rm int}+Z'
 \xrightarrow[\text{Lem.~\ref{lem:final_rot}}]{U_{\rm fin}\,(m_R)}
 H_R+E+\mathcal R
 \xrightarrow{\text{flow}}
 \text{gap}.
\]
Here $Z'=U_{\rm int}ZU_{\rm int}^*$ preserves its $(D+N_{>b/2})$ form
bound because $U_{\rm int}$ and $U_{\rm fin}$ both commute with $D$ and
$N_{>b/2}$; the final spectral flow absorbs $\mathcal R$ and identifies
the periodic one-quasiparticle fourth level.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}p{.22\linewidth}p{.26\linewidth}p{.44\linewidth}@{}}
\toprule
Symbol & Scaling / definition & Role in Section~\ref{sec:protected} \\
\midrule
$t$, $\varpi$ & $\|\mathbf h\|_\infty/J$, $|r_xr_yr_z|\ge t^{1/20}$ & Field amplitude and angular product \\
$m_R$ & $6\sqrt3\,\mathcal K_3\varpi t^3+O(t^5)$ & Matched reference Dirac gap ($m_R\gtrsim t^{61/20}$) \\
$\ell_0$, $\mu_0$, $b$ & $t^{-\beta}$, $t^\alpha$, $B\mu_0$ ($0<\beta\ll\alpha\ll 1$) & Reference range, transfer cutoff, and $H_l$ soft cutoff \\
$s$, $u$, $v$ & $t^{3/5}$, $t^{1.99}$, $t^{3.99}$ & Intermediate scale and quartic/bilinear weights in $V$ \\
$p_*$, $p_{\rm int}$ & Valence bounds of $V$ and order-$n$ trees & Finite-valence inputs to Propositions/Lemmas~\ref{prop:interface}, \ref{lem:inter_rot} \\
$g_s$, $\Lambda_*$ & $\le C_A t^{63/20}$, $4(n'+1)s$ & Weighted scale-$s$ interaction strength and mixed-leg threshold \\
$\rho$, $F_1$ & $t^{-1/100}$, $\mu_0^{-40}$ & Row-buffer factor and fourth-root tail length of $H_l$-filters \\
\bottomrule
\end{tabular}
\caption{Scales and local notation for Section~\ref{sec:protected}.}\label{tab:sec11_scales}
\end{table}

\subsection{Matched reference Hamiltonian and vortex cost}\label{sec:refcost}

Take the filter of Section~\ref{sec:fixedW} with an even Gevrey-$2$
frequency cutoff of width $a$ in place of $\omega_0$, equal to one on
$[-a/2,a/2]$, where $0<a<\omega_0$ with $\omega_0$ fixed in
\eqref{eq:lowwindow}. Let $T_j$ ($j=2,3$) denote the quadratic
Wick projections of the plane flat lifts of $A_j$ in that construction
with respect to the massless vacuum, retaining each anchor separately
and omitting scalars. Group the terms by the repeated bond at order
two and the triangle center at order three, using the same grouping
for the counterterms in Section~\ref{sec:reduction}.
Lift the quadratic entries back to spins along
shortest bond paths, averaging over symmetry-related choices, and
truncate each anchor at range $\ell_0=t^{-\beta}$ for a fixed small
$\beta>0$:
\begin{equation}
 H_R=T_{\rm ex}+t^2 T_2^{[\ell_0]}+t^3 T_3^{[\ell_0]} .
 \label{eq:dressedref}
\end{equation}
In a gauge $u$, denote its one-particle matrix by $h_u$, its
excitation operator by $\ex^R$, and the antiperiodic flat vacuum
energy by $e_R$.

\begin{proposition}[Reference gap and vortex cost]\label{prop:reference}
For $0<\beta<1/10$, all sufficiently small $t$, and all sufficiently
large bounded-aspect tori, the flat gap and unprojected vortex
energies of $H_R$ satisfy
\begin{align}
 m_R&=6\sqrt3\,\mathcal K_3 |r_xr_yr_z|t^3+O(t^5),\label{eq:refgap}\\
 E^v_u(H_R)-e_R&\ge c\,d(w)\qquad(d(w)>0) ,              \label{eq:refvort}
\end{align}
with the parity rule of Lemma~\ref{lem:parity}. Moreover,
\eqref{eq:refvort} persists (with its corresponding flat vacuum
energy) when $h_u$ is replaced by
\[
 h_u^>=h_u-l_b(h_u),\qquad
 l_b(v)=v\psi(v/b),
\]
where $0\le\psi\le1$ is smooth even, equal to one on $[-1,1]$ and
zero outside $[-2,2]$, with $b=Ct^\alpha$ and $0<10\beta<\alpha<1$.
\end{proposition}

\begin{proof}
Each triangle uses all three colors, so the symbol of $T_3$ is
$r_xr_yr_z h_3^{(2)}(k)$, with valley entries given by
\eqref{eq:source_symbol}. For $T_2$ the
same local construction uses a bond traversed twice, with only the
identity frame and the frame of one flip. In both cases the sum of
absolute two-leg coefficients from a radius-$R$ shell is bounded by
$C(1+R)^4$ times its operator norm. The shell estimate in
Section~\ref{sec:zerocubic} therefore gives an $O(t^\infty)$ error
in every fixed symbol derivative upon truncation at $\ell_0=t^{-\beta}$.

In the flat gauge, time reversal acts by complex conjugation with
opposite signs on the two sublattices, fixing $B_e$. Because the
filter weight is real and even, reversing the inner time integral
cancels complex conjugation of $i$ in $\mathcal G$; hence $T_2$ is
off-diagonal and $T_3$ is diagonal, as is preserved by the massless
covariance. The two simple zeros of the off-diagonal symbol shift by
$O(t^2)$, while at either original valley the opposite diagonal
masses are given by Proposition~\ref{prop:zerocubic}. Testing at the
displaced zeros and using the uniform lower Lipschitz bound on the
off-diagonal entry confines any minimizer to $O(t^3)$ disks around
them, where the $O(t^3)$ $C^1$-norm of the diagonal symbol limits
its variation to $O(t^5)$. The two-by-two estimate of
\eqref{eq:twomasses} then yields \eqref{eq:refgap} and persists along
the interpolation to the chiral symbol with coefficient
$\mathcal K_3 r_xr_yr_z t^3$, preserving the parity rule of
Lemma~\ref{lem:parity}. In particular,
\begin{equation}
 c t^{61/20}\le c' t^3\varpi\le m_R\le C t^3\varpi .
 \label{eq:angularmass}
\end{equation}
For $v\ge m_R$, every momentum with a band in $[-v,v]$ lies within
$Cv$ of a displaced zero (since the diagonal norm in fixed valley
neighborhoods is at most $C(t^3\varpi+t^5+t^3|k-k_\pm'|)$), giving
the uniform site spectral distribution bound $F_x(v)\le C v^2$. At
fixed parameters, the four flat vacuum energies differ by
$O_t(L^{-\infty})$.

To prove \eqref{eq:refvort}, we compare the site-diagonal
differences $(|h_u|)_{xx}-(|h_{\flatf}^\infty|)_{xx}$ against their
$K=0$ counterparts. The comparison in \eqref{eq:chess} and the
finite-torus transfer of Lemma~\ref{lem:cusp} give the lower bound
$c_v d(w)$ before parity projection. In every gauge, operator
H\"older continuity of the square root bounds
$|(|h_u|)_{xx}-(|h_0|)_{xx}|$ by $O(t)$. At distance
$U=\min(b(x),L/4)$ from defects, the polynomial sandwich of
Lemma~\ref{lem:cusp} at degree $\asymp U/\ell_0$ together with
$F_x(v)\le C v^2$ bounds the clean diagonal error by
$C(\ell_0/U)^3$. Taking the minimum of the two bounds sums per
defect to
\[
 C\sum_{j\ge1}j\min(t,\ell_0^3/j^3)\le C \ell_0^2 t^{1/3}=o(1),
\]
while capped distances $U=L/4$ and finite-to-plane flat comparisons
cost $O(\ell_0^3/L)$, proving \eqref{eq:refvort}.

For the flattened matrix $h_u^>$, it remains to compare site
diagonals of $g_b(v)=|v|\psi(v/b)$. On a clean radius $U$, the
indicator $\id_{[-2b,2b]}(v)$ is majorized by
$C W_{m_{\rm H}}(v^2/M^2)^4$ from Lemma~\ref{lem:cusp} for an odd
$m_{\rm H}\asymp\min(U/\ell_0,1/b)$ with small constant and fixed spectral
bound $M$, bounding the local spectral weight of $[-2b,2b]$ by
$C(b+\ell_0/U)^2$ (and by $1$ for bounded $U/\ell_0$). Since
$0\le g_b(v)\le 2b\,\id_{[-2b,2b]}(v)$, summing out to
$U=\ell_0 b^{-5/4}$ costs at most $C\ell_0^2(b^{1/2}+b|\log b|)=o(1)$
per vortex. Beyond this radius, write
$g_b(v)=|v|-|v|(1-\psi(v/b))$; the first term costs $C(\ell_0/U)^3$
per site and the smooth second term costs at most
$C_p b^{1-p}(\ell_0/U)^{p-1}$ by Chebyshev truncation. Summing with
$p=17$ yields $o(1)$ per vortex and an $o_L(1)$ cap error, and
smoothness of $|h_{\flatf}^>|$ gives superpolynomial twist splittings.
Taking $t$ small and then $L$ large makes the combined loss less
than $c_v/2$ per vortex. Thus we may use $c=c_v/2$ in
\eqref{eq:refvort} for both matrices.
\end{proof}

\subsection{Hard-mode occupation bounds}\label{sec:hardmode}

Write $N_{>b}$ for the gauge-invariant number of occupied
positive-energy modes of $h_u$ above $b$ in each sector, so
$N_{>b}\le b^{-1}\ex^R$. Let $H_l$ be the spin quadratic with matrix
$l_b(h_u)$ and set $H_>=H_R-H_l$; functions of $h_u$ commute, also
after parity restriction. All smooth cutoffs below are taken
Gevrey-$2$. For an energy transfer $\omega=E_{\rm out}-E_{\rm in}$,
the maps of Section~\ref{sec:fixedW} have multipliers
\[
 \mathcal W_\delta:\ \widehat w_\delta(\omega),\qquad
 \mathcal G_\delta:\ \frac{1-\widehat w_\delta(\omega)}{\omega}
 \quad\text{(zero at $\omega=0$)}.
\]
We take $\widehat w_\delta=1$ on $[-\delta/2,\delta/2]$ and zero
outside $(-\delta,\delta)$. Thus $\mathcal W_\delta$ retains small
transfers, while $\mathcal G_\delta$ divides the complementary part
by the energy difference. A superscript specifies the Hamiltonian
(default $H_R$).

\begin{lemma}[Empty hard slots]\label{lem:hardslots}
Suppose a Hermitian spin anchor $Z_x$ annihilates the physical flat
space with all modes above $b$ empty in every twist (up to
$O_t(L^{-\infty})$), and has norm at most $M$ and radius-$n$ spin
approximation error at most $C_p M(1+n/F)^{-p}$ for all $p$ and some
$F\ge1$. Then
\begin{equation}
 \pm\sum_x Z_x\le C M(1+F+\ell_0/b)^{C_0}(D+N_{>b/2})
                    +O_t(L^{-\infty})\id ,                \label{eq:hardform}
\end{equation}
with an absolute constant $C_0$ and $C$ depending only on finitely
many of the $C_p$.
\end{lemma}
\begin{proof}
Apply the Fock isometry $I_x$ of Lemma~\ref{lem:lowwindow} with two
slots per site: a smooth high amplitude vanishing on $(-\infty,b/2]$
and equal to one on $[b,\infty)$, and its complementary square root
as low amplitude, keeping zero modes low. Requiring cleanliness and
empty high slots in a radius-$n$ ball costs $C n^2(D+N_{>b/2})$ upon
summation over $x$. Approximate $Z_x$ at radius $cn$ ($c$ small) and
compare the projected rows with the flat rows using Chebyshev degree
$\lfloor c'n/\ell_0\rfloor$. Each of the $O(n^2)$ high rows has
Euclidean error $e_n\le C_p b^{-p}(1+n/\ell_0)^{1-p}$. After
complement alignment, the frame difference has norm at most
$C(n e_n)^{1/2}$ (for $e_n\le1/n$) and its Fock implementer costs
$O(n^2)$; taking the square root for the compression of $Z_x^*Z_x$
yields
\[
 \|(I_x Z_x I_x^*)Q_{x,n}\|
 \le C M\min\!\big(1,\,(1+n/F)^{-8}+n^{5/4}e_n^{1/4}\big)
       +O_t(L^{-\infty}).
\]
Taking $p=40$ gives $e_n\le C(1+\ell_0/b)^{40}n^{-39}$ and hence
$n^{5/4}e_n^{1/4}\le C(1+\ell_0/b)^{10}n^{-8}$. In the flat
comparison, tracing out the orthogonal spectator modes of any low-slot
test vector $\Psi$ as in Lemma~\ref{lem:lowwindow} yields a reduced
matter state $\rho_{\rm mat}=\operatorname{Tr}_{\rm spectator}|\Psi\rangle\langle\Psi|$
obeying $\langle\Psi,M_T^{\rm rep}\Psi\rangle=\operatorname{Tr}(\rho_{\rm mat}M_T)$
and supported on matter states with all modes above $b$ empty and arbitrary
particle number.

To correct the parity we need a \emph{lower} bound on the number of
soft modes. By particle-hole symmetry a positive eigenvalue attains
$m_R$ at some $k_0$. The first spatial moment of the hopping in
\eqref{eq:dressedref} is bounded independently of $\ell_0$, so the
symbol has a uniform Lipschitz constant $C$. For $m_R<b/2$, Weyl's
inequality puts a positive eigenvalue below $b$ throughout the disk
$|k-k_0|<b/(2C)$. Each twisted grid has at least $cb^2N$ points
there once $bL$ is large. The spectral space $|h_{\flatf}|\le b$
is invariant under conjugation. For $n\le c''bL$ with $c''$ small,
its real dimension exceeds the $O(n^2)$ local row constraints.
As in Lemma~\ref{lem:lowwindow}, discard the off-diagonal parity
blocks of $\rho_{\rm mat}$ and conjugate the non-physical block by
the Majorana of an orthogonal unit row in this space. This preserves
the expectation of $M_T$ and leaves every mode above $b$ empty.

Thus the dyadic telescope starts at $n_0\asymp 1+F+\ell_0/b$
(costing $CMn_0^2(D+N_{>b/2})$) and runs up to $c'' bL$, where
higher moments make the discarded tail
$O_t(L^{-\infty})$. Summing against $n^2$ proves \eqref{eq:hardform}.
\end{proof}

Any flat state with no particles above $b$ is an exact vacuum of the flattened
Hamiltonian $H_>=H_R-H_l$, regardless of how much soft energy it carries in
$H_l$. Since $H_R$ and $H_l$ commute, restricting the energy transfers in both
also restricts the transfer in their difference $H_>$, forcing any transition
from a flat hard-empty state to a vortical sector to vanish by the $H_>$ vortex
gap of Proposition~\ref{prop:reference}.

\begin{lemma}[Second filter for a flux-changing anchor]\label{lem:secondfilter}
Let $X_x$ have zero flat compression and $H_R$ energy transfers in
$[-\omega_0,\omega_0]$, where $\omega_0$ is small compared with $c$
in \eqref{eq:refvort}. Then $Z_x=\mathcal W_{\omega_0}^{H_l}(X_x)$
annihilates the flat hard-empty space of Lemma~\ref{lem:hardslots},
and for every integer $k\ge1$,
\begin{equation}
 \|X_x-Z_x\|\le C_k\omega_0^{-k}\|\operatorname{ad}_{H_l}^k X_x\|.
 \label{eq:secondfilter}
\end{equation}
Moreover, for any spin operator $X$ supported in a radius-$r$ box,
\begin{equation}
 \|\operatorname{ad}_{H_l}^k X\|
 \le C_k[b(1+r+\ell_0)^2]^k\|X\| .                           \label{eq:softder}
\end{equation}
\end{lemma}
\begin{proof}
Simultaneous diagonalization of $H_R$ and $H_l$ bounds the $H_>$
transfers of $Z_x$ by $2\omega_0$. Every flat input with no modes
above $b$ is an $H_>$ vacuum, whereas every output is vortical, so
Proposition~\ref{prop:reference} forces $Z_x$ to vanish on that
subspace. Because the filter multiplier equals one near zero, its
time kernel has vanishing positive moments, and Taylor's formula
gives \eqref{eq:secondfilter}.

To prove \eqref{eq:softder}, conjugate $H_l$ by any Pauli word $P$
supported in the radius-$r$ box. In the gauge Majorana
representation, each spin reverses its site Majorana and incident
link, so in a common input gauge the matrices $h$ and $h'$ of $H_R$
and $PH_RP^*$ differ only on rows and columns meeting the enlarged
box of radius $r+2\ell_0$, hence have rank difference at most
$\mathfrak r=C(1+r+\ell_0)^2$. Rescaling by $b$ and applying the
Helffer--Sj\"ostrand formula to $f(v)=v\psi(v)$ with almost-analytic
extension $(f(x)+iyf'(x))\tau(y)$, the resolvent difference
$(z-h'/b)^{-1}-(z-h/b)^{-1}$ has rank at most $\mathfrak r$ and norm
at most $2/|\operatorname{Im}z|$, hence trace norm at most
$2\mathfrak r/|\operatorname{Im}z|$. Integrating against
$|\partial_{\bar z}\tilde f(z)|\le C|\operatorname{Im}z|$ and
restoring $b$ gives
\[
 \|l_b(h')-l_b(h)\|_{\rm tr}\le C b\mathfrak r .
\]
The Fock norm of $PH_lP^*-H_l$ is bounded by this trace norm, and
complex-time conjugation by $H_l$ multiplies it by at most
$e^{4b|z|}$ via one-particle matrix conjugation. The
interaction-picture integral equation on the full Fock space
therefore gives
$\|e^{zH_l}P e^{-zH_l}P^*-1\|\le \exp(C|z|b\mathfrak r e^{4b|z|})-1$.

Averaging $U_z=\operatorname{avg}_P(e^{zH_l}P e^{-zH_l}P^*)$ over
the local Pauli group of the box yields $\|U_z-1\|\le 1/2$ for
$|z|\le c_1/(b\mathfrak r)$. By group translation and linearity,
$e^{zH_l}X e^{-zH_l}U_z=U_z X$ for every $X$ in the local spin
algebra, so $\|e^{zH_l}Xe^{-zH_l}\|\le 3\|X\|$ on this disk.
Cauchy's inequality gives \eqref{eq:softder}.
\end{proof}

Because $\operatorname{ad}_{H_l}$ commutes with free $H_R$ evolution,
its time integrals, and plaquette twirling, \eqref{eq:softder}
applies via the Leibniz rule to the input radii of nested commutators
of evolved short anchors. Moreover, any even product of fields
supported in $[-b/2,b/2]$ with gauge transports and clean masks
commutes with $N_{>b/2}$ and $D$, leaving \eqref{eq:hardform}
invariant under conjugation by such generators.

\subsection{Local extensions from the flat algebra}\label{sec:extensions}

Passing from simplifications in the flat vacuum back to arbitrary flux sectors
requires two local extensions: absorbing an operator that is small only on
$P_{\rm flat}$ into a dirty-collar error plus a small local remainder, and
applying a smooth low-energy cutoff to individual Wick fields across sectors
with zero modes.

\begin{lemma}[One-collar estimate]\label{lem:onecollar}
Let $P=P_{\rm flat}$. Suppose Hermitian spin anchors $X_x$ commute
with the plaquettes, satisfy $\|X_x\|\le M$ and
$\|P X_x P\|\le\epsilon$, and admit radius-$r$ approximants with
error at most $CM e^{-c(r/F)^{1/4}}$ for $r\ge F\ge1$. Then for any
$F\le f\le c_0 L$,
\begin{equation}
 \sum_x X_x=B_{\rm dirt}+\mathcal R,\qquad B_{\rm dirt}P=0,
 \qquad \pm B_{\rm dirt}\le C M f^2 D ,
 \quad
 \|\mathcal R\|_{a_1,1/4}
 \le C f^4(\epsilon+M e^{-c'(f/F)^{1/4}}),
 \label{eq:onecollar}
\end{equation}
where $\|\cdot\|_{a_1,1/4}$ is the interaction norm of
Section~\ref{sec:micro} with weight $e^{a_1\diam^{1/4}}$ and
$a_1=c'' f^{-1/4}$.
\end{lemma}
\begin{proof}
Construct Hermitian approximants $T_r$ by normalized conditional
expectation followed by plaquette twirling (both contractions
preserving balls), and let $C_x$ be the clean projection of
Lemma~\ref{lem:clean} for $T_f$. Since $[C_x,T_f]=0$, setting
$B_{\rm dirt}=\sum_x(1-C_x)T_f(1-C_x)$ yields the form bound by
counting collars. In every clean sector, $C_x T_f C_x$ acts as the
same even local matter operator, whose norm in both parities is
realized inside a single flat physical sector via an exterior
Majorana; hence
\[
 \|C_xT_f C_x\|\le\|P T_f P\|\le\epsilon+CM e^{-c(f/F)^{1/4}} .
\]
Combining $C_xT_f C_x$ with the telescoping differences
$T_{2r}-T_r$ ($r=f,2f,\ldots$, terminating at the full torus), where
support size and anchor multiplicity each contribute $O(r^2)$,
yields \eqref{eq:onecollar} for $c''$ small enough.
\end{proof}

On a gapped flat torus the contraction $\Gamma(\chi)$ multiplies each
uncontracted Wick leg by $\chi(h_u)$. A vortex can bind a zero mode.
The cutoff leaves this mode unchanged, so the construction needs no
choice of its occupation. We couple each matter site to an auxiliary
vacuum fermion carrying the same gauge sign. Its contractions supply
the missing covariance $C-\chi C\chi$.

\begin{lemma}[Local realization of Wick attenuation]\label{lem:auxchannel}
Let $\chi=\cos\vartheta$ with $\vartheta$ a real even Gevrey-$2$
cutoff vanishing near zero and equal to $\pi/2$ outside a larger
interval, with transition scale $\delta>0$. There exists a
gauge-covariant contraction $\mathcal D_\chi$ on families of
full-Fock matter operators that coincides on every gapped flat torus
with $\Gamma(\chi)$, multiplying each vacuum Wick leg by
$\chi(h_u)$, and extends to all sectors including those with zero
modes. For a product of a fixed number of even local bond lifts
evolved for free times $|v_i|\le C_q \delta^{-2}$, with centers
within $C_q \delta^{-3}$, radii at most $\ell_0\le \delta^{-1/10}$,
and full-Fock norm product $M$, the output restricts to a spin
anchor of norm at most $M$ whose radius-$r$ approximation errors for
$r\ge C_q' \delta^{-3}$ are bounded by
$C_q M e^{-c_q\sqrt{r\delta^3}}$.
\end{lemma}
\begin{proof}
Working before parity restriction, adjoin one complex vacuum fermion
$a_j$ per matter site, graded against the $c_i$. Set $h=h_u$,
$T=\cos\vartheta(h)$, $Q=\id_{(0,\infty)}(h)\sin\vartheta(h)$, and
define the star-homomorphism
\begin{equation}
 c_i\longmapsto \widetilde c_i
   = (Tc)_i+\sqrt2\big((Qa)_i+(Qa)_i^*\big),
 \label{eq:auxchannel}
\end{equation}
letting $\mathcal D_\chi$ apply \eqref{eq:auxchannel} once to the
entire product followed by the auxiliary vacuum expectation. Since
$\overline h=-h$, $T$ is real symmetric and
$2\operatorname{Re}(QQ^*)=\sin^2\vartheta(h)$ across the full spectrum, since
$\sin\vartheta$ vanishes near zero, giving
$\{\widetilde c_i,\widetilde c_j\}=2\delta_{ij}$ and contractivity.
On a flat torus the vacuum covariance is $C=2\id_{(0,\infty)}(h)$,
so the auxiliary contraction $2QQ^*=C-TCT^\top$ reduces joint-vacuum
Wick subtraction to the Wick word on the $T$ rows.

Every twirled local spin operator has a canonical local even lift in
every gauge: the zero-curl coboundary of Lemma~\ref{lem:clean}
cancels all flipped links while retaining local loop signs, and by
the exterior Majorana argument its full-Fock norm in each gauge is
bounded by its spin norm. This lift acts linearly on each short
factor and intertwines physical and full-Fock free evolution.

Assigning $a_i$ the same site gauge sign as $c_i$ leaves the
auxiliary vacuum invariant: under $G=\operatorname{diag}(g_i)$,
$T(Gu)=GT(u)G$ and $Q(Gu)=GQ(u)G$, implemented on the auxiliary
space by second quantization of $G$. Total grading is preserved, so
every even input remains parity-even after the auxiliary
expectation, and $P_c\mapsto(\det G)P_c$ matches \eqref{eq:par}
since the honeycomb lattice is trivalent; on $\ker h$,
\eqref{eq:auxchannel} acts as the identity.

For locality, the rows of an evolved factor are real-time rotations
of \eqref{eq:auxchannel}. Approximate $T,Q$ and the real-time
rotations by Chebyshev polynomials of degree
$\lfloor c r/\ell_0\rfloor$ (with $c$ small), incurring errors
$C \delta^{-1} e^{-c\sqrt{\delta r/\ell_0}}$ by \eqref{eq:tailleg}
and $C e^{C|v_i|-c r/\ell_0}$ respectively. Orthonormalizing each
factor's $k=O(\ell_0^2)$ approximating rows via the inverse square
root of their real Gram matrix changes the frame by
$O(\sqrt k\,\epsilon_0)$ for row error $\epsilon_0$, and the Fock
implementer of Lemma~\ref{lem:lowwindow} adds an $O(k)$ factor.
Telescoping factors before taking the auxiliary expectation yields
the stated error for $r\ge C_q'\delta^{-3}$. Because the
approximating frames and Gram corrections use only links inside the
ball and transform covariantly, trivializing a spanning tree and
pairing matter sites by tree paths shows that their auxiliary
expectation is a local spin operator in a fixed enlargement of the
ball (ending with the full torus once the ball reaches a fraction of
a period), with norm controlled by the direct sum over gauges.
\end{proof}

\subsection{Finite-valence reduction}\label{sec:reduction}

A product of many fields can create and absorb nearly equal energies.
The transfer filter alone therefore leaves words of arbitrarily high
degree as the volume grows. We separate the interaction according to
how each part will enter the gap estimate. Terms that require a vortex
or a hard particle go into $Z$ and are bounded in quadratic form.
The low-energy interaction $V$ will undergo two more rotations, so
we need a bound on its degree. The remainder must be small in the
local interaction norm for the final spectral flow. Set
\[
 \mu_0=t^\alpha,\qquad s=t^{3/5},\qquad b=B\mu_0,\qquad
 0<\beta\ll\alpha\ll1 .
\]
We call an error negligible at precision $A$ if its interaction norm
with weight $\exp(t^{b_0}\diam(X)^{1/4})$ is at most $C_A t^A$, for
a fixed $b_0>0$ independent of $A$. The proof of
Lemma~\ref{lem:polyloss} applies to fourth-root weights upon replacing
the squares in the definition of $R_0$ by fourth powers.

\begin{proposition}[Reduction to a matter interaction of bounded degree]\label{prop:interface}
Fix a precision $A>0$ and a sufficiently large constant $B\ge B_{\min}$.
Then there exist $\alpha,\beta,a>0$ (independent of $t,r,L$), a
valence bound $p_*$, and a constant $C_{A,B}$ such that, for all
sufficiently small $t$ and then all sufficiently large bounded-aspect
tori $L\ge L_0(t,r)$, a bounded number of spin rotations with
polynomial locality transform $H_{\rm Z}(\mathbf h)|_{J_W=0}$ into,
up to a scalar and a negligible interaction at precision $A$,
\begin{equation}
 H_R+V+Z,\qquad
 \pm Z\le C_{A,B} t^{1/2}(D+N_{>b/2})+O_t(L^{-\infty})\id .
 \label{eq:interface}
\end{equation}
Here $a$ is fixed before $t$ is shrunk, while both the leading mass
coefficient $\mathcal K_3$ in
$m_R(a)=6\sqrt3\,\mathcal K_3 t^3\varpi+O_a(t^5)$ and the universal
locality exponent $b_0$ are independent of $a$. The anchors of $Z$
annihilate the physical flat space with all modes above $b$ empty (in
particular the three flat vacua), and $H_R+V+Z$ satisfies a polynomial
locality bound. Moreover, $V$ is a clean lift of a translation-invariant
finite list (integrals allowed) of even Wick polynomials in the matched
plane vacuum of valence at most $p_*$: each
plane anchor has free energy transfer at most $\mu_0$ and is a
superposition of words in translated point fields evolved for times at
most $t^{-2\alpha}$ and smoothly cut off at $C_{A,B}\mu_0$ (with
uniformly bounded rescaled smooth norms), averaged under a common free
time translation by $\mathcal W_{\mu_0}$ with all centers within
$t^{-3\alpha}$ of the anchor. The absolute coefficient sums per anchor
before counting external field norms satisfy
\begin{equation}
 C_{A,B} t^{2-1/100}\quad(p\ge4),\qquad
 C_{A,B} t^{4-1/100}\quad(p=2).                              \label{eq:ivert}
\end{equation}
Up to negligible errors, the clean lift implements this plane
expression on boxes of radius $t^{-4\alpha}$ with a clean collar and
vanishes on dirty boxes.
\end{proposition}

We isolate the two main mechanisms behind Proposition~\ref{prop:interface}
in Lemmas~\ref{lem:short_red} and~\ref{lem:valence_taylor} before
completing the flat comparison, bracket assembly, and parameter
hierarchy.

\begin{lemma}[Two-stage transfer reduction and quadratic counterterm cancellation]\label{lem:short_red}
Fix $q\ge 4$, $0<a<\omega_0/(4q)$, $B\ge B_{\min}$, and $0<10\beta<\alpha\ll 1$.
Starting from $H_{\rm Z}(\mathbf h)|_{J_W=0}=H_R-tF_r-t^2T_2^{[\ell_0]}-t^3T_3^{[\ell_0]}$,
conjugating first by the order-$q$ $\mathcal G_a$-recursion (ordered
exponentials through degree three, single exponential from degree four)
and then by the order-$q$ neutral $\mathcal G_{\mu_0}$-recursion leaves
retained neutral anchors $\mathcal W_{\mu_0}Y'_j$ ($2\le j\le q$) and
flux-changing anchors of $H_R$-transfer at most $qa<\omega_0/4$, with
per-anchor norms $O_q(t^{j-30j\alpha})$ through all stopped degrees
$j\le 2q$. At degrees $j=2,3$, the neutral counterterms cancel the
quadratic Wick part in the matched plane vacuum down to
\[
 \sum_{i<l}\big|\langle\partial_l\partial_i U_{j,x}\rangle_R\big|
 \le C t^{j+2}+O(t^\infty),
\]
where $U_{j,x}:=t^j\mathcal W_a(A_{j,x}(H_R)-T_{j,x}^{[\ell_0]})$.
Moreover, every $H_l$-filter of width at least $\mu_0$ satisfies a
fourth-root localization tail on length scale $F_1=\mu_0^{-40}$.
\end{lemma}
\begin{proof}
Starting at $H_R$ with perturbations
$-tF_r,-t^2T_2^{[\ell_0]},-t^3T_3^{[\ell_0]}$ (holding $H_R$ fixed
in formal degree), perform a recursion through order $q$: at each
order $j$, remove high transfers of the full coefficient $Y_j$ using
$\mathcal G_a$ with $a<\omega_0/(4q)$, leaving $\mathcal W_a Y_j$.
Use the ordered product of exponentials through order three and a
single exponential from order four onward. Let $\mathcal E_W$ denote the
plaquette-twirl projection onto flux-conserving (neutral) operators. Because
$-tF_r$ flips two adjacent plaquettes (nonzero syndrome), at order two the
neutral coefficient is
\[
 \mathcal E_W Y_2=A_2(H_R)-T_2^{[\ell_0]}.
\]
At order three, every commutator pairing $-tF_r$ (or the degree-one generator
$\mathcal G_a(-F_r)$) with the neutral degree-two generator
$\mathcal G_a(\mathcal E_W Y_2)$ or the neutral counterterm $-T_2^{[\ell_0]}$
carries the single-flip syndrome of $F_r$ and hence vanishes under $\mathcal E_W$;
thus the neutral degree-three coefficient is
\[
 \mathcal E_W Y_3=A_3(H_R)-T_3^{[\ell_0]}.
\]
Grouping each counterterm with its parent yields the rooted degree-$j$ neutral
anchors $U_{j,x}:=t^j\mathcal W_a\bigl(A_{j,x}(H_R)-T_{j,x}^{[\ell_0]}\bigr)$
($j=2,3$).

At orders two and three, replacing $H_R$ by $T_{\rm ex}$ in the
filters costs $O(t^2)$ in every fixed polynomial spatial moment,
uniformly in $\ell_0$. Indeed, write
$H_R=T_{\rm ex}+t^2 D_t$, where the interaction $D_t$ has uniformly
bounded polynomial moments of every order in $\ell_0$. For any local
operator $O$ supported near $x$, Duhamel's formula
\[
 \tau_v^{H_R}(O)-\tau_v^{T_{\rm ex}}(O)
 =i t^2\int_0^v \tau_{v-u}^{H_R}\bigl([D_t,\tau_u^{T_{\rm ex}}(O)]\bigr)\,du
\]
combined with the fixed-velocity Lieb--Robinson bound for $T_{\rm ex}$
gives the unweighted norm estimate
$\|\tau_v^{H_R}(O)-\tau_v^{T_{\rm ex}}(O)\|\le C t^2(1+|v|)^C\|O\|$.
To bound the radius-$r$ approximation error when $r>(1+|v|)^4$,
truncate $D_t$ at range $R=\min(\ell_0,\sqrt r)$ and put
$H_R^{[R]}=T_{\rm ex}+t^2 D_t^{[R]}$. A second Duhamel comparison gives
\[
 \|\tau_v^{H_R}(O)-\tau_v^{H_R^{[R]}}(O)\|
 \le t^2\int_0^{|v|}\|[D_t-D_t^{[R]},\tau_{\operatorname{sgn}(v)u}^{H_R^{[R]}}(O)]\|\,du.
\]
Summing the truncated Lieb--Robinson estimate (exponent $C|u|-cd/R$)
over interaction anchors bounds the right-hand side by
$C_m t^2 R^{-m}(1+R)^2(1+|v|)^3\|O\|$ for every $m$ (and by $0$ when
$R=\ell_0$); for $R=\sqrt r$ and $|v|\le r^{1/4}$, taking $m$
sufficiently large gives $C_M t^2 r^{-M}\|O\|$. It therefore suffices
to compare the two finite-range evolutions $\tau_v^{H_R^{[R]}}$ and
$\tau_v^{T_{\rm ex}}$ via the preceding Duhamel formula, where
$H_R^{[R]}$ obeys a Lieb--Robinson estimate with exponent
$C|v|-c r/R\le C r^{1/4}-c\sqrt r$ while retaining the explicit
factor $t^2$ throughout the integrand. This bounds the radius-$r$ tail
of $\tau_v^{H_R}(O)-\tau_v^{T_{\rm ex}}(O)$ for $|v|\le r^{1/4}$ by
$C_M t^2 r^{-M}\|O\|$. Integrating against the fixed Schwartz filter $w_a(v)$ (using the unweighted $O(t^2(1+|v|)^C)$
bound together with the Schwartz moments of $w_a$ on $|v|>r^{1/4}$)
establishes
\[
 \|\mathcal G_a^{H_R}(O)-\mathcal G_a^{T_{\rm ex}}(O)\|_{{\rm loc},p}
 +\|\mathcal W_a^{H_R}(O)-\mathcal W_a^{T_{\rm ex}}(O)\|_{{\rm loc},p}
 \le C_{a,p} t^2\|O\|
\]
for every fixed polynomial moment $p$ uniformly in $\ell_0$, and the
same bound passes through the finitely many anchored nested commutators
at orders two and three. Passing from the massless vacuum to the
matched vacuum shifts each local covariance by $O(t^2)$ (integrating
$C\min(1,t^2/|f(k)|)$ over $\mathbb T^2$). Interpolating covariances
linearly and differentiating Wick's formula shows that on a $k$-row
operator $X$ this shifts the vacuum expectation, and similarly every
two-leg derivative, by at most $Ck^2t^2\|X\|$. By definition of $T_j^{[\ell_0]}$
(which cancels the massless-vacuum two-leg expectation of $A_j(T_{\rm ex})$ up
to the radius-$\ell_0$ truncation tail $O(t^\infty)$), the plane quadratic Wick
coefficients of $U_{j,x}=t^j\mathcal W_a(A_{j,x}(H_R)-T_{j,x}^{[\ell_0]})$
($j=2,3$) therefore satisfy
\[
 \sum_{i<l}\big|\langle\partial_l\partial_i U_{j,x}\rangle_R\big|
 \le C t^{j+2}+O(t^\infty),
\]
since on a radius-$r$ shell the two row sums and covariance
comparison cost $O((1+r)^8)$ against the summable moment tails. The
filter $\mathcal W_a$ preserves this bound in point-row coordinates
because the row and column $\ell^1$ norms of $e^{-ivh_{\flatf}}$ are
$O((1+|v|)^4)$, and truncating at $\ell_0$ incurs $O(t^\infty)$.

Split the retained anchors $\mathcal W_a Y_j$ by plaquette twirling
into neutral and flux-changing parts. On the neutral part (which
begins at $j=2$), run a second single-exponential recursion through
order $q$ using $\mathcal G_{\mu_0}$, leaving
$\mathcal W_{\mu_0}Y'_j$; orders two and three undergo no neutral
bracket. Conjugate the flux-changing terms by this same exponential
and expand through degree $q$. Each resulting flux-changing anchor
has zero flat compression and $H_R$-transfer at most $qa<\omega_0/4$,
since twirling and filtering preserve transfer bounds and transfers
add in products.

The order of filtering and spatial truncation matters: a local
conditional expectation need not preserve energy transfers. For each
flux-changing anchor $X_x$ we apply $\mathcal W_{\omega_0}^{H_l}$ to
the untruncated tree, so Lemma~\ref{lem:secondfilter} gives exact
annihilation of the flat hard-empty space for \eqref{eq:hardform},
while spatial truncations enter in the norm and tail bounds below.
For neutral anchors we instead cut the inputs \emph{before} the final
$\mathcal W_{\mu_0}$ in \eqref{eq:exacthigh}. Its full time integral
enforces the transfer bound $\mu_0$ on the cut expression; the
difference from the uncut filtered anchor goes into the local remainder.

To track norms and tails across both recursions, observe that each
first-recursion anchor has uniform polynomial moments, so replacing
it by its radius-$\ell_0$ truncation for estimates costs
$O(t^\infty)$. Free $H_R$-propagation outside distance $r$ is
bounded by $C|X|\|O_X\|\min(1,\exp(C|v|-c\,r/\ell_0))$, while the
Gevrey-$2$ time kernels decay as $C\mu_0^{-1}e^{-c\sqrt{\mu_0|v|}}$.
Replacing innermost brackets with $H_R$ by their filtered
differences, cutting times at $\mu_0^{-2}$ and relative centers at
$\mu_0^{-3}$ costs $O(t^\infty)$ in a weakened stretched weight;
each join costs $O_q(\mu_0^{-6})$ for relative translations and each
inverse costs $O(\mu_0^{-1})$, yielding per-anchor norm bounds
$C_q t^{j-30j\alpha}$ through all stopped degrees $\le 2q$.

For localization of the second filter, expand $l_b(h_u)$ in
Chebyshev polynomials $T_n(h_u/M)$ ($M$ a fixed spectral bound):
the degree-$n$ coefficient is at most $C e^{-c\sqrt{bn}}$, while
each site term $c_i(T_n(h_u/M)c)_i$ is a spin operator of radius
$O(n\ell_0)$ and norm at most $\sqrt2$ in every sector. Hence the
interaction norm of $H_l$ at weight $e^{c\mu_0\sqrt r}$ is at most
$C\ell_0^4\sum_{n\ge0}(1+n)^4 e^{-c'\sqrt{bn}}\le C_B\ell_0^4 b^{-5}
\le C_B\mu_0^{-6}\le C_B\mu_0^{-16}$
(using $\mu_0\sqrt{\ell_0}=o(\sqrt b)$ and $10\beta<\alpha$). Splitting the
Lieb--Robinson estimate at $|v|=c_1\mu_0^{17}\sqrt r$ gives a
fourth-root tail on length $F_1=\mu_0^{-40}$ for any $H_l$-filter of
width at least $\mu_0$.
\end{proof}

\begin{lemma}[Wick-attenuation Taylor truncation and high-energy annihilation]\label{lem:valence_taylor}
Fix a Taylor order $P\ge 4$, set $D_0=10(P+1)b$, and choose $\chi$ as
in Lemma~\ref{lem:auxchannel} equal to one on $[-2D_0,2D_0]$ and zero
outside $[-3D_0,3D_0]$. For each cut neutral coefficient $U_x$ produced
by Lemma~\ref{lem:short_red} (at degree $j\in\{2,\dots,q\}$, with
at most $n_{\rm row}\le C_q t^{-2\beta}$ rows across all short factors
evolved for times $\le\mu_0^{-2}$), define the spin anchors $Y_x$ and $Z_x^{\rm hi}$ by
\eqref{eq:exacthigh}. Then:
\begin{enumerate}[label=(\roman*)]
\item Both $Y_x$ and $Z_x^{\rm hi}$ have norm and fourth-root tail
prefactor $O_q(t^{j-30j\alpha})$ on length $F_1$.
\item $Z_x^{\rm hi}$ annihilates the physical flat hard-empty space
$\operatorname{ran}P_b$ exactly ($Z_x^{\rm hi}P_b=0$).
\item On $P_{\rm flat}$, both the degree-$P$ Taylor remainder of
$\Gamma(u\chi)Y_x$ at $u=1$ and the second-filter difference
$Y^{\rm hi}-\mathcal W_{D_0}^{H_l}Y^{\rm hi}$ (with
$Y^{\rm hi}=(1-\Gamma(\chi))Y_x$) are bounded by
$C_{q,P,B}(t^{-2\beta}\mu_0)^{P+1}$ times the product norm bound, while
the absolute sum of the degree-$2$ plane Wick coefficients per anchor
is bounded by $Ct^{j+2}+O(t^\infty)$ for $j=2,3$ and by
$O(t^{4-120\alpha-4\beta})$ for $j\ge 4$.
\end{enumerate}
\end{lemma}
\begin{proof}
To count fields before expanding a time-evolved spin operator into
monomials, we multiply every uncontracted Wick leg by $u\chi$: a word
of degree $p$ acquires a factor $u^p$, so the Taylor polynomial of
$\Gamma(u\chi)Y$ at $u=0$ selects the degrees $p\le P$, while each
derivative exposes one low-energy row whose small norm controls the
remainder.

On each unprojected flat torus, $\Gamma(T)$ is a contraction for any
real contraction $T$ commuting with the covariance, realized by
dilating $f\mapsto(Tf,(1-T^*T)^{1/2}f)$ onto an independent copy in
the same vacuum and taking the copy expectation. For a product $X$
of localized factors on separately orthonormal families $f_i$,
marking one uncontracted row in Wick's formula yields the exact
differentiation identity
\begin{equation}
 \frac{d}{du}\Gamma(T+uQ)X
   =\sum_i c(Qf_i)\diamond\Gamma(T+uQ)(\partial_i X),
 \quad c(g)\diamond Y=c^-(g)Y+(-1)^{|Y|}Yc^+(g),
 \label{eq:wickdiff}
\end{equation}
where $\partial_i$ acts on the factor containing $f_i$ with the
graded Leibniz sign and $\|c(g)\diamond Y\|\le 2\|g\|\|Y\|$. With
$n_{\rm row}$ rows counted with multiplicity, the $p$th derivative on any
segment of contractions is bounded by $(2n_{\rm row}\max_i\|Qf_i\|)^p$ times
the product of factor norms.

Before the final $\mathcal W_{\mu_0}$ in the neutral part, replace
each first-recursion anchor by its infinite-volume twirled
radius-$\ell_0$ conditional expectation and apply the time cut
$\mu_0^{-2}$ and displacement cut $\mu_0^{-3}$ (with constants
chosen small enough that branch sums stay within those limits).
Comparing finite-torus and plane factors on a contractible collar
incurs stretched-exponential error in $L$ at fixed $t$, while the
radius, time, and displacement cuts cost $O_{\rm loc}(t^\infty)$
upon interpolating unweighted bounds with the stretched tails below.
Distributing free evolutions across each product produces at most
$C_q$ short factors with their canonical full-Fock lifts after
twirling (Lemma~\ref{lem:auxchannel}), each evolved for time at most
$\mu_0^{-2}$, giving $n_{\rm row}\le C_q t^{-2\beta}$. On a flat torus, the
projection of a point row onto $|h|\le C\mu_0$ has norm
$O_C(\mu_0)$ for large $L$ by the flat spectral distribution.

Fix a Taylor order $P$, set $D_0=10(P+1)b$, and choose $\chi$ as in
Lemma~\ref{lem:auxchannel} equal to one on $[-2D_0,2D_0]$ and zero
outside $[-3D_0,3D_0]$. Writing $U_x$ for the cut neutral
coefficient (including its power of $t$), define the spin anchors
\begin{equation}
 Y_x=\mathcal W_{\mu_0} U_x,\qquad
 Z_x^{\rm hi}=\mathcal W_{D_0}^{H_l}\mathcal W_{\mu_0}
           (U_x-\mathcal D_\chi U_x),
 \label{eq:exacthigh}
\end{equation}
applying $\mathcal D_\chi$ to each specified product before physical
restriction. Both anchors have norm and fourth-root tail prefactor
at most $C_q t^{j-30j\alpha}$ on length $F_1$. In the flat algebra,
$\Gamma(\chi)$ commutes with free evolution under $H_R$ and $H_l$;
setting $Y=Y_x$ and $Y^{\rm hi}=(1-\Gamma(\chi))Y$, Taylor
expansion of $\Gamma(u\chi)Y$ at $u=0$ through degree $P$ has
remainder bounded by $C_{q,P,B}(t^{-2\beta}\mu_0)^{P+1}$ times the
product norm bound, and its degree-$p$ coefficients are Wick words
with at most $n_{\rm row}^p$ leg choices whose scalar expectations are bounded
by the product of factor norms. At $j=2,3$ there is just one input
anchor before the final $\mathcal W_{\mu_0}$, since a neutral bracket
starts at degree four. For $p=2$ first combine the counterterm and
the other contributions in the same point-row basis of this anchor.
The coefficient of the two attenuated rows at $i,l$ is then
$\langle\partial_l\partial_i U_x\rangle_R$ in the plane, with the
common free time still to be integrated. Taking absolute values
\emph{after} this sum gives $Ct^{j+2}+O(t^\infty)$ by the two-leg
estimate above. For $j\ge4$ we instead sum over both exposed rows,
counting occurrences in different factors separately. Before charging
any external field norms, the absolute sum per anchor is at most
\[
 C_{q,P,B}\,n_{\rm row}^2 t^{j(1-30\alpha)}
 \le C'_{q,P,B}\,t^{4-120\alpha-4\beta}.
\]
The choices $60q\alpha<1/400$ and $2(P+1)\beta<1/400$ below imply
$120\alpha+4\beta<1/100$, as required for the $O(t^{3.99})$
bilinear bound in \eqref{eq:ivert}.

On the flat space, $Z_x^{\rm hi}$ acts as
$\mathcal W_{D_0}^{H_l}Y^{\rm hi}$. Let $P_\lambda$ here denote the
projection onto states with no particles above energy $\lambda$ in
the full flat Fock space, and set $\Lambda=2D_0$. In a normally
ordered energy expansion, every word of $Y^{\rm hi}$ contains a leg
above $\Lambda$, since $\chi=1$ below this threshold. Hence
$P_\Lambda Y^{\rm hi}P_\Lambda=0$, and the same compression of
$Z_x^{\rm hi}$ vanishes because $[H_l,P_\Lambda]=0$.

The two filters also control the \emph{output} of $Z_x^{\rm hi}P_b$.
Its input is an $H_>$ vacuum, and the transfers in $H_R$ and $H_l$
are at most $\mu_0$ and $D_0$, respectively. Thus the output has
$H_>$ excitation energy at most $D_0+\mu_0<\Lambda$. A particle of
energy $E>\Lambda>2b$ costs its full energy $E$ in $H_>$, and all
other excitation energies are nonnegative. Consequently
\[
 Z_x^{\rm hi}P_b=P_\Lambda Z_x^{\rm hi}P_b
              =P_\Lambda Z_x^{\rm hi}P_\Lambda P_b=0 .
\]
This identity survives physical parity restriction. To bound the
part removed by the second filter, expand
$\Gamma(1-\varphi+u\varphi)Y$ at $u=0$, with $\varphi=1$ on
$[-2b,2b]$ and $\varphi=0$ outside $[-3b,3b]$. Every term through
degree $P$ has at most $P$ legs on which $l_b$ is nonzero, hence
$H_l$-transfer at most $2Pb<D_0/2$. The map
$1-\mathcal W_{D_0}^{H_l}$ kills this polynomial, and
$1-\Gamma(\chi)$ commutes with the filter and has norm at most two.
Thus $Y^{\rm hi}-\mathcal W_{D_0}^{H_l}Y^{\rm hi}$ is bounded by
$C_{q,P,B}(t^{-2\beta}\mu_0)^{P+1}$ times the product bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:interface}]
In Lemma~\ref{lem:valence_taylor}, evaluate the degree-$P$ Taylor
polynomial of $u\mapsto\Gamma(u\chi)Y_x$ about zero at $u=1$ on the
plane. Denote its scalar by $c_x$ and lift the remaining words to $V_x$
by \eqref{eq:wicklift} on clean balls of radius $\mu_0^{-4}$.

For the comparison alone, split the common $\mathcal W_{\mu_0}$ time
integral at $\mu_0^{-2}$. At shorter times use the same Chebyshev
polynomials of degree $\lfloor c\mu_0^{-4}/\ell_0\rfloor$ on the torus
and the plane. For small $c$ their rows agree entrywise in a trivial
gauge by finite propagation. Telescope the exposed fields using
$\|c(f)-c(g)\|\le\sqrt2\|f-g\|_2$ and orthonormalize the frames of
the short factors inside the coefficients as in Lemma~\ref{lem:auxchannel}.
The resulting operator error, including the long-time tail, is
$O(t^\infty)$ since the row counts and kernel masses grow only
polynomially in $t^{-1}$ at fixed order.

At fixed $t$ the common polynomial rows lie in a finite box. Entrywise
convergence of the vacuum covariances there gives convergence of all
scalar expectations and pair subtractions by Wick's formula, uniformly
over the four twists and bounded times. After summation and integration
we take $L\ge L_0(t,r)$ to make this remaining error per anchor at most
$t^{4A'+10}$, where $A'>A$ is fixed below to absorb the polynomial losses
of the five conjugations.

With $P_{\rm f}=P_{\rm flat}$,
$X_x=Y_x-Z_x^{\rm hi}-c_x\id-V_x$, and
$M_j=C_{q,P,B}t^{j-30j\alpha-2P\beta}$ (where the factor $t^{-2P\beta}$
accounts for the at most $n_{\rm row}^P\le (C_q t^{-2\beta})^P$ row tuples
in $V_x$), the two Taylor estimates give
\begin{equation}
 \|P_{\rm f} X_x P_{\rm f}\|
 \le C_{q,P,B} M_j (\mu_0 t^{-2\beta})^{P+1}
             +O(t^\infty)+t^{4A'+10}.                  \label{eq:flatdifference}
\end{equation}
On the full spin space, $X_x$ commutes with all plaquettes and has
norm and tail prefactor $O(M_j)$ on length $F_1$. Applying
Lemma~\ref{lem:onecollar} with $f=\mu_0^{-44}$ yields a dirty form
bound $C M_j \mu_0^{-88}D$ and an interaction error bounded by
$C\mu_0^{-176}$ times \eqref{eq:flatdifference} plus $O(t^\infty)$,
while Lemma~\ref{lem:hardslots} applies directly to $Z_x^{\rm hi}$.

For the bracket assembly, anchor each commutator on the left and sum
over the right anchor before taking spatial shells: two inputs with
norms $M_i$ and ball errors $C M_i e^{-c(r/F)^{1/2}}$ have
commutator bounded by $C M_1 M_2 e^{-c(|x-y|/F)^{1/2}}$, summing
over $y$ with cost $CF^2$ and preserving the same tail scale $F$.
For $H_R$-filters, splitting inputs at $r/2$ and time at
$cr/\ell_0$ yields $F=\mu_0^{-5/2}$ throughout (since
$\ell_0\le \mu_0^{-1/10}$), so cutting relative centers at
$c_q\mu_0^{-3}\gg F$ discards $O(t^\infty)$.

To estimate \eqref{eq:secondfilter} for the flux-changing anchors,
expand both recursions down to the original spin flips and the
range-$\ell_0$ counterterms, replacing innermost commutators with
$H_R$ by filtered differences. Each leaf $X_\ell$ now has radius
$O(1+\ell_0)$; filters and twirls act at internal nodes. For a tree
$\mathcal T$ with leaf centers of diameter $r$ and
$N_{\mathcal G}(\mathcal T)$ applications of $\mathcal G_{\mu_0}$, set
\[
 M_{\mathcal T}:=C_q\,\mu_0^{-N_{\mathcal G}(\mathcal T)}
                 \prod_{\ell\in\mathrm{leaves}(\mathcal T)}\|X_\ell\|,
\]
absorbing the fixed-$a$ kernel masses into $C_q$. For $r>C_q F$,
restrict each free propagation to a buffer of width $c_q r$.
For $c_q$ sufficiently small the resulting nested commutator vanishes:
a connected union of the enlarged leaf supports would have diameter
less than $r$. The propagation tails above therefore bound the
fixed-position contribution by $\|Y\|\le C_q M_{\mathcal T}
e^{-c_q\sqrt{r/F}}$, also valid for $r\le C_q F$ by the norm bound.
On the untruncated tree, $\operatorname{ad}_{H_l}$ commutes with
the $H_R$-filters and plaquette twirls. The Leibniz rule thus sends
all $2k$ derivatives to the leaves, where \eqref{eq:softder} gives
\[
 \|\operatorname{ad}_{H_l}^{2k}Y\|
 \le C_{k,q} M_{\mathcal T}\big[b(1+\ell_0)^2\big]^{2k}.
\]
Interpolating $v\mapsto e^{ivH_l}Ye^{-ivH_l}$ on $2k$ equally spaced
points of step $h$, differentiating at zero, and optimizing $h$ yields
the Landau--Kolmogorov bound
\[
 \|\operatorname{ad}_{H_l}^k Y\|^2
 \le C_k\|Y\|\,\|\operatorname{ad}_{H_l}^{2k}Y\|.
\]
Summing the retained half-tail over relative positions costs
$C_q F^{2(j-1)}$ (absorbing $\mu_0^{-N_{\mathcal G}(\mathcal T)}F^{2(j-1)}$
into $t^{-30j\alpha}$), giving unweighted difference bound
$\epsilon=C_{k,q,B}t^{j-30j\alpha}(\mu_0 t^{-2\beta})^k$ for
$X_x-\mathcal W_{\omega_0}^{H_l}X_x$. Interpolating $\epsilon$ with
the fourth-root tail $M e^{-c(r/F_1)^{1/4}}$ via successive
conditional expectations produces dyadic shells of size
$C\sqrt{\epsilon M}\,e^{-c'(r/F_1)^{1/4}}$ and interaction norm at
most $C F_1^4\sqrt{\epsilon M}$ at rate $c''F_1^{-1/4}$. Pairing
Hermitian parts, collecting the filtered flux-changing anchors,
$Z_x^{\rm hi}$, and the dirty terms of Lemma~\ref{lem:onecollar}
defines $Z$ in \eqref{eq:interface}.

We choose the parameters in the order
$A\to A'\to q\to a\to \alpha\to (P,k)\to \beta$. First
fix $A'>A$ above the fixed polynomial losses of the five exact
conjugations in the two recursions (three ordered exponentials and
two single exponentials; whenever $60q\alpha<1/400$, all generator
anchors have bounded norms and tails on length $\mu_0^{-3}\le t^{-1}$,
so their interaction norms at rate $t$ are $O_q(t^{-4})$, fixing the
loss exponent in Lemma~\ref{lem:polyloss}). Choose $q>4(A'+10)$ and
then $0<a<\omega_0/(4q)$, so that stopped branches (degrees
$q+1\le j\le 2q$) carry prefactor $C_q t^{(q+1)(1-30\alpha)}$. Next
choose $\alpha>0$ so that $60q\alpha$, $176\alpha$, and the
exponent loss $40C_0\alpha$ from \eqref{eq:hardform} are each below
$1/400$. Choose $P,k>8(A'+10)/\alpha$, and finally choose $\beta>0$
so that $2(P+1)\beta<1/400$ and $10\beta<\alpha$. Then
$30j\alpha+2p\beta<1/100$ for $j\le q,p\le P$, establishing
\eqref{eq:ivert}; both small differences gain at least
$(\alpha-2\beta)\min(P+1,k)$ before interpolation; the total form
bound of $Z$ is at most
$C_{A',B}t^{1/2}(D+N_{>b/2})+O_t(L^{-\infty})\id$; and the
polynomial locality bound on $H_R+V+Z$ follows by subtracting the
negligible interaction from the exactly conjugated Hamiltonian.
\end{proof}

\subsection{Exact rows and local products}\label{sec:exactrows}

The bound on $Z$ depends on $N_{>b/2}$. A polynomial cutoff has a
small tail above $b/2$. On a large torus these tails can accumulate.
We keep the spectral cutoff exact in both generators and use
Chebyshev polynomials only to estimate its spatial range. For
each Wick expression, record its centers, row multipliers, paths, and numerical
plane contractions, and denote by $[A]_C$ the lift \eqref{eq:wicklift}
evaluated on this list with the exact spectral rows of $h_u$ and a clean
projection $C$ around the root, using the reversed list for adjoints and
keeping scalar coefficients (including contractions from earlier joins) outside
the lift.

\begin{lemma}[Free evolution and masked joins]\label{lem:maskedjoin}
For a simultaneous free translation $\tau_v$ of all rows of a word,
writing $0$ for the matched plane reference,
\begin{equation}
 \tau_v^{H_R}([A]_C)=[\tau_v^0 A]_C,\qquad
 [H_R,[A]_C]=[[H_R^0,A]]_C ,                            \label{eq:exacttranslate}
\end{equation}
where the inner commutator differentiates the list of rows. Whenever
every row multiplier vanishes outside $[-\Lambda,\Lambda]$, $[A]_C$
commutes with $N_{>\Lambda'}$ for all $\Lambda'\ge\Lambda$.

Let $\mu=s$ in the intermediate rotation and let $\mu$ be the
smallest dyadic row scale in the final rotation. Take buffered balls
accommodating every row out to distance
\[
 r_*=\rho/s\quad\text{or}\quad r_*=\ell_0\rho/\mu,
 \qquad \rho=t^{-\nu},\quad \nu=1/100,\quad \beta<\nu/4,
\]
respectively. For a join of two overlapping buffered balls with
parent clean projection $C$ covering both balls and their collars,
the summed interactions at any fixed expansion order satisfy, up to
$O_{\rm loc}(t^\infty)$,
\begin{equation}
 \big[[A]_{C_1},[B]_{C_2}\big]
 = [\, [A,B]_{\rm plane}\,]_C
    +(1-C)\big[[A]_{C_1},[B]_{C_2}\big],                 \label{eq:parentmask}
\end{equation}
while nonoverlapping buffered pairs have commutator
$O_{\rm loc}(t^\infty)$.
On a single buffered clean mask, interchanging adjacent entries
of a Wick list changes its sign up to the same interaction error.
\end{lemma}
\begin{proof}
In every gauge $\tau_v(c)=e^{-ivh_u}c$; masks and paths are scalars,
and simultaneous translation leaves each numerical plane contraction
invariant, proving \eqref{eq:exacttranslate}. Every unpaired field
involves only zero modes and modes of energy at most $\Lambda$, all
commuting with $N_{>\Lambda'}$ for $\Lambda'\ge\Lambda$.

For \eqref{eq:parentmask}, each row multiplier is a product of a
real-time evolution $e^{-ivh}$, finitely many smooth Gevrey-$2$
cutoffs of transition width at least $c\mu$, and (in the final
rotation) a combined signed-shell factor $\chi_z(\pm h)e^{-w|h|}$
with $z\ge\mu$ and $w\ge0$. Approximate each factor---taking
$\chi_z(\pm h)e^{-w|h|}$ jointly so that its support stays separated
from the cusp at zero---by a Chebyshev polynomial of degree
$\lfloor c r/\ell_0\rfloor$, with $c$ small enough that the full
product propagates less than $r/4$. The cutoffs and signed-shell
factors obey \eqref{eq:tailleg}, yielding error at most
$C\mu^{-1}e^{-c\sqrt{\mu r/\ell_0}}e^{-czw}$, while the real-time
factor has error $C\min(1,e^{C|v|-c'r/\ell_0})$ (using the zero
approximant at long times). Each real time $v$ is a sum of finitely
many filter times of width at least $s$ and input times
$O(\mu_0^{-2})=o(s^{-1})$. Splitting each filter time at a small
multiple of $r/\ell_0$ and integrating against the Gevrey-$2$ kernels
(with the factors $e^{-czw}$ controlling all imaginary-time
integrals up to fixed powers of $m_R^{-1}$) bounds the integrated
row error for $r\ge r_*$ in every gauge by
\[
 C t^{-C'}\exp(-c''\sqrt{\mu r/\ell_0}),
\]
and the same bound compares plane contractions against their
polynomial values by Cauchy--Schwarz.

Call the polynomial approximation at $r_*$ the core. On $C=1$ the
two child masks equal one and all core rows and paths lie in a common
trivial gauge. Lemma~\ref{lem:wicklift} identifies their product with
one Clifford substitution, provided the same polynomial rows are
used in the numerical plane contractions. This proves the clean
part of \eqref{eq:parentmask} for the cores. The dirty part keeps the
actual commutator. For disjoint buffers the even cores commute; we
discard this commutator \emph{before} expanding into plane contractions.

For the permutation statement, let $A'$ interchange two adjacent
entries $F,G$ of $A$, with their paths and multipliers, and let
$A_{\rm del}$ delete them. In a fixed gauge denote the transported
fields by $\widehat F=\tau_{o y_F}F^u$ and $\widehat G=\tau_{o y_G}G^u$.
Before any time integration, the partial pairings in
\eqref{eq:wicklift} give the identity
\begin{equation}
 [A]_C+[A']_C
 =\bigl(\{\widehat F,\widehat G\}-\{F^0,G^0\}\bigr)[A_{\rm del}]_C .
 \label{eq:swap_defect}
\end{equation}
Pairings to other entries cancel in pairs. Leaving both fields free
gives the first anticommutator, while pairing them together subtracts
the sum of the two plane contractions. The difference vanishes for
the cores on $C=1$. For the exact rows it need not vanish, even on
a clean box: the rows extend beyond its boundary.

We estimate all the discarded tails in the spin interaction norm.
Telescope each core to the exact expression at radii $r_j=2^j r_*$
up to the size of the torus, using the exact operator for the last
increment. The polynomial rows give local spin operators by
Section~\ref{sec:lift-matter}. At fixed order let $R\le C t^{-4}$
bound the initial buffered radii, using \eqref{eq:angularmass}.
An increment at $r_j$ has radius $O(R+r_j)$; its support size and
the number of roots through a site each cost $O((1+R+r_j)^2)$.
For disjoint buffers a nonzero commutator of increments requires
their enlarged supports to meet. Charging it to the larger radius
costs at most another $O((1+R+r_j)^2)$ relative positions per join.
Thus, for fixed orders, the total error at fourth-root rate $t^2$
is bounded by a finite sum over scale choices of bounds of the form
\[
 C t^{-D_1}\sum_{j\ge0}(1+R+r_j)^{D_2}
 \exp\!\left(Ct^2(R+r_j)^{1/4}-c\sqrt{\mu r_j/\ell_0}\right).
\]
Here the powers may depend on the orders. Products are telescoped
one factor at a time, retaining one tail at the largest radius;
the other factors and time integrals cost at most fixed powers of
$t^{-1}$. For the final rotation use the smallest scale in the
corresponding list, or telescope each row from its own buffer.
Since $\mu\gtrsim t^{61/20}$, $\beta<\nu/4$ and
$\sqrt{\mu r_*/\ell_0}\ge t^{-(\nu-\beta)/2}$, the negative exponent
absorbs the weight and every polynomial loss. This proves
$O_{\rm loc}(t^\infty)$ uniformly in $L$, including for
\eqref{eq:swap_defect}, while the exact rows retain the
time-translation and occupation identities of \eqref{eq:exacttranslate}.
\end{proof}

Parent radii are assigned recursively, rooted at the left child; at
fixed orders they are $O(\rho/s)$ in the intermediate rotation and
$O(\ell_0\rho/m_R)$ in the final rotation. Overlap restrictions
depend solely on centers and scale labels and are incorporated into
the plane recursion below.

An energy filter constrains the sum of the signed energies of a word,
not the energy of each field. We need this constraint after lifting the
word to a sector whose one-particle spectrum differs from the plane
spectrum. The common time of each input vertex keeps track of the sum.

\begin{lemma}[Energy transfer under a change of flux sector]\label{lem:vertex-transfer}
Consider a tree of $j$ Wick vertices, each averaged over an independent
common free time $v_i$ by $\mathcal W_{\delta_i}$. Form the plane joins
and lift the resulting Wick list by \eqref{eq:wicklift} with exact rows.
Keep the filter integrals untruncated and the masks, paths and overlap
conditions independent of the $v_i$. Write $I$ for the legs left by
the plane joins, before the pair subtractions in \eqref{eq:wicklift}.
In each gauge, every surviving frequency assignment satisfies
\begin{equation}
 \left|\sum_{\ell\in I}\omega_\ell\right|
       \le\sum_{i=1}^j\delta_i ,                           \label{eq:vertex-transfer}
\end{equation}
where a creator has frequency $+\epsilon$, an annihilator $-\epsilon$,
and a zero mode frequency zero. The bound also holds with additional
spectral multipliers on individual legs. Thus a pure word has total
particle energy at most $\sum_i\delta_i$. In a word of valence $p\ge2$,
a leg of energy $E>\sum_i\delta_i$ requires an opposite-sign leg of
energy at least $(E-\sum_i\delta_i)/(p-1)$.
\end{lemma}
\begin{proof}
Resolve every unpaired field in the spectral measure of $h_u$ and
every numerical contraction in the matched plane spectral measure.
The latter include both the pairs removed in the joins and the pair
subtractions in \eqref{eq:wicklift}. Stationarity of the plane vacuum
makes a contraction between vertices $i$ and $i'$ depend on their
times through $v_i-v_{i'}$. A line of frequency $\epsilon$ therefore
contributes $+\epsilon$ at one end and $-\epsilon$ at the other.
For example, if a single line joins two vertices and the other legs
have frequency sums $\Omega_1,\Omega_2$, the filters require
\[
 |\Omega_1+\epsilon|\le\delta_1,\qquad
 |\Omega_2-\epsilon|\le\delta_2 .
\]
The line cancels from the sum even when the other legs belong to a
vortical sector.

In general, hold all other time variables fixed. Each leg contributes
a phase $e^{i\omega_\ell v_i}$ at its original vertex; later free
translations add time shifts and spectral multipliers change only the
amplitude. The time kernels are integrable and the spectral measures
of the rows have finite variation, so we can integrate the $v_i$
first at fixed centers. Each filter restricts the signed sum at its
vertex to $[-\delta_i,\delta_i]$. Summing these constraints cancels every
line removed by a join. The paired entries still in the output list
also sum to zero in each subtraction of \eqref{eq:wicklift}. This
proves \eqref{eq:vertex-transfer} both for the list and for its
unpaired fields. The last two assertions follow by separating the two
signs. All these restrictions hold before permuting any fields.
\end{proof}

\subsection{From the intermediate scale to the spin gap}\label{sec:below}

We complete the proof of Theorem~\ref{thm:unpenalized} by two final
flux-preserving rotations that commute with $N_{>b/2}$. The first
(Lemma~\ref{lem:inter_rot}) restricts energy transfers to $s=t^{3/5}$:
any surviving word carrying a leg well above $s$ must also carry an
opposite-sign leg of comparable energy to balance the transfer, placing
it under an occupation bound in $N_{>4(n'+1)s}$, while the remaining
words live purely below $2C_{\rm cut}s$. There two low-energy fields
supply the factor $s^2$ that pushes $O(t^2)$ quartic vertices below
$m_R$ during the second rotation down to $m_R$
(Lemma~\ref{lem:final_rot}), leaving only a tiny local remainder for the
final spectral flow.

\begin{lemma}[Intermediate rotation from $\mu_0$ to $s=t^{3/5}$]\label{lem:inter_rot}
Let $H_R+V+Z$ be the reduced Hamiltonian of Proposition~\ref{prop:interface}
at precision $A_{\rm in}$ and parameter $B>20n$, let $n,n'\ge 1$ be
fixed integers, write $p_{\rm int}$ for the maximum valence attained
through degree $n$ in the single-exponential recursion below, and fix
$C_{\rm cut}>100p_{\rm int}(n'+1)$. Then for all sufficiently small $t$
and sufficiently large $L$, there is a flux-preserving quasi-local spin
unitary $U_{\rm int}$ commuting with $D$ and every $N_{>\Lambda}$
($\Lambda\ge b/2$)---with truncated anchor radii $O_{n,A_{\rm in}}(t^{-4})$,
anchored norm sums $O_{n,A_{\rm in}}(t^{-3})$, and exact tails obeying
Lemma~\ref{lem:maskedjoin}---such that, up to a scalar,
\[
 U_{\rm int}(H_R+V+Z)U_{\rm int}^*
 =H_R+V_{\rm low}+E_{\rm int}+U_{\rm int}ZU_{\rm int}^*+\mathcal R_{\rm int},
\]
where:
\begin{enumerate}[label=(\roman*)]
\item $U_{\rm int}ZU_{\rm int}^*$ retains the form bound
\eqref{eq:interface} and exact annihilation on $P_{\rm flat}\HH\cap\ker N_{>b}$;
\item $E_{\rm int}$ annihilates $P_{\rm flat}\HH\cap\ker N_{>4(n'+1)s}$
and satisfies $\pm E_{\rm int}\le C_{A_{\rm in}}u N_{>4(n'+1)s}+o(t^{1/2})D$;
\item $V_{\rm low}$ is a finite list of clean-masked even Wick words
supported below $2C_{\rm cut}s$, each carrying a common $\mathcal W_s$
free time average, whose weighted rooted coefficient sums obey
\eqref{eq:middlecost};
\item $\mathcal R_{\rm int}$ is a sum of $O_{\rm loc}(t^\infty)$
truncation/swap remainders and stopped order-$(>n)$ branches gaining
$(u/s^2)^n=t^{0.79n}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Tracking vertex degree by a formal parameter, run the
single-exponential plane recursion of Section~\ref{sec:plane-rotation}
through order $n$ with
\[
 S_j=\mathcal G_s \Gamma(\chi_0) A_j,\qquad
 A_j+[S_j,H_R]=(1-\Gamma(\chi_0))A_j+
             \mathcal W_s\Gamma(\chi_0)A_j ,
\]
where $\chi_0$ equals one on $[-4n\mu_0,4n\mu_0]$ and vanishes
outside $[-8n\mu_0,8n\mu_0]$, choosing $B>20n$. Each copy of $V$
retains its own $\mathcal W_{\mu_0}$ average from
Proposition~\ref{prop:interface}. Lemma~\ref{lem:vertex-transfer}
therefore bounds the transfer of $A_j$ by $j\mu_0$ in every gauge.

For any fixed integer $M\ge0$, let $a_j^{(M)}$ bound the rooted sum
of absolute coefficients at order $j$ weighted by
$\prod_i(1+s|v_i|)^M$ over the external row times $v_i$ (before
counting external row norms), and let $a_{2,\mathrm{bil}}^{(M)}$ be
the corresponding bilinear bound at $j=2$. With $u=t^{1.99}$ and
$v=t^{3.99}$, we have
\begin{equation}
 a_j^{(M)}\le C_{j,M} u^j s^{-2(j-1)},\qquad
 a_{2,\mathrm{bil}}^{(M)}\le C_M(u^2/s+uv/s^2).
 \label{eq:middlecost}
\end{equation}
Indeed, at each binary join, each inverse costs $C/s$. For a
spanning vacuum contraction at relative time $v'$, decompose the
positive-frequency projector into dyadic shells
$m_R\lesssim z\lesssim C_A\mu_0$: on shell $z$, the multiplier has
$L^2$ norm $O(z)$ and derivatives of order $k\le3$ of $L^2$ norm
$O_k(z(z^{-1}+|v'|)^k)$ by \eqref{eq:legbounds} and Duhamel, so
Cauchy--Schwarz with weight $(1+|x|/(z^{-1}+|v'|))^3$ bounds its
row sum by $C(1+z|v'|)$. Summing over shells gives
$O(1+|\log t|+|v'|)=O((1+s|v'|)/s)$. Because each external or
relative time is a sum of finitely many filter times (from
$\mathcal W_{\mu_0},\mathcal G_s,\mathcal W_s$) and input times
$O(\mu_0^{-2})=o(s^{-1})$, submultiplicativity
$1+s|v_a+v_b|\le(1+s|v_a|)(1+s|v_b|)$ factors all $(1+s|v|)$ weights
into finite moments of the individual Gevrey-$2$ kernels, affecting
only the constant $C_{j,M}$. Nonspanning pairs cost $O(1)$ by the
CAR. For a bilinear output at $j=2$ from two vertices of valence
$\ge4$, at least two contractions cross the join; summing two
together by Cauchy--Schwarz and Parseval costs $O(1)$ independently
of $v'$, yielding $u^2/s$, while a bilinear input contributes
$uv/s^2$. In particular, $a_j^{(M)}=O_M(t^{3.57})$ for $j\ge3$ and
new bilinears are $O_M(t^{3.38})$.

Split the second retained term further by a cutoff $\chi_1$ equal to
one on $[-C_{\rm cut}s,C_{\rm cut}s]$ and zero outside $[-2C_{\rm cut}s,2C_{\rm cut}s]$,
where $C_{\rm cut}>100p_{\rm int}(n'+1)$. In each discarded term,
telescope $1-\prod_i\chi_i$ to mark a high leg and split it by sign.
For $1-\Gamma(\chi_0)$ the marked energy exceeds $4n\mu_0$ and the
transfer is at most $n\mu_0$. For
$(1-\Gamma(\chi_1))\mathcal W_s\Gamma(\chi_0)$ the corresponding
bounds are $C_{\rm cut}s$ and $s$. By Lemma~\ref{lem:vertex-transfer} an
opposite-sign leg has energy at least
\[
 \frac{\min\{3n\mu_0,(C_{\rm cut}-1)s\}}{p_{\rm int}-1}>8(n'+1)s
\]
for small $t$, since $\mu_0/s\to\infty$. On each other leg insert
a smooth cutoff for this opposite sign, zero through $4(n'+1)s$
and one from $8(n'+1)s$, and its complement. The term with only
complements vanishes after the common time integrations. This argument
also covers a marked leg in a numerical pair subtraction: the two
frequencies of that pair are opposite. Each remaining list has a
marked creator and annihilator above $4(n'+1)s$.

\emph{Spin implementation of the intermediate rotation.}
Apply Lemma~\ref{lem:maskedjoin} with $\mu=s$ and unsplit low rows.
With identical masks and paths on both sides,
\eqref{eq:exacttranslate} gives
\[
 [[S_j]_C,H_R]=-[\Gamma(\chi_0)A_j]_C+
                  [\mathcal W_s\Gamma(\chi_0)A_j]_C .
\]
Because every generator row carries $\chi_0(h_u)$ and
$8n\mu_0<b/2$, the generator commutes with $D$ and $N_{>\Lambda}$
for all $\Lambda\ge b/2$, preserving the form bound and exact
hard-empty annihilation of $Z$. In particular the generator preserves
both $N_{>b/2}$, used in the form bound, and $N_{>b}$, whose kernel
in the flat sector is the hard-empty space.

On dirty balls, passing from the radius-$\mu_0^{-4}$ mask of $V$ to
the radius-$O(\rho/s)$ mask costs $O(u t^{-2\nu}s^{-2})D$. For a
join of a degree-$i$ generator with a degree-$j$ word, counting
overlapping buffered balls gives per-root bound
$C(a_i^{(0)}/s)a_j^{(0)}t^{-2\nu}s^{-2}$ (each plane contraction in
\eqref{eq:wicklift} is bounded by Cauchy--Schwarz and transports
have modulus one), and summing over dirty parent roots yields total
debit at most $C u^2 t^{-4\nu}s^{-5}D=o(t^{1/2})D$; unmasking
scalars costs at most $C a_j^{(0)}\rho^2 s^{-2}D$. As in
Lemma~\ref{lem:spin-normal}, leave dirty errors inside the remaining
exact conjugation via the integral remainder formula; stopped
branches ($i+j>n$) gain $(u/s^2)^{n}=t^{0.79n}$.

We apply the mixed-term classification to the completed coefficients
of the intermediate rotation, performing the transfer test on each
original list before reordering.
We then move the marked creator to the left and the marked annihilator
to the right by \eqref{eq:swap_defect}, putting all swap defects into
$\mathcal R_{\rm int}$. With $F^-$ the creator and $G^+$ the annihilator,
the retained representative factors in each gauge as
\[
 [\,{:}F^- A_{\rm mid}G^+{:}\,]_C
   =\widehat F^-\,[\,{:}A_{\rm mid}{:}\,]_C\,\widehat G^+ .
\]
Indeed a plane contraction starting at $F^-$ or ending at $G^+$
vanishes, including a contraction of the two ends with each other.
The identity is sectorwise; only the full even product is lifted
to spins. The rightmost field kills every state with no particles
above $4(n'+1)s$, and the adjoint has the same property.
By the spectral estimate of \eqref{eq:outer} (without $1/s$), the
sectorwise sum of squared end annihilators is bounded by
$C N_{>4(n'+1)s}$, so Cauchy--Schwarz in root translations yields a
total form bound $C_A u N_{>4(n'+1)s}$. The remaining vertices form
$V_{\rm low}$, supported below $2C_{\rm cut}s$ with transfer at most $s$.

\emph{Size and range of the generator.}
The outer $\mathcal G_s$ costs $C/s$ in time-kernel mass. The unsplit
rows and their pair contractions have bounded norm, so by
\eqref{eq:middlecost} the sum of generator term norms per root at
order $j\le n$ is at most
\[
 C_j a_j^{(0)}/s\le C'_j (u/s)(u/s^2)^{j-1}
 =C'_j t^{1.39+0.79(j-1)} .
\]
At fixed order the overlapping buffers give a core radius
$O_n(\rho/s)=O_n(t^{-0.61})$, with the tails of Lemma~\ref{lem:maskedjoin}.
Thus increasing $n$ changes the constants, not the radius exponent,
while the first stopped coefficient gains $t^{0.79n}$ relative to $u$.
\end{proof}

\begin{lemma}[Final rotation down to $m_R$ and mask upgrades]\label{lem:final_rot}
Given $V_{\rm low}$ from Lemma~\ref{lem:inter_rot} and any fixed order
$n'\ge 1$, there is a flux-preserving quasi-local spin unitary
$U_{\rm fin}$ commuting with $D$ and every $N_{>\Lambda}$ for
$\Lambda\ge 2(n'+1)s$ (in particular $\Lambda_*:=4(n'+1)s$, $b/2$, and
$b$)---with truncated anchor radii $O_{n,n',A_{\rm in}}(t^{-4})$,
anchored norm sums $O_{n,n',A_{\rm in}}(t^{-3})$, and exact tails
obeying Lemma~\ref{lem:maskedjoin}---such that, up to a scalar,
\[
 U_{\rm fin}(H_R+V_{\rm low})U_{\rm fin}^*
 =H_R+E_{\rm fin}+\mathcal R_{\rm fin},
\]
where $E_{\rm fin}P_R=0$ exactly at finite volume,
\[
 \pm E_{\rm fin}\le C(1+|\log t|)^d t^{1/10}\ex^R+o(t^{1/2})D,
\]
and $\mathcal R_{\rm fin}$ combines $O_{\rm loc}(t^\infty)$ row/swap
tails with stopped order-$(>n')$ branches gaining $(g_s/m_R)^{n'}=O(t^{n'/10})$.
\end{lemma}
\begin{proof}
Weight each word of $V_{\rm low}$ of valence $p\ge2$ by $s^{p-2}$ and
denote the resulting summed bound (including time moments
$\prod_i(1+s|v_i|)^4$) by $g_s$; by \eqref{eq:middlecost},
\[
 g_s\le C_A(t^{3.38}+t^{1.99}s^2)\le C_A t^{63/20}.
\]
Apply the pure-inverse recursion of Section~\ref{sec:plane-rotation}
through order $n'$. On dyadic shells $z\le C_A s$, the real-time
factors add at most $C(1+z|v'|)^4\le C_A(1+s|v'|)^4$ per row in
\eqref{eq:legbounds}, absorbed by \eqref{eq:middlecost}. Thus
spanning contractions have bounded displacement sums and nonspanning
pairs cost $C_A s^2$. For a join of valences $p_1,p_2$ with $l$
contractions, $p=p_1+p_2-2l$ satisfies
$s^{p-2}s^{2(l-1)}=s^{p_1-2}s^{p_2-2}$, and each inverse costs
$C/m_R$, giving rooted weighted bound
$C_{A,k}(1+|\log t|)^{C_{A,k}}g_s(g_s/m_R)^{k-1}$ at order $k$ (and for
scalars with weight $s^{-2}$), where \eqref{eq:angularmass} gives
$g_s/m_R=O(t^{63/20-61/20})=O(t^{1/10})$. For each surviving mixed
word use \eqref{eq:swap_defect} and the same end-field factorization.
On its clean mask each signed row at scale $z$ has norm at most
$C_A z$ times its imaginary-time decay: compare the core with the
plane row by \eqref{eq:legbounds}, and bound the row tail by
\eqref{eq:tailleg}. For this norm bound the real-time multiplier
can be dropped by unitarity on the one-particle space. Each plane
pair costs at most $C_A z_i z_j$, so the middle costs $C_A s^{p-2}$
with the row exponentials retained. Keeping both ends exact,
\eqref{eq:outer} and
Cauchy--Schwarz in root translates give exact annihilation on $P_R$
and form bound at most $C_{A,k}(1+|\log t|)^{C_{A,k}}g_s(g_s/m_R)^{k-1}/m_R$
relative to $\ex^R$.

\emph{Mask upgrade at the first vertex.}
For each center $y$, fix nested paths of length $O(1+|x-y|)$ to
every covering-plane endpoint $x$ (projected to the torus) and
extend a plane row $k$ as
$\tau_{oy}\sum_{|x-y|<L/4} k_{yx}\tau_{yx}c_x$; for $L$ sufficiently
large at fixed $t$, the omitted tail decays as
$e^{-c\sqrt{m_R L/\ell_0}}$ and is absorbed into $O_{\rm loc}(t^\infty)$
by Lemma~\ref{lem:maskedjoin}. On the old radius-$O(\rho/s)$ mask,
this extension agrees with the exact unsplit gauge row up to
$O_{\rm loc}(t^\infty)$: their polynomial cores coincide in the
clean gauge and the transported plane tail has no larger $\ell^2$
norm than the original tail. Because the signed-shell decomposition is
performed on the \emph{plane} spectrum before lifting, subgap vortex
eigenvalues below $m_R$ enter only through the exact spectral rows
installed on the upgraded clean collar. The extension
is linear and the numerical plane pair subtractions are bilinear, and
in every gauge the truncated sign-changed shell field has norm at
most $C z_i$ by the CAR and the plane $\ell^2$ bound. For minimum
scale $z$, impose a new clean mask of radius $C_A\ell_0\rho/z$
containing the old one, where Lemma~\ref{lem:maskedjoin} passes to
exact spectral rows up to $O_{\rm loc}(t^\infty)$. On the omitted
roots (at most $C_A(\ell_0\rho/z)^2 d(w)$), each valence-$p$ word
has norm at most $C_A z s^{p-1}$ (as each numerical pair is
$O(z_i z_j)$), so dividing by the weight $s^{p-2}$ gives total
dirty form bound $C_A(\ell_0\rho)^2 g_s s/m_R$ per vortex up to
logarithms.

\emph{Parent masks at subsequent joins.}
In the second term of \eqref{eq:parentmask}, replace each child by
its core polynomial approximant (leaving tails in
$O_{\rm loc}(t^\infty)$). Where both child masks equal one, each
child separately carries plane rows up to site signs. Expanding the
commutator of even products to a single cross anticommutator and
summing over relative cell translation $y$ bounds its magnitude by
$2\sum_{y,x}|k_1(x)||k_2(x-y)|\le 2\|k_1\|_1\|k_2\|_1$, controlled by
\eqref{eq:legbounds} and \eqref{eq:middlecost}. The left input $S_i$
is pure of largest scale $S$ and has no internal pair subtractions,
so at least one remaining left leg (of norm $\le CS$) cancels the
outer inverse $C/S$; the remaining $p_1+p_2-3$ legs cost at most
$C_A s^{p_1+p_2-3}$ (including pairs on the right), leaving
$C_A s$ after dividing by $s^{p_1-2}s^{p_2-2}$. The same $1/S$
cancellation applies when unmasking a scalar plane join (via one
nonspanning pair containing a remaining left leg). Summing over the
at most $C_A(\ell_0\rho/m_R)^2 d(w)$ exceptional parent roots bounds
the join debit per vortex by $C_A(\ell_0\rho)^2 g_s^2 s/m_R^2$ up to
logarithms and higher powers of $g_s/m_R$. By \eqref{eq:angularmass},
the first-vertex and join debits scale at least as
$t^{0.68-2\beta}$ and $t^{0.78-2\beta}$ before logarithms, both
$o(t^{1/2})$.

\emph{Invariance and integral remainder.}
Each input to the final rotation carries the common $\mathcal W_s$
average from the intermediate rotation. By Lemma~\ref{lem:vertex-transfer},
the energies in a pure word at order $k\le n'$ sum to at most $ks$.
Thus a smooth cutoff on each generator leg, equal to one through $n's$
and zero from $2(n'+1)s$, leaves every signed shell unchanged after
the common time integrations. It commutes with the imaginary-time
multipliers, so differentiation still gives
$[[S_k]_C,H_R]=-[\mathcal P A_k]_C$. In fact, the signed pure
rows have no internal contractions and vanish near zero, so integration
of the common imaginary-time derivative has no boundary term at
infinity in any sector. By Lemma~\ref{lem:maskedjoin} the generator
commutes with $D$ and every $N_{>\Lambda}$ for $\Lambda\ge2(n'+1)s$,
in particular at $4(n'+1)s$, $b/2$ and $b$.

Pairing each list with its adjoint and using the same root, paths, and
mask in the inverse and in the term it cancels, substitute
\eqref{eq:parentmask} at each join in the integral expansion of
Lemma~\ref{lem:spin-normal} and continue expanding only on the plane
term. Keeping the dirty term and row/swap errors inside the remaining
exact conjugation preserves the $D$-form bound and loses only the fixed
polynomial locality exponent of Lemma~\ref{lem:polyloss}, assigning the
entire discrepancy either to $E_{\rm fin}$ or to $\mathcal R_{\rm fin}$.

\emph{Size and range of the generator.}
On the upgraded clean mask the $p$ legs of a pure word contribute
at most $C_{A,k}s^p$ apart from the imaginary-time decay. Dividing
by the coefficient weight $s^{p-2}$ leaves $s^2$, and the last
inverse costs $C/m_R$. Thus at order $k\le n'$ the sum of generator
term norms per root is at most
\[
 C_{A,k}(1+|\log t|)^{C_{A,k}}s^2(g_s/m_R)^k .
\]
This is bounded for every fixed $k$ since $g_s/m_R=O(t^{1/10})$.
The smallest shell is $m_R$, so the core radius is at most
$C_{A,n,n'}\ell_0\rho/m_R=O_{A,n,n'}(t^{-(3.06+\beta)})=O_{A,n,n'}(t^{-4})$
by \eqref{eq:angularmass}. Lemma~\ref{lem:maskedjoin} controls the tails.
For a stopped coefficient $n'<k\le2n'$ there is no last inverse:
the same estimate has $s^2g_s(g_s/m_R)^{k-1}$ in place of
$s^2(g_s/m_R)^k$, leaving $O(t^{n'/10})$ even after the fixed logarithms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unpenalized}]
\emph{Parameter hierarchy.}
For both generators the preceding bounds allow the common core radius
$O(t^{-4})$ and the loose norm sum $O(t^{-3})$ per root. Counting roots
through a site and sites per support costs $O(t^{-8})$ each; the weight
$\exp(t^2\diam(X)^{1/4})$ is bounded on the cores. Including the tails
of Lemma~\ref{lem:maskedjoin} thus gives an interaction norm
$O_{n,n',A_{\rm in}}(t^{-19})$ for each generator. Only the constant
depends on the orders and input precision. Hence the polynomial loss
exponents in Lemma~\ref{lem:polyloss} and the final spectral-flow loss
$B_*$ below can be fixed before choosing $n,n',A_{\rm in}$.
We therefore fix the final
precision $A>B_*+4$, choose $A_{\rm in}$ above $A$ plus the fixed losses
of the two rotations and shell conversion ($O(t^{-16})$), choose $n,n'$
with $0.79n>A_{\rm in}+10$ and $n'/10>A_{\rm in}+10$, take $B>20n$ in
Proposition~\ref{prop:interface}, and finally choose
$C_{\rm cut}>100p_{\rm int}(n'+1)$ once $p_{\rm int}$ is fixed, taking
$t_0$ small so that $2C_{\rm cut}s\ll\mu_0$ and $m_R\ll s$.

Applying Proposition~\ref{prop:interface} and Lemmas~\ref{lem:inter_rot}
and~\ref{lem:final_rot} in succession brings $H_{\rm Z}(\mathbf h)|_{J_W=0}$,
modulo a scalar, into the form $H_R+E+\mathcal R$. Put all errors from
row truncation, reordering on clean collars, and finite-order stopping
into $\mathcal R$, and collect $U_{\rm fin}U_{\rm int}ZU_{\rm int}^*U_{\rm fin}^*$,
$U_{\rm fin}E_{\rm int}U_{\rm fin}^*$, and $E_{\rm fin}$ into $E$. With
$\Lambda_*=4(n'+1)s$, combining their bounds gives, for a fixed $d$,
\[
 \pm E\le C t^{1/2}(D+N_{>b/2})+C u N_{>\Lambda_*}
 +C(1+|\log t|)^d t^{1/10}\ex^R+O_t(L^{-\infty})\id .
\]
The dirty terms are included in the coefficient of $D$. Using
$N_{>v}\le\ex^R/v$, the relative cost in excitation energy is
bounded by a constant times
\[
 \frac{2t^{1/2}}{b}+\frac{u}{\Lambda_*}+(1+|\log t|)^d t^{1/10}
 =\frac{2}{B}t^{1/2-\alpha}+\frac{t^{1.39}}{4(n'+1)}
   +(1+|\log t|)^d t^{1/10}=o(t^{1/20}).
\]
Thus, with $P_R$ the projection onto the three compatible flat vacua
of $H_R$,
\[
 EP_R=0,\qquad
 \pm E\le C t^{1/20}\ex^R+o(1)D+O_t(L^{-\infty})\id .
\]
The equality $EP_R=0$ holds at finite volume. Both late rotations
preserve $P_{\rm flat}\HH\cap\ker N_{>b}$, on which $Z$ vanishes.
The final rotation preserves $\ker N_{>\Lambda_*}$, on which the
intermediate mixed terms vanish. Each remaining scattering term ends
in an exact annihilator of the matched vacuum, and the dirty terms
vanish on $P_{\rm flat}$.

By Proposition~\ref{prop:reference}, $H_R-e_R\ge\ex^R+cD-O_t(L^{-\infty})\id$.
Together with the bound on $E$, $EP_R=0$ and the parity rule this
gives an initial gap above $m_R/2$ at large $L$. Follow
$H_R+E+v\mathcal R$ on the interval where the gap stays above
$m_R/4$, using the filter of Lemma~\ref{lem:quantclose} with
frequency support in $(-m_R/8,m_R/8)$.
We detail the two changes to its locality estimate.

First, at fourth-root rate $t^{b_0}$ the path has interaction norm
at most $C_A t^{-b_0}$ and $\mathcal R$ has norm at most $C_A t^A$,
enlarging the fixed $b_0$ to include the two late conjugations.
For inputs inside radius $R/2$, split the time integral at
$T=c_A t^{2b_0}R^{1/4}$. At $|u|\le T$ the propagation exponent is
\[
 C_A t^{-b_0}|u|-c t^{b_0}R^{1/4}
 \le -\tfrac12 c t^{b_0}R^{1/4}.
\]
For the filtered observable and its flow generator, respectively,
the long-time integrals are bounded for $j=0,1$ by
\[
 \int_{|u|>T}|u|^j m_R|w_1(m_Ru)|\,du
 \le C_p m_R^{-j}(1+m_RT)^{-4p-4}.
\]
Since $m_R^{-1}\le Ct^{-61/20}$, both bounds cost only a fixed
power of $t^{-1}$ at each fixed spatial moment $p$. The input tail
outside $R/2$ has the same property. Taking $p=50$ first gives the
bounded generator norm in the weight $(1+R)^{-20}$ and the transported
anchor tails of order $(1+R)^{-8}$ as in Lemma~\ref{lem:quantclose}.

Second, the hopping range is now $O(\ell_0)$. In the occupation
estimate a polynomial of degree $\lfloor cR/\ell_0\rfloor$ still
fits in the collar, costing at most an extra fixed power of $\ell_0$
at a fixed moment. For the doubling rotation, the first hopping
moment is uniformly bounded and $\ell_0 m_R=o(1)$, so
$\|h_{\flatf}(k+i\xi)-h_{\flatf}(k)\|\le C|\xi|e^{C\ell_0|\xi|}$
is at most $m_R/4$ for $|\xi|\le c m_R$. The same Riesz contour
therefore gives exponentially decaying rows with polynomial moment
losses. As $\ell_0\le t^{-1/10}$, the telescoping argument of
Lemmas~\ref{lem:cost}--\ref{lem:form} bounds the centered change by
\[
 C_A t^{A-B_*}(\ex^R/m_R+D)+O_t(L^{-\infty})\id
\]
in absolute form, with $B_*$ independent of the precision $A$.
At fixed $t$, arbitrarily high moments give the indicated
finite-size error. For $A>B_*+4$ the coefficient of $\ex^R$ is
$O_A(t^{A-B_*-61/20})=o(t^{1/20})$. The lower bound on the
complement of $P_R$ thus keeps the gap above $m_R/4$ through $v=1$,
while the band width stays $O_t(L^{-\infty})$.

In the three compatible twists, physical excitations above the flat vacuum
require an even number of quasiparticles, whereas in the periodic twist
$(+1,+1)$ the unconstrained vacuum has the wrong parity and a single
quasiparticle yields a physical state. On $P_R^\perp$, every flat physical
state therefore satisfies $\ex^R\ge m_R$ by Lemma~\ref{lem:parity}, while every
vortical state costs at least $c>0$. Conversely, adjoining to $P_R$ the
periodic one-particle state nearest a band minimum forms a physical
four-dimensional trial space on which $D=0$ and $\ex^R\le m_R+C/L$.
Min--max yields
\[
 (1-Ct^{1/20})m_R-O_t(L^{-\infty})
 \le E_4-E_3\le
 (1+Ct^{1/20})(m_R+C/L)+O_t(L^{-\infty}).
\]
Taking $L\to\infty$ first, using $O(t^2/\varpi)=O(t^{39/20})$ in
\eqref{eq:refgap}, and restoring $J$ proves \eqref{eq:zerogap},
while local indistinguishability transports from $P_R$ through the
finite rotations and final flow as in Section~\ref{sec:micro}.

The same bounds locate the fourth state in the rotated frame. Let
$\Psi_4$ be a normalized fourth eigenvector pulled back by the final
spectral flow in this frame, so $\Psi_4\perp\operatorname{ran}P_R$.
Let $Q_1$ project onto the full one-quasiparticle space of $H_R$ in
the flat periodic twist. Outside $P_R+Q_1$, a flat state costs at least
$2m_R$ in $\ex^R$, and the vortex cost is larger than $2m_R$ for small
$t$. Applying the lower form bound to $\Psi_4$ and the upper trial
bound to its energy gives
\[
 (1-Ct^{1/20})m_R\bigl(1+\|(\id-P_R-Q_1)\Psi_4\|^2\bigr)
 \le (1+Ct^{1/20})(m_R+C/L)+O_t(L^{-\infty}).
\]
Thus $\limsup_{L\to\infty}\|(\id-Q_1)\Psi_4\|^2=O(t^{1/20})$.

Finally, for $h_{i,a}=Jts_{i,a}r_a+b_{i,a}$, the exact on-site
unitary of Corollary~\ref{cor:signfield} removes the signs $s_{i,a}$
while fixing every bond. The residual perturbation has interaction
norm at most $3t^{B_0}$ (in units $J=1$), and conjugating it through
the fixed sequence of rotations loses at most a fixed power
$C t^{-b'}$ by Lemma~\ref{lem:polyloss}; choosing $B_0>A+b'$ absorbs
it into $\mathcal R$, completing the proof.
\end{proof}

\section{Open problems}\label{sec:sharp}
At $J_W=0$, is a torus of linear size $L\asymp t^{-3}$, up to
logarithmic factors, large enough to resolve the one-quasiparticle
threshold at the fourth spin level? For a fixed field direction with
$r_xr_yr_z\ne0$, the cubic mass sets this length scale. More precisely,
does the ratio of $E_4-E_3$ to $6\sqrt3\,\mathcal K_3|h_xh_yh_z|/J^2$
tend to one as $t\to0$ with $L\ge C t^{-3}\log^p(2/t)$ for some fixed
$C,p>0$? Theorem~\ref{thm:full_zeeman} reaches the inverse-mass scale
up to logarithms at large penalty. At zero penalty, one ingredient is
the rate at which the single-bond response in \eqref{eq:Dscalar}
approaches its plane limit.

\paragraph{Periodic fields.}
The alternating field $r_A=(1,1,0)$, $r_B=(0,1,1)$ opens a cubic gap
at large $J_W$ even though the on-site product vanishes everywhere.
Does this gap survive at fixed finite $J_W/J$? How does matter
propagation during a virtual excursion change the relative weights of
chains, stars, and longer loops (compare~\cite{adhh} for finite-time
normal forms)?

\paragraph{Competing flux patterns.}
In the static chiral model at $J_W=0$, which configuration first
undercuts the vortex-free state as $|K|/J$ increases from $2/5$
toward $1.31$? Does the cost of a dilute vortex pair vanish first,
or does a stripe or a flux crystal win while isolated pairs still
cost energy?

\paragraph{Chiral transport and vortex exchange.}
How does the quasi-local spectral flow along the gapped path of
Theorem~\ref{thm:full_zeeman} transport the operators that exchange
well-separated vortices? Can the same path relate the microscopic
energy current to the quantized thermal Hall response associated
with chiral central charge $c_-=\pm1/2$?

\appendix
\section{Computational bounds}\label{app:verify}
The energy comparisons in Sections~\ref{sec:mass} and \ref{sec:closure}
require upper and lower bounds on traces. For the cubic mass in
Section~\ref{sec:zerocubic}, we instead bound the residuals of two
trial vectors. We use integer and rational arithmetic and $100$- to
$384$-bit FLINT/Arb ball arithmetic~\cite{flint}. The source includes
\texttt{vortex\_mass.py}, \texttt{vortex\_bridge.py},
\texttt{verify\_kitaev\_chiral.py}, \texttt{verify\_field\_rg.py},
and \texttt{dirac\_resolvent.py}.

\paragraph{1. Energy gain on a rosette ($\tau\in[7/40,2/5]$, Section~\ref{sec:mass_ros}).}
Table~\ref{tab:mass} combines the gain on dirty rosettes with the loss on clean
shells across $\tau=|K|/J\in[7/40,2/5]$. On $[\frac{144}{49},36]$, truncating
the binomial expansion of $(1+\frac59 e^{i\theta})^{1/2}$ under
$(954+810\cos\theta)/49=(\frac{27}{7})^2|1+\frac59 e^{i\theta}|^2$ produces a
degree-$D$ rational polynomial $p_D$ approximating $\sqrt s$ within
$R_D=\frac{162}{7}|b_{D+1}|$ ($b_j=(\frac59)^j\binom{1/2}{j}$), so
$e_k\le R_k/2$ decays exponentially. Clean shells $2\le k\le 10$ are
evaluated at rational $q=\tau^2=p/Q$ ($Q=4\times 10^5$), where the $A$-sublattice
flat compression on $S_{2k}(A_0)$ takes the form $C_k(q)=C_0+(p/Q)C_2$ with
integer matrices $C_0,C_2$; using $e_j\le e_{10}$ on $10\le j\le 39$ and taking
$D=40$ bounds the remaining tail by $\sum_{k\ge 40}12(k+1)e_k<1.1\times 10^{-9}$.
Iterating $T_j((49C_k-954I)/810)\delta_0$ ($j\le D$) on $H^{-1}\ZZ^n$
($H=2^{31}$, propagated rounding bound $0.51\sqrt n\,j(j+1)/(2H)$) together
with $81\times 81$ grid sums in $100$-bit Arb encloses
$P(q)=\frac14\sum_{k=2}^{10}w_k[\langle p_{40}(C_k(q))\rangle_0
-\operatorname{avg}_{\rm grid}p_{40}(E^2)]$
at $361$ rounded cosine nodes in $[49/1600,4/25]$ and the four
additional values $q=1/25,1/16,9/100,49/400$. Here
$w_k=12(k+1)$ for $k<10$ and $w_{10}=\sum_{j=10}^{39}12(j+1)$.
Under the affine cosine parametrization of this interval,
$F(\theta)=P(q(\theta))$ has trigonometric degree at most $D$.
Writing $h$ for the largest gap between consecutive sample angles,
Cauchy's estimate on disks of radius $2/D$ gives
$\|F''\|_\infty\le e^2D^2\|F\|_\infty/2$. Linear interpolation then
gives $\|F\|_\infty\le\max_i|F(\theta_i)|/(1-e^2D^2h^2/16)$.
The same calculation bounds the loss from $k\ge6$ by $1.71\times10^{-4}J$.
On the $751+15$ dirty orbits across mesh cells $[\tau_i,\tau_{i+1}]$
($\tau_i=i/200$, $35\le i\le 80$), linear interpolation $Y=(1-s)Y_i+sY_{i+1}$
($s\in[0,1]$) of positive rational nodal matrices $Y_i\approx\sqrt{M(\tau_i)}$
satisfies, since $M(\tau)=(X_0+\tau X_1)(X_0+\tau X_1)^\top$ is quadratic in
$\tau$,
\[
 Y^2-M(\tau)=(1-s)\big(Y_i^2-M(\tau_i)\big)+s\big(Y_{i+1}^2-M(\tau_{i+1})\big)
          +s(1-s)\big(\Delta X\Delta X^\top-(\Delta Y)^2\big)\succeq -\delta I
\]
with $\delta=\max(r_i,r_{i+1})+\frac14\|\Delta Y\|_{\infty,\mathrm{row}}^2$
and $2Y\succeq I$, whence $\sqrt{M(\tau)}\preceq Y+\delta I$ by operator
monotonicity. Exact integer arithmetic checks rational nodal matrices
$Y_i,Z_i$ satisfying $Y_i-Z_i^2\succeq 0.72I$ and
$r_i:=\|Y_i^2-M(\tau_i)\|_{\infty,\mathrm{row}}<10^{-3}$, paired with flat
secant convexity (second derivative $<60$, error $60/(8\cdot 200^2)$).

\begin{table}[ht]\centering\small
\begin{tabular}{@{}rrrrr@{\qquad\qquad}lrrr@{}}
\toprule
$40\tau$&$10^6 c_1$&$10^6 c_2$&$10^6 c_3$&$10^6 c_4$
&$|K|/J$&dirty gain $\ge$&clean loss $<$&net mass $>$\\
\midrule
7 &22640&$-4492$&$-4444$&$-624$ & $7/40$      &0.047784&0.025920&0.0218\\
8 &26392&$-3697$&$-3644$&$-504$ & $1/5$       &0.086076&0.020487&0.0655\\
9 &30096&$-3262$&$-3208$&$-423$ & $1/4$       &0.139842&0.014703&0.1251\\
10&33545&$-3176$&$-3156$&$-365$ & $3/10$      &0.164478&0.013145&0.1513\\
11&36760&$-3419$&$-3370$&$-322$ & $2/5$       &0.103038&0.022354&0.0806\\
12&39842&$-3965$&$-3921$&$-289$ & $[1/5,7/20]$&0.073116&0.027532&0.0455\\
13&42038&$-4783$&$-4746$&$-264$ & $[7/40,2/5]$&0.034824&0.027532&0.0072\\
14&43041&$-5843$&$-5814$&$-248$ &&&&\\
15&43472&$-7118$&$-7096$&$-244$ &&&&\\
16&43399&$-8578$&$-8564$&$-253$ &&&&\\
\bottomrule
\end{tabular}
\caption{Left: dihedral orbit weights $c_1,\dots,c_4$ at knots $\tau=7/40,\dots,16/40$
(interpolated linearly in $\tau$ and shifted by $-3.6\times 10^{-4}$ prior to
evaluating $\max(c_4,0)$ on subintervals). Right: lower bounds on dirty-rosette
gains, upper bounds on clean-shell losses, and resulting net vortex masses in
units of $J$.}\label{tab:mass}
\end{table}

\paragraph{2. Vortex cost near zero chirality ($0\le |K|/J\le 7/40$, Section~\ref{sec:mass_bridge}).}
The first fourteen intervals of Table~\ref{tab:bridge} are computed by
\texttt{vortex\_bridge.py} in $100$-bit Arb and exact integer/rational
arithmetic, while the final interval $[7/40,2/5]$ is taken from
Table~\ref{tab:mass}.

\emph{Chamber baseline.}
For the $19$ orbits at $m_{\rm c}=5$ in Lemma~\ref{lem:chess}, degree-$39$ Hermite
upper bounds on $\mu\in\{0,0.02,\dots,0.86\}$ using nonwinding fixed-point
central moments ($2^{-41}$ rounding), paired with cell-wise Jensen flat lower
bounds on a $128^2$ grid with factor $\operatorname{sinc}(\pi/128)$, yield a
gain exceeding $0.0417J$ at $\mu=0$. For comparison, $512$-grid Arb midpoint
quadrature of $\av{|f|-\frac12\sqrt{6+2|f|}}$ encloses the period-two crystal
excess in $(0.0607J,0.0731J)$.

\emph{Adaptive $(F_4,F_6)$ rosette rule.}
On $[0.025,0.110]$, we assign $S(x)=S_4(x)$ whenever $F_4(x)$ contains at least
two vortices; $S_6(x)$ whenever $F_4(x)$ holds a single vortex and
$F_6(x)\setminus F_4(x)$ is clean (falling back to $S_4(x)$ with the worst
outer orbit weight otherwise); $S_6(x)$ (or the same $S_4$ fallback) whenever
$F_4(x)$ is clean and $F_6(x)\setminus F_4(x)$ is dirty; and otherwise the
largest clean $S_{2k}(x)$ ($k\ge 3$).

\emph{Five intervals on $[0,0.025]$.}
On dirty $S_3/S_4$ centers, bounding $H_s\preceq A+108(0.035)^2I$ and applying
\eqref{eq:invsqrtmin} at $p=12$ bounds the loss by
$5787/500$ per vortex before multiplication by $q$, using
$\alpha_0:=\alpha(0,0)<28.119585$. For a clean shell $F_{2k}$ and an
interval $[\tau_-,\tau_+]$, use the notation of \eqref{eq:massless}:
$w=w_{\rm ch}$, $\nu=\mu^2+\omega^2$, $L=a+\nu$ and
$0\le\xi=sqw/L\le s\eta$ with $\eta=27\tau_+^2$. Write
\[
 \|R\|_\mu^2:=\frac{2}{\pi}\int_0^\infty
       \av{\frac{w}{L}|R|^2}\,d\omega .
\]
The square root of the loss bound in \eqref{eq:massless} is then
$\|(1-(1-\xi)Lg)/\sqrt{1-\xi}\|_\mu$.

Let $d\sigma$ be the measure defined by
$\int F(a)\,d\sigma(a)=\av{w F(a)}$ and let $Z_p$ be its monic orthogonal
polynomial of degree $p$. Choose the largest $p\le k$ in
$\{2,3,4,5,6,8,10,12,16,20,24,32,40,48,64\}$ and put
$n=2\lfloor(k-1)/4\rfloor+1$. Define
\[
 R_p=\frac{Z_p(a)}{Z_p(-\nu)},\quad P_p=\frac{1-R_p}{L},\qquad
 R_{\rm b}=\frac{W_n(a/36)^2}{W_n(-\nu/36)^2},\quad
 P_{\rm b}=\frac{1-R_{\rm b}}{L}.
\]
The first trial approximates $1/L$. The second also approximates the
first correction $sqw/L^2$ to $1/(L-sqw)$:
\begin{equation}
 g_1=P_p,\qquad g_2=P_p+sqwP_{\rm b}^2 .                  \label{eq:bridge-trials}
\end{equation}
Both numerators $1-R$ vanish at $a=-\nu$. Thus $P_p$ has degree $p-1$,
and $P_{\rm b}$ has degree $n-2$ for $n\ge3$ and is zero for $n=1$.
Since $a$ propagates two bonds and $w$ four, $P_p d_{\alpha,x}$ fits
in radius $2p\le2k$. For $n\ge3$ the correction acting on the same
row requires radius at most $2+4+4(n-2)=4n-2\le2k$.

To bound $e_p:=\|R_p\|_{\mu_-}$, where $\mu_-=\sqrt{108}\,\tau_-$,
compress multiplication by $a$ in $L^2(d\sigma)$ to polynomials of
degree $<p$, calling the compression $A_p$. Orthogonality of
$1-LP_p=R_p$ to this space gives $P_p=(A_p+\nu)^{-1}1$ and
\[
 \|R_p\|_\mu^2=\av{\frac{w}{\sqrt{a+\mu^2}}}
       -\langle 1,(A_p+\mu^2)^{-1/2}1\rangle_\sigma .
\]
Indeed, expanding $|1-LP_p|^2/L$ leaves $1/L-P_p$ after integration
against $d\sigma$. The roots of $Z_p$ lie in $(0,36)$, so
$|Z_p(-\nu)|$ increases with $\nu$ and $\|R_p\|_\mu\le e_p$.
The routine \texttt{krylov\_errors} uses exact weighted Fourier moments
through degree $129$ and \eqref{eq:invsqrtmin} with $48$ poles to bound
the compressed term from below at $\mu_-$. At each pole $z$ a dyadic
trial polynomial $y$ gives the lower bound
$2\langle 1,y\rangle_\sigma-\langle y,(A_p+\mu_-^2+z)y\rangle_\sigma$
on the resolvent matrix element.

For the correction, $0\le R_{\rm b}\le1$. The flat distribution bound
$\Pr(a\le u)\le 4u/37$ follows from Lemma~\ref{lem:cusp} for
$u\le37/100$ and a $192^2$ Arb grid above that threshold.
Layer cake using $|W_n(a/36)|^4\le\min(1,36^2/(n^4a^2))$ gives
$\av{W_n(a/36)^4}\le 8\cdot36/(37n^2)$. For $n\ge3$ use
$W_n(-\nu/36)\ge1+(n^2-1)\nu/216$ and $w/L\le27$ to obtain
\[
 \|R_{\rm b}\|_\mu^2\le
 \frac{27\cdot8\cdot36}{37n^2}\frac{5\sqrt{216}}{16\sqrt{n^2-1}}
 \le\frac{27\cdot12\cdot216}{37n^3}.
\]
Together with $\|R_{\rm b}\|_\mu^2\le\alpha_0$ this gives the bound
$B_n^2:=\min\{\alpha_0,27\cdot12\cdot216/(37n^3)\}$ also for $n=1$.

The residuals of \eqref{eq:bridge-trials} are
\begin{align*}
 1-(1-\xi)Lg_1&=(1-\xi)R_p+\xi,\\
 1-(1-\xi)Lg_2&=(1-\xi)R_p+
       \xi(1-\xi)(2R_{\rm b}-R_{\rm b}^2)+\xi^2 .
\end{align*}
Since $(1-\xi)L\ge a+\omega^2$, we have
$\|1/\sqrt{1-\xi}\|_\mu\le\sqrt{\alpha_0}$. The triangle inequality
therefore bounds the integrated loss per site by the smaller of
\[
 \int_0^1(e_p+s\eta\sqrt{\alpha_0})^2\,ds,\qquad
 \int_0^1(e_p+2s\eta B_n+s^2\eta^2\sqrt{\alpha_0})^2\,ds .
\]
The routine \texttt{low\_interval} multiplies this minimum by
$12(k+1)/8$ and switches to $g_H$ of Lemma~\ref{lem:cusp} at
$k=201,201,199,175,159$, respectively, in the five successive intervals.
For the tail, put $m_{\rm H}=2\lfloor(k+1)/4\rfloor+1$ and $c=(m_{\rm H}^2-1)/216$.
The same layer-cake estimate with $a-sqw\ge(1-\eta)a$, retaining
$\mu_-^2$ in $W_{m_{\rm H}}(-\nu/36)\ge1+c(\mu_-^2+\omega^2)$, bounds shell $k$
including its multiplicity and the $1/8$ factor by
\[
 \frac{12(k+1)\,27\cdot36\cdot5}
 {37\cdot16(1-\eta)^2m_{\rm H}^2\sqrt c\,(1+c\mu_-^2)^{7/2}} .
\]
For $k\ge2000$ use $\sqrt{m_{\rm H}^2-1}\ge499k/1000$ and sum the resulting
$k^{-2}$ bound by integration from $1999$. Adding the dirty loss to
the clean sum and multiplying by $\tau_+^2$ bounds the debit in
\eqref{eq:shiftid}.

The alias-free flat bounds for
$\av{w/\sqrt{a+\mu^2}}$ and $\bar\alpha(q)$ use the Hermite-$4$ minorant
$R(b):=37^{-1/2}P_-(b/37)/(b/37)\le b^{-1/2}$ at $(m_{\rm H}=401,811^2)$ and
$(m_{\rm H}=121,491^2)$, with remainders below $27\cdot7\cdot12/m_{\rm H}^3$ and
$27\cdot7\cdot12/((1-27q)^2m_{\rm H}^3)$ respectively.

\emph{Seven intervals on $[0.025,0.080]$.}
Between the knots
\[
 1000\tau\in\{25,32,40,47,55,62,70,75,80\},
\]
screening the $44{,}223$ orbits with $S_3/S_4$ leaves $9{,}563$ inner $S_4$ and
$34$ outer $S_6$ masks for the adaptive $(F_4,F_6)$ bound at $p=8$.
These eight interpolation intervals need not coincide with the seven
reporting intervals of Table~\ref{tab:bridge}: for each reporting
interval take the least endpoint gain over all interpolation intervals
that overlap its interior. For the clean shells $k\ge3$ choose lower
energy cutoffs $e_{\min}=1/4,5/16,3/8,7/16,1/2,2/3,3/4$ in order
of increasing reporting interval, so $e_{\min}^2\le108\tau_-^2$.
We use squared-modulus binomial polynomials on $[e_{\min}^2,(25/4)^2]$
with exact split-integer Chebyshev matrix-vector products, $5$-point
Gauss--Legendre quadrature in $s\in[0,1]$ (valid on $|s-1/2|\le 4$ where
$\Re H_s\ge 108qI$), and Chebyshev interpolation in $q$ with Cauchy remainders.

\emph{Two intervals on $[0.080,0.175]$.}
Using $2{,}164$ outer $S_6$ masks on $[0.080,0.110]$ and $F_4$ discharging on
$[0.110,0.175]$, we apply the $p=8$ rational square-root majorant
\[
 \sqrt x\le\frac{1}{p}+\frac{x}{4p}+
 \sum_{j=1}^{p-1}\frac{4+z_j}{2p}\frac{x}{x+z_j},
 \qquad z_j=4\tan^2(j\pi/(2p)),
\]
bounded quadratically in $\tau$ via $\|\delta_0-y\|^2+\|X^\top y\|^2/z_j$,
together with binomial clean bounds of degree $84$ on $[9/16,36]$ and degree
$66$ on $[1,36]$. Across $[0,7/40]$, the resulting periodic-lift lower bound
exceeds $0.00110850J$ per vortex.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$1000\,|K|/J$ & lower bound $/J$ & $1000\,|K|/J$ & lower bound $/J$ & $1000\,|K|/J$ & lower bound $/J$ \\
\midrule
$0\text{--}10$  & $0.02955$ & $25\text{--}31$ & $0.02149$ & $66\text{--}74$  & $0.00612$ \\
$10\text{--}16$ & $0.02671$ & $31\text{--}38$ & $0.02138$ & $74\text{--}80$  & $0.00483$ \\
$16\text{--}20$ & $0.02037$ & $38\text{--}46$ & $0.01834$ & $80\text{--}110$ & $0.00110$ \\
$20\text{--}23$ & $0.01418$ & $46\text{--}55$ & $0.01419$ & $110\text{--}175$& $0.00274$ \\
$23\text{--}25$ & $0.00950$ & $55\text{--}66$ & $0.00846$ & $175\text{--}400$& $0.00729$ \\
\bottomrule
\end{tabular}
\caption{Periodic-lift vortex-mass lower bounds (rounded down) across
$0\le |K|/J\le 2/5$, uniting Lemma~\ref{lem:bridge} ($[0,7/40]$, uniform
minimum $>0.00110850J$) with Table~\ref{tab:mass} ($[7/40,2/5]$, uniform
minimum $>0.00729285J$).}\label{tab:bridge}
\end{table}

\paragraph{3. Crystal energy ($|K|/J\ge 1.31$, Section~\ref{sec:closure}).}
Partitioning $j=J/|K|\in[0,100/131]$ by the nine rational knots
\[
 j_r\in\{0,\tfrac12,\tfrac35,\tfrac23,\tfrac{71}{100},\tfrac{74}{100},
          \tfrac{755}{1000},\tfrac{761}{1000},\tfrac{100}{131}\},
\]
monotonicity compares $-e_{\rm c}(j_r,1)$ at each left endpoint against
$-e_{\flatf}(j_{r+1},1)$ at each right endpoint. At $j_r$, degree-$14$
Chebyshev interpolation of $x\mapsto g_{\rm c}(9x;j_r)$ with centered-form Arb
error bounds on $256$ subintervals and the exact binomial moments $M_s$ of
Lemma~\ref{lem:moment} bounds $-e_{\rm c}(j_r,1)$ from below; at $j_{r+1}$,
cell-wise Jensen on a $256\times 256$ grid on $\mathbb T^2$ with the exact
$10$-mode Fourier average and $\operatorname{sinc}$ cell factors bounds
$-e_{\flatf}(j_{r+1},1)$ from above. Evaluating all eight subintervals in
$100$-bit Arb establishes $e_{\flatf}(J,K)-e_{\rm c}(J,K)>0.0023\,|K|$ for
$|K|/J\ge 131/100$ and $>0.113\,|K|$ for $|K|/J\ge 2$.

\paragraph{4. Matrix elements of the one-bond resolvent (Section~\ref{sec:zerocubic}).}
For the one-bond gap \eqref{eq:bondratio}, $3004$ geometric steps of ratio
$201/200$ from $a=10^{-5}$ to $b_{\rm end}$ with monotone upper enclosures on
$[l,h]$ and analytic endpoint tails establish $\Delta_{\rm bond}>0.2517$.
Each odd moment integral
$m_{2r+1}=\frac{1}{3\pi}\int_0^\infty B_r(\omega)\,d\omega$ is evaluated by
$100$-point Gauss--Legendre quadrature on dyadic intervals $[l,2l]$ from
$2^{-170}$ to $16$: on the complex disk of center $3l/2$ and radius $l$,
$|E^2/(E^2+z^2)|\le |z|/\operatorname{Re}z$ bounds the integrand by $5$, giving
degree-$199$ Taylor error at most $10\cdot 2^{-200}$ and quadrature error at
most $20l\cdot 2^{-200}$, while $B_r\le 1$ below $2^{-170}$ and $100$
alternating geometric terms of ratio at most $9/64$ above $16$ keep the total
error radius before division by $3\pi$ below $2^{-168}$.

Solving midpoint-preconditioned Hankel systems in $384$-bit Arb for the monic
orthogonal polynomials through degree nine (squared norms $h_j$, subleading
coefficients $l_j$ with $l_0=0$) yields the Jacobi diagonals $6(l_j-l_{j+1})$
and links $6\sqrt{h_{j+1}/h_j}$. Rounding all parameters (including $P_\pm$) and
conjugate-gradient trial vectors $\bar Y,\bar z$ (each of norm $<20$) to
multiples of $2^{-36}$ perturbs the operator on the trials by at most
$128\cdot 20\cdot 2^{-36}$, staying below $10^{-6}$ together with the
right-hand sides and $x$ (reserved in the bounds). The routine
\texttt{exact\_checks} in \texttt{dirac\_resolvent.py} verifies both
full-space residuals, including the two outgoing Jacobi links, by
integer arithmetic.

For \eqref{eq:otherbonds}, let $\alpha_\pm,\beta_\pm$ denote the
first diagonal and first off-diagonal entries of the respective Jacobi
matrices. In orbital order $(+1,+2,-1,-2)$ the only possible nonzero
entries of $r$ are
\[
 \tfrac14\big(P_+(\alpha_+-2),\,P_+\beta_+,\,P_-(\alpha_-+2),\,P_-\beta_-\big).
\]
Write $D=2^{36}$ and use tildes for the rounded parameters. The same
routine applies $\widetilde x$ to $\widetilde r$ and checks
$\operatorname{Re}\langle\widetilde x\widetilde r,\bar z\rangle>7.51$
and $\bar z_0<12$. The first check uses integer vectors
$4D^2\widetilde r$ and $D\bar z$ and the integer matrix $D\widetilde x$,
with common denominator $4D^4$. Flipping the first minus orbital carries
the sign $(-1)^{N_+}$, where $N_+$ counts occupied plus orbitals;
the charge $-2$ component has zero overlap with $\bar z$.

Each parameter error is below $1/D$. Since $P_\pm\le1$ and the Jacobi
entries have magnitude at most $6$, we have $\|r-\widetilde r\|\le8/D$
and $\|x-\widetilde x\|\le2/D$. Together with $\|r\|=1/\sqrt2$,
$\|\widetilde x\|\le2$ and $\|\bar z\|<20$, these bound the projection
error by $10^4/D$. Thus the centered trial projection in the plane
exceeds $7.51-10^4/D-12\cdot0.52560>1.20$. The routine
\texttt{cubic\_bound} propagates these bounds using rational arithmetic
and compares the result with twice \eqref{eq:staticpair}.

\section{Commutator bounds for the three energy bands}\label{app:classes}
We give the estimates used in Lemma~\ref{lem:sc_hf_bands}(3). A subscript $A$ or $B$ on a class
denotes the corresponding norm of that input. The spanning contraction
costs $L_g=C_p\log(2/m)$ in the weighted row sum. Each other
contraction costs $O(\delta^2)$ unless both legs belong to Band~$2$.
After dividing by the two input weights, each $1$--$2$ contraction
gains a factor $\delta$ and the presence of a $2$--$2$ line gains
a further $\delta^2$ by choosing that line to span the two inputs.

Writing $\mathsf U:=\mathsf S_0+\mathsf M_1$, we have
$[\mathsf S_0,\mathsf H_0]=0$, $[\mathsf S_0,\mathsf H_m]$ lands in
$\mathsf H_m,\mathsf H_0$, and $[\mathsf H_0,\mathsf H_0]$ lands in
$\mathsf H_0$ apart from scalars. Taking the smallest gain for each
possible output gives
\begin{align*}
 \|[A,B]\|_{\mathsf S_0}&\le L_g\bigl(\mathsf U_A \mathsf U_B+\delta(\mathsf M_{1A}\mathsf H_{mB}+\mathsf H_{mA}\mathsf M_{1B})\\
  &\qquad\ +\delta^2(\mathsf M_{1A}\mathsf H_{0B}+\mathsf H_{0A}\mathsf M_{1B}+\mathsf H_{mA}\mathsf H_{mB}
   +\mathsf H_{mA}\mathsf H_{0B}+\mathsf H_{0A}\mathsf H_{mB})\bigr),\\
 \|[A,B]\|_{\mathsf M_1}&\le L_g\bigl(\mathsf U_A \mathsf M_{1B}+\mathsf M_{1A}\mathsf U_B+\delta(\mathsf M_{1A}\mathsf H_{mB}+\mathsf H_{mA}\mathsf M_{1B})\\
  &\qquad\ +\delta^2(\mathsf M_{1A}\mathsf H_{0B}+\mathsf H_{0A}\mathsf M_{1B}+\mathsf H_{mA}\mathsf H_{mB}
   +\mathsf H_{mA}\mathsf H_{0B}+\mathsf H_{0A}\mathsf H_{mB})\bigr),\\
 \|[A,B]\|_{\mathsf H_m}&\le L_g\bigl((\mathsf U_A+\mathsf H_{mA})\mathsf H_{mB}+\mathsf H_{mA}\mathsf U_B\\
  &\qquad\ +\delta((\mathsf M_{1A}+\mathsf H_{mA})\mathsf H_{0B}+\mathsf H_{0A}(\mathsf M_{1B}+\mathsf H_{mB}))\bigr),\\
 \|[A,B]\|_{\mathsf H_0}&\le L_g\bigl(\mathsf U_A \mathsf H_{mB}+\mathsf H_{mA}\mathsf U_B+\mathsf H_{mA}\mathsf H_{mB}
  +\delta(\mathsf H_{mA}\mathsf H_{0B}+\mathsf H_{0A}\mathsf H_{mB})\\
 &\qquad\ +\delta^2(\mathsf M_{1A}\mathsf H_{0B}+\mathsf H_{0A}\mathsf M_{1B}+\mathsf H_{0A}\mathsf H_{0B})\bigr),
\end{align*}
while the fully contracted scalar part ($p_{0o}=p_{1o}=p_{2o}=0$) attached to
each distinguished anchor $x$ obeys the companion anchored bound
\begin{align}
 \big|\mathrm{scalar}_x([A,B])\big|
 &\le L_g\bigl(\delta^2 \mathsf U_A \mathsf U_B+\delta^3(\mathsf M_{1A}\mathsf H_{mB}+\mathsf H_{mA}\mathsf M_{1B})
  +\delta^5(\mathsf H_{mA}\mathsf H_{0B}+\mathsf H_{0A}\mathsf H_{mB})\notag\\
 &\qquad\ +\delta^4(\mathsf M_{1A}\mathsf H_{0B}+\mathsf H_{0A}\mathsf M_{1B}+\mathsf H_{mA}\mathsf H_{mB}+\mathsf H_{0A}\mathsf H_{0B})\bigr).
 \label{eq:scalar_comm}
\end{align}

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\bibitem{kitaev} A. Kitaev, Anyons in an exactly solved model and beyond,
Ann.\ Phys.\ \textbf{321}, 2--111 (2006), arXiv:cond-mat/0506438.
\bibitem{liebflux} E. H. Lieb, Flux phase of the half-filled band,
Phys.\ Rev.\ Lett.\ \textbf{73}, 2158--2161 (1994).
\bibitem{macris} N. Macris and B. Nachtergaele, On the flux phase conjecture at
half-filling: an improved proof, J.\ Stat.\ Phys.\ \textbf{85}, 745--761 (1996).
\bibitem{franklieb} R. L. Frank and E. H. Lieb, Possible lattice distortions in
the Hubbard model for graphene, Phys.\ Rev.\ Lett.\ \textbf{107}, 066801 (2011),
arXiv:1105.0693.
\bibitem{jaffejanssens} A. Jaffe and B. Janssens, Characterization of
reflection positivity: Majoranas and spins, Commun.\ Math.\ Phys.\ \textbf{346},
1021--1050 (2016).
\bibitem{goller} L. Goller and M. Porta, Stability of the $\pi$-flux phase for
$\mathbb Z_2$ lattice gauge theory coupled to fermionic matter, J.\ Stat.\ Phys.\
\textbf{193}, 60 (2026), arXiv:2501.10065.
\bibitem{bachmann} S. Bachmann, L. Goller and M. Porta, Emergent anyons in a
weakly interacting gauged Chern insulator, arXiv:2611.14658 (2026).
\bibitem{bhm} S. Bravyi, M. B. Hastings and S. Michalakis, Topological quantum
order: stability under local perturbations, J.\ Math.\ Phys.\ \textbf{51},
093512 (2010), arXiv:1001.0344.
\bibitem{bh} S. Bravyi and M. B. Hastings, A short proof of stability of
topological order under local perturbations, Commun.\ Math.\ Phys.\ \textbf{307},
609--627 (2011).
\bibitem{mz} S. Michalakis and J. P. Zwolak, Stability of frustration-free
Hamiltonians, Commun.\ Math.\ Phys.\ \textbf{322}, 277--302 (2013).
\bibitem{xu_qdm} Y. Xu, Spectral gap, stability, and $\mathbb Z_2$ topological
order for isotropic and anisotropic triangular-lattice quantum dimer models,
arXiv:2612.02204 (2026).
\bibitem{hxz_dg} Y. Xu, Coherent and incoherent deformations
of non-Abelian quantum doubles and fracton codes: spectral gaps, off-RK
stability, and $n=1$ mixed-state transitions, arXiv:2612.10362 (2026).
\bibitem{hastings} M. B. Hastings, The stability of free Fermi Hamiltonians,
\href{https://arxiv.org/abs/1706.02270}{arXiv:1706.02270}, version 2 (2017).
\bibitem{parity} F. L. Pedrocchi, S. Chesi and D. Loss, Physical solutions of
the Kitaev honeycomb model, Phys.\ Rev.\ B \textbf{84}, 165414 (2011).
\bibitem{kells} G. Kells, J. K. Slingerland and J. Vala, Description of
Kitaev's honeycomb model with toric-code stabilizers, Phys.\ Rev.\ B
\textbf{80}, 125415 (2009).
\bibitem{fermlr} B. Nachtergaele, R. Sims and A. Young, Lieb--Robinson bounds,
the spectral flow, and stability of the spectral gap for lattice fermion
systems, J.\ Math.\ Phys.\ \textbf{59}, 075205 (2018), arXiv:1705.08553.
\bibitem{nsyloc} B. Nachtergaele, R. Sims and A. Young, Quasi-locality bounds
for quantum lattice systems. I. Lieb--Robinson bounds, quasi-local maps, and
spectral flow automorphisms, J.\ Math.\ Phys.\ \textbf{60}, 061101 (2019),
arXiv:1810.02428.
\bibitem{bk} D. C. Brydges and T. Kennedy, Mayer expansions and the
Hamilton--Jacobi equation, J.\ Stat.\ Phys.\ \textbf{48}, 19--49 (1987).
\bibitem{lesniewski} A. Lesniewski, Effective action for the Yukawa$_2$ quantum
field theory, Commun.\ Math.\ Phys.\ \textbf{108}, 437--467 (1987).
\bibitem{pedra} W. de Siqueira Pedra and M. Salmhofer, Determinant bounds and
the Matsubara UV problem of many-fermion systems, Commun.\ Math.\ Phys.\
\textbf{282}, 797--818 (2008).
\bibitem{gm} A. Giuliani and V. Mastropietro, The two-dimensional Hubbard model
on the honeycomb lattice, Commun.\ Math.\ Phys.\ \textbf{293}, 301--346 (2010).
\bibitem{dffr} N. Datta, R. Fern\'andez, J. Fr\"ohlich and L. Rey-Bellet,
Low-temperature phase diagrams of quantum lattice systems. II. Convergent
perturbation expansions and stability in systems with infinite degeneracy,
Helv.\ Phys.\ Acta \textbf{69}, 752--820 (1996).
\bibitem{adhh} D. Abanin, W. De Roeck, W. W. Ho and F. Huveneers, A rigorous
theory of many-body prethermalization for periodically driven and closed
quantum systems, Commun.\ Math.\ Phys.\ \textbf{354}, 809--827 (2017).
\bibitem{flint} The FLINT team, FLINT: Fast Library for Number Theory (with Arb
ball arithmetic), \href{https://flintlib.org}{https://flintlib.org}.
\end{thebibliography}
\end{document}